\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[final,stretch=15,shrink=20]{microtype}
\usepackage{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{array,booktabs,tabularx,enumitem}
\usepackage[table]{xcolor}
\usepackage{graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{titlesec,needspace,placeins,fancyhdr}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{Ink}{HTML}{123443}
\definecolor{Sea}{HTML}{006762}
\definecolor{Soft}{HTML}{E6F1EE}
\definecolor{Slate}{HTML}{495D6B}
\usepackage[unicode=true,pdfencoding=auto,psdextra,bookmarksnumbered=true,
  colorlinks=true,linkcolor=Sea,citecolor=Sea,urlcolor=Sea,
  pdfdisplaydoctitle=true,pdfauthor={Kazuki Matoya},
  pdfsubject={Commutative symbolic rank over an arbitrary field},
  pdfkeywords={Edmonds' problem, symbolic rank, polynomial identity testing, matrix completion, linear delta-matroids, Lean 4}]{hyperref}
\newcommand{\F}{\mathbb{F}}
\newcommand{\K}{\mathbb{K}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\T}{^{\mathsf T}}
\newcommand{\Op}{O^{+}}
\newcommand{\ann}{\mathcal{V}}

\DeclareMathOperator{\rk}{rank}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\Span}{span}

\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\row}{row}
\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\Pf}{Pf}
\newcommand{\sh}{\mathbin{\triangle}}
  \newcommand{\sfont}{\sffamily}
  \newcommand{\thbody}{\itshape}
  \renewcommand{\baselinestretch}{1.032}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\setlist{itemsep=2pt,topsep=4pt,parsep=2pt,leftmargin=1.8em}
\newtheoremstyle{result}{8pt plus 2pt minus 2pt}{7pt plus 1pt minus 1pt}%
  {\thbody}{}{\normalfont\bfseries\color{Ink}}{.}{.55em}{}
\newtheoremstyle{exposition}{7pt plus 1pt}{6pt plus 1pt}%
  {\normalfont}{}{\normalfont\bfseries\color{Ink}}{.}{.55em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{exposition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\titleformat{\subsubsection}{\sfont\bfseries\normalsize\color{Ink}}%
  {\thesubsubsection}{.6em}{}
\titleformat{\paragraph}[runin]{\normalfont\bfseries\color{Ink}}{}{0pt}{}[]
\titlespacing*{\subsubsection}{0pt}{2ex plus .5ex}{.7ex}
\titlespacing*{\paragraph}{0pt}{1.2ex plus .5ex minus .2ex}{.55em}

\newcommand{\papertoc}{\clearpage
  \begingroup\small
  \pdfbookmark[1]{\contentsname}{toc}\markboth{\contentsname}{}\tableofcontents
  \endgroup\clearpage}
\makeatletter
\let\@mkboth\@gobbletwo
\makeatother

\newcommand{\MSTitle}{A Deterministic Subcubic Algorithm for Edmonds' Problem with Rank-Two Coefficients}
\newcommand{\MSPaperTitle}{A Deterministic Subcubic Algorithm for Edmonds' Problem with Rank-Two Coefficients}
\newcommand{\MSDisplayTitle}{A Deterministic Subcubic Algorithm for\\Edmonds' Problem with Rank-Two Coefficients}
\newcommand{\MSShortTitle}{A Subcubic Algorithm for Edmonds' Problem}
\newcommand{\MSRecord}{Hexagon 2612.12918}
\newcommand{\MSRecordLink}{https://hexagonmath.org/2612.12918}
\newcommand{\MSBeforeDate}{Revision of \href{https://hexagonmath.org/2612.12918v2}{v2}\enspace\textperiodcentered\enspace }
\newcommand{\MSDate}{1 January 2027}
\newcommand{\MSMain}{thm:main}
\newcommand{\MSProofSection}{sec:verification}
\newcommand{\MSProofURL}{https://github.com/tomabou/math/tree/a9c74f3ff31b340994f0bbb70b8bc4939671ff82/rank2-edmonds}
\newcommand{\MSProofID}{a9c74f3ff31b}
\newcommand{\MSDeclaration}{Rank2.compiled}
\newcommand{\MSProofFile}{https://github.com/tomabou/math/blob/a9c74f3ff31b340994f0bbb70b8bc4939671ff82/rank2-edmonds/Rank2/Compiled.lean\#L24}
\newcommand{\MSTextWidth}{450pt}

\RequirePackage{geometry,xcolor,fancyhdr,titlesec,hyperref,etoolbox}
\providecommand{\MSTextWidth}{158mm}
\providecommand{\MSAuthor}{Kazuki Matoya}
\providecommand{\MSOrcid}{0009-0003-6714-827X}
\providecommand{\MSAuthorPage}{https://github.com/tomabou}
\providecommand{\MSDisplayTitle}{\MSTitle}
\providecommand{\MSPaperTitle}{\MSTitle}
\providecommand{\MSDate}{\today}
\providecommand{\MSRecord}{Preprint}
\providecommand{\MSRecordLink}{}
\providecommand{\MSBeforeDate}{}
\providecommand{\MSMain}{thm:main}
\providecommand{\MSProofSection}{sec:verification}
\providecommand{\MSProofURL}{}
\providecommand{\MSProofID}{}
\providecommand{\MSProofFile}{}
\providecommand{\MSDeclaration}{}
\providecommand{\MSProofHeading}{Formal verification}
\providecommand{\MSShortTitle}{\MSTitle}
\providecommand{\MSIfLink}[2]{\ifdefempty{#1}{#2}{\href{#1}{#2}}}
\definecolor{MSInk}{HTML}{15364A}
\definecolor{MSAccent}{HTML}{00635E}
\definecolor{MSSlate}{HTML}{41576A}
\definecolor{MSRule}{HTML}{A0BABB}
\title{\MSTitle}
\author{\MSAuthor}
\date{\MSDate}
\hypersetup{pdfauthor={\MSAuthor},pdftitle={\MSPaperTitle},pdflang={en},
  pdfdisplaydoctitle=true,colorlinks=true,linkcolor=MSAccent,
  citecolor=MSAccent,urlcolor=MSAccent,bookmarksnumbered=true}
\newcommand{\MSRoman}{\fontfamily{lmr}\selectfont}
\newcommand{\MSSans}{\fontfamily{lmss}\selectfont}
\newcommand{\MSPageNumber}{{\small\MSSans\color{MSInk}\thepage}}
\fancypagestyle{msopening}{\fancyhf{}\fancyfoot[C]{\MSPageNumber}%
 }
\titleformat{\section}{\normalfont\MSRoman\bfseries\fontsize{14}{17}\selectfont\color{MSInk}}%
  {\textcolor{MSAccent}{\thesection}}{.68em}{}
\titleformat{\subsection}{\normalfont\MSRoman\bfseries\fontsize{12}{15}\selectfont\color{MSInk}}%
  {\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .9ex minus .3ex}{1.25ex plus .25ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.85ex plus .25ex}
\newcommand{\MSRuleLine}[2]{\par\nobreak\nointerlineskip
  \hbox{\color{#1}\rule{\linewidth}{#2}}\par\nobreak}
\renewcommand{\maketitle}{%
  \thispagestyle{msopening}\pdfbookmark[1]{Title and abstract}{msopening}%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  {\MSSans\small\color{MSSlate}\MSIfLink{\MSRecordLink}{\textbf{\MSRecord}}%
     \hfill\MSBeforeDate\MSDate\par}
  \vspace{6pt}\MSRuleLine{MSAccent}{.85pt}\vspace{10pt}%
  {\MSRoman\bfseries\fontsize{18}{21.6}\selectfont\color{MSInk}%
    \raggedright\MSDisplayTitle\par}
  \vspace{7pt}%
  {\MSRoman\large\color{MSInk}\MSAuthor
    \hfill{\MSSans\footnotesize\href{https://orcid.org/\MSOrcid}{ORCID \MSOrcid}%
    \hspace{1.2em}\href{\MSAuthorPage}{Contact}}\par}
  \vspace{8pt}\MSRuleLine{MSRule}{.45pt}\vspace{7pt}%
  \endgroup}
\renewenvironment{abstract}{\par\begingroup\small\setlength{\parindent}{0pt}%
  \setlength{\parskip}{2.5pt}\textbf{\color{MSInk}Abstract.}\enspace\ignorespaces}%
  {\par\endgroup\nobreak\vspace{6pt}}
\newcommand{\MSGuide}[1]{%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  \MSRuleLine{MSRule}{.45pt}\vspace{6pt}%
  {\MSSans\small\bfseries\hyperref[\MSMain]{Theorem~\ref*{\MSMain}}%
   \hspace{1.3em}\hyperref[\MSProofSection]{\MSProofHeading}%
   \ifdefempty{\MSProofURL}{}{\hfill\href{\MSProofURL}{Proof sources \texttt{\MSProofID}}}\par}
  \ifdefempty{\MSProofFile}{}{%
   \vspace{2pt}{\small\color{MSSlate}\MSSans Lean 4\enspace
      \href{\MSProofFile}{\texttt{\MSDeclaration}}\par}%
  }%
  \vspace{2pt}{\small\color{MSSlate}\raggedright #1\par}%
  \vspace{6pt}\MSRuleLine{MSRule}{.45pt}\endgroup}

\begin{document}
\maketitle
\begin{abstract}
Given an $n\times p$ matrix of affine functions in $m$ variables, we seek the largest square submatrix whose determinant is not identically zero. Each variable's coefficient matrix has rank at most two. Let $N=1+n+p+m$ and fix $0<\varepsilon<0.005$. When each variable coefficient is given as a product of an $n\times2$ and a $2\times p$ matrix, our deterministic algorithm uses $O_\varepsilon(N^{2.995+\varepsilon})$ operations over any field. This is subcubic. For dense rational inputs the bound, including factorization, drops from $O(N^{14})$ in Matoya's earlier work (Hexagon 2612.09001) to $O(N^3)$. We batch rank increases and record dependencies in a forest. We return the rank, a witnessing minor and a point making it nonzero, using at most a quadratic extension. Lean 4 verifies rank and cost for one program across all sizes, and witness recovery for programs indexed by input dimensions.
\end{abstract}
\MSGuide{Section~\ref{sec:concept} explains the search, Section~\ref{sec:applications} gives the applications and Section~\ref{sec:verification} maps the outputs to Lean.}

\section{Introduction}\label{sec:intro}

A matrix can have a perfect matching between its rows and columns and still have identically zero determinant. If each occupied position is a different indeterminate, every matching gives its own monomial, and no cancellation is possible. With two signed occurrences of each variable, as in the Tutte matrix of a triangle, the two cycle orientations cancel. This is a first place to study the effect of commutativity on Edmonds' symbolic rank problem \cite[p.~244]{edmonds}.

Let $\F$ be any field. Take $m$ independent commuting variables and an $n\times p$ matrix
\begin{equation}\label{eq:main}
 A(X)=A_0+\sum_{i=1}^m X_i U_iV_i,\qquad
 U_i\in\F^{n\times 2},\qquad V_i\in\F^{2\times p}.
\end{equation}
Zero padding allows ranks zero and one. There is no restriction on $A_0$. Put $[m]=\{1,\ldots,m\}$ and define
\[
 \rho(S)=\rk_{\F(X)}\left(A_0+\sum_{i\in S} X_i U_iV_i\right),\qquad
 r_*=\rho([m]),\qquad M=1+m,\quad N=1+n+p+m .
\]
Thus $r_*$ is the largest order of a minor that is a nonzero polynomial. It is also the maximum numerical rank if extension fields are allowed. For a square matrix, testing $r_*=n$ decides determinant nonvanishing.

\begin{theorem}[Main result]\label{thm:main}
For each $\varepsilon>0$ there is a deterministic algorithm, common to all dimensions and fields, with the following bounds for~\eqref{eq:main}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item It computes $r_*$, an assignment attaining $r_*$ and the row and column sets of a minor witnessing it in
\begin{equation}\label{eq:rankcost}
       O_\varepsilon\bigl(N^{9/4+\varepsilon}+M^{599/200+\varepsilon}\bigr)
                      \quad\text{operations}.
\end{equation}
Any prescribed three distinct field elements suffice as the alphabet. Without such input, the output may use an extension of degree at most two.
\Needspace{8\baselineskip}
\item It computes, in total time
\begin{equation}\label{eq:maskcost}
       O_\varepsilon\bigl(N^{9/4+\varepsilon}+M^{7/2+\varepsilon}\bigr),
\end{equation}
the lexicographically least bit vector $\mathbf1_S$ with $\rho(S)=r_*$, using the given variable order and $0<1$. It can return a witnessing assignment of support $S$, a minor of order $r_*$ and the exponents and coefficient of a nonzero term of that minor with support $S$.
\end{enumerate}
The costs count unit arithmetic, zero tests, comparisons, elementary index operations and individual array accesses. Over $\Q$ the intermediate bit lengths are polynomial in the input length. If the coefficients are supplied as dense matrices, add $O((1+m)np+N)$ for reading and factoring them.
\end{theorem}

In particular, $599/200=2.995$, so taking $\varepsilon=1/1000$ gives exponent $2.996$ in $N$, and in $M$ when $n+p=O(M)$. The distinction between the two input formats is necessary. On an all-zero dense input, a deterministic algorithm missing even one variable-coefficient entry could not distinguish changing just that entry to one. At $n=p=m$ reading alone can therefore take cubic time.

\paragraph{What is recovered?}
Every retained index is indispensable, but the lexicographic order need not minimize cardinality. For $\diag(X_1+X_2,X_1+X_3)$ it gives $\{2,3\}$ although $\{1\}$ works. For $s=|S|$, bisection gives all outputs of~(ii) in $O_\varepsilon(N^{9/4+\varepsilon}+(1+s)M^{5/2+\varepsilon})$ operations (Corollary~\ref{as:outsize}). How the term encodes a combinatorial object depends on the reduction. In several cases a different recovery step gives the object at the cost of~(i).
The \href{https://github.com/tomabou/math/blob/a9c74f3ff31b340994f0bbb70b8bc4939671ff82/rank2-edmonds/Rank2/Device/Example.lean}{formal version of the diagonal example}
uses indices starting at zero and returns the mask $(0,1,1)$.

\Needspace{13\baselineskip}
\paragraph{Reading the guarantees.}
The two bounds in Theorem~\ref{thm:main} cover different outputs.
The uniform Lean theorem \texttt{Rank2.compiled} has two modes.
Section~\ref{sec:verification} describes the additional witness theorems
for programs chosen separately for each input shape.
\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.20\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.33\linewidth}@{}}
\toprule
Bound & Outputs in this paper & Outputs of \texttt{Rank2.compiled}\\
\midrule
\eqref{eq:rankcost}, part~(i) & Rank, a maximizing point and a minor & Rank\\
\eqref{eq:maskcost}, part~(ii) & Rank, least support in lexicographic order, a point, a minor and a term with its coefficient & Rank and least support in lexicographic order\\
\bottomrule
\end{tabularx}
\end{center}
The support guarantee includes existence of a corresponding term and
realizing points. For the bounds that depend on $s$ and for the applications,
see Corollary~\ref{as:outsize} and Section~\ref{sec:applications}, respectively.

\Needspace{5\baselineskip}
\subsection{Which problems are included?}\label{sec:included}

A single rank-one coefficient can link two vector configurations. With rank two we can also require the two vectors of a pair to be selected together. Table~\ref{tab:includes} shows how the two constructions specialize to graphs. Write $e_a$ for a coordinate vector and $u\wedge v=uv\T-vu\T$. There is one variable per edge, common label or pair. In a bipartite graph the two coordinate vectors belong to the two different vertex spaces.

\begin{table}[ht]
\centering\small
\caption{Homogeneous instances ($A_0=0$). The last column specifies the combinatorial optimum. Section~\ref{sec:pfaffian} proves the formulas and gives the recovery procedures.}\label{tab:includes}
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}ll>{\raggedright\arraybackslash}X@{}}
\toprule
Problem & Coefficient & Meaning of the rank\\
\midrule
Bipartite matching & $e_a e_b\T$ & $r_*$ is the maximum matching size.\\
Linear matroid intersection & $u_i v_i\T$ & $r_*$ is the largest size of a label set independent in both configurations.\\
Graph matching & $e_a\wedge e_b$ & $r_*/2$ is the maximum matching size.\\
Linear matroid parity & $u_i\wedge v_i$ & $r_*/2$ is the largest number of pairs whose combined vectors are independent.\\
\bottomrule
\end{tabularx}
\end{table}

For example, replacing the vectors of a pair by the two endpoint vectors makes independence of the combined vectors equivalent to the absence of a repeated vertex. The factor of two in the last two rows counts the two vectors contributed by each selected pair. Rank two also allows the rows and columns involved in a variable to be chosen independently. An arbitrary $2\times2$ block in a partitioned matrix, multiplied by its own variable, is one such coefficient.

The constant matrix allows prescribed entries and couplings between these choices. A matrix in which every unknown occurs at most twice fits by using at most two elementary matrices per unknown. Conversely, adding rows and columns gives this form for any input~\eqref{eq:main}, with a known rank offset (Section~\ref{sec:representation}). An alternating constant part also lets us express feasibility conditions by nonsingular principal submatrices. For instance, Equation~\eqref{eq:closest} turns a minimum symmetric difference of two feasible sets into the number of specified rows minus their symbolic rank. The variables in that construction record edges between two copies of a ground set. The sets themselves must be decoded from the minor.

\paragraph{The base field matters.}
Over $\mathbb F_2$ the read-twice matrix
\[
            [X]\ \oplus\ \begin{pmatrix}X&1\\1&1\end{pmatrix}
\]
has determinant $X(X-1)$, but both numerical ranks are two \cite[\S1.2]{matoya-two}. In fact, deciding nonsingular completion over $\mathbb F_2$ is NP-complete even with each symbol used at most twice \cite[Corollaries 3 and 10]{hky}. Over any explicitly represented field with a supplied three-element alphabet, part~(i) gives a ground-field completion.

\Needspace{5\baselineskip}
\subsection{Related work and scope of the improvement}\label{sec:literature}

We write $\Op(B)$ for $O_\eta(BL^\eta)$ for every fixed $\eta>0$, where $L$ is the local size parameter, at least two. For expressions involving only $M$ or only $N$ use that parameter, increased to two if necessary. Products of a fixed number of slacks and polylogarithms are absorbed by starting with smaller $\eta$.

\paragraph{Identity testing and the rank-two boundary.}
Random substitution followed by elimination has long been available \cite{lov79,zippel,schwartz}. A fixed nonzero minor of order $r_*$ has total degree at most $r_*$. Uniform independent sampling from $s$ distinct values misses it with probability at most $r_*/s$. With a sufficiently large extension this gives a randomized value algorithm at essentially the cost of matrix multiplication. Our aim is a worst-case deterministic bound.

A read-twice matrix has entries that are constants or variables, each variable in at most two positions. Aravind and Joglekar \cite[\S5]{aj} singled out identity testing for its determinant. The rank bound in~\eqref{eq:main} is invariant under row and column basis changes, and the converse reduction to two occurrences increases the dimensions only linearly. The determinantal representation is credited to Anderson, Shpilka and Volk in \cite[Remark~2.10]{il}. Equation~\eqref{eq:readtwo} gives the pointwise rectangular rank identity of \cite[\S1.1, Eq.~(2)]{matoya-two}.

The starting point is the deterministic polynomial-time algorithm for rank two \cite[Theorem~1]{matoya-two}. For explicit coefficients it gives $O(N^{14})$ with a grid of $32(m+2)^3$ elements (also over $\Q$ without a grid) and $O(N^{155})$ without a grid over arbitrary fields. Both include a point and a minor. The latter uses $\{1,u,u^2\}^m$ with one indeterminate $u$. To isolate the gain in the rank search, Table~\ref{tab:comparison} uses a stronger comparison. Applying our field simulation to the earlier grid algorithm gives $\Op(N^{14})$ even without a supplied grid, with extension degree at most two (Remark~\ref{rem:oldgrid}). Our bound~\eqref{eq:rankcost} plus a dense scan gives $O(N^3)$ for $\varepsilon<1/200$ and the factored bound is strictly subcubic.
\paragraph{Other coefficient bounds and objectives.}
The fixed-coefficient-rank theorem \cite[Theorem~1]{matoya-bounded}
returns the rank for any fixed bound $d$ in place of two, with a
polynomial depending on $d$. The weighted result
\cite[Theorem~1.1]{matoya-weighted} treats square pencils with signed
integer weights on the variables. It optimizes over the exponents of
surviving determinant monomials. Here we order the supports of rank
witnesses, even when every full-size determinant vanishes. Exponents
with the same support can have different weights.

\paragraph{Matching, matroids and completion.}
The rank-one homogeneous case is linear matroid intersection. An arbitrary constant part is allowed by Ivanyos, Karpinski and Saxena \cite{iks} and by Soma \cite[Theorem~3.2]{soma}, who gives a bound with exponent $2.77$. The homogeneous alternating case is linear matroid parity \cite{lov80,lov81,lov89,schrijver}, and includes graph matching through the Tutte matrix \cite{tutte,geelen}. We give the formulas and recovery in Section~\ref{sec:pfaffian}. Faster specialized algorithms are available for these problems. For instance, on full-row-rank inputs of rank and width both of order $b$, deterministic bounds $\Op(b^{5/2})$ are available for linear matroid intersection \cite[Theorem~1.1]{hamada} and, over a fixed field, linear matroid parity \cite[Theorem~1.1]{matoya-parity}. The former gives $\Op(N^{5/2})$ even with a constant term in the rank-one case (Remark~\ref{rem:rankone}). For parity see also the $O(b^3)$ shortest augmenting path algorithm of Hamada and Iwata \cite[Theorem~1.1]{hamada-iwata}.

Allowing an arbitrary \emph{alternating} constant matrix changes this comparison. Given alternating $A_0$ of order $n$ and $m$ pairs $(u_i,v_i)$, maximize the rank of
\[
          A_0+\sum_i x_i(u_i v_i\T-v_i u_i\T).
\]
Soma \cite[Theorems 4.3 and 5.2]{soma} obtains $O((m+n)^4)$ via mixed alternating completion. Pak \cite[Theorem~1.1]{pak} obtains a Boolean assignment in $O(mn^3)$ over $\Q$. Mixed completion is also closely related to linear delta-matroid parity \cite{geelen-iwata}. Combining earlier methods yields $\Op((1+n+m)^{13/4})$ for the Boolean assignment, as we detail in Remark~\ref{rem:altcompare}. Corollary~\ref{cor:alt} obtains one over every field in~\eqref{eq:rankcost}. This improves all three bounds for $m=\Theta(n)$ on factored inputs. For other dimension ratios we also apply compression to the earlier algorithms (Figure~\ref{fig:density}).

\paragraph{Linear delta-matroids.}
Here a linear delta-matroid is given by the index sets of nonsingular principal submatrices of an alternating matrix, allowing a twist by symmetric difference. Projection permits private indices. Given a partition of the public indices into pairs, minimize the number met in exactly one element by a feasible set. Geelen, Iwata and Murota \cite{gim} gave a deterministic augmenting algorithm for linear delta-matroid parity. Koana and Wahlstr\"om \cite[\S1 and Corollary~1, full version]{kw} describe a deterministic implementation bound $O(b^{\omega+1})$ and obtain randomized $O(b^\omega)$ algorithms with high probability over sufficiently large common fields, including for projected inputs. They also discuss weighted variants. Here $\omega$ denotes a square multiplication exponent and $b$ bounds the total dimension.

Theorem~\ref{thm:dm} gives a deterministic $\Op(b^{2.995})$ bound with the actual sets, including private witnesses. For unweighted parity this improves the cited deterministic implementation bound even with fast multiplication. The theorem also handles disjoint covering, symmetric difference, common feasibility and partition. The same bound holds for signed penalties on broken pairs and for weighted symmetric difference and disjoint covering (Corollary~\ref{cor:dmweights}). The key is that on an alternating pencil one can meet all prefix row ranks simultaneously (Proposition~\ref{prop:rowgreedy}). For comparison we derive two bounds using earlier algorithms. Reduction to general weighted intersection gives $O(b^5)$ (Remark~\ref{rem:dmcompare}), and using one unweighted search of \cite{gim} per priority decision gives $\Op(b^{13/4})$ (Proposition~\ref{prop:priority}). Maximizing the weight of a common feasible set remains a separate objective \cite{matoya,matoya-witness}.

\paragraph{Partitioned matrices.}
The problem includes a matrix divided into $\mu$ by $\nu$ blocks, each a constant matrix of order two times its own symbol. Iwata and Murota \cite{im} gave a min--max theorem and Hirai and Iwamasa \cite[Theorems 1.1 and 2.4]{hi} a combinatorial $O((\mu\nu)^2\min(\mu,\nu))$ algorithm. Iwamasa's more general degree algorithm \cite[Theorem~1.1]{iw-degree} gives $O(\mu\nu\min(\mu,\nu)^2)$ for the value by setting all degrees to zero and taking the last order with finite degree.

Hirai and Iwamasa \cite[\S5, preprint version]{hi} also outline an $O(\mu\nu\min(\mu,\nu))$ algorithm without a proof there. For sparse inputs we compare with their fully analyzed algorithm.

For a nonempty set $E$ of nonzero blocks, \cite[Theorems 3.1 and 3.2]{hi} gives $O(|E|^2\min(\mu,\nu))$ work after initialization. For $\mu,\nu,|E|=\Theta(b)$, Corollary~\ref{cor:blocks} improves this cubic bound to $\Op(b^{599/200})$, including a maximum matching in their sense and a Boolean assignment. For dense square partitions with $b^2$ variables the exponent in the side length $b$ would be $5.99$. This improvement concerns sparse inputs.

\begin{table}[ht]
\centering\small
\caption{Selected deterministic upper bounds, as exponents of $b$ up to arbitrarily small slack. Rows 1, 2 and 4 compare with bounds derived here from earlier algorithms. In rows 1--2 the input is factored and $n,p,m=\Theta(b)$. In rows 3--4 the total presentation size in indices is $\Theta(b)$. In row 5, $\mu,\nu,|E|=\Theta(b)$.}\label{tab:comparison}
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.11}
\begin{tabularx}{\linewidth}{@{}Xlrr@{}}
\toprule
Task & Comparison & Bound & Here\\
\midrule
General rank and point, arbitrary field, no grid & Remark~\ref{rem:oldgrid} & $14$ & $2.995$\\
Alternating Boolean completion & Remark~\ref{rem:altcompare} & $3.25$ & $2.995$\\
Fewest broken pairs & \cite{gim,kw} & $3.25$ & $2.995$\\
Signed cost of broken pairs & Prop.~\ref{prop:priority} & $3.25$ & $2.995$\\
Sparse block matching & \cite[Thms.~3.1, 3.2]{hi} & $3$ & $2.995$\\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Noncommutative rank.}
For that homogeneous block class the commutative and noncommutative ranks agree. In general, deterministic algorithms for noncommutative rank \cite{ggow,iqs} solve a relaxation. See Hirai \cite{hirai} for the associated polytopes. For general~\eqref{eq:main}, after homogenization the noncommutative rank is half the symbolic rank of the generic blow-up of size two \cite[Theorem~1.1]{iwamasa}. The relaxation can nevertheless be strict. For example,
\[
            \begin{pmatrix}0&X&Y\\-X&0&Z\\-Y&-Z&0\end{pmatrix}
\]
has commutative rank two. Substituting $I_2,E_{12},E_{21}$ for $X,Y,Z$ gives rank six, since the Schur complement is a commutator with diagonal entries $1,-1$ up to sign. It is precisely cancellation with \emph{commuting} variables that the tests below must recognize.

\paragraph{Matrix multiplication.}
Following the square bound of OpenAI \cite{openai} and Uzna\'nski's rectangular analysis \cite{uzn}, Amanov, van den Berg and Zuiddam \cite[Theorem~1.2]{abz} give the tensor bound used here. In particular the shape $(b,\sqrt b,b)$ costs $\Op(b^2)$, uniformly over fields (Lemma~\ref{lem:mm}).

\Needspace{8\baselineskip}
\section{How the algorithm finds rank}\label{sec:concept}

\Needspace{5\baselineskip}
\subsection{Moving without gaining rank}

Start from a numerical assignment, for instance zero. A first idea is to try changing a few variables and to accept only a strict rank improvement. This strategy can fail even at coefficient rank one. For $d\ge2$, take diagonal entries $1,\ldots,1,0$, with $X_i$ at $(i,i+1)$ for $i<d$ and $X_d$ at $(d,1)$. All other entries are zero. The determinant is $(-1)^{d-1}X_1\cdots X_d$ and the leading minor of order $d-1$ is one. Every proper subset of the changes from zero leaves the rank exactly $d-1$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=8.7mm,y=7.35mm,>=Stealth,every node/.style={font=\small}]
\node[inner sep=0] at (-4.35,0) {$\displaystyle
\begin{pmatrix}
 1&X_1&0&0&0\\
 0&1&X_2&0&0\\
 0&0&1&X_3&0\\
 0&0&0&1&X_4\\
 X_5&0&0&0&0
\end{pmatrix}$};
\foreach \i in {1,2,3,4} {
 \draw[Slate!65,thick] (\i,.94)--(\i,-.94);
 \draw[Sea,very thick] (\i,.94)--(\i+1,-.94);
}
\draw[Sea,very thick] (5,.94) -- (5.5,.94) -- (5.5,-1.75) -- (.5,-1.75) -- (.5,-.94) -- (1,-.94);
\foreach \i in {1,2,3,4,5} {
 \node[circle,draw=Ink,fill=white,inner sep=1.65pt] at (\i,.94) {$\i$};
 \node[circle,draw=Ink,fill=white,inner sep=1.65pt] at (\i,-.94) {$\i$};
}
\node[left,text=Slate] at (.56,.94) {rows};
\node[left,text=Slate] at (.56,-.94) {columns};
\end{tikzpicture}
\caption{Keeping the four constant edges (vertical) certifies rank four. To reach rank five all five variable edges (green) are needed. Moving just four variables leaves a one-coordinate improvement available.}\label{fig:cycle}
\end{figure}

The first principle is to change the center of the search even when the rank stays fixed. At a point of rank $r$, keep a nonsingular pivot of order $r$. After its elimination all the rank still to be gained is in a matrix of rational functions of a shift $X$, namely
\[
          L\,X(I-CX)^{-1}R .
\]
Here $X$ repeats each scalar shift twice along the diagonal. The end matrices $L,R$ are the parts of the factors visible after elimination. The middle matrix $C$ describes what passes through the pivot. Its effect can be seen by expanding the expression as $LXR+LXCXR+\cdots$. Different orders of traversing the blocks can contribute to the same monomial. Finding a path in the nonzero pattern would not settle whether their sum vanishes.

This residual and the idea of moving at fixed rank already appear in \cite[\S\S2--3]{matoya-two}. For one scalar entry with all terminal blocks active, that algorithm tests restrictions to at most five variables and changes up to three coordinates at a time to reveal new interactions. It budgets for testing up to $np$ residual entries on each of up to $1+\min(n,p)$ passes. Even a unit charge for each test in that accounting gives a cubic bound in the balanced case. Two changes are needed. We will share work across different entries, and we will avoid paying the cost of an exact search after each gain.

Call the symbolic rank of this residual matrix the \emph{gap} $\Delta$. A nonzero numerical residual that keeps the pivot gives an improvement. A zero one changes the center without losing any rank. The algorithm never calls a subroutine to read $\Delta$. It keeps upper bounds, certified by the way a search stops.

\Needspace{5\baselineskip}
\subsection{Learning the dependencies}

The second principle is to learn which constant rows $a$ kill $X(I-CX)^{-1}R$ identically. If we know this subspace, we can test whether it contains all rows of $L$. Even partial information helps. If, modulo certified annihilating rows, the remaining rows span at most $b$ dimensions, the gap is at most $b$.

Why can these dependencies be learned cheaply? Write $a_i,R_i$ for the parts of $a,R$ at block $i$. The linear coefficient requires $a_iR_i=0$. Since the block has width two, $R_i\ne0$ leaves at most a line of possibilities for $a_i$. When two blocks each leave a line, the mixed quadratic coefficient can force a ratio between their two scalar multipliers. We will prove that the entire annihilator has a basis with disjoint block supports, apart from unrestricted coordinates, even if some blocks of $R$ vanish. This makes it possible to share deductions across the many rows of $L$.

\begin{example}\label{ex:ratio}
Here is a small example of how the dependencies appear. For a column $x=(x_1,x_2,x_3)\T$ of variables and scalars $d_1,d_2,d_3$, take
\[
 \begin{pmatrix}I_3&x\\ x\T D H&0\end{pmatrix},
 \qquad D=\diag(d_1,d_2,d_3),\qquad
 H=\begin{pmatrix}0&1&0\\-1&0&1\\0&-1&0\end{pmatrix}.
\]
Each variable occurs in the last row and the last column only. Its coefficient has rank at most two. The residual after eliminating $I_3$ is
\[
       -x\T D H x=(d_2-d_1)x_1x_2+(d_3-d_2)x_2x_3 .
\]
The two mixed terms give the constraints $d_1=d_2$ and $d_2=d_3$. Thus the path $1,2,3$ leaves one possible direction $(1,1,1)$ for cancellation. With $(d_1,d_2,d_3)=(1,1,0)$, start at zero and set $x_2=1$ first. The rank remains three, but the residual becomes $-x_3$, and $x_3=1$ raises the rank. With all three multipliers equal the cancellation is complete in every characteristic. In a general pencil the analogous pairwise constraints are only necessary. The determinant of the matrix in Figure~\ref{fig:cycle}, for instance, has no nonzero term of degree two or less.
\end{example}

In the general algorithm a forest stores these ratios. A tree can predict only one direction, which must still pass a test for cancellation of \emph{all} orders. That test is the scalar problem of Section~\ref{int:sec}. Its proof splits a table along rank-one interactions and analyzes the remaining pieces using, among other tools, Naji's equations characterizing intersection graphs of chords of a circle \cite{naji,traldi}. As a test fails, the search may expose a new block, join trees, or discard a direction. If the failed identity matters for $L$, it can instead give an increase in rank. Only the rows and columns needed immediately are updated. The other changes are accumulated for rectangular matrix products.

\Needspace{5\baselineskip}
\subsection{Spending less on the earlier improvements}

An exact forest search costs $\Op(M^{5/2})$ after compression. Paying this for each of a linear number of improvements would cost $\Op(M^{7/2})$. The third principle is to ask coarser questions while there is room for many improvements.

\begin{table}[ht]
\centering\small
\caption{Order of execution. Each row gives a guaranteed upper bound at the end of the stage. The procedure may reach a better point earlier.}\label{tab:schedule}
\begin{tabularx}{\linewidth}{@{}Xll@{}}
\toprule
Search & Gap after the stage & Total work\\
\midrule
Batching, Theorem~\ref{thm:batch} & $O(M^{0.995})$ & $\Op(M^{2.995})$\\
Shared restrictions, Theorem~\ref{thm:local} & $O(M^{0.72})$ & $\Op(M^{2.995})$\\
Threshold forests, Theorem~\ref{thm:forest} & $O(M^{0.49})$ & $\Op(M^{2.995})$\\
Exact forests, Theorem~\ref{thm:forest} & $0$ & $\Op(M^{2.99})$\\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Batching.}
When many improvements are possible, we want several independent ones at once. We group columns of $L$ into nearly optimal collections of independent sets. Tests with a designated column per block can then use a common restriction for a whole group. Simultaneous rank gains might cancel. We protect specific nonzero minors before accepting a common shift. Even if the gain is small, the sizes of the independent collections can improve. A bounded potential charges both kinds of progress.

\paragraph{Shared restrictions.}
We next build many small restrictions, adding blocks as new interactions are found. We keep the forest of an old restriction when it grows. Its answer is expressed by zero coordinates and ratios, so one can compare rows against a changing list of equations without testing a dense subspace each time. If no test produces an improvement, counting changes of dimension over repeated passes gives the gap bound.

\paragraph{Thresholds and deletion.}
Finally we allow a controlled number of unresolved directions in a forest. Lower thresholds need more work per search but can be reached after fewer rank increases. The final threshold is one, when integrality certifies exactness. This last search also explains the support bound. Setting one more variable to zero at a maximizing point costs at most two units of rank, so testing a deletion never requires restarting the earlier stages.

For a small support we can do better by bisecting the variable order. Set an entire interval to zero and maximize rank on the rest. If the answer uses three indices in this interval, the rank deficit is at most six. To process the left half, reintroduce the right half. To process the right half, return to the same point and reintroduce the indices kept on the left. Both searches face a gap of at most six. This is how the support size enters Corollary~\ref{as:outsize}.

We prove the ingredients in dependency order, which reverses much of Table~\ref{tab:schedule}. Both earlier searches use the forest as a subroutine. Section~\ref{sec:assembly} then gives the execution order and the proof of the main bounds. The support and application arguments can be read directly using the search guarantees.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=4.88cm,y=1.67cm,
 every node/.style={align=center,font=\small},
 entry/.style={draw=Ink!40,fill=white,rounded corners=2pt,
       text width=39mm,inner sep=3.5pt,minimum height=11mm},
 core/.style={entry,draw=Sea!80,fill=Soft},
 link/.style={-{Stealth[length=1.8mm,width=1.5mm]},draw=Ink!74,line width=.65pt}]
\node[entry] (shift) at (-1,2) {Change of center\\Lemma~\ref{lem:shift}};
\node[entry] (tree) at (0,2) {Test on a single tree\\Theorem~\ref{thm:internal}};
\node[entry] (merge) at (1,2) {Merging points\\Lemma~\ref{lem:merge}};
\node[core] (forest) at (0,1) {Forest search\\Theorem~\ref{thm:forest}};
\node[entry] (warm) at (0,0) {Reuse of a forest\\Theorem~\ref{thm:warm}};
\node[entry] (reach) at (1,0) {Reachable columns\\Lemma~\ref{lem:reach}};
\node[core] (local) at (0,-1) {Shared restrictions\\Theorem~\ref{thm:local}};
\node[core] (batch) at (1,-1) {Rank gains in batches\\Theorem~\ref{thm:batch}};
\node[entry] (exact) at (-1,-.5) {Small remaining gap\\Theorem~\ref{thm:forest}};
\node[core] (main) at (0,-2) {Rank and support\\Section~\ref{sec:assembly}};
\draw[link] (shift)--(tree);
\draw[link] (shift.south)--(forest.west);
\draw[link] (tree)--(forest);
\draw[link] (merge.south)--(forest.east);
\draw[link] (forest)--(warm);
\draw[link] (forest.south east)--(reach.north);
\draw[link] (forest.south west)--(exact.north);
\draw[link] (warm)--(local);
\draw[link] (reach.south west)--(local.north east);
\draw[link] (reach)--(batch);
\draw[link] (local)--(main);
\draw[link] (batch.south)--(main.east);
\draw[link] (exact.south)--(main.west);
\end{tikzpicture}
\caption{Main dependencies of the proof. An arrow points to a use of a result. The three searches, shaded above the final step, run in the opposite order from their construction in the paper.}\label{fig:proof}
\end{figure}

\paragraph{Reading the proof.}
The key link in Figure~\ref{fig:proof} is that a forest search has three uses. It closes a small gap, it lets us enlarge a restriction without discarding its state, and it constructs actual columns from evaluations on a small set of variables. The last use underlies both of the searches carried out before the gap is small. Most of Section~\ref{sec:applications} uses only Theorem~\ref{thm:main}, the primitives and Section~\ref{sec:rounding}. Row priorities also use the final forest of Theorem~\ref{thm:warm}.

\paragraph{Where the exponent comes from.}
A quadratic search per unit of rank would give a cubic bound. Batching lets us postpone even that expense until the gap is $O(M^{0.995})$. At the first scale of shared restrictions we can then spend $\Op(M^2)$ per call, including the pivot change. The product is $\Op(M^{2.995})$. As the gap falls, the restrictions can grow and the cost per call can rise. In the forest stage, for example, when the known gap bound is twice a threshold $a$, we need at most $2a$ calls to bring it below $a$. Each costs $\Op(M^{2.995}/a)$ in the threshold range of Theorem~\ref{thm:forest}. We halve the threshold down to $\lceil M^{0.49}\rceil$. At this point even exact searches cost only $\Op(M^{0.49}M^{2.5})$ in total. The proof in Section~\ref{sec:assembly} checks that the ranges of the three searches meet.
\papertoc
\phantomsection
\addcontentsline{toc}{section}{Guide to notation}
\markboth{Guide to notation}{}
\section*{Guide to notation}
\begingroup
\small
\noindent Page numbers link to the definitions or a central use. The meaning of a letter such as $R$ is local to the part of the argument indicated.\par
\medskip
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.34}
\noindent\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xr@{}}
\toprule
\rowcolor{Soft}\multicolumn{3}{@{}l@{}}{\hspace{4pt}\sfont\bfseries\color{Ink} Pencil and operation counts}\\
$A_0,U_i,V_i$ & Constant matrix and the two factors of coefficient $i$ & \pageref{eq:main}\\
$n,p,m$ & Rows, columns and variables & \pageref{eq:main}\\
$N,M$ & $1+n+p+m$ and $1+m$ & \pageref{eq:main}\\
$\rho(S),r_*$ & Symbolic rank using $S$ and using all variables & \pageref{eq:main}\\
$\Op,\ U(a,b,c)$ & Arbitrarily small exponent loss and the product bound & \pageref{eq:mm}\\
$\gamma(H,T)$ & Exponent for greedy elimination with $T$ rows, $H$ columns & \pageref{eq:widthpower}\\
$\F,\K$ & Input field and working extension field & \pageref{lem:grid}\\
\rowcolor{Soft}\multicolumn{3}{@{}l@{}}{\hspace{4pt}\sfont\bfseries\color{Ink} Transfers and changes of center}\\
$P$ & Inverse of the current pivot extended by zeros & \pageref{eq:lcr}\\
$X,\ T_C(X)$ & Block diagonal $\diag_i(X_i I_2)$ and $X(I-CX)^{-1}$ & \pageref{eq:lcr}\\
$L,C,R$ & Left terminal, central table and right terminal & \pageref{eq:lcr}\\
$\Delta$ & Rank still missing, equal to the symbolic rank of $LT_C(X)R$ & \pageref{eq:gap}\\
$C^Z,L^Z,R^Z$ & Tables after a regular shift $Z$, before further pivoting & \pageref{eq:shift}\\
$\ann(C,R)$ & Constant rows $a$ for which $aT_C(X)R=0$ & \pageref{eq:ann}\\
\rowcolor{Soft}\multicolumn{3}{@{}l@{}}{\hspace{4pt}\sfont\bfseries\color{Ink} Tests on trees and forests}\\
$e_{ij},a,h$ & Safety determinant, predicted row and $aT_C(X)b$ & \pageref{int:safe}\\
$W_{ij},H_{ij},d_i(j)$ & Normalized block, its lower left entry and mark test & \pageref{int:W}\\
$f_{ij},e$ & Pair labels and the constant in the Naji equations & \pageref{int:najieq}\\
$L_i,U_i$ & Positions of the two occurrences of $i$ in a word & \pageref{int:word}\\
$a$ & Target threshold for the remaining rank gap & \pageref{thm:forest}\\
$D,b=Rv,E_B$ & Active blocks, probe and coordinate mask for $B$ & \pageref{fo:active}\\
$A_B,U_B,Q$ & Two projections on a candidate and the forest test matrix & \pageref{fo:tables}\\
$J_1,\mathcal B$ & Exceptional inactive blocks and unresolved candidates & \pageref{fo:gap}\\
$Y,\Phi(Y)$ & Forest record and decreasing potential & \pageref{fo:potential}\\
\rowcolor{Soft}\multicolumn{3}{@{}l@{}}{\hspace{4pt}\sfont\bfseries\color{Ink} Sharing restrictions and batching rank gains}\\
$k,K=k^2$ & Local scale and number of passes & \pageref{thm:local}\\
$\ann_P,\mathcal H$ & Annihilator on $P$ and intersection of stored spaces & \pageref{loc:eq}\\
$s,r,q,b,g$ & Rank, two scales, target batch gain and stopping scale & \pageref{ba:scale}\\
$r_j,\Psi$ & Maximum coverage by $j$ independent sets and batch potential & \pageref{ba:potential}\\
\rowcolor{Soft}\multicolumn{3}{@{}l@{}}{\hspace{4pt}\sfont\bfseries\color{Ink} Recovery and applications}\\
$F_S,G$ & Restricted minor polynomial and its reciprocal transform & \pageref{as:reflect}\\
$D,t,R$ & $1+n+p$, $\min(m,np)$ and $1+t$ for width reduction & \pageref{as:resize}\\
$d,s$ & Initial rank gap and size of the lexicographically least support & \pageref{as:outsize}\\
$w,\delta,T$ & Sum of coefficient ranks, $w-d$ and $1+\min(m,\delta^2)$ & \pageref{as:complement}\\
$E,P_j,T_j,Z_j$ & Public indices, private indices, twist and private witness & \pageref{eq:dm}\\
$\mathcal U_j,z_v$ & List for tree $j$ and vector for row $v$ in a quotient & \pageref{eq:prmin}\\
\bottomrule
\end{tabularx}
\endgroup
\clearpage

\Needspace{8\baselineskip}
\section{Elementary operations and simultaneous nonvanishing}\label{sec:primitives}

We use exact arithmetic. An operation is a field addition, subtraction, multiplication, division by a tested nonzero element, a zero test, an elementary index or counter operation or comparison, or a single array read or write. Boolean flags and loop control are charged as well. A vector of length $s$ takes $O(s)$ operations to copy. Index sets are kept as lists or masks with explicit conversions. Ties can always be settled by the first available index in a scan. All counters and addresses are polynomially bounded in the dimensions for fixed accuracy. A ceiling of a fixed rational power can be found by comparing integer powers in binary search. We may charge even a polylogarithmic cost for these operations. The algorithms do not pack lists of scalars into integers. In the weighted application, weights may belong to a separate ordered field. We charge one unit for a comparison or elementary arithmetic operation on weights. In the matrix field only arithmetic and zero tests are used.

\Needspace{5\baselineskip}
\subsection{Products and elimination}

For three nonnegative exponents, sort them as $a\ge b\ge c$ and set
\begin{equation}\label{eq:mm}
 U(a,b,c)=a+b+\frac{\bigl((a+b)c-ab\bigr)_+^2}{4abc},
              \qquad x_+=\max(x,0),
\end{equation}
where the fraction is zero for $c=0$. We also use $U$ with its arguments in any order and put $\omega=9/4$.

\begin{lemma}\label{lem:mm}
A product with three axes bounded by constant multiples of $s^a,s^b,s^c$ costs $\Op(s^{U(a,b,c)})$ operations, uniformly over fields and over exponents in a fixed bounded range. In particular square products cost $\Op(s^\omega)$ and axes $s,s,\sqrt{s}$ cost $\Op(s^2)$. For zero-one inputs, the ordinary integer product can also be obtained in this bound.
\end{lemma}
\begin{proof}
We spell out what is needed from the rectangular matrix multiplication theorem \cite[Theorem~1.2]{abz}. Over any given field, for fixed positive rational axes exponents and $\sigma>U$, there are an integer $d\ge2$ and a bilinear formula for dimensions $i,j,k$ at least the respective powers of $d$, using $r<d^\sigma$ products of linear forms. Indeed that theorem bounds the infimum exponent of tensor rank. Permutations of the axes preserve tensor rank by the trilinear trace expression. For a zero exponent ordinary summation suffices.

First choose such a formula over $\Q$. The identities to check are just the coefficients of the product of two matrix units in each output entry. Thus the formula works in every characteristic except possibly the finitely many primes dividing its denominators. Test these primes by repeated addition of one and use, for each exception, a fixed formula over the corresponding prime field given by the same theorem. The finite data can even be found by exhaustive search for rational $\sigma$, checking the indicated identities, with all size and coefficient bounds tending to infinity together. All these data are fixed before the input dimensions or the field are known.

Let $\ell$ be least with $s\le d^\ell$, absorbing fixed dimension factors by a constant number of tiles. Pad to $i^\ell,j^\ell,k^\ell$ and recurse on blocks. In each term the left linear form precedes the right one, so the coefficient identities apply to block products. Flattening the product tensor in each direction gives $r\ge\max(ij,jk,ki)$, since different matrix units give slices of disjoint nonempty support. With $h$ levels left, making all linear forms and recombining the results takes $O((ij)^h+(jk)^h+(ki)^h)=O(r^h)$ operations, including padding, addresses and individual copies. Summation gives $O((1+\ell)r^\ell)$. For integer counting, simulate the rational formula with a fixed common denominator per linear layer. Numerators and denominators grow by a constant factor per layer, apart from the single multiplication at a leaf. On binary inputs their bit lengths are $O(\log(2s))$. Ordinary digit arithmetic absorbs this overhead in the slack.

Finally $0\le((a+b)c-ab)_+\le\min(ac,bc)$, so the added term in~\eqref{eq:mm} lies between zero and $c/4$. Hence $U$ is continuous also at the boundary. Round exponents upwards on a sufficiently fine fixed rational mesh. Uniform continuity makes the loss arbitrarily small. Among the finitely many shapes fitting the dimensions choose one of smallest $U$, testing fit by integer power comparisons. A coordinatewise upward rounding of the asserted bounds is among the fitting shapes. The two special cases follow by substitution.
\end{proof}

\begin{lemma}[Selected inverse]\label{lem:elim}
For a $t\times u$ array with $1\le t\le u$ one can find its rank, a row basis in greedy order, equally many columns giving a nonsingular submatrix on that basis, and the inverse of the submatrix, in $\Op(ut^{5/4})$ operations. One may transpose to give columns priority. In particular for dimensions at most $d$ one can also perform basis changes, find nullspaces, and compute determinants in $\Op(d^\omega)$.
\end{lemma}
\begin{proof}
For a single row scan for the first nonzero entry. Otherwise recurse on the first half of the rows, obtaining the pivot $P=A[I,J]$. For remaining rows $B$ form
\[
          A[B,\bar J]-A[B,J]P^{-1}A[I,\bar J]
\]
and recurse on this residual. The first half is spanned by its chosen rows. Independence modulo that span is exactly independence of residual rows, proving the priority assertion. Empty pivots contribute zero. On the selected submatrix use
\[
 \begin{pmatrix}P&D\\ E&G\end{pmatrix}=
 \begin{pmatrix}I&0\\EP^{-1}&I\end{pmatrix}
 \begin{pmatrix}P&0\\0&G-EP^{-1}D\end{pmatrix}
 \begin{pmatrix}I&P^{-1}D\\0&I\end{pmatrix}
\]
for the inverse and determinant, including permutation signs (count cycles). In a node with $b$ rows pad inner dimensions to $b$ and split the width into pieces of size $b$. The nonrecursive work is $\Op(ub^{\omega-1})$. Permutations, scans and extraction take $O(ub)$. Summing by levels gives a geometric series with ratio $2^{2-\omega}<1$, up to rounding. Basis changes reducing the matrix to an identity and zeros follow from the same two triangular eliminations and rescaling the pivot. The zero part gives the kernels. Extending the inverse by zero on other positions gives a \emph{selected inverse} $P_0$ with $A P_0 A=A$ and $P_0 A P_0=P_0$.

For priority on the longer axis, scan batches of at most $t$ columns. Order the previously kept columns before the next batch, pad with zeros to a square of order at most $2t$ and apply the transposed procedure. Induction gives the greedy basis of each prefix. The $\lceil u/t\rceil$ calls fit the same bound.
\end{proof}


\paragraph{When the number of columns is large.}
For integers $1\le T\le H$ put
\begin{equation}\label{eq:widthpower}
 \gamma(H,T)=
 \begin{cases}
  1+1/(4\log_T H)& T\ge2,\\
  1&T=1 .
 \end{cases}
\end{equation}
Thus $1\le\gamma(H,T)\le5/4$. The following variant is useful both for many variables and for many private indices in Section~\ref{sec:weighted}.

\begin{lemma}[Greedy choice in a wide array]\label{lem:wide}
In an array with at most $T$ rows and $H$ columns we can select the greedy column basis in any prescribed order in
\[
              O_\varepsilon\bigl(H T^{\gamma(H,T)+\varepsilon}\bigr)
\]
operations, for every fixed $\varepsilon>0$. The exponent loss is on $T$ alone.
\end{lemma}
\begin{proof}
Pad by zeros and read the columns in the given order. In the row recursion of Lemma~\ref{lem:elim}, keep the relative order of unselected columns at every step. We claim that the set of pivot columns, sorted back into input order, is already the greedy column basis. It suffices to check that their number in each prefix is the rank of that prefix. At a leaf this follows from choosing the first nonzero entry. By induction the pivots chosen on the upper rows within any prefix span the upper parts of all columns of that prefix. These upper pivots are independent. Consequently the elimination of an upper nonpivot column uses no pivot farther to the right. The rank of the full prefix is therefore the number of upper pivots in it plus the rank of the corresponding prefix in the lower residual. Induction gives the claim. A mask and a scan restore the original order.

For $T\ge2$, fix an integer $C>1$ with $1/(4C)<\varepsilon/3$. First take a width bounded by $2T^a$, where $1\le a\le C$. Apply Lemma~\ref{lem:mm} to the entire rectangles in the recursion. At depth $j$ write $T^s=\max(1,T/2^j)$, so $0\le s\le1$. There are $O(T^{1-s})$ nodes, each with $O(T^s)$ rows. The axes of each product in a node, up to permutation, are bounded by constant multiples of $T^a,T^s,T^s$. The bound in~\eqref{eq:mm} gives
\[
 U(a,s,s)=a+s+\frac{s^2}{4a},\qquad
 1-s+U(a,s,s)\le a+1+\frac1{4a}.
\]
This includes the inverse calculation, scans and copies. Apply the uniform estimate for $a,s\in[0,C]$ with slack $\varepsilon/4$. Summation over $O(\log(2T))$ levels gives $O_\varepsilon(T^{a+1+1/(4a)+\varepsilon/2})$. For $H\le T^C$ take $a=\log_T H$. The values $a,s$ are used only in the analysis. Lemma~\ref{lem:mm} already selects the products by integer power comparisons.

If $H>T^C$, process batches of $T^C$ new columns, putting the retained basis first in each batch. The basis stays selected and spans all preceding columns. Thus the choices agree with a single greedy scan. At most $2H/T^C$ calls suffice. Use $a=C$ also on the final partial batch, for a total cost of $O_\varepsilon(H T^{1+\varepsilon})$. When $T=1$ just scan the input. In each batch retain indices and original columns. All rational height bounds are therefore those of individual eliminations on the input data.
\end{proof}

\Needspace{5\baselineskip}
\subsection{Equality, avoidance and working fields}

We first reason in a working field $\K$ with a list of sufficiently many distinct scalars, called the grid. Its implementation over $\F$ is given immediately afterwards.

\begin{lemma}\label{lem:poly}
The following operations take $\Op(v)$ time for total length $v$.
\begin{enumerate}
\item Multiply univariate polynomials, take a remainder by a monic polynomial, or evaluate at a list of points. Given nonzero univariate polynomials of total degree $D$, find a common nonzero point among $D+1$ distinct points.
\item Classify a list of field elements by equality using zero tests, or classify equal-length vectors by equality, with $v$ counting all entries and list positions.
\item For a matrix with $b$ nonzero rows of length $a$, construct a column vector having nonzero pairing with every row, with $v=ab+a+b$ and at least $b+1$ grid points.
\end{enumerate}
\end{lemma}
\begin{proof}
Split each polynomial into $k$ equal-length pieces with zero padding, for a large constant $k$. The fixed grid constant covers the $2k-1$ interpolation nodes. Treat the piece number as degree in an auxiliary variable. Evaluate at $2k-1$ distinct grid elements, multiply recursively, interpolate with the fixed Vandermonde inverse, and add the shifted coefficients. The work is $O_k(v^{\log_k(2k-1)})$ since the nonrecursive cost is linear. The exponent tends to one. From $gb=1\bmod T^h$ obtain an inverse modulo $T^{2h}$ by $b(2-gb)$, since the error squares in all characteristics. Reverse the coefficients to compute quotient and remainder. For evaluation, form the balanced product tree of the $T-z$ for the points $z$. Pass remainders down to the children. At each depth the sum of degrees is linear. Repeated points are allowed. Multiply the polynomials in the avoidance problem by the same tree method, and use the root bound.

To classify elements, build this product tree with the list as roots. Route a query to the left if the left polynomial vanishes on it and to the right otherwise. Evaluate all queries reaching a node together. The first matching leaf is a class label. The total query count per level is at most the list length. For vectors, process coordinates from the end. Sort pairs of integer labels for the next coordinate and the already classified suffix by mergesort, giving a new label per distinct pair. Merging two lists takes a linear scan, hence the overhead is logarithmic per entry.

For the last assertion assign each row to its last nonzero position. Set coordinates of the column from left to right. At a position each assigned row forbids one value, computed from its partial sum. Use the first assertion and update sums by a scan of the rows. This proves all three bounds.
\end{proof}

\begin{lemma}[A grid over an arbitrary field]\label{lem:grid}
With $\Op(B)$ preparation one can use a grid of $B\ge2$ distinct scalars in a finite extension, at a factor $(1+\log B)^{O(1)}$ in base-field operations per working-field operation or access. This includes adaptive branching and requires no factoring oracle.
\end{lemma}
\begin{proof}
Generate $0,1,\ldots,B-1$ in $\F$. Test each positive multiple of one against zero. If none vanishes, all are distinct and we are done. Otherwise the first positive integer mapping to zero is the characteristic $p$. Starting from the prime field, perform quadratic extensions until the size reaches $B$. At size $q<B$ in odd characteristic find $x$ with $x^{(q-1)/2}=-1$ and adjoin a root of $T^2-x$. Such an $x$ exists since the nonzero squares have size $(q-1)/2$ and are all the roots of $T^{(q-1)/2}-1$. In characteristic two, $q=2^e$, choose $x$ with $x+x^2+\cdots+x^{2^{e-1}}=1$. The trace polynomial takes values in $\{0,1\}$, is nonzero, and has degree less than $q$. The polynomial $T^2+T+x$ has no root since the trace of $z^2+z$ is zero. Scan the field in basis-digit order, using repeated squaring. Arithmetic in the tower reduces to a constant number of operations at each preceding level (for inversion use the quadratic norm), hence costs $\poly(\log B)$ per operation.

Let $h$ be the final degree over the prime field. It is a power of two and is $O(\log B)$. The last generator has degree $h$, since every proper subfield lies in the preceding field by the subfield theorem for finite fields. Express its first $h+1$ powers in tower coordinates and solve for its monic minimum polynomial $f$. The first $B$ different coefficient vectors of length $h$ in this power basis will be the grid. No search goes through the entire last extension.

Over $\F$, $f$ need not remain irreducible. Maintain one monic divisor $g$ of positive degree, initially $f$. Use polynomials of length at most $h$ as registers and reduce old data modulo the current $g$ upon reading. To test $a$ for zero, compute the monic $\gcd(a,g)$. If it has positive degree, replace $g$ by this gcd and answer zero. Otherwise answer nonzero and, if required, invert by the extended Euclidean algorithm. Schoolbook polynomial arithmetic here takes $\poly(h)$ operations. Modulo any irreducible factor of the final $g$, all earlier operations and all branch decisions are valid, since the successive moduli form a divisibility chain. Every root of $g$ still has minimum polynomial $f$ over the prime field, so the grid elements remain distinct. Equivalently, each finite prefix of the computation agrees with a field computation. This also gives termination from a uniform field bound. One can run the same component selection first on an auxiliary square-free quadratic algebra, with a further such simulation over it. Use the final surviving component at each level.
\end{proof}

A grid of size $cM^2$ with a sufficiently large fixed $c$ will suffice. We can request grid values for the new center rather than for the displacement, by translating the list used for that coordinate. We generate only the required prefix of a translated list. In particular, over $\Q$ a sequence of moves can always leave a changed coordinate at a small integer.

\Needspace{5\baselineskip}
\subsection{Combining witnesses without enumerating the grid}\label{sec:merge}

We frequently have several nonzero conditions, each known at some point but not necessarily at a common point. The degree bound in a \emph{single} coordinate is what makes it cheap to reconcile them. We also allow partial reconciliation during a binary search.

\begin{lemma}[Merging]\label{lem:merge}
Suppose a table $Z$ at a regular point, under a change on a set $W$ of $s$ coordinates, updates by
\begin{equation}\label{eq:update}
             Z_{\rm new}=Z+P D(I-CD)^{-1}Q .
\end{equation}
Here $D$ is the diagonal of changes, each repeated a bounded number of times. Regularity requires the displayed inverse. The auxiliary tables $P,Q,C$ update by the same rule, using the corresponding rows and columns of the joint table with blocks $Z,P,Q,C$. This includes Schur complements. Assume $1\le s\le u$, all relevant dimensions are $O(u)$, and the grid suffices for the following degree bounds.
\begin{enumerate}
\item At each of two regular points protect a list of nonzero tests. A test may be a bounded-size rational expression in specified entries, or a bounded sum of products of such factors, with all denominators also protected. Expressions may include individual coordinate values. The total length counting factor occurrences and specified positions is $O(u)$. We can make the points agree on $W$, leaving the other coordinates unchanged on their respective sides and preserving each list on its own side. Given the $O(s)$ relevant strips of each table and the specified entries, the cost is
\begin{equation}\label{eq:mergecost}
                         \Op(u s^{\omega-1}).
\end{equation}
Each coordinate needs $O(u)$ grid elements.
\item Suppose $H\ge1$ conditions are nonsingularity of affine pencils of order $O(u)$ in $O(u)$ variables, with given factors of bounded width per variable. From a witnessing point for each, one point satisfying all can be found in $\Op(Hu^\omega)$ time, using $O(H)$ grid elements per coordinate.
\end{enumerate}
Output values on the changed coordinates can be chosen from the grid. For $s=0$ no alignment is needed.
\end{lemma}

\begin{proof}
At a leaf change one coordinate to an indeterminate $t$ on both sides. The changes are $t-x_i$ and $t-y_i$. Only a bounded-order inverse is needed in~\eqref{eq:update}. Each specified entry has numerator and denominator of bounded degree. Each side's conditions, cleared of denominators, together with the denominators, hold at its own old value. The product of all these univariate polynomials is nonzero, even if no single old value works for both. The sum of degrees is $O(u)$. Form the products of factors in balanced trees, keeping numerators and denominators separately and using a common denominator for each bounded sum. By Lemma~\ref{lem:poly} choose a new value in $\Op(u)$ operations.

To implement the sequential decisions, bisect $W$ in its prescribed order. At the entrance to an interval of length $b$, keep the relevant $O(b)$ columns of $P$, rows of $Q$, square of $C$, and the specified entries. Pass restrictions to the left half. Use all its choices together in~\eqref{eq:update} to obtain the entrance data for the right half. Block elimination shows that the determinant for this combined update is the product of the successive regularity determinants, so it is nonzero. The corrections to $P,Q,C$ on the remaining indices use outside factors $(P,C),(C,Q),(C,C)$ respectively on the proper strips. Computing the inverse and all required strips takes $\Op(ub^{\omega-1})$ by tiling and Lemmas~\ref{lem:mm} and~\ref{lem:elim}. After forming the left multiplier of $Q$, the specified entries alone take $O(ub)$ by dot products. Summing the geometric costs by depth proves~\eqref{eq:mergecost}. No unrequested part of a large updated table has to be written.

For a large determinant condition at a point where its matrix $B$ is nonsingular, form the table $V B^{-1}U$ for its factors. For a change $\delta$ at $i$, test
\[
  \frac{\det(B+\delta U_iV_i)}{\det B}
                         =\det(I+\delta V_i B^{-1} U_i).
\]
Elimination gives the same table update with the appropriate minus sign. A bounded-degree test per condition is enough. Apply bisection separately to the tables using common choices at the leaves. For many initial points, merge the sets of conditions up a balanced tree. Each condition occurs once per level. At most a logarithmic factor is lost. This proves the second bound, including preparation of the inverses.
\end{proof}

\paragraph{Forms of the lemma used below.}
A nonsingular submatrix of~\eqref{eq:update} can be protected by the two determinants of $I-CD$ and the corresponding border
\begin{equation}\label{eq:border}
             \begin{pmatrix} I-CD & Q\\ -PD& Z\end{pmatrix},
\end{equation}
selecting the relevant rows and columns in $P,Q,Z$. The dependence on each coordinate is confined to a bounded number of columns. Earlier eliminations may likewise be undone by restoring their pivot rows and columns. A separate fractional linear change of each variable can be cleared in its own columns, protecting the scalar denominators. In particular a regular nonzero scalar transfer of block width two needs at most five candidate values per coordinate to move an already valid point to a grid, since the two determinants have individual degrees at most two each.

If small proposals relative to one origin have total support and test length $s$, merge them first among themselves on unions of supports. At a node of size $b$ (the sum of lengths below it), reconstruct both endpoint tables from the origin restricted to these supports and test indices. Both preparation and alignment cost $\Op(b^\omega)$. At each level $\sum b^\omega\le s^\omega$. Only the last alignment with a long list of old conditions uses~\eqref{eq:mergecost} with a larger $u$. Finally, if two endpoints differ on $W_0\sqcup W_1$, aligning only $W_0$ gives new endpoints $x',y'$ with $x,x'$ differing only on $W_0$ and $x',y'$ differing only on $W_1$. Any disagreement maintained between $x$ and $y'$ persists in at least one of these two comparisons. This supports bisection even when movement along a single common line is inconvenient.

\Needspace{8\baselineskip}
\section{Rank gains and constant annihilators}\label{sec:transfer}

\Needspace{5\baselineskip}
\subsection{One reduction and a movable pivot}

We now reduce the dimensions once, even if the algorithm will later delete variables. Write $U=[U_1\,\cdots\, U_m]$, stack the $V_i$ vertically in $V$, and use the same letter $X$ for a tuple and for the block diagonal $\diag_i(X_i I_2)$. For any field extension the symbolic rank is unchanged, as the coefficients of every minor embed injectively. Specialization cannot increase symbolic rank. The empty determinant is one.

\begin{lemma}[Compression]\label{lem:compress}
In $\Op(N^{9/4})$ operations one can form a pencil $B$ of the same type with both dimensions at most $4m$ and a fixed rank offset. For every point over any extension, and for every restriction obtained by fixing variables to zero,
\begin{equation}\label{eq:compression}
           \rk A(X)=\rk A_0-2m+\rk B(X).
\end{equation}
\end{lemma}
\begin{proof}
Reduce $A_0$ to an identity of order $r_0=\rk A_0$ and zeros by Lemma~\ref{lem:elim}. Apply the same left transformation to $U$ and right transformation to $V$. Denote their pivot and remaining parts by subscripts $+$ and $-$ respectively. In
\[
 \begin{pmatrix}
 I&0&U_+ X\\0&0&U_-X\\-V_+&-V_-&I_{2m}
 \end{pmatrix}
\]
elimination of the last pivot leaves the transformed $A(X)$. Elimination of the first leaves a matrix from which we can keep just a row basis $U'$ of $U_-$ and a column basis $V'$ of $V_-$ in the corresponding strips. The deleted rows and columns are constant linear combinations of the retained ones. The result is
\[
                  B(X)=\begin{pmatrix}
                       0&U'X\\-V'&I_{2m}+V_+U_+X
                        \end{pmatrix}.
\]
Each variable occurs in its own pair of columns, which supplies its factors. Counting pivot sizes proves~\eqref{eq:compression}. All products and basis operations have dimensions $O(N)$.
\end{proof}

We write $A$ again for the current pencil, possibly compressed or restricted. At a point $t$ of rank $r$, put $A=A(t)$ when no argument is shown. Choose a nonsingular $r$-minor with rows $I$ and columns $J$. Put its inverse in positions $J\times I$ of $P$ and zeros elsewhere. Introduce the left terminal, central table, right terminal and transfer
\begin{equation}\label{eq:lcr}
 \begin{gathered}
 L=(I-AP)U,\qquad C=-VPU,\qquad R=V(I-PA),\\
 T_C(X)=X(I-CX)^{-1}=(I-XC)^{-1}X .
 \end{gathered}
\end{equation}
Here an identity matrix in a formula is also denoted by $I$. A displacement $Z$ is \emph{regular} if $I-CZ$ is invertible. Indeterminates always give a regular displacement since the determinant has constant term one.

\begin{lemma}[Shift]\label{lem:shift}
For a regular displacement $Z$, put $T=T_C(Z)$ and $F=LTR$. The old pivot positions remain nonsingular and the new rank is $r+\rk F$. In particular the gap for the current pencil is
\begin{equation}\label{eq:gap}
             \Delta=r_*-r=\rk_{\K(X)} L T_C(X) R\le 2m .
\end{equation}
After eliminating just the old pivot the tables are
\begin{equation}\label{eq:shift}
        C'=C+CTC,\qquad L'=L+LTC,\qquad R'=R+CTR.
\end{equation}
We also write $C^Z,L^Z,R^Z$ for these tables. For any further regular displacement $X$,
\begin{equation}\label{eq:compose}
 T_C(Z+X)=T_C(Z)+(I-ZC)^{-1}T_{C'}(X)(I-CZ)^{-1}.
\end{equation}
With $D$ a selected inverse of $F$, further pivoting gives
\begin{equation}\label{eq:repivot}
 C''=C'-R'DL',\qquad L''=(I-FD)L',\qquad R''=R'(I-DF).
\end{equation}
\end{lemma}
\begin{proof}
Eliminating either side of a block matrix with identity diagonal blocks gives $\det(I+DE)=\det(I+ED)$ for conforming rectangular matrices. Applied to the pivot this gives determinant ratio $\det(I-CZ)$. The new zero-extended inverse there is
$P_Z=P-PUTVP$, as direct multiplication using $T=Z+ZCT$ verifies. With $A'=A+UZV$, expansion and $APA=A$ give
\[
 A'-A'P_Z A'=LTR,\qquad
 -VP_ZU=C',\quad (I-A'P_Z)U=L',\quad V(I-P_ZA')=R'.
\]
The first matrix is the Schur complement extended by zeros, giving the rank assertions, also for the indeterminates. For composition use
\[
 I-C(Z+X)=(I-CZ)(I-C'X),\qquad
 I+TC=(I-ZC)^{-1},\qquad I+CT=(I-CZ)^{-1}.
\]
Multiplying~\eqref{eq:compose} through by its denominator proves the formula. Thus the residual after $Z$ is $F+L'T_{C'}(X)R'$. Eliminating the pivot of $F$ from this residual gives~\eqref{eq:repivot}. Equivalently the selected inverse for the enlarged pivot is $P_Z+(I-P_ZA')D(I-A'P_Z)$, by block inversion.
\end{proof}

All identities in~\eqref{eq:shift} and~\eqref{eq:compose} concerning transfers apply to arbitrary $L,C,R$ of conforming sizes. In particular a scalar row $a$ and column $b$ are transported to $a^Z=a(I-ZC)^{-1}$ and $b^Z=(I-CZ)^{-1}b$. If $Z$ is supported on $S$, only the $S\times S$ part of $T_C(Z)$ can be nonzero, and that part is computed with $C_{SS}$. Thus~\eqref{eq:shift} has the form of Lemma~\ref{lem:merge}. The corrections including~\eqref{eq:repivot} have width $O(|S|)$. To find the rank and pivot of $F$ it suffices first to choose a column basis of $R_S$ and use only those columns of $F$. For dimensions $O(M)$ and $1\le |S|\le M$ this takes $\Op(M|S|^{5/4})$ operations on the extracted strips, without writing out $F$.

\Needspace{5\baselineskip}
\subsection{Separating relations by two independent points}

Use block indices $i$ and the two scalar coordinates in each block. Let $E_i$ project onto the two coordinates of $i$, and $E_B=\sum_{i\in B}E_i$. Restrictions are identified with their zero extensions where convenient. An identity involving free $X$ is always an identity of rational functions, including over finite fields.

\begin{lemma}[Separation]\label{lem:separation}
Suppose $LT_C(X)R=0$. At a generic displacement $X$ write
\[
 L_X=L(I-XC)^{-1},\qquad R_X=(I-CX)^{-1}R .
\]
At blocks where $L_X E_i$ and $E_iR_X$ are both nonzero, the column space of $L_X E_i$ is a line. Group those blocks by equality of the lines. For each resulting class $B$,
\begin{equation}\label{eq:separate}
                L E_B T_C(X)R=0,\qquad L T_C(X) E_B R=0,
                \qquad \rk(L E_B)\le1.
\end{equation}
\end{lemma}
\begin{proof}
With $T_X=T_C(X)$, the difference formulas
\begin{align}
 L(T_Y-T_X)R &= L_X(Y-X)R_Y,\label{eq:difference}\\
 L_Y-L_X &= L_X(Y-X)C(I-YC)^{-1}\label{eq:difference2}
\end{align}
follow by multiplying by the denominators. In~\eqref{eq:difference} set $Y=X+\lambda E_i$, cancel $\lambda$, then put $\lambda=0$. This gives $L_XE_i R_X=0$. Since the width is two, both nonzero factors then have rank one.

Take $X,Y$ algebraically independent and let $Z$ choose each coordinate from the corresponding $X$ or $Y$ coordinate. All these mixed points have the same zero pattern of the indicated blocks and the same partition into lines, since the deciding equalities are unchanged by injective renaming of indeterminates. The actual lines may move. We claim for every class that
\[
             D_B(Z):= L_Z E_B(Y-Z) R_Y=0 .
\]
The sum over classes vanishes by~\eqref{eq:difference}, since omitted blocks have either $L_Z E_i=0$ or $E_i R_Y=0$. Induct on the number of classified coordinates still taken from $X$. The case of zero is immediate. Change one such $i$ from $X$ to $Y$ to obtain $Z'$. If $i\notin B$, induction gives
\[
 D_B(Z)=(L_Z-L_{Z'}) E_B(Y-Z') R_Y .
\]
Every column lies in $\im L_Z E_i$ by~\eqref{eq:difference2}, and also in $\im L_Z E_B$ by definition. The two lines are distinct, hence each column is zero. The single class containing $i$ follows by the vanishing sum. This argument needs no simultaneous independence of three or more lines.

Take $Z=X$ and specialize first $X=0$, then separately $Y=0$. These regular specializations give the two identities in~\eqref{eq:separate}. The rank bound follows by specializing the vanishing two-rowed minors of $L_X E_B$ to zero.
\end{proof}

For the rest of the paper the \emph{annihilator} and its column counterpart mean the spaces of constant vectors
\begin{equation}\label{eq:ann}
 \ann(C,R)=\{a:aT_C(X)R=0\},\qquad
 \mathcal W(L,C)=\{b:LT_C(X)b=0\}.
\end{equation}
They commute with extension of scalars, since clearing the denominator gives finite linear systems on coefficients. We never assemble those systems. Under a regular shift they transform by
\begin{equation}\label{eq:transport}
 \ann(C',R')=\ann(C,R)(I-ZC)^{-1},\quad
 \mathcal W(L',C')=(I-CZ)^{-1}\mathcal W(L,C).
\end{equation}
Indeed~\eqref{eq:compose} proves the forward inclusions and the reverse shift proves the others.

\begin{lemma}[Structure and passage between groups]\label{lem:structure}
The following properties hold for arbitrary $C,R$.
\begin{enumerate}
\item The row annihilator is a direct sum of unrestricted two-coordinate blocks and lines on pairwise disjoint sets of remaining blocks. All other coordinates vanish. On a free block $R_i=0$. On the support $B$ of each line, $\rk R_B\le1$. The transposed statement holds for columns.
\item Suppose $LT_C(X)R=0$ and every block $L_i$ is nonzero. The annihilator is spanned by coordinate rows and restrictions of individual rows of $L$ to sets of blocks, using only restrictions that are themselves annihilating.
\item Suppose each $L_i$ is nonzero, and blocks have been partitioned into groups with $\rk[L_i\,L_j]\ge2$ across different groups. If $b\in\mathcal W(L,C)$ then, for a group $G$ and any regular $Z$ supported outside $G$,
\begin{equation}\label{eq:crossgroup}
        E_G b\in\mathcal W(L,C),\qquad
        E_G C T_C(Z)b\in\mathcal W(L,C).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For the first assertion take $L$ to consist of basis rows of $\ann(C,R)$. A block with $E_iR_X=0$ at the generic point is free since $E_iT_C(X)R=X_i E_i R_X=0$, and $R_i=0$ by specialization. A block with $L_X E_i=0$ has $L E_i=0$. In every other class $B$, Lemma~\ref{lem:separation} shows that the rows restricted to $B$ still annihilate and span at most a line. This proves the direct sum, after discarding zeros and shrinking the support of each nonzero line to its actual support.

Apply the same separation to $(R\T,C\T,L\T)$. The classified blocks are the same, but now grouped by row lines of $E_i R_X$. For each new class $D$, all rows of $LE_D$ still belong to the original row annihilator. If a nonzero line supported on $B$ met two such classes, projecting its generating row onto these two classes would give two independent annihilating rows supported in $B$. This contradicts the line bound. Hence $B$ is contained in one $D$, giving $\rk R_B\le1$ by~\eqref{eq:separate} on the transposed problem. This proof allows a block of a generic line to disappear at the origin.

For the second assertion append an arbitrary annihilating row $v$ to $L$ before using separation. At every classified block the original $L$ has a nonzero column. On each class the restriction of $v$ is therefore a multiple of some original restricted row. These restrictions are annihilating, and on free blocks coordinate rows suffice.

For the third apply separation to $L,C,b$. Independence across groups persists at a generic point by specialization to the origin. Thus each class lies in a single group. The unclassified blocks have $E_i b=0$ because every $L_i$ is nonzero. Summing the second identity of~\eqref{eq:separate} proves the first inclusion. Now shift by indeterminates outside $G$. The same hypotheses persist and $b^Z=(I-CZ)^{-1}b$ is in the shifted column space~\eqref{eq:transport}. Hence $E_G b^Z$ belongs to that space. Multiplication by $I-CZ$ leaves this column unchanged since $Z E_G=0$. Consequently $E_G b^Z$ belongs to the original column annihilator. Subtract $E_G b$ and use $b^Z=b+CT_C(Z)b$. Clearing denominators allows specialization at every regular $Z$, even where the shifted groups would no longer be separated.
\end{proof}

\begin{lemma}[Two columns for all restrictions]\label{lem:twocol}
Work over a field $\K$ containing a grid of $c(1+m)^2$ distinct elements for a sufficiently large constant $c$. For $R\in\K^{2m\times p}$ there is a matrix $Y\in\K^{p\times2}$ such that, simultaneously for every block subset $S$ and every $C$ over $\K$,
\[
       \ann(C_{SS},R_SY)=\ann(C_{SS},R_S).
\]
The construction takes $\Op(mp+m^2+p+1)$ operations.
\end{lemma}
\begin{proof}
Choose $Y$ to preserve nonzero scalar rows of $R$ and independence of every pair of scalar rows. Fix $S$, abbreviate $C_{SS},R_S$ by $C,R$, and let $L$ span the annihilator for $RY$. The columns of $RY$ are in $\mathcal W(L,C)$. Apply the \emph{column} direct sum of Lemma~\ref{lem:structure} to this space. On coordinates forced to zero the corresponding rows of $R$ vanish as well. On the support of any line the projected matrix has rank at most one. The unprojected matrix has the same rank there by preservation of single rows and pairs. Thus their restricted column spaces coincide. Free blocks impose no conditions. The direct sum now gives $\im R\subseteq\mathcal W(L,C)$, proving the nontrivial inclusion. The other follows by multiplication by $Y$.

For construction, discard zero rows, choose $u$ by Lemma~\ref{lem:poly} with $r_i u\ne0$ on every remaining row, and put $s_i=r_i/(r_i u)$. It suffices to separate unequal $s_i$ by $s_i v$ and take $Y=[u,v]$. Indeed the two-rowed determinant on $i,j$ is $(r_i u)(r_j u)(s_j v-s_i v)$. Find the last differing coordinate for each unequal pair by refining equal suffix classes one coordinate at a time from the right, as in Lemma~\ref{lem:poly}. Whenever a class splits, list all cross pairs of distinct children. Each pair is listed once, and each pair of nonempty child lists accounts for at least one output. Now choose $v$ from left to right. At the last differing coordinate each recorded pair forbids one value, using the partial dot products of its two rows. Avoid those values by Lemma~\ref{lem:poly} and update the partial dot products at every coordinate. This costs the claimed amount, including the lists. Empty input or no nonzero row permits $Y=0$.
\end{proof}

\paragraph{Why the working field occurs in the hypothesis.}
Over $\mathbb F_2$ take four blocks with first rows $r_1=e_1\T,r_2=e_2\T,r_3=e_3\T,r_4=(1,1,1)$ and zero second rows. For any binary $Y$ with two columns, some $r_iY$ is zero or two of them coincide. In the first case take $C=0$ on that singleton, where the first row gives $x_i r_i$ before projection. In the second put $C_{ij}=C_{ji}=E_{21}$ on the colliding pair and all other blocks zero. Since $CXC=0$, the row with blocks $e_2\T$ at both ends and zero elsewhere gives $x_ix_j(r_i+r_j)\ne0$ before projection and zero afterwards. In either case the annihilator changes. Lemma~\ref{lem:grid} lets us use the two-column construction even for these inputs.

\Needspace{5\baselineskip}
\subsection{When tests on pairs suffice}

The following criterion will turn a failure of a global identity into a small visible failure after a change of center. For a scalar transfer
$h=aT_C(X)b$ define $e_{ij}=\det[b_i,C_{ij}b_j]$ for $i\ne j$. A restriction to $S$ means setting $X_i=0$ off $S$. By the bordered determinant~\eqref{eq:border}, a restriction to at most two variables can be tested in bounded time. Say that a zero $e_{ij}$ is stable if it remains identically zero on replacing $C,b$ by $C^Z,b^Z$ for a fresh formal displacement $Z$.

\begin{lemma}\label{lem:stable}
Suppose all $a_i,b_i$ are nonzero and every zero $e_{ij}$ is stable. If all restrictions of $h$ to at most two variables vanish, then $h=0$.
\end{lemma}
\begin{proof}
The coefficients for $X_i,X_i^2$ give $a_ib_i=a_iC_{ii}b_i=0$. Thus $\ker a_i=\langle b_i\rangle$ is invariant under $C_{ii}$. The coefficient for $X_iX_j$ is $a_iC_{ij}b_j+a_j C_{ji}b_i$, so $e_{ij}=0$ iff $e_{ji}=0$.

Induct on the number of blocks. Stability is inherited by a restriction, by setting the eliminated variables to zero in its definition. Suppose $e_{ij}=0$. Shift generically on the complement $W$ of $\{i,j\}$. By induction on $W,W\cup\{i\},W\cup\{j\}$ and~\eqref{eq:compose}, the accumulated constant is zero and the new singleton transfers vanish. The transported terminals remain nonzero since specialization to zero restores them. Both cross blocks map the corresponding input line into the other input line by stability. The two diagonal blocks preserve their lines as well. Thus on these two blocks $I-C'X$ and its inverse preserve the direct sum of the input lines. The remaining transfer is zero, as desired. The base cases of at most two blocks are immediate.

It remains to treat a complete graph of nonzero $e_{ij}$. In each block choose coordinates with $b_i=(1,0)\T$ and $a_i=(0,1)$ and write
$C_{ij}=\left(\begin{smallmatrix}P_{ij}&Q_{ij}\\ H_{ij}&K_{ij}\end{smallmatrix}\right)$.
The diagonal blocks are upper triangular. Adding $bf$ with $f_i=(K_{ii}-P_{ii},-Q_{ii})$ makes them scalar and divides the transfer by $1-fT_C(X)b$, a unit at zero. This follows by solving $w=X(b+Cw+bfw)$ for $w$. Remove the scalar diagonals using the invertible substitution $x_i\mapsto x_i/(1-K_{ii}x_i)$ in $(X^{-1}-C)^{-1}$. These changes preserve vanishing on each restriction and leave $H$ fixed.

Continue with the normalized entries. In $X+XCX+XCXCX+\cdots$ the words using just two blocks must alternate. The coefficient of $x_i x_j$ gives $H_{ij}=-H_{ji}$. That of $x_i^2x_j$ is $H_{ij}(P_{ji}-K_{ij})$. Hence $P_{ji}=K_{ij}$ for all distinct $i,j$. The two words of length four now give
$H_{ij}^2(Q_{ij}+Q_{ji})$, since the terms $\pm H_{ij}P_{ij}K_{ij}$ cancel. Thus $Q_{ij}=-Q_{ji}$. With $J$ block diagonal of blocks $\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$ we have $a=b\T J$, and $D=J(X^{-1}-C)$ is alternating, including zero diagonal in characteristic two. So is $D^{-1}=-(D^{-1})\T D D^{-1}$. The transfer is $-(Jb)\T D^{-1}(Jb)=0$.
\end{proof}

\Needspace{8\baselineskip}
\section{Connected scalar transfers}\label{int:sec}

Here we solve a problem on $q\ge1$ blocks, over the working field $\K$. The input is a block matrix $C$ with blocks of size two, a column $b$, and a spanning tree $D$ such that
\begin{equation}\label{int:safe}
 b_i\ne0\ (i\in[q]),\qquad e_{ij}:=\det[b_i,C_{ij}b_j]\ne0
 \quad (ij\in D,\ \text{both directions}).
\end{equation}
We call such a tree safe. Consider the equations
\begin{equation}\label{int:tree}
 a_i b_i=0\quad(i\in[q]),\qquad
 a_i C_{ij}b_j+a_j C_{ji}b_i=0\quad(ij\in D).
\end{equation}
These determine a nonzero row $a$ up to a common factor. Indeed, write $a_i v=\alpha_i\det[b_i,v]$, fix the root multiplier to one, and propagate the ratios $-e_{ij}/e_{ji}$. We call this the predicted row. All its blocks are nonzero. Put
\[
 h(x)=aT_C(X)b,\qquad X=\diag_{i\in[q]}(x_i I_2).
\]
A subscript on $h$ restricts the variables to the indicated set by setting the others to zero. We say that the local tests pass if every restriction to at most two variables vanishes identically.

\begin{theorem}\label{thm:internal}
Given \eqref{int:safe} and access to $c(1+q)^2$ distinct grid elements for a sufficiently large constant $c$, one can deterministically decide $h=0$ in $\Op(q^{9/4})$ operations. In $\Op(q^{5/2})$ operations one can also, if $h\ne0$, find a regular shift $z$ such that the tree is still safe and the predicted row \emph{recomputed} from $C^z,b^z$ fails a local test. Over $\Q$ the intermediate heights are polynomial in $q$ and the input and grid heights. The returned coordinates have height at most $4c_0+20$ for grid height $c_0$, independently of the input table.
\end{theorem}

The distinction between moving a row by \eqref{eq:shift} and recomputing it by \eqref{int:tree} matters. The latter produces a failure that can be read from the new table and the same tree alone. We first arrange to find a regular $v$ with $h(v)\ne0$. We show immediately how to convert any such point to the required output. This leaves us free to use different coordinates and even different normalizations in the search for $v$.

\paragraph{Structure of the proof.}
There are two kinds of separation. A cut of the \emph{table} is useful if only one independent signal crosses it in each direction after the terminals are removed. The two sides can then be tested separately, keeping one extra vertex on each side. Lemmas~\ref{int:stitch} and~\ref{int:parts} reduce the problem to irreducible tables of total size at most $3q$. A split of the \emph{graph} only says that the edges across a cut form a rectangle. The graph records where the mixed coefficients can impose a ratio, so this weaker separation may survive even in an irreducible table.

For each irreducible table, small sizes and the case with no marks in Section~\ref{int:norm} are elementary. There are three remaining cases.
\begin{enumerate}[nosep]
\item With a universal vertex, we test the blocks on the remaining vertices for scalar and adjugate relations and, in the mixed case, for two total orders (Proposition~\ref{int:orders}).
\item Without such a vertex, if the graph has no nontrivial split, we use the Naji equations to compare the table with one of two explicit families in which all orders cancel (Sections~\ref{int:naji}--\ref{int:speed}).
\item If the graph still has a nontrivial split and no universal vertex, the answer is always $h\ne0$ (Corollary~\ref{int:reject}). To exhibit a point we must also show how to uncover a failure of one of the preceding tests by changing the center (Sections~\ref{int:exchange}--\ref{int:twomoves}).
\end{enumerate}
The last distinction accounts for two different costs. A structural obstruction can settle the decision in the $9/4$ bound. Following a sequence of shifts to exhibit the obstruction numerically is charged only to the $5/2$ bound.

\Needspace{5\baselineskip}
\subsection{Cost of shifts and recovery of a local failure}\label{int:duel}

On any set of bounded size each test of identity costs a constant. After multiplication by $\det(I-CX)$ the numerator is a bordered determinant with at most two columns involving each variable. Thus it has individual degrees at most two. Multiplying also by the denominator to test for a regular nonzero value still gives bounded degrees. Successive univariate interpolation, or enumeration on a fixed product grid, suffices. This reasoning also applies to any fixed number of rational operations on a bounded number of blocks, with a possibly larger constant.

\begin{lemma}\label{int:book}
A sequence of $O(q)$ regular shifts, each on a bounded number of coordinates, costs $\Op(q^{5/2})$ if each step requests $O(q)$ entries of the current table and uses $O(q)$ simultaneous nonvanishing constraints of bounded degree in the coordinates being changed, each obtained by a bounded number of field operations from a bounded number of entries. This includes maintaining the terminals and the accumulated response for any bounded number of input columns and output rows. A constant number of such sequences and a constant number of full table inspections are allowed.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:poly} for avoidance, at cost $\Op(q)$ per step. For a fixed number of coordinates, one can fix them successively, preserving a nonzero coefficient in the remaining variables for each condition. By \eqref{eq:shift} a step adds a bounded number of outer products. Their factors need only a bounded number of rows and columns of the old table. Keep up to $B=\lceil\sqrt q\rceil$ steps in factored form. Reading a scalar costs $O(B)$, giving $O(q^2 B)$ in total. After each group add the corrections by one matrix product of inner dimension $O(B)$, at cost $\Op(q^2)$ by Lemma~\ref{lem:mm}. There are $O(q/B+1)$ such products. Before a full inspection apply even an incomplete group of corrections. Constructing a table at an initially specified regular point by one inverse and a bounded number of products costs $\Op(q^{9/4})$ by Lemmas~\ref{lem:elim} and \ref{lem:mm}. The true entries at every step are also given by a single shift from the initial table at the current absolute coordinates. By determinants they have polynomial height whenever those coordinates do. Each factor is computed by bounded-size formulas from true entries, so a reconstruction by Lemma~\ref{lem:mm} and the pending dot products have polynomial height as well.
\end{proof}

\begin{lemma}\label{int:convert}
Given a regular $v$ with $h(v)\ne0$, the witness in Theorem~\ref{thm:internal} can be constructed in $\Op(q^{5/2})$ operations.
\end{lemma}
\begin{proof}
Keep two regular points $u,v$, starting with $u=0$. At $u$ require safety, $h(u)=0$, and \eqref{int:tree} for the transported row $a^u$. At $v$ require $h(v)\ne0$. Replace each coordinate in turn at both points by the same grid element. Preserve safety at $u$, regularity at both points and nonvanishing at $v$. These are $O(q)$ nonvanishing tests of bounded degree, each true at its own previous value. Then check all the equalities at $u$. Lemma~\ref{int:book} applies, including the two independent table updates. Before or at the last step some equality must fail, since the two points would otherwise coincide.

Return to $u$ just before this failure and form its full table once. With $U=\diag_i(u_i I_2)$ the row $a^u=a(I-UC)^{-1}$ is nonzero, so it is proportional to the prediction there. Take the coordinate just changed and the at most two vertices of the failed equality, forming a set $S$ of size at most three. The predicted transfer on $S$ is nonzero. Indeed, if it vanished, the change of its constant term and the coefficients of $x_i$ and $x_ix_j$ for distinct $i,j\in S$ after the step would vanish by Lemma~\ref{lem:shift}. These include the failed equality. If $|S|\le2$ we are done.

Otherwise choose a vector $w$ on $S$ from a constant grid such that the prediction at $u$ gives a regular nonzero transfer at $w$. For the three-block table at $u$ consider all the determinants $e_{ij}$ after a further shift on $S$. Find a direction $p$ on $S$ from a constant grid such that every one of these rational functions that is nonzero as a function stays nonzero as a function of $\lambda$ on $\lambda p$. It suffices to make them nonzero at $p$, with a nonzero denominator. Now choose $\lambda$ on the grid subject to the following conditions.
\begin{enumerate}[nosep]
\item The shift is regular, the tree stays safe, and all these nonzero functions remain nonzero at $\lambda p$.
\item Using the row predicted anew at $u+\lambda p$, the transfer on $S$ is regular and nonzero at the further displacement $w$.
\end{enumerate}
In the first condition there are $O(q)$ tests of bounded degree. The second holds at zero. Each prediction multiplier used in it is a product of at most $q-1$ ratios of bounded degree, so the second condition excludes only $O(q)$ values. At one trial of $\lambda$ use \eqref{eq:shift} on the three changed coordinates to obtain only the terminal blocks, the entries at the tree edges and the three-block restriction. One tree traversal computes the new prediction, giving $O(q)$ work per trial and $O(q^2)$ for $O(q)$ trials. Every remaining zero $e_{ij}$ on $S$ now stays zero under any further formal shift on $S$, by composition. Lemma~\ref{lem:stable} and the second condition force a local failure for the recomputed row. Each returned coordinate is zero or a grid value plus at most one product of two grid values. By clearing two denominators, either a sum or a product has height at most the sum of the two input heights plus one, using the convention of Section~\ref{sec:heights}. Thus the output has the stated bound even if the initial $v$ had much larger entries. The products along tree paths also have polynomial height.
\end{proof}

\Needspace{5\baselineskip}
\subsection{Normalization and marks}\label{int:norm}

We use the normalization and interaction graph of \cite[\S4]{matoya-two}. We include the argument to specify the remaining changes of coordinates and the tests on nonedges. Run all local tests first. We may henceforth assume all blocks of both terminals are nonzero and the tests pass, repeating the tests on new tables whenever needed. Choose a basis in each block with $b_i=e_1$, $a_i=e_2\T$, using $a_i b_i=0$. We shall use the following operations preserving vanishing on every restriction.
\begin{itemize}[nosep]
\item Adding a feedback term $bf$ to $C$ divides $h$ by $1-fT_C b$. Adding $g a$ divides it by $1-aT_C g$. Here $f$ and $g$ are any row and column respectively. Both formulas follow by solving the resulting scalar equation for the additional input or output.
\item Adding $\ell_i I_2$ to each diagonal block substitutes $x_i/(1-\ell_i x_i)$ for $x_i$, as seen in $(X^{-1}-C)^{-1}$. Its inverse substitutes $x_i/(1+\ell_i x_i)$, also defined at zero.
\end{itemize}
The singleton tests make the diagonal blocks upper triangular. Adding $bf$ with $f_i=((C_{ii})_{22}-(C_{ii})_{11},-(C_{ii})_{12})$ makes them scalar. Remove the scalar diagonals. In this normalized table write
\begin{equation}\label{int:W}
 W_{ij}=\begin{pmatrix}P_{ij}&Q_{ij}\\H_{ij}&R_{ij}\end{pmatrix},
 \qquad d_i(j)=R_{ij}-P_{ji},\qquad Z_{ij}=Q_{ij}+Q_{ji}.
\end{equation}
Thus $W_{ii}=0$ and $H_{ij}=a_i C_{ij}b_j$. The coefficients of $x_ix_j$ and $x_i^2x_j$ in the normalized transfer are $H_{ij}+H_{ji}$ and, when this sum vanishes, $-H_{ij}d_i(j)$. If $H_{ij}=-H_{ji}\ne0$, both differences $d$ vanish and the $x_i^2x_j^2$ coefficient is $H_{ij}^2 Z_{ij}$. Indeed, in $X+XWX+XWXWX+\cdots$ the only words to sum alternate $i,j$, since the diagonal blocks are zero. In particular $H$ is alternating. Let $G$ have edge $ij$ exactly if $H_{ij}\ne0$. It is connected by \eqref{int:safe}. An ordered pair $(i,j)$ with $d_i(j)\ne0$ is called a mark. Only nonedges can be marked.

We record the freedom still available in \eqref{int:W}. Change bases by $\left(\begin{smallmatrix}1&u_i\\0&1\end{smallmatrix}\right)$, then use feedback and remove scalar diagonals. The off-diagonal formulas are
\begin{equation}\label{int:gauge}
\begin{aligned}
 P'_{ij}&=P_{ij}+f_j-u_i H_{ij},&
 R'_{ij}&=R_{ij}+f_i+H_{ij}u_j,\\
 Q'_{ij}&=Q_{ij}+g_j-g_i+P_{ij}u_j-u_i R_{ij}-u_i H_{ij}u_j,&
 H'_{ij}&=H_{ij}.
\end{aligned}
\end{equation}
Here $f_i,g_i$ are scalars. These are exactly the remaining changes of normalized bases and feedback, since keeping each diagonal scalar requires feedback row $(f_i,g_i)$ and column $(-g_i,f_i)\T$. They leave $d$ unchanged. We may also use the reversed table $\widehat W_{ij}=\adj W_{ji}$, where $\adj$ is the classical adjugate. The adjugate is linear in size two and reverses products. Reversing every word therefore negates the transfer, since the lower left entry changes sign. It leaves $H$ fixed.

When a regular nonzero point has been found in changed coordinates, we always bring it back as follows. Merge it with zero using Lemma~\ref{lem:merge}, keeping regularity and nonvanishing on its side and all denominators of the inverse changes, including regularity of the original problems, on the zero side. Indeed, clear a substitution $x_i\mapsto p_i(x_i)/q_i(x_i)$ with affine $p_i,q_i$ in the two columns indexed by $i$ of the denominator or bordered determinant. The resulting pencils have order $O(q)$ and each variable occurs in only two columns. All $q$ scalar denominators of that substitution are protected together by the single diagonal determinant $\det\diag_i(q_i(x_i))$. Thus only a bounded number of determinant conditions is needed per normalization. In a feedback step, regularity on both sides ensures that the dividing factor is nonzero by the rank-one determinant formula. For a constant number of changes the cost is $\Op(q^{9/4})$. If an actual shift is made during a search, we inspect the accumulated scalar. A nonzero value immediately finishes the search. Otherwise composition gives the desired lift by addition, with no further nonvanishing test.

\begin{lemma}\label{int:balanced}
If there is no mark, decision and construction of a nonzero restriction of bounded size in the negative case cost $O(q^2)$.
\end{lemma}
\begin{proof}
Take any spanning tree of $G$ by scanning rows during a search. Test every restriction to the union of two of its edges. Write the blocks of $T_W b$ as $(s_i,y_i)\T$. The two state equations multiplied by $y_i,s_i$ and subtracted give
\begin{equation}\label{int:energy}
 \sum_i y_i
 =\sum_{i,j}\bigl[s_i(H_{ij}s_j+R_{ij}y_j)-y_i(P_{ij}s_j+Q_{ij}y_j)\bigr]
 =-\sum_{i<j} Z_{ij} y_i y_j .
\end{equation}
Here the last equality uses the absence of marks. The formula holds on each restriction. Assume all tests passed. We show $Z_{ij}=0$ by induction on tree distance. This holds for edges. On a longer path use its first and last edges $ik,lj$. Every pair there other than $ij$ is at smaller distance. Hence $Z_{ij}y_i y_j=0$. But $[x_ix_k]y_i=H_{ik}\ne0$ and $[x_jx_l]y_j=H_{jl}\ne0$, forcing $Z_{ij}=0$. Equation~\eqref{int:energy} on the whole table finishes the proof, also in characteristic two.
\end{proof}

\Needspace{5\baselineskip}
\subsection{Separating a transfer across a cut}\label{int:cut}

For disjoint nonempty $S,T$ let
\begin{equation}\label{int:border}
 M(S,T)=\begin{pmatrix}0&a_T\\ b_S&C_{ST}\end{pmatrix},
 \qquad D(S,T)=\rk M(S,T)-2.
\end{equation}
The second number is the rank of the map induced by $C_{ST}$ from $\ker a_T$ to $\K^{2|S|}/\langle b_S\rangle$. This follows by pivoting on one nonzero entry of each terminal. Its rank is at least $\rk H_{ST}$ by testing this map on the individual $b_j$ and against the $a_i$. Hence a cut of a connected graph has both numbers $D(S,T),D(T,S)$ at least one. We call it \emph{admissible} if both equal one. A cut is nontrivial if each side has at least two vertices. A table with no nontrivial admissible cut is called irreducible.

At zero accumulated scalar, block basis changes and feedback preserve each rank in \eqref{int:border} by invertible row and column operations, and diagonal changes leave the crossing blocks untouched. Reversal interchanges the two directed ranks. Indeed, write $J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$ and $J_S,J_T$ for the corresponding direct sums. Using $\adj A=JA\T J^{-1}$ on each normalized block gives
\[
 M_{\rm rev}(S,T)=\diag(-1,J_S)M(T,S)\T\diag(1,J_T^{-1}).
\]
In particular all these operations preserve admissibility. Each directed rank is also invariant under regular shifts supported on $S\cup T$. Include the accumulated scalar in the top left corner after a shift. A shift on $S$ alone with $B=T_{C_{SS}}(Z_S)$ multiplies $M(S,T)$ on the left by
\[
 \begin{pmatrix}1&a_S B\\0&I+C_{SS}B\end{pmatrix}.
\]
It is invertible. Similarly a shift on $T$ alone is an invertible right multiplication. This proves invariance for a formal shift. Specialization to a regular shift cannot increase rank, and the inverse shift gives the reverse inequality. In particular at accumulated scalar zero, irreducibility is preserved.

\begin{lemma}\label{int:stitch}
Let $(S,T)$ be an admissible cut and let $iz$ cross it, with $i\in S$, $z\in T$ and $H_{iz}\ne0$. Then
\[
 h_{S\cup T}=0\quad\Longleftrightarrow\quad
 h_{S\cup\{z\}}=h_{T\cup\{i\}}=0 .
\]
Both restrictions are connected if the original table is connected on $S\cup T$.
\end{lemma}
\begin{proof}
The nonzero entries of $H_{ST}$ form a rectangle since it has rank one. Thus all vertices on the $S$ side incident with a crossing edge are adjacent to $z$, and similarly for $i$. This gives connectivity. Necessity follows by restriction. For sufficiency, lift the two rank-one maps to obtain
\[
 C_{ST}=c_S r_T+b_S f_T+g_S a_T,\qquad
 C_{TS}=c_T r_S+b_T f_S+g_T a_S .
\]
Indeed, after subtracting the lifted rank-one part the image of $\ker a_T$ is in the span of $b_S$. Extend its scalar coefficient to a row $f_T$. The remainder factors through $a_T$. Now subtract $bf+ga$ on the whole table and use the same letter $C$ for the result. Only the rank-one parts remain across the cut, and all vanishing assumptions are preserved.

Put $B_S=T_{C_{SS}}(X_S)$ and define $d_S=a_S B_S c_S$, $e_S=r_S B_S b_S$, $f_S^*=r_S B_S c_S$, and similarly on $T$. By restriction $a_S B_S b_S=a_T B_T b_T=0$. With $v=X(b+Cv)$ and $u_S=r_S v_S$, $u_T=r_T v_T$ we have
\[
 u_S=e_S+f_S^* u_T,\qquad u_T=e_T+f_T^* u_S,\qquad h=d_S u_T+d_T u_S.
\]
The numerator after multiplication by the unit $1-f_S^* f_T^*$ is
\[
 d_S e_T+e_S d_T+(d_S e_S)f_T^*+f_S^*(d_T e_T).
\]
This pairs $(d_S,e_S,d_S e_S,f_S^*)$ with the corresponding vector for $T$ by a nonsingular bilinear form. Let $V_S,V_T$ be the spans of the formal power series coefficient vectors. The two groups of variables are disjoint, so vanishing is equivalent to orthogonality of the spans. Use the same definition for restrictions. As $H_{iz}=(a_i c_i)(r_z b_z)$ and $H_{zi}=(a_z c_z)(r_i b_i)$ are nonzero, both $d_{\{i\}},e_{\{i\}}$ have a nonzero linear term, and their product starts in degree two. Thus the coefficient vectors in degrees one and two are independent, giving $\dim V_{\{i\}}\ge2$ and likewise $\dim V_{\{z\}}\ge2$. The hypotheses give
\[
 V_{\{i\}}\subseteq V_S\subseteq V_{\{z\}}^\perp,\qquad
 V_{\{z\}}\subseteq V_T\subseteq V_{\{i\}}^\perp .
\]
All inclusions are equalities by dimension, proving orthogonality.
\end{proof}

\Needspace{5\baselineskip}
\subsection{Finding all irreducible restrictions}\label{int:decomp}

For a simple graph a \emph{split} is a cut whose crossing edges form a nonempty complete bipartite graph on subsets of the sides. We use the term even for trivial cuts. Call a connected graph \emph{prime} if it has at least five vertices and no nontrivial split. Admissibility implies a split, but a split need not be admissible. The following common implementation will also be needed for graphs alone.

For each ordered pair set $L_{uw}=M(\{u\},\{w\})$ and use labels $A_{uw}=(L_{uw},L_{wu}\T)$, multiplied componentwise by matrix multiplication. For graph splits alone use $A_{uw}\in\{0,1\}$, the adjacency indicator. In both cases invertibility means adjacency. With pivot edge $iz$ a cut $S\ni i$, $T\ni z$ passes exactly if
\begin{equation}\label{int:fit}
 A_{uw}=A_{uz} A_{iz}^{-1} A_{iw}\qquad (u\in S,\ w\in T).
\end{equation}
For the two matrix labels this amounts to vanishing of both Schur complements in \eqref{int:border}. In particular the condition is independent of the crossing edge used. In the next lemma a side means one side of a cut passing \eqref{int:fit} in whichever version is being used.

\begin{lemma}\label{int:parts}
In $O(q^2)$ operations one can partition any proper subset of a connected table into its maximal contained sides. For the transfer version one can, within the same bound, produce connected irreducible restrictions of total size at most $3q$ whose simultaneous vanishing is equivalent to vanishing on the whole table.
\end{lemma}
\begin{proof}
Skip empty subsets and handle $q\le2$ by the local tests for the second assertion. Start at a root $o$ outside the given subset. A graph search supplies an order in which each vertex other than $o$ has an earlier neighbor. Let its parent be its earliest neighbor. For a part $P$ avoiding $o$, let $i$ be its first vertex and $z$ the parent of $i$, thus $z\notin P$. If $P$ is a side, every vertex of $P$ with an outside neighbor has parent $z$. Indeed, its outside neighbors are precisely those of $i$ outside $P$, and $z$ precedes every inside vertex. The other vertices reach such a boundary vertex by following parents within $P$.

Refine a part $P$ by testing \eqref{int:fit} for one outside column $w$ at a time. If it fails anywhere, color $P$ in order. A vertex $v$ receives color one if it passes the comparison with $w$ and either is adjacent to $z$ or $w$, or has its parent in $P$ of color one. All others receive color two. The first vertex and a failing vertex have different colors. No side $U\subseteq P$ is broken. In fact, on its boundary the parent and adjacencies to $z,w$ are common. The comparisons agree, since for a boundary vertex $x$ with exterior neighbor $y$, both columns on $U$ are obtained from row $x$ by the same left multipliers $A_{vy}A_{xy}^{-1}$. These are invertible on the boundary. If that boundary has color one, all interior vertices pass the comparison by the same multiplication and inherit color one along parents. If it has color two, the interior vertices cannot reach color one, having no exterior neighbor. Recursing on the two colors therefore produces precisely the maximal sides.

Here is the accounting, including the hierarchy needed below. To find all restrictions start with the side $[q]\setminus\{o\}$. Whenever a side $P$ is confirmed, delete its first vertex $i$ and run the refinement on the rest to form its children. Maintain for each part a list of pending outside columns. Every omitted column on the part is a pending column times a fixed right multiplier. Initially all outside columns are pending. At the start of a part put its own pivot $z$ on the list if it is missing. Keep $z$ pending without testing it against itself. Delete each other successful column as a right multiple of $z$. At a division retain the remaining pending columns, including $z$ and any failed column, and add the vertices just separated from the part. After deletion of $i$ from a confirmed side the columns $i,z$ suffice. These rules maintain the stated invariant by restriction and associativity. Passing the tests on the pending columns implies success on every column.

A successful scan of a column costs $O(|P|)$ using the ordered list of the part. Charge it to the ordered pairs separated when the column was introduced, counting the initial outside pairs as well. In descendants the rows receiving any one such charge are disjoint. Reintroducing a pivot column costs at most $O(q)$ in additional charges per division or deletion, by the same disjointness. Failed scans, coloring, list copying and finding pivots each cost $O(q)$ per division or deletion. There are at most $q$ deletions and $q-1$ binary divisions, since deletion never duplicates a vertex and a binary division increases the number of nonempty parts by one. This proves the quadratic bound, also for a single refinement.

To justify the rest of the construction, contracting a side to an incident vertex, also called its marker, preserves connectivity and allows cuts to be lifted. A side in the contracted table not containing the marker is still a side after the original side is restored. Indeed, pick a pivot edge of the new cut before restoration. On its retained side each restored column is a right multiple of the marker column by \eqref{int:fit}, so the pivot test extends to it. The two directions are already encoded in the labels.

For a confirmed side $P$ consider $P\cup\{z\}$. Contract each child to its first vertex. Its parent in the original vertex order is available as the opposite marker. If the parent lies outside $P$ it is $z$, and if it lies in a different child it is that child's first vertex, since this first vertex is also incident with every exterior neighbor of the child. Thus, by Lemma~\ref{int:stitch}, we need just the child problems with their respective opposite markers and the central restriction $\{i,z\}\cup R$, where $R$ consists of the child markers. In the latter no side of size at least two avoids both $i,z$. Restoring the children, adding back the whole child when its marker belongs to the side, and restoring the outside of $P$ would give a side inside $P\setminus\{i\}$ meeting at least two children, contradicting maximality.

On $R$ draw $u\to w$ for distinct vertices if \eqref{int:fit} fails with pivot $iz$. A cut separating $i$ from $z$ is admissible exactly when no arc leaves the subset of $R$ put with $i$. Successively peel off sink strongly connected components, always using $iz$ as pivot. The resulting restrictions consist of one component and $i,z$ apiece. The absence of a nonsingleton side avoiding both markers is inherited by the lifting property. A nontrivial cut separating them is excluded by strong connectivity. If $R$ is empty the pair $i,z$ already passed the local tests. This proves irreducibility and the equivalence by repeated application of Lemma~\ref{int:stitch}.

The sets $R$ across the hierarchy are disjoint. Form each directed graph by scanning all ordered pairs in it. To obtain its components, record finishing times by depth-first search and search in the reverse graph in decreasing order of those times, ignoring vertices assigned earlier. For an arc between two different components the largest finishing time in the source component exceeds that in the target. Indeed, a search entering the source first reaches the target before finishing, and a search entering the target first must finish it before entering the source. The reverse searches therefore visit one component apiece. Marking at discovery and scanning each row once in each search costs $O(|R|^2)$ per graph. The total output size is at most $3\sum |R|\le3q$, so copying the induced tables also fits the bound.
\end{proof}

For later use, one can test primeness in $O(q^2)$ by fixing three distinct vertices and running the first part of Lemma~\ref{int:parts} in the graph version on the complement of each pair of them. Every nontrivial split has a side avoiding some pair. We now solve each irreducible restriction. Restrictions on at most four vertices can be handled by direct interpolation, and unmarked restrictions by Lemma~\ref{int:balanced}. We reuse the letter $q$ for the current size.

\Needspace{5\baselineskip}
\subsection{A universal vertex and two orders}\label{int:hub}

Suppose first that there is a vertex $k$ adjacent to every other vertex. We call such a vertex universal. For each $i\ne k$ put $h_i=H_{ik}$. In \eqref{int:gauge} use zero parameters at $k$ and
\[
 u_i=P_{ik}/h_i,\qquad f_i=-R_{ik},\qquad g_i=Q_{ik}-u_i R_{ik}.
\]
Then $W_{ik}=h_i E_{21}$ and $W_{ki}=-h_i E_{21}$ for the matrix unit $E_{21}$, by the pair tests. This normalization also works on the neighborhood of a vertex that is not universal. The vertices other than $k$ in the present problem will be called leaves, regardless of their mutual adjacencies. Put
\[
 D_i=\diag(1,h_i),\qquad B_{ij}=D_i^{-1}W_{ij}(\adj D_j)^{-1},
 \qquad y_i=h_i x_i,\qquad Y=\diag_i(y_i I_2).
\]
With $U$ the vertical stack of one $I_2$ per leaf and $t=x_k$, elimination of $k$ gives
\begin{equation}\label{int:response}
 M_B(Y)=U\T T_B(Y)U,\qquad h=(-t,1) M_B(Y)(1,t)\T .
\end{equation}
Indeed $E_{21}^2=0$, so the leaf blocks are unchanged. Their terminals become $D_i(1,t)\T$ and $h_i(-t,1)D_i^{-1}$, and $D_i^{-1}W_{ij}D_j=h_j B_{ij}$. Comparing the three coefficients in $t$ proves that $h=0$ exactly when $M_B$ is scalar. At a regular numerical point where it is nonscalar, one of three distinct values of $t$ works. Regularity is independent of $t$ by the same elimination.

A module of a block table on the leaves is a nonempty subset $S$ such that $B_{it},B_{ti}$ are independent of $i\in S$ for each $t\notin S$. In our irreducible table there is no proper module of size at least two. Such a set would give an admissible cut with $k$ outside. In the forward bordered matrix multiply the block rows by $D_i^{-1}$. They become copies of a single pair of rows, including at $k$ and at the terminal. In the reverse matrix multiply the block columns by $(\adj D_i)^{-1}$ for the same conclusion. Both ranks are at most three, a contradiction.

\begin{proposition}\label{int:orders}
For this irreducible table $M_B$ is scalar exactly in the following cases.
\begin{enumerate}[nosep]
\item Every $B_{ij}$ is scalar.
\item Every reverse block is the adjugate of its forward block.
\item There are distinct scalars $c,d$ and a matrix $A$ of characteristic polynomial $(T-c)(T-d)$. Every off-diagonal block is one of $A,\adj A,cI,dI$. On each of the two eigenspaces of $A$ there is a total order of the leaves in which the entries above the diagonal act by $c$ and those below it by $d$.
\end{enumerate}
Decision takes $O(q^2)$ operations and a regular nonscalar value in case of failure can be found in $\Op(q^{5/2})$ operations.
\end{proposition}

\paragraph{Sufficiency and the tests.}
The first case is immediate. In the second, with $J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$ and $\mathcal J$ its direct sum, $\mathcal J(Y^{-1}-B)$ is alternating. Indeed $J\adj A=A\T J$, and each diagonal block is a multiple of $J$. Its inverse is alternating, as follows by congruence, so
\[
 M_B J^{-1}=U\T [\mathcal J(Y^{-1}-B)]^{-1} U
\]
is alternating in size two, and $M_B$ is scalar. In the last case use a common eigenbasis. For either eigenspace in its order write $v_i=y_i(1+\sum_{j\ne i}B_{ij}v_j)$ with scalar entries, $s=\sum v_i$ and $p_i=\sum_{j\le i}v_j$. Then
\[
 (1+cy_i)v_i=y_i\{1+cs+(d-c)p_{i-1}\},\qquad
 1+ds=(1+cs)\prod_i\frac{1+d y_i}{1+c y_i}.
\]
The second equality follows by taking ratios of consecutive $1+cs+(d-c)p_i$. It determines $s$ uniquely since $d-c\ne0$, and the result is independent of the order.

For necessity, a scalar response on $i,j$ requires that $B_{ij}+B_{ji}$ and $B_{ij}B_{ji}$ be scalar, from the coefficients of $y_i y_j$ and $y_i^2 y_j$. If $B_{ij}$ is nonscalar, substituting $B_{ji}=sI-B_{ij}$ and using Cayley--Hamilton gives $s=\tr B_{ij}$. Hence pairs have three possible colors. Red means a nonscalar matrix and its adjugate. Blue means two distinct scalars. Gray means equal scalars. An unclassified pair gives a witness immediately. If both red and blue occur, choose an oriented representative $A$ of red and representatives $cI,dI$ of blue. Check the characteristic polynomial, membership of every pair in the two representative pairs up to reversal, and absence of a directed triangle in each of the two tournaments whose forward blocks are respectively $A,cI$ and $\adj A,cI$. Under the polynomial test the four blocks are distinct. These tests are necessary for the third case regardless of the choices of representatives, and sufficient by transitivity.

The tournament check takes quadratic time. Repeatedly delete a vertex of maximum outdegree if it dominates the rest, updating degrees. Otherwise that vertex has an in-neighbor, and some out-neighbor points to an in-neighbor, since failing this every in-neighbor would have strictly larger outdegree. One quadratic scan finds the triangle. Thus a failed decision with both colors can be recorded on a set $F$ of at most seven leaves. Include the two representative pairs and, when needed, an offending pair or triangle. A bounded number of nonvanishing conditions keeps the failure valid while entries vary. Preserve one nonscalar component difference for red and a failure of the adjugate equality for blue. For a polynomial failure preserve one unequal coefficient. For a membership failure compare the ordered pair $(B_{ij},B_{ji})$ with $(A,\adj A)$, $(cI,dI)$ and the two reverse pairs. Preserve one unequal entry against each candidate. This also rules out gray pairs such as $(cI,cI)$. For a triangle preserve distinctness of the candidates and an inequality against each of the other three candidates on each directed edge. Then either a preceding test fails or that triangle keeps its orientation.

\paragraph{Forcing the two colors to span.}
We prove that a failed decision always gives a witness, by constructing one. For each pair of distinct elements of $F$, expand that pair to the entire leaf set. At each step take a new leaf $t$ that distinguishes two current leaves $i,j$, in the sense that
\begin{equation}\label{int:dist}
 (B_{it},B_{ti})\ne(B_{jt},B_{tj}).
\end{equation}
This is possible by absence of proper nonsingleton modules. In each expansion compare to the first leaf, updating the list of possible $t$ by one scan after each insertion. Record one unequal entry at each step. The preparation costs $O(q^2)$ and adds $O(q)$ nonvanishing conditions. At any table preserving them no two elements of $F$ can belong to the same proper module. A module containing two would contain their successive distinguishing leaves as well. At this same preparation stage we also record the two directed trees per vertex of $F$ described below in the construction of a four-vertex path.

At a regular absolute shift $Z$ of the leaf variables keep
\[
 C^z=(I-BZ)^{-1}B,\quad D=(I-BZ)^{-1}U,\quad E=U\T(I-ZB)^{-1},
 \quad M_B(Z).
\]
Here $D_i,E_i$ now denote the shifted input and output blocks. Keep both invertible. If $M_B(Z)$ is nonscalar we are done. Check all singleton responses. Their first two coefficients are $E_iD_i$ and $E_i C^z_{ii}D_i$, so we either have a witness with one more shift or
\[
 E_i D_i=\gamma_i I,\qquad C^z_{ii}=c_i I,\qquad \gamma_i\ne0 .
\]
The residual response is now in the same form as \eqref{int:response}, with leaf table $L_{ij}=D_i^{-1} C^z_{ij} E_j^{-1}$ for $i\ne j$, $L_{ii}=0$, and new variable $x_i=\gamma_i w_i/(1-c_iw_i)$ for the actual further shift $w_i$. This follows by changing the internal basis by $D_i$ and removing the scalar diagonals. For an actual shift only at $r$ put $x=x_r$. For distinct $i,j$ different from $r$ the new table satisfies
\begin{equation}\label{int:moveL}
 (I+x L_{ir}) L'_{ij}(I+x L_{rj})=L_{ij}+x L_{ir}L_{rj}.
\end{equation}
Indeed the new terminals are $D_i(I+x L_{ir})$ and $(I+x L_{rj})E_j$. The record, including \eqref{int:dist}, is imposed on $L$ throughout. A queried pair outside the color classification yields a witness with at most two further shifts. In this and the subsequent tests on at most four leaves, nonscalarity persists as a rational condition in the actual $w_i$ since the displayed substitutions have rational inverses. Use the constant-size grid test on these $w_i$ directly, protecting regularity as well. The normalized $L$ is read from the actual shifted entries each time by the formulas above.

Grow a red tree from the representative red edge along its recorded expansion. The next vertex $t$ distinguishes two vertices already joined by the tree, hence distinguishes the ends $i,j$ of some tree edge. If $it$ or $jt$ is red, attach $t$. Otherwise both are scalar in each direction. If $L_{it}=aI$, $L_{jt}=bI$ with $a\ne b$, shifting $j$ in \eqref{int:moveL} gives linear coefficient
\[
 [x]L'_{it}=(b-a)L_{ij}-abI .
\]
This is nonscalar. A difference in the opposite direction gives the same conclusion for $L'_{ti}$ using $L_{ji}$. Thus one additional nonvanishing test forces a red edge or a pair failure.

Next grow a blue tree in the same manner, retaining the red tree. Suppose its distinguishing edge has $L_{ij}=aI$, $L_{ji}=bI$, $a\ne b$. If neither $it$ nor $jt$ is blue, they are both adjugate pairs, with $A_1=L_{ti}\ne A_2=L_{tj}$. Shift $i$. In comparing $L'_{tj}$ with $\adj L'_{jt}$ we can remove the common left factor $(I+x A_1)^{-1}$, leaving
\[
 \frac{A_2+xa A_1}{1+xa}\ne\frac{A_2+xb A_1}{1+xb}.
\]
The inequality holds as rational functions because $(a-b)(A_1-A_2)\ne0$. It forces blue or a failure.

Each step preserves the recorded conditions, regularity, invertibility of all terminal blocks and the colors on both existing trees by nonzero entries as above. Recheck the tree pairs for classification after the step. All old conditions hold at zero and the new one is nonzero as a rational function of the actual shift $w_r$. Choose $w_r$ itself on the grid. Each step uses $O(q)$ entries, including a scan of the tree edges to find the distinguished edge. Lemma~\ref{int:book} applies to both trees. Absolute coordinates are sums of $O(q)$ grid elements and have polynomial height.

\paragraph{Triangle tests.}
Inspect the entire final table $L$, checking every pair. There are two further rules whose violation gives a nonscalar response on three leaves.
\begin{enumerate}[nosep]
\item No triangle has three different colors.
\item On a triangle using both red and blue and no gray, the two equal-colored pairs have identical blocks in both directions as seen from their common vertex.
\end{enumerate}
Indeed, on a red edge with two unequal blue pairs to a third vertex, the red extension above creates a nonscalar block on a pair that generically still fails the adjugate equality. On a blue edge with unequal red pairs, the blue extension likewise destroys the adjugate equality while a nonscalar block persists. In a three-color triangle, take the red edge and move its endpoint incident with the gray edge, forcing a nonscalar block on the blue pair. Each violation therefore yields a pair outside the classification after one formal shift. The original three-leaf response cannot have been scalar, by the shift formula.

\begin{lemma}\label{int:tri}
A triangle of prescribed directed edge classes on $q$ vertices, possibly requiring inequality of the labels on two specified edges, can be found or ruled out in $\Op(q^{9/4})$ operations. Labels may be bounded tuples of field elements. A bounded number of simultaneous inequalities is allowed.
\end{lemma}
\begin{proof}
Give labels equality-class numbers by Lemma~\ref{lem:poly}. For each inequality try all choices of a differing binary digit and its two values. This gives only polylogarithmically many triples of Boolean masks. Multiply the first two masks and inspect the entries selected by the third, with transposes as needed. In a positive entry scan for a middle vertex. Distinctness can be imposed by zero diagonals.

Use the integer product of zero-one matrices in Lemma~\ref{lem:mm}. Each entry then counts at most $q$ paths and no positive count is lost in small characteristic.
\end{proof}

Apply Lemma~\ref{int:tri} to the two rules with both directed blocks as a label. From here on suppose all tests passed.

\paragraph{Modules of the red graph.}
In a complete graph colored in three colors without a triangle using all three, the three spanning color graphs cannot all be connected on at least two vertices. Use induction, the two-vertex case being immediate. If all are connected, delete $v$. By induction some color, say the third, becomes disconnected. Between any two of its components all pairs have the same color, since along an edge of color three the colors to a vertex of a different component must agree. Vertex $v$ meets every component by an edge of color three. A neighbor of $v$ in color one therefore belongs to a component joined to every other component in color one. The analogous conclusion for color two is incompatible with this.

Since red and blue both span connected graphs, gray is disconnected. Each gray component is a module of the red graph, meaning that any exterior vertex sees it entirely or not at all. The red graph and its complement are connected, so its maximal proper modules partition the vertices. Indeed, the union of two intersecting modules is a module. If two different maximal ones intersect, their union is the whole set, and between the two differences and the intersection all cross pairs have the same adjacency. This disconnects the graph or its complement. The quotient $\Gamma$ on the maximal modules has no proper nonsingleton module, since such a module would lift by union. Both $\Gamma$ and its complement are connected. Only red and blue occur between its parts, since each gray component lies in a part.

Connect two red edges in $\Gamma$ if they share an endpoint and the other endpoints are joined in blue. All red edges then lie in a single equivalence class under chains of these steps. Indeed, the vertices incident to the edges in one class form a module. If an outside vertex saw just one end of an edge, it would enter the class. Connectivity along the class gives the assertion. Hence each class spans a connected graph on all vertices. If there were more than one class, coloring by one class, all other classes, and blue would contradict the three-color fact just proved. The same chain property holds in blue.

Choose representatives of the parts. Along a chain the two blocks seen from a shared endpoint agree by the second triangle rule. Thus all red pairs have one common pair of values up to reversal, and likewise for blue. These values, including their directions, are independent of representatives. To change the representative at one endpoint of an edge, follow a chain to an edge of the same color missing that endpoint. Such an edge exists, since otherwise connectivity of that color makes the endpoint isolated in the other color. Propagate the equalities back from the unchanged edge. Consequently each part is a module of $L$ itself. The recorded vertices of $F$ are all in different parts. The common red and blue pairs are therefore the current representatives $A,\adj A$ and $cI,dI$ from the record.

\paragraph{Four leaves suffice at the final table.}
Find an induced four-vertex path in the entire red graph as follows. Fix $v$, let $S$ be its neighbors, $T$ the remaining vertices except $v$. If a vertex in $S$ sees just one end of a red edge in $T$, the four vertices with $v$ give the path. Try also the complementary test on $S$, using that the complement of a four-vertex path is such a path. It suffices to scan the edges of spanning forests in $T$ and in the complementary graph on $S$, against the opposite set, in quadratic time. Otherwise each red component in $T$ has uniform adjacency to every vertex of $S$ and each complementary component in $S$ has uniform adjacency to every vertex of $T$. By connectivity on both sides, every vertex in $T$ sees some vertex of $S$ and every vertex of $S$ misses some vertex in $T$. Choose $a\in S$ of maximum degree into $T$, $d\in T$ missed by $a$, and $b\in S$ seeing $d$. There is $w\in T$ seen by $a$ but missed by $b$. Then $a,b$ are in different complementary components, and $d,w$ are in different red components. Thus $d,b,a,w$ is the path. This too costs $O(q^2)$.

If all four vertices lie in one part, this path would not test the common values. To prevent this choose $v\in F$. In fact every proper module of $L$ containing $v$ is a singleton. For this stronger property, when making the record also draw, for each $v\in F$, an arc $i\to t$ on the other leaves if $t$ distinguishes $i$ from $v$. This graph is strongly connected initially, since any nonempty proper forward-closed set together with $v$ would be a proper nonsingleton module. Keep one in-tree and one out-tree at an arbitrary root by $O(q)$ more nonzero entries per $v$, found in $O(q^2)$ by scanning the graph and its transpose. Then this stronger property persists. In the final path construction, a path through $v$ therefore meets four different parts, since no two or three vertices of an induced four-vertex path form a module of it. The path $d,b,a,w$ in the last construction also meets four different parts, as its vertices on opposite sides of $S,T$ are distinguished by $v$. Thus we need never compute the module quotient.

Renumber the path $1,2,3,4$. Reversing the names within each representative pair if necessary, the triangle rules give
\[
 L_{12}=L_{32}=L_{34}=A,\qquad L_{13}=L_{14}=L_{24}=cI .
\]
Test the four-leaf response. If scalar, the same colors persist under a formal shift of vertex $3$, since each pair retains its defining nonvanishing condition and remains classifiable. Applying the triangle rules after that shift gives $L'_{14}=L'_{24}$ and the reverse equality. Indeed a further violation would make the four-leaf response nonscalar. Substitution in \eqref{int:moveL} gives
\[
 \frac{c}{1+xc}=\frac{c+x\det A}{1+x\tr A+x^2\det A}
\]
and the same equation with $d$ replacing $c$. Thus the characteristic polynomial of $A$ has distinct roots $c,d$.

For either eigenspace orient the pairs of $\Gamma$ by action $c$ in the forward direction. A directed triangle must be monochromatic by the second triangle rule. If $i\to j\to k\to i$ is such a triangle, move the edge $ij$ along a chain of that color. When $i$ is replaced by $i'$, the pair $ii'$ has the other color. Hence $i'\to j$. If $i'k$ also had the other color, $i'\to j\to k$ would violate the rule. So $i'k$ has the same color as $ik$, and $k\to i'$ by the rule again. The argument for replacing $j$ is identical after reversing all arrows. The triangle therefore persists with $k$ fixed, and no chain edge can be incident with $k$, contradicting the chain property. Both orientations are total orders. Their restriction to $F$ now contradicts the preserved failure. Thus a bounded-size test must have supplied a witness. Together with the two trees and Lemma~\ref{int:tri}, this proves Proposition~\ref{int:orders}.

\Needspace{5\baselineskip}
\subsection{Prime graphs and the Naji equations}\label{int:naji}

The next case is a prime graph with a mark. The graph alone will enforce a restricted set of values in a suitably normalized table. We first establish the graph fact used for that purpose. In a prime graph every degree is at least two, no two vertices have the same neighborhood outside the pair, and deletion of any vertex leaves the graph connected. Indeed a vertex of degree one and its neighbor, or a pair with the same exterior neighborhood, would form one side of a nontrivial split. After deleting a cut vertex each component attaches only to that vertex. A component of size at least two would give a nontrivial split, and singleton components would give leaves of degree one. In particular there is at most one universal vertex.

In an abelian group written additively take $e$ with $2e=0$. On ordered pairs of distinct vertices consider
\begin{equation}\label{int:najieq}
\begin{aligned}
 f_{ij}-f_{ji}&=e &&(ij\in E),\\
 f_{ij}&=f_{ik} &&(jk\in E,\ ij,ik\notin E),\\
 f_{ki}-f_{kj}+f_{ji}-f_{ij}&=e &&(ij\notin E,\ ik,jk\in E).
\end{aligned}
\end{equation}
Here $E$ denotes the edge set. For the group $\mathbb F_2$ and $e=1$ these are Naji's equations. We use Naji's theorem in the following form \cite[Theorem~29]{traldi}. A prime graph admitting such a binary solution is the interlacement graph of a word in which each letter occurs twice. Two letters are adjacent precisely when their occurrences alternate. No algorithm for constructing that word is needed. We also use two graph results of Bouchet \cite{bouchet}, stated in \cite[Proposition~19 and the proof of Theorem~21]{traldi}. By local complementations a prime graph of order five can be turned into a five-cycle. One of larger order can be turned into a graph from which some vertex can be deleted leaving a prime graph. Local complementation at $v$ toggles adjacency between distinct neighbors of $v$ only. For the homogeneous equations we need a statement over arbitrary abelian groups, including multiplicative groups of fields. We give the argument in full. The binary uniqueness result for prime Naji graphs is \cite[Theorem~21]{traldi}.

\begin{lemma}\label{int:hom}
On a prime graph, every solution of \eqref{int:najieq} with $e=0$ over any abelian group has the form
\begin{equation}\label{int:homform}
 f_{ij}=u_i\quad(ij\notin E),\qquad
 f_{ij}=u_i+u_j+c\quad(ij\in E).
\end{equation}
\end{lemma}
\begin{proof}
Call the solutions in \eqref{int:homform} elementary. Direct substitution shows they are solutions. We show the assertion is invariant under local complementation. Connectivity is preserved, since toggled edges can be replaced by paths through $v$. The same is true of each split. For $v$ on one side, the crossing adjacency matrix changes by adding its row modulo two to the rows of its neighbors on that side. Thus its rank over $\mathbb F_2$ remains one exactly when it was one.

Subtract an elementary solution to make all $f_{iv}=0$. Let $N$ be the neighbors of $v$ and $W$ its nonneighbors excluding $v$. Write $g_u=f_{vu}$ for $u\in W$. The equations through $v$ say that $g$ is constant on components of $G[W]$, $f$ is symmetric on $N$, and for $i\in N$, $u\in W$,
\[
 f_{iu}=f_{ui}=-g_u\ (iu\in E),\qquad f_{ui}=0\ (iu\notin E).
\]
On complementing at $v$, keep the normalization and the entries on $N$, negate $g$, and use the displayed prescriptions with the new $g$. For $iu\notin E$ take $f'_{iu}=f_{iu}-g_u$. In $W$ add $3g_u$ to $f_{uw}$ on edges, keep it on nonedges within one component and negate it across components.

To verify the transformation, within $N$ the last two equations exchange roles by symmetry. For $i,j\in N$, $u\in W$ with $iu$ present and $ju$ absent, the equations require $f_{ju}=f_{ij}+g_u$ if $ij$ is present and $f_{ju}=f_{ij}$ otherwise. These prescriptions are exchanged. If $iu,ju$ have the same status the conditions hold by symmetry and the displayed values. For $i\in N$, $u,w\in W$ with $iu,iw$ present and $uw$ absent the condition is $f_{wu}-f_{uw}=g_u-g_w$, preserved since $g_u=g_w$ in a common component. If only $iu$ is present among $iu,iw$, the condition is $f_{iw}=-g_u-f_{uw}$ for $uw$ present and $f_{wu}=0$ otherwise. In the first case $g_u=g_w$, and the new right side is $g_u-(f_{uw}+3g_u)=f_{iw}-g_w$. If neither is present the only possible condition is equality of $f_{iu},f_{iw}$ along $uw$. Within $W$ the edge additions cancel in the last equation, and both sides of the middle equation get the same sign. This covers all triples.

The transformation is an involution. In a normalized elementary solution one has $u_i=A$ on $N$, $u_v=B$, $u_w=0$ on $W$, $c=-A-B$. It transforms to the same form with $A'=A-B$, $B'=-B$. Thus the assertion about all solutions is invariant.

By Bouchet's results it remains to treat a five-cycle and the extension from $G-v$ prime to $G$ prime. In the cycle the two nonneighbors of any vertex are adjacent, forcing the nonedge values in its row to agree. Subtracting these row parameters makes them zero. The last equation now makes the edge value constant around the cycle. For the extension subtract an elementary solution agreeing off $v$ by induction. Put $a_i=f_{iv}$ and $b_i=f_{vi}$. Then $a_i=b_i$ on $N$, and nonadjacent $i,j\in N$ have $a_i=a_j$. If $u\in W$ misses any vertex of $N$ then $a_u=0$, and if $u$ sees $i\in N$ then $b_u=a_i+a_u$. Also $b$ is constant on each component of $G[W]$.

If there are several classes of $a$ on $N$, distinct classes are completely joined. Each $u\in W$ meets at most one class and therefore has $a_u=0$. Each component of $G[W]$ attaches to just one class, since $b$ is constant on it. A class together with its attached components gives a nontrivial split if it has size at least two. If all such unions are singletons the graph is complete, again impossible. Hence $a_i=t$ on $N$. A component of $W$ with $b_u\ne t$ has all its boundary vertices adjacent to the whole of $N$, since $a_u\ne0$ there. It would give a nontrivial split, or, if a singleton, a twin of $v$. Thus $b_u=t$ and $a_u=0$ on $W$. This is the elementary solution with $u_v=t$ and all other parameters zero.
\end{proof}

\Needspace{5\baselineskip}
\subsection{Equations from short shifts}\label{int:short}

Here and below, a nonedge has distinct endpoints. A nonedge is marked if at least one direction has a mark. Let $N(i)$ be the neighbor set of $i$ and $\overline N(i)$ its nonneighbors other than $i$. For distinct $i,j,k$ put
\begin{equation}\label{int:FLJ}
\begin{aligned}
 F_{ijk}&=H_{ik}(P_{kj}-P_{ij})+H_{kj}(R_{ik}-R_{ij}),\\
 L_{ijk}&=H_{ij}(P_{ik}+P_{jk})+F_{ijk},\\
 J_{ijk}&=(W_{ki}W_{ij}W_{jk})_{21}
                 +H_{ik}\det W_{jk}-H_{jk}\det W_{ik}.
\end{aligned}
\end{equation}
These formulas will also be used outside prime graphs. In a zero restriction, a marked nonedge stays a nonedge after arbitrary formal shifts within the restriction. Indeed the shifted transfer is zero by composition. The shifted terminals remain nonzero and can be put back in standard coordinates by bases regular at shift zero, chosen there to be the identity. After restoring the scalar diagonals by feedback, a new edge would force both shifted differences to be zero, contradicting the mark at zero.

Shift $k$ by $y$, with $W_{kk}=0$. The shifted $H$ entry, computed with the transported terminals, is
\begin{equation}\label{int:moveH}
 H^y_{ij}=e_2\T(I+yW_{ki})(W_{ij}+yW_{ik}W_{kj})(I+yW_{jk})e_1 .
\end{equation}
For a nonedge $ij$ its linear coefficient is $F_{ijk}$. If $ik,jk$ are both edges the two reverse products are scalar, and expansion gives
\begin{equation}\label{int:polyH}
 H^y_{ij}=H_{ij}+yL_{ijk}+y^2J_{ijk}.
\end{equation}
Thus on a zero triple with a marked nonedge $ij$ we have $F_{ijk}=F_{jik}=0$. In particular the following two conditions are necessary on all zero triples.
\begin{equation}\label{int:lineangle}
\begin{aligned}
 d_i(j)&=d_i(k) &&(jk\in E,\ j,k\in\overline N(i)),\\
 H_{ik}d_j(i)+H_{jk}d_i(j)&=0 &&(ij\notin E,\ i,j\in N(k)).
\end{aligned}
\end{equation}
For the first, if either value is nonzero use that marked pair and the two first coefficients to get both $P_{ji}=P_{ki}$ and $R_{ij}=R_{ik}$. For the second, if either direction is marked, add the two equations $F=0$ and use the adjugate relations. The other cases are automatic. We call these the line and angle equations.

There is one more equation on a two-edge path $i,k,j$ with marked nonadjacent ends. With $\sigma_{ijk}=(R_{ij}-R_{ik})/H_{ik}$ it is
\begin{equation}\label{int:tripleQ}
 Q_{ij}-Q_{kj}-Q_{ik}=\sigma_{ijk}(P_{ik}-R_{kj}).
\end{equation}
Indeed $F_{ijk}=0$ gives $P_{kj}-P_{ij}=\sigma_{ijk}H_{kj}$. With this substitution $J_{ijk}$ is $-H_{ik}H_{jk}$ times the difference between the two sides of \eqref{int:tripleQ}, by expanding \eqref{int:FLJ}. Both coefficients must vanish.

\begin{lemma}\label{int:types}
On a prime graph with at least one mark, if the line equation holds and the two $d$'s in every angle are either both zero or both nonzero, exactly one of the following patterns occurs.
\begin{enumerate}[nosep]
\item In the full case, $d_i(j)\ne0$ for all ordered nonedges.
\item In the one-sided case, $G$ is bipartite with parts $A,B$ and $d_i(j)\ne0$ on an ordered nonedge exactly when $i\in A$.
\end{enumerate}
In either case, if the triple restrictions vanish, the line equation also holds for $P_{ji}$ and $R_{ij}$ individually as $j$ ranges along an edge in $\overline N(i)$.
\end{lemma}
\begin{proof}
The bits $[d_i(j)\ne0]$ solve \eqref{int:najieq} with $e=0$ over $\mathbb F_2$. By Lemma~\ref{int:hom} the parameters on each edge satisfy $u_i+u_j=c$. For $c=0$ connectivity and the mark force all parameters to be one. For $c=1$ they alternate and yield the bipartition, with $A$ the ones. Both parts then have size at least two, by minimum degree. In the line equation at least one of $ij,ik$ is marked, since $jk$ is an edge. The two first-coefficient equations give the final assertion.
\end{proof}

\Needspace{5\baselineskip}
\subsection{Ratios in the full case and new edges in the one-sided case}\label{int:ratiosec}

In the full case assign to an ordered pair $H_{ij}^2$ on edges and $d_i(j)^2$ on nonedges. The line and angle equations are exactly what is needed to make these values satisfy the homogeneous equations over the multiplicative group $\K^\times$. If the graph is prime, Lemma~\ref{int:hom} gives nonzero $\xi_i,\kappa$ such that
\begin{equation}\label{int:xi}
 d_i(j)^2=\xi_i\ (ij\notin E),\qquad H_{ij}^2=\kappa\xi_i\xi_j\ (ij\in E).
\end{equation}
For two full tables on the same graph satisfying these equations of lines and angles, one can instead use ratios without squaring. The signs in the angle equations cancel. Thus for some nonzero $\alpha_i,\beta$,
\begin{equation}\label{int:ratios}
 d'_i(j)=\alpha_i d_i(j)\ (ij\notin E),\qquad
 H'_{ij}=\alpha_i\alpha_j\beta H_{ij}\ (ij\in E).
\end{equation}
We use these consequences as identities without computing group coordinates.

\begin{lemma}\label{int:triangle}
Suppose the graph is prime and the marks are full. Vanishing requires both conditions below.
\begin{enumerate}[nosep]
\item For each $k$ the polynomial
\begin{equation}\label{int:pairpol}
 D_k(y)=(1+yP_{lk})(1+y R_{kl})
\end{equation}
is independent of $l\in\overline N(k)$.
\item On every triangle $i,j,k$ with $k$ nonuniversal,
\begin{equation}\label{int:triQ}
 H_{ij}+yL_{ijk}+y^2J_{ijk}=H_{ij}D_k(y).
\end{equation}
\end{enumerate}
Given a failure of either condition, a nonzero restriction on at most four vertices can be located using $O(q^2)$ operations and a bounded number of line and angle searches, including searches after a single formal shift.
\end{lemma}
\begin{proof}
Check lines and angles on the original table, stopping at any failure by \eqref{int:lineangle}. Shift $k$ by an indeterminate $y$. Put $A_i=1+yR_{ki}$, $B_i=1+yP_{ik}$. Restore the terminal coordinates by the mutually inverse matrices
\[
 U_i=\begin{pmatrix}B_i&0\\yH_{ik}&1/A_i\end{pmatrix},\qquad
 V_i=\begin{pmatrix}1/B_i&0\\ yH_{ki}&A_i\end{pmatrix}.
\]
Indeed $A_i=B_i$ on neighbors, and $U_k=V_k=I$. Form $\widetilde W_{ij}=V_i(W_{ij}+yW_{ik}W_{kj})U_j$ and normalize the diagonal by the feedback of Section~\ref{int:norm}. Each singleton test passes since the old $ik$ restriction vanishes. If any pair test fails, the corresponding pair and $k$ give a nonzero restriction by composition. Otherwise all old edges and marks persist by specialization at $y=0$, so no new edges occur. Check lines and angles again, a failure giving at most four original vertices. If they pass, \eqref{int:ratios} applies. For $l\in\overline N(k)$ and $i\in N(k)$ direct multiplication gives
\[
 d'_k(l)=\frac{R_{kl}}{A_l}-\frac{P_{lk}}{B_l}
         =\frac{d_k(l)}{A_l B_l},\qquad H'_{ik}=H_{ik}.
\]
Thus $A_l B_l=1/\alpha_k$ is independent of $l$, proving the first test. Also $\alpha_i\alpha_k\beta=1$ at all neighbors.

Suppose $k$ has two nonadjacent neighbors $u,v$. Test the original triple $u,v,k$. If zero, write $h_u=H_{uk}$ and $p_u=P_{uk}$, and similarly for $v$. As the two shifted diagonal blocks at neighbors are scalar, multiplication gives
\[
 d'_u(v)=\frac{(1+yp_u)d_u(v)-y h_u(Q_{uv}+Q_{vu})}{1+yp_v}.
\]
By \eqref{int:tripleQ} in both directions, $Q_{uv}+Q_{vu}=(p_u-p_v)(\sigma_{uvk}-\sigma_{vuk})$. The equation $F_{vuk}=0$ gives $\sigma_{vuk}=(P_{vu}-R_{uk})/h_u$, so this sum is $(p_u-p_v)d_u(v)/h_u$. Thus $\alpha_u=1$ and every neighbor has the same multiplier one. We obtain $\beta=D_k(y)$, proving \eqref{int:triQ} by \eqref{int:polyH}.

It remains to consider a clique $N(k)$. Some $l$ distinguishes $i,j$ outside the pair. Relabel them so that $il$ is an edge and $jl$ is not. Swapping $i,j$ negates the two sides of \eqref{int:triQ} by the adjugate rule. The clique assumption implies $kl$ is absent. Now $N(j)$ is not a clique, for otherwise $j,k$ would have the same exterior neighbors. Use the previous argument with center $j$, testing \eqref{int:triQ} on $i,k,j$ with the nonneighbor $l$. Check also the original four-vertex restriction $i,j,k,l$.

Here are the algebraic details transferring the identity back to $k$. Put $s=H_{ik}P_{ij}-H_{ij}P_{ik}$. On the zero four-vertex restriction $P_{jl}=P_{kl}$ and $R_{lj}=R_{lk}$ by the line condition. Subtracting the two equations $F_{lji}=F_{lki}=0$ after scaling by $H_{ik},H_{ij}$ respectively, and using $H_{il}\ne0$, gives the first of
\[
 H_{ik}P_{lj}=s+H_{ij}P_{lk},\qquad H_{ik}R_{jl}=s+H_{ij}R_{kl}.
\]
The reverse equations $F_{jli}=F_{kli}=0$ give the second. On the triangle, expansion of \eqref{int:FLJ} with $R_{ab}=P_{ba}$, $Q_{ab}=-Q_{ba}$ and $H_{ab}=-H_{ba}$ gives
\[
 L_{ikj}=L_{ijk}+2s,\qquad
 H_{ik}J_{ikj}=H_{ij}J_{ijk}+s(L_{ijk}+s).
\]
For example the $Q$ terms of $H_{ij}J_{ijk}$ are $-H_{ij}H_{ik}H_{jk}(Q_{ij}-Q_{ik}-Q_{kj})$ and are unchanged on swapping $j,k$. The remaining terms use
\[
 J_{ijk}\big|_{Q=0}=H_{ij}P_{ik}P_{jk}
 +H_{ik}P_{jk}(P_{kj}-P_{ij})
 +H_{jk}P_{ik}(P_{ji}-P_{ki}).
\]
Substituting the two identities for $P_{lj},R_{jl}$ into the linear and quadratic tests at $j$ now gives exactly the tests at $k$. Hence a failed test at $k$ must have produced a witness in a preceding check. The separating vertex and a missing edge of a neighborhood are found by a scan of at most $q^2$ pairs.
\end{proof}

\begin{lemma}\label{int:halfnew}
In the one-sided case on a prime graph, for each nonedge $ij$ and common neighbor $k$, vanishing requires $F_{ijk}=0$ and \eqref{int:tripleQ}, including when $i,j\in B$. From a failure one can find a nonzero restriction on at most five vertices by a bounded number of applications of the preceding tests.
\end{lemma}
\begin{proof}
Only $i,j\in B$ remains. Shift their common neighbor $k\in A$ by $y$ as in Lemma~\ref{int:triangle}. A failure of either equation implies by \eqref{int:polyH} that $ij$ becomes an edge. Check the shifted local conditions, then the line and angle conditions. If successful, the shifted graph retains all old edges and marks. It can add edges only inside $B$. It remains prime. Indeed in any crossing rectangle the incident vertices of $A$ must all be on one side, since there are no $A$--$A$ edges. Removing the $B$--$B$ edges leaves a rectangle, nonempty by original connectivity. Hence any nontrivial split was already present. The new graph contains a triangle and at least one mark, so by Lemma~\ref{int:types} it has full marks.

Choose an original nonneighbor $l$ of $k$, for instance a different element of $A$. It remains a nonneighbor. Check \eqref{int:pairpol} for all centers and \eqref{int:triQ} for $i,j,k$ on the new table. The latter cannot hold. To see this, evaluate it at the reverse shift $-y$. The center block remains zero. At neighbors the diagonal before feedback is scalar, hence the feedback used in Lemma~\ref{int:triangle} is zero in their columns as well as at $k$. Removing scalar diagonals has no effect on the three off-diagonal pairs. The left side is therefore the original $H_{ij}=0$, by composition and invariance of the terminal pairing under basis changes. On the right we have $R'_{kl}=R_{kl}/A_l$, $P'_{lk}=P_{lk}/B_l$, since the correcting feedback in column $l$ leaves the lower row unchanged. Hence the right side is $H'_{ij}/(A_l B_l)\ne0$. Lemma~\ref{int:triangle} now gives at most four vertices in the new table. Adding $k$ lifts the restriction to the original table.
\end{proof}

In these lemmas a search after one or two formal shifts is literal and inexpensive. The only operations used before a failure is localized are rational expressions of bounded depth on entries, zero and equality tests, and combinatorial searches on their results. The degrees in the at most two shift parameters are bounded by an absolute constant. For equality-class labels in Lemma~\ref{int:tri}, represent a rational function of one variable by the coefficients of coprime numerator and monic denominator, using the Euclidean algorithm in bounded degree. For two variables do this over the rational function field of the first variable and normalize its coefficients in turn. These computations have bounded size and polynomial height. Graph searches take no products along field-valued paths. Thus the shifted searches cost the same asymptotic number of base-field operations as unshifted ones. A nonzero restriction obtained this way is tested numerically only after adjoining the shifted vertices and returning to the original field.

For the rest of the prime decision procedure assume that there is no universal vertex. Choose $p_i\in\overline N(i)$ and $q_i\in N(i)$ for every $i$. In \eqref{int:gauge} take
\[
 f_i=-P_{p_i i},\qquad u_i=(P_{i q_i}-P_{p_{q_i} q_i})/H_{i q_i},
 \qquad g_i=0 .
\]
This arranges $P_{p_i i}=P_{i q_i}=0$. Our next goal is a comparison table $W^\circ$ with zero transfer and exactly the given $H,P,R$. Only its existence is used. We shall then check the remaining entries $Q$ without constructing $W^\circ$.

\Needspace{5\baselineskip}
\subsection{A comparison table from a double occurrence word}\label{int:full}

Suppose all ordered nonedges are marked and the line and angle equations hold. Put $r_i=d_i(p_i)$ and, using any one edge $ab$, $c=r_ar_b/H_{ab}$. Then \eqref{int:xi} gives
\begin{equation}\label{int:mag}
 d_i(j)^2=r_i^2\ (ij\notin E),\qquad
 (H_{ij}c)^2=(r_i r_j)^2\ (ij\in E).
\end{equation}
The first test in Lemma~\ref{int:triangle} is also required. By the normalization, it means $D_i(y)=1+yr_i$ for every $i$.

\paragraph{The word table.}
For a word with each vertex occurring at two positions $L_i<U_i$ and no repeated position, write
\[
 B_j(n)=[L_j<n]-[U_j<n],\qquad D_j^*(n)=[U_j<n].
\]
Assume its interlacement graph is $G$. For arbitrary nonzero $\rho_i,\gamma$ take zero diagonal blocks and, for $i\ne j$,
\begin{equation}\label{int:word}
\begin{aligned}
 P^*_{ij}&=\rho_j(B_j(L_i)-1),&
 Q^*_{ij}&=\gamma D_j^*(L_i),\\
 H^*_{ij}&=\frac{\rho_i\rho_j}{\gamma}(B_j(L_i)-B_j(U_i)),&
 R^*_{ij}&=\rho_i(D_j^*(L_i)-D_j^*(U_i)).
\end{aligned}
\end{equation}
This table has zero transfer. To prove it write the state blocks as $(v_i,y_i)\T$ and start a running scalar at $1-\sum_j \rho_j v_j$. At $L_i$ add $\rho_i v_i$ and at $U_i$ add $\gamma y_i-\rho_i v_i$. Just before $L_i$ the scalar is
\[
 1-\sum_j\rho_j v_j+\sum_j
 \bigl(\rho_j B_j(L_i)v_j+\gamma D_j^*(L_i)y_j\bigr)
 =v_i/x_i-\rho_i v_i,
\]
by the first state equation. At $U_i$ just before its change the value is $v_i/x_i-\gamma y_i/(\rho_i x_i)$, since the difference of the two preceding values is $\gamma y_i/(\rho_i x_i)-\rho_i v_i$ by the second equation. The two events therefore multiply the scalar by $(1-\rho_i x_i)^{-1}$ and $1-\rho_i x_i$, respectively. Their products cancel over the word. The total increment $\gamma\sum_i y_i$ is zero.

The bits $b_{ij}=B_i(L_j)$ solve \eqref{int:najieq} over $\mathbb F_2$ with $e=1$. On interlacing pairs exactly one left endpoint is inside the other's interval. Two interlacing intervals neither of which interlaces $i$ are either both inside $i$ or both have left endpoints outside $i$. If $i,j$ do not interlace but both interlace $k$, they are disjoint or nested. In the disjoint case precisely one of $L_i,L_j$ lies inside $k$. In the nested case either both or neither do, and exactly one of $b_{ij},b_{ji}$ is one. These give the three equations. The same endpoint comparisons yield
\begin{equation}\label{int:signs}
 H^*_{ij}=(-1)^{b_{ij}}\rho_i\rho_j/\gamma\ (ij\in E),
 \qquad d^*_i(j)=(-1)^{b_{ij}}\rho_i\ (ij\notin E).
\end{equation}
The following arguments prove existence of this word and adjust its table by \eqref{int:gauge} to match the input.

\paragraph{Characteristic different from two.}
By \eqref{int:mag} the quotients $H_{ij}c/(r_i r_j)$ on edges and $d_i(j)/r_i$ on nonedges are signs. Write them as $(-1)^{\beta_{ij}}$. Alternation, lines and angles give \eqref{int:najieq} with $e=1$ over $\mathbb F_2$, so Naji's theorem gives a word. Apply Lemma~\ref{int:hom} to $\beta-b$ and write its parameters as $u_i,v$. Setting $\rho_i=r_i(-1)^{u_i}$, $\gamma=c(-1)^v$ in \eqref{int:signs} matches $H,d$.

The additional test is that for each $i$
\begin{equation}\label{int:slope}
 s_i=\frac{2P_{ij}-r_j}{H_{ij}}\qquad(j\in N(i))
\end{equation}
is independent of $j$. Necessity follows by comparing $j,k\in N(i)$. If $jk$ is absent, subtract $F_{kji}=0$ from $F_{jki}=0$ and use $P_{kj}+R_{jk}=r_j$, $P_{jk}+R_{kj}=r_k$. This gives $(2P_{ij}-r_j)H_{ik}=(2P_{ik}-r_k)H_{ij}$. If $jk$ is present, use $L_{ikj}-L_{ijk}=2(H_{ik}P_{ij}-H_{ij}P_{ik})$ and the linear terms of \eqref{int:triQ} at $j,k$ to get the same equality. A failed comparison thus leads to the first triple or to Lemma~\ref{int:triangle} for one triangle. Comparing only to $q_i$ suffices.

On a nonedge $2P^*_{ij}+\rho_j=-d_j(i)$, and on an edge $2P^*_{ij}+\rho_j=H_{ij}\gamma/\rho_i$, by \eqref{int:word}. Thus the parameters in \eqref{int:gauge} given by
\[
 f_j=(r_j+\rho_j)/2,\qquad u_i=(\gamma/\rho_i-s_i)/2,\qquad g_i=0
\]
match $P$ on both kinds of pairs, using $2P_{ij}-r_j=-d_j(i)$ on nonedges. They also match $R$, since $R$ is specified by $P,d$. This gives the comparison table.

We shall need the following consequence for the faster decision procedure.
\begin{equation}\label{int:binary}
 P_{ij}\in\{0,r_j\}\qquad(i\ne j).
\end{equation}
On nonedges this follows from $D_j(y)=1+yr_j$. On edges square \eqref{int:slope}, compare with $j=q_i$ where $P_{i q_i}=0$, and use \eqref{int:mag}. This gives $(2P_{ij}-r_j)^2=r_j^2$, proving \eqref{int:binary}.

\paragraph{Characteristic two.}
Now $H_{ij}=r_i r_j/c$ on edges and $d_i(j)=r_i$ on nonedges. Put $s_{ij}=P_{ij}/r_j$. Check $F_{ijk}=0$ on nonedges with common neighbor $k$. Check also consistency on edges of
\begin{equation}\label{int:voltage}
 t_i-t_j=w_{ij},\qquad w_{ij}=1-s_{ij}+s_{ji}.
\end{equation}
We prove necessity and localize failure below. Assuming consistency, define
\[
 \beta_{ij}=
 \begin{cases}
 s_{ij}+t_i & ij\in E,\\
 s_{ji}+1 & ij\notin E .
 \end{cases}
\]
This solves \eqref{int:najieq} in the additive group of $\K$ with $e=1$. The first equation is \eqref{int:voltage}, the second is the line condition on $P$, and the third reduces to $s_{ki}-s_{kj}+s_{ij}-s_{ji}=1$, which is $F_{ijk}=0$. On the finite-dimensional $\mathbb F_2$-span of the entries and $1$ there exists a linear functional taking $1$ to $1$, by extending $\{1\}$ to a basis. Applying it yields a binary solution and hence a word.

Regard the word bits $b$ as field elements. By Lemma~\ref{int:hom}, $\beta-b$ has parameters $u_i,a$ in \eqref{int:homform}. In \eqref{int:word} take $\rho_i=r_i,\gamma=c$. The $H,d$ entries match. Since $P^*_{ij}/r_j=b_{ji}+1$ on nonedges and $P^*_{ij}/r_j=b_{ij}$ on edges, use column additions $r_j u_j$ and shear parameters $(t_i-u_i-a)c/r_i$ in \eqref{int:gauge}. This matches $P,R$ as well. Furthermore $\beta_{i p_i}=1$ implies $u_i\in\mathbb F_2$, and $\beta_{i q_i}=t_i$ implies $t_i-a\in\mathbb F_2$. Therefore $s_{ij}\in\mathbb F_2$ for every pair, proving \eqref{int:binary} also here.

\paragraph{A failed cycle equation.}
Choose a rooted spanning tree in parent-first order and set $t$ successively along its edges, starting with zero at the root. At insertion check all edges to earlier vertices. Suppose the first conflict occurs at $i$. The earlier set $S$ is connected and consistent. Two neighbors $j,k\in S$ give different values $w_{ij}+t_j$, $w_{ik}+t_k$. Suppose all tests $F=0$ on nonedges with a common neighbor in the induced table on $S\cup\{i\}$ pass.

Among all conflicting neighbor pairs take a shortest connecting path in $S$. Its closure through $i$ is induced, since a chord would shorten the path, and an interior neighbor of $i$ would conflict with at least one endpoint. Its $w$ sum is nonzero by consistency in $S$. If the cycle has length at least four, for each column $j$ the entries $s_{aj}$ at nonneighbors on the cycle have a common value $z_j$. Indeed, deleting $j$ and its cycle neighbors leaves a path to which the line condition applies. For successive $a,b,c$ of the cycle, $F_{acb}=0$ gives $s_{ba}+s_{bc}+z_a+z_c=1$. Hence
\[
 w_{ab}=(z_a+z_b-s_{ab})-(z_b+z_c-s_{bc}).
\]
The cycle sum telescopes to zero, a contradiction. Thus there is a conflicting triangle through $i$. The linear coefficient of \eqref{int:triQ} for its three vertices, divided by the product of their $r$ values over $c$, says that the six directed $s$ entries sum to one. This makes its $w$ sum zero. So a conflict contradicts vanishing.

There is no need to compute the shortest path. For a witness check $F$ inside the consistent prefix by the algorithm below, once. Check all triples containing $i$ in $O(q^2)$ operations. A failed $F$ gives its three vertices. Otherwise the conflicting triangle is found in the same scan and Lemma~\ref{int:triangle} applies. If there is no conflict, the consistent prefix used for the single search is the whole graph. In the decision procedure a conflict alone already suffices for rejection.

\Needspace{5\baselineskip}
\subsection{A comparison table in the one-sided case}\label{int:half}

In this case we use a different rigidity statement. It is about equality of labels, with no group operations.

\begin{lemma}\label{int:fan}
Let $D$ be one side of a prime bipartite graph, and let $f(x,y)$ be labels on distinct ordered pairs in $D$. Say that $x$ distinguishes $y,z$ if $f(x,y)\ne f(x,z)$. Assume the following.
\begin{enumerate}[nosep]
\item If $a$ sees $y,z$ but misses $x$, then $x$ does not distinguish $y,z$.
\item In a triple in $D$ with a common neighbor the number of vertices distinguishing the other two is never one.
\end{enumerate}
Then $f(x,y)$ depends on $x$ alone.
\end{lemma}
\begin{proof}
For $C\subset D$ let $C^+=C\cup N(C)$, where $N(C)$ is the union of neighbor sets. If $C$ is nonempty and proper, $|C^+|\ge2$ and every crossing edge joins a member of $N(C)$ to a member of $D\setminus C$. Whenever these edges form a rectangle the outside of $C^+$ has size at most one, by primeness.

Suppose that in a triple $x,y,z$ both $x$ and $y$ distinguish the other two. Define
\[
 U=\{v\in D\setminus\{x,y\}: f(x,v)=f(x,z),\ f(y,v)=f(y,z)\}.
\]
Thus $z\in U$. Every opposite vertex $a$ touching $U$ either sees both $x,y$ or has all its neighbors in $U$. Indeed it cannot see just one of $x,y$ by the first assumption. If it misses both, the same assumption propagates both defining equalities across $a$.

First exclude the case that $z$ also distinguishes $x,y$. Every common neighbor of $x,y$ then sees $z$. If $v\in U$ sees one such common neighbor $a$ but misses another $b$, the first assumption at $b$ gives $f(v,z)=f(v,x)=f(v,y)$. The second assumption at $a$ on $z,x,v$ forces $f(z,x)=f(z,v)$ since $x,v$ do not distinguish. Similarly $f(z,y)=f(z,v)$, a contradiction. Thus every $v\in U$ sees either all common neighbors of $x,y$ or none. Take $C=D\setminus U$. By the preceding paragraph its crossing edges have precisely these common neighbors on the $N(C)$ side and form a rectangle. The outside of $C^+$ contains $z$ and hence nothing else. In particular every neighbor of $z$ touches $C$, so sees $x,y$. Cycling $x,y,z$ yields identical neighborhoods, impossible. Applying this argument with any member of $U$ replacing $z$ gives
\[
 f(v,x)=f(v,y)\qquad(v\in U).
\]
Next let $V$ be the component of $z$ inside $U$ when a step is allowed between vertices with a common neighbor. Let $M$ be the common neighbors of $x,y$ touching $V$. Let $T\subset D$ consist of vertices reachable from $x$ or $y$ by such steps on $D$ using no intermediate neighbor in $M$. Then $T\cap V=\varnothing$. Indeed, a neighbor of $V$ outside $M$ has all neighbors in $U$ and hence in $V$. For each $v\in V$ the label $f(v,\cdot)$ is constant on $T$, since it agrees at $x,y$ and the intermediate neighbors used to reach $T$ must miss $v$.

We claim that a vertex $w\in T$ touching $M$ sees the whole of $M$. Assume $w\notin\{x,y\}$, the other cases being immediate. If $w$ shares $a\in M$ with $v\in V$, then $f(w,v)$ differs from at least one of $f(w,x),f(w,y)$. Otherwise the second assumption applied to $x,w,v$ and $y,w,v$ at $a$, using constancy of $f(v,\cdot)$ on $T$, would put $w$ in $U$ and hence $V$. The difference persists along steps inside $V$. At an intermediate neighbor missing $w$, the first assumption preserves $f(w,\cdot)$. At one seeing $w$, the neighbor belongs to $M$ by disjointness, so the argument just given applies to the next vertex. For any $b\in M$ choose $v'\in V$ adjacent to $b$. The difference at $v'$ forces $w$ to see $b$ by the first assumption.

For $C=D\setminus T$ the crossing edges can use only $M$ on the $N(C)$ side, by the definition of $T$. They now form a rectangle, yet $C$ contains $z$ and the outside of $C^+$ contains both $x,y$. This contradiction excludes two distinguishing vertices in any triple. Consequently two vertices with a common neighbor cannot be distinguished by any third vertex, by the two assumptions. Finally if $f(x,y)\ne f(x,z)$, take $C$ to be the class of $y$ in row $x$. Every crossing edge then ends at $x$ outside $C^+$, whereas $x,z$ are both outside. This is again impossible.
\end{proof}

Suppose the line equations for $P,d$, the angle equations, and $F_{ijk}=0$ on nonedges with a common neighbor all hold. These are necessary by Lemmas~\ref{int:types} and \ref{int:halfnew}. In fact $F=0$ then holds on every nonedge with any third vertex, since a single incident edge reduces the equation to the line condition. In applying Lemma~\ref{int:fan}, the first assumption follows for labels derived from $P_{ji},d_i(j)$ by the line equations along $ya,az$ when $x$ misses $a$. Constancy on the same side extends to all nonneighbors, since an opposite nonneighbor has a neighbor on the same side as the row vertex.

On $A$ take $f(i,j)=d_i(j)^2$. At a common neighbor $k$,
\[
 \frac{d_i(j)^2}{H_{ik}^2}=\frac{d_j(i)^2}{H_{jk}^2}.
\]
These symmetric values on pairs of neighbors cannot distinguish at just one vertex of a triple, since two equalities force the third. Thus the lemma gives $d_i(j)^2=r_i^2$ on all nonedges from $i\in A$, with $r_i=d_i(p_i)$. Set $r_k=H_{q_k k}/r_{q_k}$ for $k\in B$. The same displayed equality gives $H_{ik}^2=(r_i r_k)^2$ on all edges.

For $i,j\in B$ put $f(i,j)=P_{ji}$, and for $i,j\in A$ in characteristic other than two put $f(i,j)=P_{ji}+d_i(j)/2$. In both cases $F=0$ and the angle equation give
\begin{equation}\label{int:spokes}
 \frac{P_{ki}-f(i,j)}{H_{ik}}=\frac{P_{kj}-f(j,i)}{H_{jk}}
 \qquad(i,j\in N(k)).
\end{equation}
Again the symmetry gives the second assumption, so $f(i,j)$ is independent of $j$ and equals $f(i,p_i)$. On $B$ this is zero. Compare \eqref{int:spokes} with $j=q_k$, where $P_{kq_k}=0$. We obtain
\begin{equation}\label{int:clear}
 P_{ki}=R_{ik}=0\qquad(i\in B,\ \text{all }k).
\end{equation}
On $A$ the common value is $r_i/2$. Thus $2P_{ji}-r_i=-d_i(j)$ on nonedges, and on edges $(2P_{ki}-r_i)^2=r_i^2$ by the same comparison with $q_k$ and the squared edge formula. This proves \eqref{int:binary}.

On $A$ in characteristic two take $f(i,j)=\psi(P_{ji}/r_i)$ with $\psi(t)=t^2-t$. Now $F=0$ and $H_{ik}=r_i r_k$ imply
\[
 (P_{ki}-P_{ji})/r_i=(P_{kj}-P_{ij})/r_j+1 .
\]
The additive map $\psi$ kills $1$. Its application gives symmetry of $\psi(P_{ki}/r_i)-f(i,j)$ as in \eqref{int:spokes}. The same argument at $p_i,q_k$ gives zero for all these $\psi$ values, so \eqref{int:binary} holds in this case as well.

\paragraph{Cancellation with a dual solution.}
Keep $P,H,R$ and set every $Q$ entry equal to zero. We show that this is a comparison table. Write the two state coordinates as $v_i,y_i$ and use an additional dual variable $w_i$ determined by
\[
 \begin{aligned}
 v_i&=x_i(1+\textstyle\sum_j P_{ij}v_j),&
 w_i&=x_i(1+\textstyle\sum_j R_{ji}w_j),\\
 y_i&=x_i\textstyle\sum_j(H_{ij}v_j+R_{ij}y_j).
 \end{aligned}
\]
All systems are invertible at the origin. Multiply the third equation by $w_i/x_i$ and sum, using the second to cancel the $R$ terms. Since every edge joins opposite sides, this gives
\[
 \sum_i y_i=\sum_{ij} w_i H_{ij}v_j=\sum_{k\in B}\Phi_k,\qquad
 \Phi_k=\sum_i H_{ik}(w_i v_k-v_i w_k).
\]
Substitute the equations for $v_k,w_k$ into $\Phi_k$ and use
\[
 w_i-v_i=\sum_j(R_{ji}w_j v_i-P_{ij}w_i v_j).
\]
The coefficient of $w_i v_j$ in the resulting sum for $\Phi_k/x_k$ is $H_{ik}(P_{kj}-P_{ij})+H_{kj}(R_{ik}-R_{ij})=F_{ijk}$. For $k\in B$ this vanishes for all $i,j$. It is zero on nonedges by the hypotheses. On edges either $j\in B$ kills the first term by \eqref{int:clear} and the second by bipartiteness, or $i\in B$ interchanges the reasons. For $i=j$ use $R_{ik}=P_{ki}$ if $H_{ik}\ne0$ and the zero diagonal. For $i=k$ or $j=k$ use \eqref{int:clear}. Thus every $\Phi_k=0$ and the comparison table has zero transfer.

\Needspace{5\baselineskip}
\subsection{Checking the last block entry along a tree}\label{int:face}

We now have a zero comparison table $W^\circ$ with exactly the prescribed entries $H,P,R$. Set $\Delta_{ij}=Q_{ij}-Q^\circ_{ij}$ within this subsection. We do not compute these differences. They vanish on the diagonal and are alternating on edges. All tests below are on the input alone.

Choose any rooted spanning tree and take every pair of its edges, allowing repetitions. On the at most four endpoints check the following tests in all possible orders.
\begin{enumerate}
\item On $ik,kj$ with distinct nonadjacent ends check \eqref{int:tripleQ}, and on a triangle check \eqref{int:triQ} using $p_k$ as the nonneighbor, read from the fixed array. For an unmarked nonedge check also $F_{ijk}=0$. In the triangle case the full pattern is automatic, since the other pattern is bipartite. Lemmas~\ref{int:triangle} and \ref{int:halfnew} apply to the comparison table as well. Subtracting its identity, in the triangle case using the $Q$ part of $J_{ijk}$ displayed in the proof of Lemma~\ref{int:triangle}, yields
\begin{equation}\label{int:tel}
 \Delta_{ij}=\Delta_{ik}+\Delta_{kj}.
\end{equation}
This also holds for identical ends by alternation on edges.

\item For distinct $i,j,k,l$ with $ik,lj$ edges, $ij$ a marked nonedge and $il,kj$ nonedges, check
\[
 [xy]H^{x e_k+y e_l}_{ij}=0.
\]
Here $e_k,e_l$ denote unit coordinate vectors. This is necessary on a zero four-point restriction by persistence of the mark. It is a bounded-size test. To see its effect on the differences, in the product for the shifted entry
\[
\begin{aligned}
 &e_2\T\big(I+\textstyle\sum_s z_s W_{si}+\sum_{s,t}z_sz_t W_{st} W_{ti}\big)\\
 &\quad{}\cdot\big(W_{ij}+\textstyle\sum_s z_s W_{is}W_{sj}
       +\sum_{s,t}z_sz_t W_{is} W_{st} W_{tj}\big)\\
 &\quad{}\cdot\big(I+\textstyle\sum_s z_s W_{js}+\sum_{s,t}z_sz_t W_{js} W_{st}\big)e_1
\end{aligned}
\]
retain just the mixed coefficient for $z_k=x,z_l=y$. Each term uses three blocks, and the $Q$ term of $(W_{ab}W_{cd}W_{ef})_{21}$ is $H_{ab}Q_{cd}H_{ef}$. As $H_{ij}=H_{il}=H_{kj}=0$, the only such terms left are
\[
 H_{ik}H_{lj}(Q_{ij}-Q_{il}-Q_{kj}+Q_{kl}).
\]
Subtracting the test on $W^\circ$ and canceling the nonzero factors gives
\begin{equation}\label{int:rect}
 \Delta_{ij}-\Delta_{il}-\Delta_{kj}+\Delta_{kl}=0 .
\end{equation}
A failure of the mixed test already supplies the four vertices.
\end{enumerate}

In fact \eqref{int:rect} holds for every pair of tree edges $ik,jl$. If the edges meet, this follows from \eqref{int:tel} through their common endpoint. Consider the crossing pairs between $\{i,k\}$ and $\{j,l\}$. Two crossing edges with a common end allow two applications of \eqref{int:tel} through that end. If the two are opposite, say $ij,kl$, use $\Delta_{il}=\Delta_{ij}+\Delta_{jl}$ and $\Delta_{kj}=\Delta_{kl}+\Delta_{lj}$. Otherwise order the two pairs so that only $kl$ could be an edge. If $ij$ is marked, the second test applies. If it is unmarked, $i,j\in B$ in the one-sided case and $k,l\in A$. Thus $kl$ is a marked nonedge, and the same test in the order $k,l,i,j$ works.

Let $o$ be the root. For fixed $jl$ the difference $\Delta_{ij}-\Delta_{il}$ is constant as $i$ moves along any tree edge. Evaluate it at $o$ and sum along the path from $o$ to $j$ to get $\Delta_{ij}=\Delta_{io}+\Delta_{oj}$. Taking $i=j$ yields $\Delta_{io}=-\Delta_{oi}$. Thus \eqref{int:gauge} with $g_j=\Delta_{oj}$ and all other parameters zero takes the comparison table to the input. This proves sufficiency after $O(q^2)$ tests and at most one invocation of a failure-localization procedure.

\Needspace{5\baselineskip}
\subsection{Cost of the prime tests}\label{int:speed}

\begin{proposition}\label{int:prime}
For a prime interaction graph without a universal vertex the zero test takes $\Op(q^{9/4})$ operations. If nonzero, a restriction to at most five vertices on which the transfer is nonzero can be found in $\Op(q^{5/2})$ operations.
\end{proposition}
\begin{proof}
The unmarked case is Lemma~\ref{int:balanced}. In the marked case check the line conditions on $d$, equality of the two nonzero bits in the angles, and then the line conditions on $P$ by Lemma~\ref{int:tri}. Failure gives a triple by Lemma~\ref{int:types} and its proof. The two patterns are distinguished by the bits at $p_i$. We must still implement the searches over all common neighbors of nonedges for the angle equation and, where required, $F=0$. All other tests in Sections~\ref{int:ratiosec}--\ref{int:face} are quadratic scans or calls made for the first failure only.

\paragraph{Decision.}
First check the necessary consequences derived under vanishing, including \eqref{int:mag} and \eqref{int:binary}. Use $c=1$ and the edge part of \eqref{int:mag} in the one-sided case. Only the edge portion of \eqref{int:binary} is needed. These tests involve just pairs. A failure is sufficient for rejection by the preceding proofs, which established necessity without any algorithmic assumptions. On an oriented edge $ik$ we now have
\[
 H_{ik}c=\epsilon_i r_i r_k,\qquad P_{ki}=b_i r_i,\qquad
 \epsilon_i\in\{1,-1\},\quad b_i\in\{0,1\},
\]
where these two bits depend on the edge. Fix them for $ik$ and $jk$. After canceling $r_k/c$, the angle equation and $F_{ijk}=0$ reduce respectively to
\[
 \begin{aligned}
 \epsilon_i r_i d_j(i)+\epsilon_j r_j d_i(j)&=0,\\
 \epsilon_i r_i(b_j r_j-P_{ij})-\epsilon_j r_j(b_i r_i-R_{ij})&=0.
 \end{aligned}
\]
For each of the sixteen choices the remaining predicate is on the pair $ij$, hence Lemma~\ref{int:tri} applies. Coinciding signs in characteristic two do no harm. Check the remaining tests, including \eqref{int:voltage} where applicable, and use Section~\ref{int:face}. No post-failure search is needed for decision.

\paragraph{Construction.}
A failed necessary consequence need not itself locate a witness. For construction we therefore check the equations from which the consequences were deduced. In the full case first check the actual angle equations, implying \eqref{int:mag}. Check \eqref{int:pairpol}, then \eqref{int:slope} or the characteristic-two procedure, with the prescribed failure searches. In the one-sided case check both the angles and $F$ directly. The preceding arguments then supply a comparison table, so the last tests are exactly those of Section~\ref{int:face}.

We describe a common scheme for the expensive triple searches. Keep a set $S$ of possible endpoints $i,j$, initially all vertices in the search. The centers $k$ remain unrestricted. Put $b=\lceil q^{1/4}\rceil$, $D=b^3$. If some $v$ has at least $D$ neighbors in $S$, check every equation with one endpoint in $N(v)\cap S$ and the other in $S$ by the procedure below. If successful remove $N(v)\cap S$ from $S$. There are at most $q/D\le b$ such steps. An $O(q^2)$ scan at each step suffices to find $v$ or certify that none exists. Once all centers have fewer than $D$ remaining neighbors, collect their neighbor lists by a quadratic scan and check at most $qD^2$ triples directly.

For the full angle test write $\K^\times$ additively, let $e$ represent $-1$, and set $f_{ij}=H_{ij}$ on edges and $f_{ij}=d_i(j)$ on nonedges. The search is for a failure of the last equation of \eqref{int:najieq} when the first two are already true. This also covers the $F$ search on a consistent prefix in characteristic two, using its induced graph and the additive labels $\beta$ of Section~\ref{int:full}, with $e=1$. We do not require primeness in this search.

Check all equations containing $v$ directly in $O(q^2)$. Subtract the elementary solution \eqref{int:homform} with $u_i=f_{iv}$ for $i\ne v$, $u_v=c=0$. The resulting labels satisfy $f_{iv}=0$ and we continue to denote them by $f$. Suppose $i\in N(v)$, $ij$ is absent, $i,j\in N(k)$, with the three vertices different from $v$. The required equation becomes one of
\[
 \begin{array}{ll}
 f_{ki}=f_{kj} & j\in N(v),\\
 f_{ki}=f_{ij}-f_{vj} & j\notin N(v),\ k\in N(v),\\
 f_{ij}=e-f_{vk}-f_{kj} & j,k\notin N(v).
 \end{array}
\]
In the first row the equation centered at $v$ gives $f_{ji}-f_{ij}=e$. In the other rows the line equation gives $f_{ji}=f_{jv}=0$. In the second row the equation on $j,v$ through $k$ gives $f_{kj}=e-f_{vj}$. In the last row the equation on $v,k$ through $i$ gives $f_{ki}=-f_{vk}$. These prove all three reductions, using $2e=0$. Each row is a comparison of two pair labels, so Lemma~\ref{int:tri} applies. In multiplicative notation subtraction is division, and no discrete logarithm is involved.

For the one-sided case again check all triples containing $v$ directly. For each $k\ne v$ with common neighbors with $v$ choose one, $t=t(k)$. Check the angle and $F$ equations on $(i,t,k)$ for every other common neighbor $i$. This still costs $O(q^2)$. Then the values
\[
 a_k=H_{ik}/H_{iv},\qquad b_k=(P_{ki}-P_{vi})/H_{iv}
\]
are independent of the common neighbor $i$. If $i\in A$, compare the angles on $i,t$ at $k$ and $v$ to get the first ratio. If $i\in B$, compare the angles on $k,v$ at $i$ and $t$. In both cases the $d$'s used in the comparison are nonzero. Subtract $a_k F_{itv}$ from $F_{itk}$ to get the second ratio. Thus when $j$ is also a common neighbor, the angle and $F$ equations through $k$ follow from those through $v$, reversing the subtraction. Otherwise $j$ misses $v$ and the line tests give $d_j(i)=d_j(v)$, $P_{ij}=P_{vj}$. The two tests reduce to
\[
 \frac{d_i(j)}{H_{iv}}=-a_k\frac{d_j(v)}{H_{jk}},\qquad
 \frac{R_{ij}-P_{vi}}{H_{iv}}
   =b_k-a_k\frac{P_{kj}-P_{vj}}{H_{jk}}.
\]
The reverse $F$ equation follows by adding it to the forward one and using the angle equation. Each comparison is between a label of $ij$ and a label of $jk$. Applying Lemma~\ref{int:tri} again, each large-neighborhood step costs $\Op(q^{9/4})$. The total is
\[
 \Op\bigl(bq^{9/4}+qD^2\bigr)=\Op(q^{5/2}).
\]
The searches inside Lemmas~\ref{int:triangle} and \ref{int:halfnew} call only the line and angle searches a bounded number of times, including on full tables with a possible universal vertex. Each large-neighborhood step builds labels anew from the original data of that search, avoiding any repeated growth of rational heights.
\end{proof}

\Needspace{5\baselineskip}
\subsection{Moving and replacing vertices of a prime zero table}\label{int:exchange}

Two consequences of the prime analysis will be useful for tables with graph splits. They concern structure only. In particular neither requires computing a word. Throughout, a zero table is one with identically zero transfer.

\paragraph{Normalization at a generic point.}
On a zero table we may make formal shifts and normalize at any intermediate time. The graph and mark pattern after further formal shifts are unchanged by intervening normalizations, up to separate invertible substitutions in the shift parameters. Here are details. With terminals restored but diagonals still upper triangular, the corrected difference is
\begin{equation}\label{int:correct}
 d_i(j)=R_{ij}-P_{ji}+P_{ii}-R_{ii}.
\end{equation}
Restoring bases differ by shears, which do not affect this difference. If $bf$ is added before shifting by $Z$, put $\beta=(1-f Z b^z)^{-1}$, $r=f(I-ZC)^{-1}$. The new shifted column, row and table are
\[
 \beta b^z,\qquad a^z+\beta h(z)r=a^z,\qquad C^z+\beta b^z r,
\]
by the rank-one inverse formula. At the shifted point the feedback cancels in \eqref{int:correct}, and the common scaling of the column is absorbed by the same diagonal basis change in all blocks. Only a common factor in $H$ results. The transposed argument covers $ga$. If scalar diagonals $\ell_i I$ are added and one shifts by $w_i$, let $s_i=(1-\ell_i w_i)^{-1}$ and $z_i=s_i w_i$. Factoring $I-(C+\diag_i(\ell_i I))W$ gives terminals $s_i b_i^z,s_i a_i^z$ and blocks $s_i s_j C^z_{ij}+[i=j]\ell_i s_i I$. In restored bases using the extra $\diag(s_i,1/s_i)$, $H_{ij}$ is multiplied by $s_i^2s_j^2$ and $d_i(j)$ by $s_i^2$. All stated factors are units at zero.

After shifts by independent variables at all vertices we call the resulting table generic. No zero of $H$ or $d$ in that table can become nonzero under further formal shifts. In the original coordinates the additional shift merely substitutes $z_i+w_i$ for $z_i$ in an identity. The preceding formulas justify the same conclusion in normalized coordinates. The result is also valid if one normalizes between successive shifts on distinct vertices, because each parameter substitution is invertible over the field of preceding parameters.

\begin{lemma}\label{int:primekeep}
On a marked prime zero table, formal shifts preserve the graph and the type, full or one-sided with the same partition. Conversely let a connected marked zero table have a graph that is not a star. If after a formal shift in one coordinate the graph is prime, it was already that same prime graph.
\end{lemma}
\begin{proof}
The full case of the forward assertion follows by persistence of marks. For the one-sided case, Sections~\ref{int:half} and \ref{int:face} give a gauge with $Q=0$ and $P_{*B}=R_{B*}=0$. At any formal shift $z$, all blocks of $C^z$ are lower triangular, and the two displayed zero strips in their diagonal entries persist by multiplication along walks. At $i\in B$ both coordinates of $b_i^z$ are independent of all $z_j$ with $j\in B$. Indeed the first coordinates everywhere solve a system using only columns in $A$, and at $i\in B$ the second is $\sum_{j\in A} H_{ij}z_j(b_j^z)_1$. Differentiating $(I-CZ)b^z=b$ gives $C^z_{ij}b_j^z=0$ for $i,j\in B$. Thus no edge can appear there. The terminals can be restored by lower triangular bases since $a_i^z b_i^z=0$ and their original nonzero coordinates remain units. These preserve the two zero strips, so \eqref{int:correct} stays zero on rows in $B$. All other nonedges have marks, and the normalization argument completes the forward assertion.

For the converse start in normalized coordinates and make the one-coordinate shift at $k$ with indeterminate $y$. Normalize as in Lemma~\ref{int:triangle}. At this new prime zero table, temporarily dropping primes on its entries, consider a further variable $s$ at $k$. We will specialize to $s=-y$. For $i$ a nonneighbor of $k$ write $A_i=1+sR_{ki}$, $B_i=1+sP_{ik}$. At $s=-y$ these are nonzero rational functions of $y$, as is seen at $y=0$. We list the effects of this last shift on edges.
\begin{itemize}[nosep]
\item Edges incident with $k$ retain their values. For $i,j$ both nonneighbors of $k$ the factor on $H_{ij}$ is $A_i B_j$ by upper triangularity in \eqref{int:moveH}.
\item If $ik$ and $ij$ are edges and $jk$ is absent, \eqref{int:moveH} gives
\[
 H^s_{ij}=B_j\bigl(H_{ij}+s(P_{ik}H_{ij}+H_{ik}(P_{kj}-P_{ij}))\bigr)
         =A_j B_j H_{ij}.
\]
The last equality is $F_{kji}=0$, valid by the mark or Lemma~\ref{int:halfnew}.
\item If $i,j$ are both neighbors of $k$ and adjacent, the type must be full. For nonuniversal $k$ the factor is $A_l B_l$ for any $l\in\overline N(k)$ by Lemma~\ref{int:triangle}. For universal $k$, apply \eqref{int:ratios} to the formal shift $s$. The edges incident with $k$ fix $\alpha_i\alpha_k\beta=1$ at all other vertices, so all edges within $N(k)$ have the same factor. This factor is a polynomial in $s$ by \eqref{int:polyH}. It can remove only all or none of those edges.
\end{itemize}
At $s=-y$ we recover the original off-diagonal $H$ exactly. Indeed after the first shift the center diagonal was still zero, so the correcting feedback $bf$ had $f_k=0$. For the reverse displacement $Z$ supported on $k$, we thus have $fZ=0$. In the feedback formula above this gives $\beta=1$ and $r=f(I-ZC)^{-1}=f$. Hence reversing the shift leaves the same feedback on the original table. Explicitly the column added to each block column of $C$ is again $b$ times the appropriate $f_j$, the transported column returns to $b$ and the row returns to $a$. Such feedback does not affect $H$. Removing scalar diagonals away from $k$ has no effect on the reverse calculation in \eqref{int:moveH}, and intermediate basis changes cancel. Thus only the star could have resulted from losing any edges, excluded by hypothesis. Specialization cannot introduce an edge that was absent as a rational function. This proves the converse.
\end{proof}

\begin{lemma}\label{int:unique}
On a fixed prime graph, two marked zero tables with equal $H,d$ in normalized coordinates differ by a transformation \eqref{int:gauge}.
\end{lemma}
\begin{proof}
The transformations form a group. For two successive parameter triples $(f,g,u),(f',g',u')$ the combined parameters are $f+f'$, $g+g'+f u'$ and $u+u'$, with pointwise product. In the full case without a universal vertex use the same anchors $p_i,q_i$ and the same word in Section~\ref{int:full}. In characteristic different from two the sign solution and the word parameters can be chosen identically since $H,d$ coincide. In characteristic two the word obtained from the first table works for the second. Its binary solution can be subtracted from either field solution, and \eqref{int:word} uses just $r_i,c$ from $H,d$. Thus both tables are obtained from a common word table by \eqref{int:gauge}, including the last adjustment in Section~\ref{int:face}.

In the one-sided case take the difference $p_{ij}$ of the two $P$ entries. The corresponding $R_{ij}$ difference is $p_{ji}$. Subtracting the two $F$ equations on a common neighborhood gives
\[
 (p_{ki}-p_{ji})/H_{ik}=(p_{kj}-p_{ij})/H_{jk}
 \quad (i,j\in N(k)).
\]
As in \eqref{int:spokes}, Lemma~\ref{int:fan} on both sides gives $p_{ji}=f_i$ on nonedges and then $(p_{ki}-f_i)/H_{ik}=u_k$ on edges, independent of $i$. So \eqref{int:gauge} matches $P,R$. Finally Section~\ref{int:face} applies to the two zero tables to match $Q$.

For a universal vertex $k$ use the star normalization of Section~\ref{int:hub} in both tables. The two leaf graphs agree. This graph is connected and has no proper nonsingleton graph module, since such a module would give a split with $k$ outside. Its complement is connected as well, since otherwise its components are modules, or the leaf graph is complete. There is a leaf edge, hence a nonscalar block in $B$. An adjugate table would give no mark, since $W_{ij}=D_i B_{ij}\adj D_j$. Therefore the mixed case of Proposition~\ref{int:orders} applies. The red pairs are precisely the edges of the leaf graph. Indeed at least one red block has nonzero lower left entry, and all red blocks have the same such entry up to sign. All remaining pairs are blue.

The changes
\[
 B_{ij}\longmapsto U^{-1}B_{ij}U-zI,\quad
 U=\begin{pmatrix}1&w\\0&1\end{pmatrix}\quad(i\ne j)
\]
are available while keeping the star fixed. Substitute $u_i=w/h_i$, $u_k=z$, $f_i=-h_i z$, $f_k=w$, $g_i=-wz$, $g_k=0$ for leaves $i$ in \eqref{int:gauge}. On one oriented blue pair with values $cI,dI$ we have $d_i(j)=h_i(c-d)$, so a translation matches the pair. On one oriented red pair the two matrices now have the same trace and determinant, and the same nonzero lower left entry $H_{ij}/(h_i h_j)$. A shear matches the top left entry, forcing equality of the other entries. By the chain property proved in Section~\ref{int:hub}, on this leaf graph with no proper nonsingleton module the two triangle rules propagate equality from one oriented pair in each color to all pairs. This includes characteristic two.
\end{proof}

\begin{lemma}\label{int:replace}
Consider two normalized zero tables on the same prime graph, agreeing on all pairs outside one vertex. Denote that vertex by $z$ before and $v$ after replacement and write $R$ for the common set. Suppose the first table has a mark. The second has the same type, and there exist scalars $\lambda\ne0$, $u,f,g$ such that for all $i\in R$
\begin{equation}\label{int:replaceeq}
 \begin{aligned}
 W_{iv}&=W_{iz}\begin{pmatrix}\lambda&u\\0&1\end{pmatrix}
                      +e_1(\lambda f,g),\\
 W_{vi}&=\begin{pmatrix}1&-u\\0&\lambda\end{pmatrix}W_{zi}
                      +(-g,\lambda f)\T e_2\T .
 \end{aligned}
\end{equation}
In particular $H_{iv}=\lambda H_{iz}$, $d_i(v)=d_i(z)$ and $d_v(i)=\lambda d_z(i)$ on the corresponding nonedges. The parameters are determined by either block of a single incident edge.
\end{lemma}
\begin{proof}
The graph induced by $R$ is connected and cannot be complete. If complete, two of its at least four vertices would have the same adjacency to $z$ and be twins. In the bipartite case each part of the whole graph has at least three vertices, since a part of size two would give twins in the other part by minimum degree. Therefore $R$ contains a mark and determines the type by Lemma~\ref{int:types}, including the marked side if one-sided.

In the full case the ratios in \eqref{int:ratios} define a homogeneous solution equal to the identity on $R$. The vertex extension argument in Lemma~\ref{int:hom} gives precisely a single multiplier at the replaced vertex. That argument needed primeness only of the whole graph once the values off the vertex were zero in additive notation. In the one-sided case take $g_{ik}=H'_{ik}/H_{ik}$ on edges and $f(i,j)=d'_i(j)/d_i(j)$ on nonedges with $i\in A$, identifying the two copies of the vertex. The angles give
\[
 f(i,j)/g_{ik}=f(j,i)/g_{jk}\qquad(i,j\in A,\ k\in N(i)\cap N(j)).
\]
By symmetry and the line equation Lemma~\ref{int:fan} gives $f(i,j)=\alpha_i$ on $A$, extending to all nonneighbors along lines. Hence $g_{ik}=\alpha_i\beta_k$ for $k\in B$. Every $\alpha_i$ in $R$ is one by another vertex of $A$ in $R$, and then every $\beta_k$ there is one using a neighbor in $R$. This again leaves just one multiplier $\lambda$.

Set $\lambda_v=\lambda$ and $\lambda_i=1$ elsewhere, $D_i=\diag(1,\lambda_i)$. Replace the second table by $D_i^{-1}W_{ij}D_j/\lambda_j$. This substitutes $x_i/\lambda_i$ for $x_i$ in its transfer, by the state equations. It divides $H_{ij}$ by $\lambda_i\lambda_j$ and $d_i(j)$ by $\lambda_i$. Lemma~\ref{int:unique} now applies. On $R$ the parameters taking the first table to this rescaled second table satisfy $f_j=u_i H_{ij}$ for all distinct $i,j\in R$. If some $f_j\ne0$, then $j$ is universal in $R$ and all other $u_i$ there are nonzero. An edge among those other vertices makes another $f$ nonzero, hence makes all $u$ nonzero and forces $R$ complete. With no such edge, $R$ is a star and all its leaves must also meet $z$ by minimum degree, giving twins. Both are impossible. Thus $f$ is zero on $R$, so is $u$ by connectivity, and $g$ is constant there. Subtract that constant. Undoing the scaling gives \eqref{int:replaceeq} with the remaining parameters at $z$. Since $H_{iz}\ne0$ on an incident edge, the lower rows of the first equation, followed by its upper rows, determine all four parameters. The reverse equation gives the same uniqueness.
\end{proof}

\Needspace{5\baselineskip}
\subsection{From an irreducible table to a prime restriction}\label{int:lift}

What remains is an irreducible marked table on at least five vertices with no universal vertex, whose graph has a nontrivial split. We prove that its transfer is necessarily nonzero. This conclusion alone will suffice for decision. To construct a witness we will also give a numerical version of the argument.

\paragraph{A partition around three vertices.}
Call each part of a partition into graph split sides a branch. A vertex of a branch is active in the partition if it has a neighbor outside its branch. The active sets are nonempty by connectivity. Between two branches the edges are either absent or form the complete bipartite graph on the two active sets. Indeed all active vertices in a branch have the same outside neighbors, by the split condition. A choice of one active representative from each branch gives the same induced graph $J$ on the branch indices regardless of the choices. Each component within a branch meets its active set.

\begin{lemma}\label{int:bag}
Let $x,y,r$ be distinct vertices in a connected graph, and suppose there is no partition into three split sides containing one of these vertices each. In $O(q^2)$ operations one can form branches with $x,y,r$ in different branches and with $J$ prime. The hypothesis holds in either of the following circumstances.
\begin{enumerate}
\item There is a prime induced graph on a set $R$ containing $x,y,r$. In this case the partition can retain all members of $R$ as representatives.
\item The edges $xr,yr$ are present and $xy$ is absent. Some connected set $X$ containing $x$ misses $y,r$ and every neighbor of $y$, and there are $u\in X$ and $t\in N(y)$ for which the following equivalence fails.
\begin{equation}\label{int:breach}
 ut\in E\quad\Longleftrightarrow\quad ur\in E\ \text{and}\ xt\in E .
\end{equation}
Here $x,y,r$ can be taken as representatives.
\end{enumerate}
\end{lemma}
\begin{proof}
First, intersecting split sides $S,T$ have a union that is a split side if proper. If only one has edges to the outside of the union, its rectangle suffices. If both do, take an edge leaving $S\cap T$. Its endpoint in the intersection sees some vertex outside the union, since it is on the boundary of at least one of the two sides. Use this common crossing edge as pivot in both rectangles. The resulting factorization is valid on the union. By complementation $T\setminus S$ is also a split side if both differences are nonempty.

Take the maximal sides containing at most one of the three specified vertices. They partition the graph. Indeed every singleton is eligible, and two intersecting maximal sides would have to contain different specified vertices, else their union is eligible. But then $S,T\setminus S,(S\cup T)^c$ make the forbidden partition. Compute these maximal sides by Lemma~\ref{int:parts} on each of the three complements of pairs, retaining for each vertex the largest part containing it among the runs where present. The resulting $J$ is connected. A nontrivial split in $J$ lifts by union to one in the original graph. Its side avoiding at least two specified vertices would contradict maximality. There are at least four branches by the hypothesis, and there cannot be exactly four. Among the three products of adjacencies corresponding to perfect pairings of four vertices, two are equal as bits. Their equality is precisely zero determinant of one of the two-by-two crossing matrices, hence a split by connectivity.

In the first circumstance any side missing two vertices of $R$ contains at most one member of $R$, by restriction of the rectangle and primeness. Thus a three-part partition is impossible, and the vertices of $R$ are in distinct branches and active. In the second, suppose a three-part partition exists. In its quotient the branches of $x,y$ are nonadjacent leaves and the branch of $r$ is the center, since all three roots are active. Every edge leaving the branch of $x$ therefore ends at a neighbor of $y$. By connectivity $X$ lies entirely in that branch. Also $t$ lies outside it. The rectangle with pivot $xr$ now gives \eqref{int:breach}, a contradiction. The edges $xr,yr$ again make the three specified vertices active.
\end{proof}

\paragraph{Boundary errors.}
Keep the actual terminals, without requiring standard bases. With a pivot edge $xr$ and $u,t$ on the respective sides define
\begin{equation}\label{int:error}
 E_{ut}=C_{ut}-[\,b_u\ \ C_{ur}\,]
             \begin{pmatrix}0&a_r\\b_x&C_{xr}\end{pmatrix}^{-1}
             \binom{a_t}{C_{xt}} .
\end{equation}
The middle pivot is invertible by $H_{xr}\ne0$. The reverse error uses pivot $rx$ and indices $t,u$. Write $u\to t$ if either error is nonzero. These comparisons are just \eqref{int:fit} in both directions. On the vertices other than $x,r$ they form a strongly connected directed graph when the table is irreducible. Otherwise a nonempty proper forward-closed set together with $x$ would give a nontrivial admissible cut. We use also $E_{xt}=E_{ur}=0$, with the same convention that no arc starts at $x$ or ends at $r$. When the singleton tests pass,
\begin{equation}\label{int:minor}
 H_{ut}-H_{ur} H_{xr}^{-1} H_{xt}=a_u E_{ut} b_t.
\end{equation}
Indeed in the pivot solve with right side $(a_t b_t,C_{xt} b_t)\T$ the two-vector component is killed by $a_r$, hence a multiple of $b_r$. Multiplying the second row by $a_x$ gives the coefficient $H_{xt}/H_{xr}$. The remaining term is killed by $a_u$.

\begin{lemma}\label{int:reveal}
Suppose $\{x,u,k\}$ and $\{r,t,l\}$ are disjoint, $u\to t$ and none of $k\to t,u\to l,k\to l$ holds. Suppose $ku,tl$ are edges and
\begin{equation}\label{int:det}
 H_{ku}H_{tl}-H_{lu}H_{tk}\ne0 .
\end{equation}
Here $k=x$ or $l=r$ is allowed. If the transfer restricted to these at most six vertices is zero, independent formal shifts at $l,k$ give
\begin{equation}\label{int:revealed}
 H^z_{ut} H^z_{xr}-H^z_{ur} H^z_{xt}\ne0 .
\end{equation}
In particular \eqref{int:det} holds if $H_{ur}=0$ or $H_{xt}=0$.
\end{lemma}
\begin{proof}
Suppose first $E_{ut}\ne0$. In the bordered matrix on these two sets, the columns at $l$ are in the span of the three pivot columns. Shifting $l$ adds combinations of precisely those columns to the columns of the matrix, including the terminal column, by the right multiplication following \eqref{int:border}. The pivot column space is unchanged since the pivot stays invertible as a formal matrix. Consequently the residues after clearing the three pivot rows are unchanged. In particular the entire Schur complement is unchanged. Now the rows at $k$ are in the pivot row space and the analogous left operation also leaves the complement unchanged. In the original coordinates $E^z_{ut}=E_{ut}$.

Use standard terminal bases at zero and divide $a_u^z,b_t^z$ by their second and first coordinates respectively, writing the results as $(s,1)$ and $(1,w)\T$. The linear parts of $s,w$ in $z_k,z_l$ form the matrix
\[
 \begin{pmatrix}H_{ku}&H_{lu}\\ H_{tk}&H_{tl}\end{pmatrix}.
\]
It is invertible by \eqref{int:det}. Substituting these series into the nonzero polynomial $(s,1)E_{ut}(1,w)\T$ cannot kill its lowest nonzero homogeneous part. Now use \eqref{int:minor}. If the reverse error is nonzero instead, exchange the two sides and use alternation of $H^z$. Finally, by \eqref{int:minor} the absence of $u\to l$ forces $H_{ul}=0$ if $H_{ur}=0$, and absence of $k\to t$ forces $H_{kt}=0$ if $H_{xt}=0$. This proves the last statement.
\end{proof}

\begin{lemma}\label{int:compare}
Let $x,y,r,t$ be distinct. Suppose $xr,yr$ are edges and $d_y(x)\ne0$, and the four-vertex restriction vanishes. If $t$ meets both $x,y$, then
\[
 D(\{x,y\},\{r,t\})=D(\{r,t\},\{x,y\})=1 .
\]
The same conclusion holds at a generic point of a zero table if $rt$ is an edge and neither direction of $xt,yt$ is marked.
\end{lemma}
\begin{proof}
At a generic point a nonedge $ij$ between neighbors of $r$ stays absent under shifts at $r$. In the star normalization with $h_i=H_{ir}$, the equations $F_{ijr}=J_{ijr}=0$ give
\[
 W_{ij}=\lambda_{ij}\diag(h_j,h_i).
\]
Indeed the first equation gives the ratio of diagonal entries and the second gives $Q_{ij}=0$. Thus $d_i(j)=h_i(\lambda_{ij}-\lambda_{ji})$, and an unmarked pair has adjugate blocks. This argument holds after a further formal shift because the nonedge and the absence of marks persist. Consequently in both situations of the lemma all pairs across $\{x,y\},\{r,t\}$ have adjugate blocks and retain this property on shifting $y$ and normalizing. In the first situation this follows just from persistence of edges.

In both cases use the star normalization at $r$ on $x,y$. The marked nonedge $xy$ persists under shifts at $r$, so the same calculation gives $Q_{xy}=Q_{yx}=0$ even in the first case. Now use \eqref{int:gauge} with $f_x=-P_{yx}, f_y=-P_{xy}$ and all other parameters zero, giving $W_{xy}=\alpha E_{22}$ and $W_{yx}=\beta E_{22}$ with $\alpha,\beta\ne0$ by the angle equation. For $i=r,t$ write $M=W_{xi}, N=W_{yi}$. Move $y$ by $z$. Restore the bases as in Lemma~\ref{int:triangle}, with $T_x=\diag(1,\delta)$, $\delta=(1+z\beta)^{-1}$ and $\det T_i=1$. The new diagonal at $i$ is scalar, that at $x$ is $z\alpha\beta E_{22}$. Before removing scalar diagonals, add $z\alpha\beta E_{11}$ throughout block column $x$ by feedback. Taking the adjugate of the reverse block now gives
\[
 T_x^{-1}(M+z\alpha E_{22}N)T_i
 =\delta T_x^{-1}(M+z\beta E_{11}N)T_i+z\alpha\beta E_{22}.
\]
Comparing linear coefficients gives
\[
 \beta M=\beta E_{11}N-\alpha E_{22}N+\alpha\beta E_{22}.
\]
Thus the two top rows towards $r,t$ agree and the two bottom rows are proportional modulo the terminal row. This gives the first rank, and adjugation of these same relations gives the reverse rank, with equality in both cases by the pivot $xr$.
\end{proof}


\Needspace{5\baselineskip}
\subsection{Growing a tree of marked pairs}\label{int:grow}

\begin{lemma}\label{int:star}
Suppose the connected table is irreducible, has at least five vertices and a mark, and passes the local tests.
At a generic point of a zero table, either the graph is a star or there is a partition into branches with prime $J$ and a mark among its representatives.
For numerical input there is a procedure of cost $\Op(q^{5/2})$ that finds a regular nonzero point or, after a regular shift with zero accumulated scalar, obtains one of these two outcomes with the same input hypotheses on the shifted table.
\end{lemma}
\begin{proof}
We give one argument for both assertions. Whenever vanishing of a restriction on a bounded number of vertices is used, test it and take a regular nonzero point on failure. This convention includes the triples in \eqref{int:lineangle}. When a local argument in a zero restriction yields a new nonzero entry of $H$ or $d$ at its generic point, it is available without any move in the generic assertion, by stability under further shifts. For the numerical assertion we make a bounded-support move, specified below, to retain these nonvanishings and a linear number of old ones.

Start with $d_y(x)\ne0$. Follow a shortest path from $x$ towards $y$ until two edges remain, using the line equation to carry the mark to the new $x$. Writing $r$ for the intermediate vertex, we have
\begin{equation}\label{int:wedge}
 xr,yr\in E,\qquad d_y(x)d_x(y)\ne0
\end{equation}
by the angle equation. Maintain a set $S\subseteq N(r)$ with a tree of marked nonedges on it, initially the pair $x,y$. Every tree edge has marks in both directions. The goal of this phase is either to reach a star or to find a pair as in \eqref{int:wedge} and a vertex meeting just one of the pair.

If $S$ comprises all vertices except $r$, either this is a star or there is a graph edge $ab$ within $S$. On the marked tree path from $a$ to $b$, the first step is to a nonneighbor of $a$ and the end is adjacent to $a$. Hence some marked tree edge has its ends distinguished by $a$.

Otherwise use a directed spanning tree out of $y$ in the error graph \eqref{int:error} with pivot $xr$. An arc from $S\setminus\{x\}$ to a vertex $t$ outside $S\cup\{r\}$ exists. Along the marked tree path from its tail to $x$ there is an edge $uv$ with
\begin{equation}\label{int:bad}
 D(\{u,v\},\{r,t\})>1\quad\text{or}\quad D(\{r,t\},\{u,v\})>1 .
\end{equation}
Otherwise each consecutive pair gives the same row space towards $r,t$ including the terminal row, and the same column space in reverse, by rank three at each end. The original arc could not exist.

Keep $u,v$ fixed. Take a path from $t$ towards $r$ along a spanning tree of $G$. If the path first meets $S$ before $r$, the preceding vertex has a neighbor in $S$. If it misses some vertex of $S$, it distinguishes the ends of some marked tree edge and this phase succeeds. Otherwise it meets both $u,v$ and \eqref{int:bad} is false there by Lemma~\ref{int:compare}. Thus we have a path avoiding $S$ ending where \eqref{int:bad} is false, allowing $r$ itself at the end with a repeated column or row. Rename the last vertex satisfying \eqref{int:bad} as $t$, and the next vertex as $l$. If $t$ meets exactly one of $u,v$, the phase succeeds. If it meets both, Lemma~\ref{int:compare} gives a contradiction.

\paragraph{An inspection on at most five vertices.}
Assume $ut,vt$ are absent. Use the zero restriction on $u,v,r,t,l$, with pivot $vr$. In the first case of \eqref{int:bad}, $E_{ut}\ne0$ and $E_{ul}=0$. Under a shift at $l$ the error $E_{ut}$ stays fixed by the column operation in Lemma~\ref{int:reveal}. As $H_{tl}\ne0$, the initial value and linear coefficient of $b_t^z$ span the block. Consequently $E_{ut}^z b_t^z\ne0$ as a rational vector. In the second case the reverse argument gives $a_t^z E_{tu}^z\ne0$. In particular one of these statements holds at the generic point of the small restriction. Its zero or nonzero status is unaffected by normalizing. Basis changes are invertible, feedback adds multiples of the pivot terminal row or column, and scalar diagonal removal leaves the crossing blocks alone.

Work now at that generic point, suppressing superscripts. Both $ut,vt$ cannot be edges by Lemma~\ref{int:compare}. If just $ut$ is an edge the line equation gives $d_v(t)=d_v(u)\ne0$, so this asymmetry can be retained by preserving that mark and $ut$. The other orientation works as well. If both are absent, $rt$ must be an edge. Indeed otherwise $u,r,v$ lie in one component among nonneighbors of $t$. Since their nonedges to $t$ are stable, the two first coefficients $F$ in \eqref{int:FLJ} on each step of that path give
\[
 P_{ut}=P_{rt}=P_{vt},\qquad R_{tu}=R_{tr}=R_{tv}.
\]
In particular the column $C_{it}b_t$ is the same multiple of $b_i$ for $i=u,v$, and $a_t C_{ti}$ is the same multiple of $a_i$ there. This gives $E_{ut}b_t=0$ and $a_t E_{tu}=0$ by \eqref{int:error}, a contradiction. With $rt$ present, at least one of $ut,vt$ has a mark by the second assertion of Lemma~\ref{int:compare}. Preserve that mark and $rt$. The angle equation gives the reverse mark, and we can append $t$ to the tree on $S$. Each such operation enlarges $S$.

\paragraph{Extending one side.}
Upon finding asymmetry, rename the vertices so that \eqref{int:wedge} holds and $w$ meets $x$ but misses $y$. Then $d_y(w)=d_y(x)\ne0$. Maintain a tree of graph edges on $X$, starting with $X=\{x,w\}$, disjoint from $y,r$, with $d_y(u)\ne0$ for all $u\in X$. Take a new directed spanning tree of errors for pivot $xr$, now rooted at $w$. We seek the second circumstance of Lemma~\ref{int:bag}.

Here is a sufficient test. If $u\in X\setminus\{x\}$, $t\notin X\cup\{r\}$, $u\to t$, $yt\in E$, and either side of \eqref{int:breach} holds, the equivalence must fail. Indeed if both sides hold, apply Lemma~\ref{int:compare} to $u,y$ and to $x,y$ with common neighbors $r,t$ in each case. The two row spaces towards $r,t$ agree through the three rows at $y$ including the terminal, and so do the reverse column spaces. This excludes $u\to t$.

There is a tree arc $u\to t$ out of $X\setminus\{x\}$ since $y$ is outside. Take a path from $t$ to $r$ in the graph spanning tree. If it hits $X$, take the predecessor $s$ of the first hit. We have $s\ne y$ by the marks. If $sy$ is absent, append $s$ to $X$ by the line equation. Otherwise continue from $s$ through $y$ to $r$, deleting loops. Thus unless we have already enlarged $X$ we have a path from $t$ to $r$ disjoint from the path in $X$ from $u$ to $x$.

Write $k,l$ for the next vertices towards $x,r$ on these paths. If one of $k\to t,u\to l,k\to l$ holds, take that arc in place of $u\to t$ and repeat. The sum of the lengths remaining decreases, and $x$ cannot be the tail or $r$ the head. At termination, if $ur,xt$ are edges the right side of \eqref{int:breach} holds. Otherwise use Lemma~\ref{int:reveal}. The nonzero minor ensures an arc by \eqref{int:minor} and ensures at least one side of \eqref{int:breach}. For the numerical assertion retain the minor. In the generic assertion the original arc is already present and the required edges at the new point must already be present.

In either case $t$ meets $X$, so $t\ne y$. If $yt$ is present, our sufficient test and Lemma~\ref{int:bag} finish the proof of the structural conclusion. If absent, append $t$ to $X$ using the line equation again. Since $X$ grows and excludes $y,r$, the process terminates.

\paragraph{Cost of keeping the trees.}
For numerical input construct each directed tree once by a quadratic scan. Keep the following nonzero quantities at every move.
\begin{itemize}[nosep]
\item The regularity determinant of the move, terminal bases at all vertices, both directions of the edges in the original graph spanning tree, and \eqref{int:wedge} for the current phase.
\item One chosen error entry for each arc of the directed tree. In the first phase keep also the edges from $S$ to $r$ and the marks of its tree. In the second phase keep the tree edges on $X$ and $d_y(u)$ for $u\in X$.
\item The new quantities required in the five- or six-vertex argument.
\end{itemize}
Use the actual shifted table throughout. At each block $i$ fix once a coordinate column $c_i$ with $a_i c_i\ne0$. Use the basis with columns $b_i^z$ and $c_i/(a_i^z c_i)$, keeping the denominator and determinant nonzero. Apply \eqref{int:correct} in these bases. These formulas are rational functions even before checking the singleton tests at the new point. For a move on a bounded set all degrees are bounded, by \eqref{eq:shift}. The old conditions hold at zero, and the new ones are nonzero rational functions by the small restriction argument. They can therefore be imposed simultaneously. After each move test the accumulated scalar and all singletons. Use pair tests whenever the pair is queried, including for the maintained marks, and test all pairs at a change or end of phase. Any failure gives a regular nonzero point with at most two further coordinates changed. Irreducibility persists by \eqref{int:border}.

Each extension examines $O(q)$ entries. Tree paths are obtained by ordinary searches on $O(q)$ tree edges, tests along them cost constant time per step apart from entry access, and any check of partial adjacency to $S$ uses one row. The full scan when $S$ fills all leaves occurs at most once. There are $O(q)$ extensions and $O(q)$ constraints apiece. Lemma~\ref{int:book} gives the claimed cost.
\end{proof}


\Needspace{5\baselineskip}
\subsection{Testing and moving representatives}\label{int:branches}

Let a partition as in Lemma~\ref{int:star} have prime quotient $J$, and let $R$ be its representatives, with at least one mark. We give a procedure which uses only a bounded number of tests on such prime restrictions. In the structural argument on a zero table all tests automatically pass.

\paragraph{Exchanges at active vertices.}
Use normalized entries. First test $R$ itself, by Proposition~\ref{int:prime} or Proposition~\ref{int:orders} if there is a universal vertex. Primeness ensures irreducibility. Whenever such a test fails, obtain the nonzero point and stop. With each vertex $i$ associate matrices and a column and row
\[
 A_i=\begin{pmatrix}1&c_i\\0&\lambda_i\end{pmatrix},\qquad
 B_i=\begin{pmatrix}\lambda_i&c'_i\\0&1\end{pmatrix},\qquad
 t_i\in\K^{2\times1},\quad s_i\in\K^{1\times2}
\]
with the two identities and two zeros for a representative. For vertices $i,j$ of different branches with respective representatives $y,z$, consider the test
\begin{equation}\label{int:cross}
 W_{ij}=A_i W_{yz} B_j+t_i e_2\T+e_1 s_j .
\end{equation}
Determine the coefficients for each $i$ using the two equations with one fixed representative $x$ adjacent to $y$ outside its branch. The equations have a unique solution. In $W_{ix}$ the first column gives $c_i,\lambda_i$ since $H_{yx}\ne0$, and the second gives $t_i$. In $W_{xi}$ the lower row gives $c'_i$ and the same $\lambda_i$ by alternation, and the upper row gives $s_i$. In particular $\lambda_i\ne0$ exactly at the active vertices.

For active $i$ check also $c_i=-c'_i$ and $t_i=(-(s_i)_2,(s_i)_1)\T$. These are necessary by Lemma~\ref{int:replace} if $R$ and the representatives with $y$ replaced by $i$ both give zero transfer. Now check \eqref{int:cross} on all active pairs in different branches. For a failure test at most four restrictions, choosing independently $y$ or $i$, $z$ or $j$. They cannot all be zero. Indeed if they are, the replacement formulas hold in each single exchange, with the same coefficients even when the other replacement has been made. The degree of each vertex of $J$ is at least two, so a common adjacent representative stays in place and uniquely determines the coefficients. Composing the two formulas, using $A_i e_1=e_1$ and $e_2\T B_j=e_2\T$, gives exactly \eqref{int:cross}. If all comparisons pass, every active choice satisfies
\begin{equation}\label{int:scale}
 H_{ij}=\lambda_i\lambda_j H_{yz},\qquad
 d_i(j)=\lambda_i d_y(z)\quad(ij\notin E).
\end{equation}
The first formula applies to all pairs across branches. The second, for nonedges, follows by taking the lower right and reverse upper left entries in \eqref{int:cross}. Hence the type is independent of the choices. The scans take quadratic time and a failure stops the process after a bounded number of prime tests.

\paragraph{A first error at inactive vertices.}
Suppose now that some branch has at least two vertices. Continue testing \eqref{int:cross} on pairs with inactive vertices, for which $\lambda_i=0$ at each inactive end. Do not impose any further coefficient conditions there. If all equations hold, then for an entire branch $T$ with representative $z$ one has
\begin{equation}\label{int:colfit}
 W_{it}=W_{iz} B_t+e_1s_t,\qquad
 W_{ti}=A_t W_{zi}+t_t e_2\T\qquad(i\notin T,\ t\in T).
\end{equation}
Thus the two bordered ranks are three, impossible by irreducibility for a nonsingleton branch. In fact, with pivot $xz$ for the representative $x$ used to determine the coefficients of $t$, the two errors in \eqref{int:error} are exactly the two residuals in \eqref{int:colfit}, since the formulas already hold at $i=x$ and on the terminal. Whenever the comparisons with $z$ have passed at $i$, these residuals also measure \eqref{int:cross}.

Give each vertex its distance to the active set in its branch. Search first among pairs with exactly one inactive end, minimizing the distance of that end. If all such tests pass, search among pairs with two inactive ends minimizing the sum of distances. Name the inactive end in $T$ as $t$, and the other end $u$. Either orientation of a failure suffices. The pairs of $u$ with $z$ have passed, so $u\to t$ with pivot $xz$. Let $l$ be the next vertex on a shortest path from $t$ to the active set.
\begin{itemize}
\item In the first search the active vertices outside $T$ induce a connected graph, since $J$ minus one vertex is connected and has no isolated vertex. Choose the failing $u$ for this $t$ closest to $x$ in that graph and take the next vertex $k$ towards $x$. Then $k\to t$ is absent, and $u\to l,k\to l$ are absent by the minimal distance of $t$.
\item In the second search take $k$ one step nearer the active set in the branch of $u$. The absence of all three arcs follows from the two search priorities.
\end{itemize}
The searches require just quadratic scans and graph searches, taking the final shortest path to $x$ for a single fixed $t$. We have $H_{ku}H_{tl}\ne0$ and $H_{tk}=0$. Test the restriction on $x,z,u,t,k,l$ and stop if nonzero. Otherwise apply Lemma~\ref{int:reveal} with $r=z$. After independent shifts at $l,k$ the matrix $H'$ has
\begin{equation}\label{int:exposed}
 H'_{ut}H'_{xz}-H'_{uz}H'_{xt}\ne0 .
\end{equation}

\begin{corollary}\label{int:reject}
A marked, connected, irreducible table on at least five vertices whose graph has a nontrivial split and no universal vertex has nonzero transfer.
\end{corollary}
\begin{proof}
Suppose the transfer is zero. Pass to a generic point. All original edges and the mark remain, and the table stays irreducible. Its graph cannot be a star since it contains the original connected graph on the same vertices and the latter has no universal vertex. Lemma~\ref{int:star} therefore gives a marked prime quotient. Any nonsingleton branch would give \eqref{int:exposed}, impossible since both $ut,xt$ are absent and stable at a generic point. The generic graph itself is prime. Undo the formal shifts one at a time by Lemma~\ref{int:primekeep}. Each intermediate graph contains the original connected graph and thus cannot be a star. The original graph was prime as well, a contradiction.
\end{proof}

\Needspace{5\baselineskip}
\subsection{A numerical witness from two formal shifts}\label{int:twomoves}

For numerical construction we must turn the contradiction just used at a generic point into an actual nonzero value. We show that \eqref{int:exposed} is incompatible with vanishing of a bounded number of additional prime restrictions. First we explain how to test them.

\begin{lemma}\label{int:sample}
After at most two single-coordinate shifts by independent indeterminates, a prime restriction of the resulting table with zero accumulated scalar and all local tests passed can be tested for zero transfer in $\Op(q^{5/2})$ operations over the working field. In case of failure a regular nonzero point of the table before the shifts is obtained within the same bound.
\end{lemma}
\begin{proof}
Each shifted entry, including normalization, is a rational function of bounded degree in the two shift parameters. Only a matrix of order at most four is inverted for the actual move. Thus forming entries, testing individual identities and finding the graph take $O(q^2)$ operations. If the prime restriction has nonzero transfer over the rational function field, this is witnessed by a bounded number of nonvanishings of bounded degree, assuming its graph is retained. Indeed, without a universal vertex use Proposition~\ref{int:prime} to obtain existence of a nonzero coefficient in a numerator on at most five vertices. With a universal vertex use the failed pair test or the record $F$ in the proof of Proposition~\ref{int:orders}. That record guarantees rejection by inequalities on a bounded number of normalized leaf blocks, even though the actual nonzero transfer found by that procedure can involve many more leaves. Here we use only the failure of the initial decision on the at most seven leaves of $F$. Any table satisfying the third case of Proposition~\ref{int:orders} would pass the tests for every choice of the two representative pairs. The extra $O(q)$ inequalities used to grow trees are unnecessary for this implication, since keeping the prime graph already guarantees irreducibility. We need only the existence of the bounded record, so we need not know its vertices.

Let $D$ bound the individual degrees after clearing each condition separately, including all entry denominators and graph tests. Use a sufficiently large absolute constant. Substituting the two parameters by $\theta,\theta^{D+1}$ preserves each such nonzero polynomial, since the monomials get distinct degrees, all at most $D(D+2)$. Thus over $\Q$ even the second parameter has height at most $(D+1)(c_0+1)$ at a grid value of height $c_0$. Require regularity, valid bases, all denominators and all graph edges to persist, at most $O(q^2)$ conditions in $\theta$. By Lemma~\ref{lem:poly} take a constant number of distinct good grid values, more than the sum of the degrees in any one bounded record after substitution. For distinctness, after choosing $\theta_0$ include $\theta-\theta_0\ne0$ in the next avoidance problem. A sufficiently large grid of order $(1+q)^2$ suffices, since the sum of the degrees of the required conditions is $O(q^2)$. The cost is $\Op(q^2)$. Identities persist wherever their denominators are nonzero. If there is a record it survives at some such value by the univariate root bound. At each chosen value perform the numerical prime test with witness construction. A nonzero point is pulled back through normalization, restriction by zero extension, and addition of the specialized shifts, by the rules in Section~\ref{int:norm}.
\end{proof}

Carry out the shifts in \eqref{int:exposed} formally, first at $l$ and then at $k$, in the table used to derive the minor. Keep the actual shifted entries between moves. At each stage test the accumulated scalar and all singleton and pair restrictions, over the rational function field. Failure gives a nonzero original restriction on at most four vertices by composition and hence a point by constant-size interpolation. We can therefore use a normal form at any stage for comparisons.

\paragraph{Preserving the original representatives.}
Before the two moves, choose representatives anew so that any active vertices among $k,l$ are chosen, calling the resulting set $R$ again. The two vertices are in different branches. We need not retain $x,z$ as representatives, and \eqref{int:exposed} continues to refer to its original four vertices. The new choice has the same graph and type by \eqref{int:scale}. Test its transfer before either shift and after each, stopping at any failure by Lemma~\ref{int:sample}. To see that these tests are legitimate we show that $R$ keeps the same prime graph, and upon success the same type. For a move at a representative this follows directly from Lemma~\ref{int:primekeep}.

For a move at an inactive vertex $v$ let $y$ be the representative of its branch and $R_0=R\setminus\{y\}$. We use
\begin{equation}\label{int:reserve}
 H_{vi}=0\quad(i\in R_0),\qquad
 D(\{y,v\},R_0)=D(R_0,\{y,v\})=1 .
\end{equation}
Initially these hold for either moving vertex that is inactive. Indeed its comparisons with all active vertices of other branches have passed by minimality in the first search or success of that search. The ranks follow from \eqref{int:colfit}, using the original representative first and then restricting to $y,v$ with $y$ the new active choice. An edge from $y$ to $R_0$ remains.

Restore only the terminals. By \eqref{int:reserve}, solving on one edge out of $y$ gives \eqref{int:colfit} with multiplier zero for $v$, for the current blocks $C$ even with upper triangular diagonal blocks. Thus, writing $P,R$ for their diagonal entries as before, $P_{iv}=p$ and $R_{vi}=c$ are independent of $i\in R_0$. Also $P_{vi}=P_{yi}$ if $H_{yi}=0$. Write $\tau,\sigma$ for the diagonal entries of the upper triangular matrix $T=w(I-w C_{vv})^{-1}$. After the move by $w$ at $v$ the terminals at $i\in R_0$ become
\[
 b'_i=(1+\tau p)e_1,\qquad a'_i=(1+\sigma c)e_2\T .
\]
The correction $C_{iv} T C_{vj}$ within $R_0$ is upper triangular. Hence $H$ there changes by a common unit factor. Restoring these terminals by a common diagonal matrix leaves both diagonal entries unchanged. The additions to $R_{ij}$ and $R_{ii}$ agree, both $\sigma R_{iv}c$, as do those to $P_{ji}$ and $P_{ii}$, both $\tau pP_{vi}$. Thus \eqref{int:correct} is unchanged. If $H_{yi}=0$, then $C'_{yi}e_1=P_{yi}b'_y$, giving $H'_{yi}=0$ by the singleton test. Old edges persist, so the graph on $R$ is unchanged. Its type on success is determined by $R_0$ as in Lemma~\ref{int:replace}.

It remains to justify \eqref{int:reserve} immediately before moving an inactive $k$. Initially it holds with $v=k$ even on adjoining $l$ to $R_0$, since $k,l$ passed the comparison in both directions and both passed with all exterior active vertices. The bordered ranks are unchanged by moving $l$, by \eqref{int:border}, and remain three on removing the extra vertex because of an old crossing edge. For $i\in R_0\cup\{l\}$ we had $a_k C_{ki}=c a_i$ with a common $c$. Thus $a'_k$ is a unit multiple of $a_k$ and $a_k C'_{ki}=c a'_i$ by the shift formula. The singleton test gives $H'_{ki}=0$. This proves the needed conditions.

\paragraph{Specializing a new partition.}
Let $G'$ be the graph after both formal shifts. All old edges persist, and $G'[R]=J$. Apply the first case of Lemma~\ref{int:bag} to obtain a new prime quotient $J'$ with representatives $R'\supseteq R$. In each new branch choose a representative incident with an \emph{old} edge to another new branch. This is possible by connectivity of the old graph $G$, and vertices of $R$ already have this property. Apply the active comparisons in Section~\ref{int:branches} to $R'$ and $J'$, using Lemma~\ref{int:sample}. If there has been no failure, $R'$ gives a zero table, and across any two different new branches we have
\begin{equation}\label{int:new}
 H'_{ij}=\lambda_i\lambda_j H'_{yz}
\end{equation}
for their respective representatives $y,z$. Here the multipliers are for the new partition, and are extended by zero to its inactive vertices.

All entries $H',d'$ are regular when the two shifts specialize to zero. Call a function a unit if it is regular there with nonzero value. Every $\lambda_i$ is regular as well. Indeed, if $yt$ is the chosen old exterior edge, $\lambda_i=H'_{it}/H'_{yt}$ by \eqref{int:new}, with denominator a unit. Thus for any old edge crossing new branches the representative entry $H'_{yz}$ is a unit. Contracting the new branches in $G$ gives a connected graph, so $G[R']$ is connected.

In fact every edge of $J'$ has a unit entry. The type agrees with that on $R$ since the latter contains the marked nonedge, and in the bipartite case contains at least three vertices of each part distinguishing the two types. In the full case use \eqref{int:xi} on $R'$. There is an edge in $J$ both of whose ends have nonneighbors in $J$, since at most one vertex is universal and removing it leaves a connected graph. The two corresponding $\xi$'s are units by the old marks. Their edge entry is a unit as well, so $\kappa$ is a unit. Propagating the squared edge equation along $G[R']$ gives units at all vertices, proving the claim. In the one-sided case Section~\ref{int:half} gives $(H'_{ij})^2=r_i^2 r_j^2$ on edges and $d'_i(j)^2=r_i^2$ on marked nonedges from $i\in A$. An old mark supplies the initial unit, and the same propagation works.

It follows that $G[R']=J'$ already. Thus $R'=R$, since an additional vertex would lie with its old representative in an old branch, giving a nontrivial split of $G[R']$ by restriction. Hence $J'=J$. Match old and new branches by their representatives. Each old active vertex $i$ has at least two old neighbors among representatives outside its old branch, by minimum degree. At least one such edge crosses new branches, so $i$ remains active with a unit multiplier. If it changed branches, its adjacency in $G$ to the representatives outside both branches would agree with the old representative and, by specializing \eqref{int:new}, with the new one. This would make those two representatives twins. Conversely any new active vertex with a unit multiplier has at least two old neighbors in $R$ and so was active. Both ends of any old edge crossing new branches must be of this kind. Follow an old path inside a branch from an old inactive vertex up to its first old active vertex. None of those edges can cross new branches. Thus each old branch coincides with the corresponding new one.

Now \eqref{int:new} makes $H'$ have rank one across the old branch $T$ and its complement, contradicting \eqref{int:exposed}. Consequently at least one of the prescribed tests must have produced a witness. Only two active comparison scans, a bounded number of prime tests, and $\Op(q^2)$ further operations were used.

\begin{proof}[Proof of Theorem~\ref{thm:internal}]
Compute the prediction, run the local tests and use Lemma~\ref{int:parts}. For each irreducible restriction deal first with bounded sizes and the unmarked case by direct evaluation and Lemma~\ref{int:balanced}. Test for a universal vertex and primeness by quadratic scans and the procedure following Lemma~\ref{int:parts}. Use Proposition~\ref{int:orders} with a universal vertex, Proposition~\ref{int:prime} in the remaining prime case, and Corollary~\ref{int:reject} otherwise. If the sizes are $q_i$, the total decision cost is
\[
 \Op\bigl(q^2+\textstyle\sum_i q_i^{9/4}\bigr)=\Op(q^{9/4})
 \qquad\bigl(\textstyle\sum_i q_i\le 3q\bigr).
\]

For a nonzero transfer construct a point on one failing restriction. In the case of Corollary~\ref{int:reject} use Lemma~\ref{int:star}. Any shift in it that has zero accumulated scalar preserves nonvanishing of the transfer since translation is invertible. A resulting star is handled by Proposition~\ref{int:orders}. For a prime quotient use the representative procedure of Sections~\ref{int:branches} and \ref{int:twomoves}. If all branches are singletons the first prime test already finds the point. All other cases have already provided constructions. Extend a point by zero and undo the changes in Section~\ref{int:norm}. Finally Lemma~\ref{int:convert} applied to the full input gives the prediction failure and the claimed coordinate bound. Total construction cost is $\Op(q^{5/2})$.

For rational input, restrictions just copy entries. The initial tree products use $O(q)$ factors, and each fixed-size normalization, shift test or formal coefficient comparison uses bounded-degree formulas. During the longer shift sequences each coordinate is a sum of $O(q)$ grid choices or is set directly, and Lemma~\ref{int:book} bounds all actual table heights. There is no chain of nested changes along the cut decomposition, since the children copy the original blocks. A path to a witness can use the two tree phases of Lemma~\ref{int:star} once, the two formal shifts of \eqref{int:exposed} once, and the two color trees of Proposition~\ref{int:orders} in the successful witness call. Other prime tests read separate restrictions of the same table. In particular the constant number of samples in Lemma~\ref{int:sample} use the same unshifted data. The comparison tables in Sections~\ref{int:full} and \ref{int:half} enter the proof only. Thus only a bounded number of sequences and inverse changes using Lemma~\ref{lem:merge} are composed before the final conversion in Lemma~\ref{int:convert}. The height estimates for the matrix products and polynomial operations in Lemmas~\ref{lem:mm} and \ref{lem:poly} are given in Section~\ref{sec:heights}. Thus all intermediate heights are polynomial as stated.
\end{proof}

\Needspace{8\baselineskip}
\section{A forest search at fixed rank}\label{fo:sec}

We now use the scalar algorithm on many disjoint trees. The trees serve two purposes. First, a row annihilating the transfer must follow the predicted row of each tree, up to a scalar. We will count how many such directions we have yet to certify. Second, at a fixed rank we can shift the center so that a failed test either joins trees, rules out a direction, or brings more blocks into the forest. We will bound the amount of data to be changed explicitly by the progress of the round. The main cost issue is how to find this data.

\begin{theorem}[Forest search]\label{thm:forest}
Let $M=1+m$. In the compressed problem with $n,p\le4M$, suppose a point is given and a grid of $cM^2$ distinct elements of $\K$ is available, with $c$ sufficiently large. The following deterministic searches return a point of strictly larger rank or a point of the same rank with gap $\Delta<a$. Their costs, including the initialization at the given point, are
\[
\begin{array}{ll}
 a=1 & \Op(M^{5/2}),\\[2pt]
 \lceil M^{49/100}\rceil\le a\le \lceil M^{18/25}\rceil
 & \Op(M^{599/200}/a).
\end{array}
\]
Here $a$ is an integer. In particular, from a known upper bound $O(M^{18/25})$ on the initial gap we can reach gap zero in $\Op(M^{599/200})$. The same assertions hold with prescribed variables kept at zero. Each coordinate returned can be kept at its initial value or taken from the grid.
\end{theorem}

The proof will also give a version for repeated calls with no left terminal, stated as Theorem~\ref{thm:warm} below. We include the case $m=0$ by taking the forest empty, with no work beyond initialization. For prescribed zeros we zero both corresponding factor blocks in the input and leave those coordinates unchanged. Throughout, fix orders for indices and grid elements, and use the first available choice for all ties.

\paragraph{How a round works.}
The main choice is how many inconclusive tests to tolerate. Once a first check has ruled out an immediate gain, each unresolved tree contributes at most one to a bound on the gap, and each unresolved inactive block contributes at most two (Section~\ref{fo:bound}). If few remain, we stop. Otherwise, we turn the failures into requests for a change of center and impose them together (Section~\ref{fo:request}). If even that change gives no gain, the forest makes measurable progress (Lemma~\ref{fo:drop}).

One could implement this rule by reading three tables after every change. For the exact search, however, even $M$ quadratic scans would exceed the budget. Sections~\ref{fo:budgets}--\ref{fo:sum} prove that we can locate failures by keeping a few columns current and preserving selected failures from earlier rounds. The central point is that the number of columns to replace depends on the progress just made.

\Needspace{5\baselineskip}
\subsection{Certificates carried by the trees}\label{fo:stamps}

By Lemma~\ref{lem:shift} we can work with the three tables $L,C,R$ at the current center. For any regular shift $Z$ put $S=T_C(Z)$. A nonzero $LSR$ gives a rank gain. Otherwise we can keep the pivot positions and apply \eqref{eq:shift}. In constructing proposals we will use the right sides of \eqref{eq:shift} even before testing $LSR$, just as algebraic expressions in the current tables. They compose under regular shifts. In particular, all shifts at one rank are relative to a common initial pivot.

For a block set $B$ write $E_B$ for its diagonal mask on scalar coordinates. We freely identify a row or column restricted to $B$ with its zero extension when multiplying by the full tables. We call a column $R[:,c]$ of $R$ an actual column and a linear combination $b=Rv$ a probe. At a round boundary take
\begin{equation}\label{fo:active}
 D=\{i:R_i\ne 0\},\qquad b_i\ne0\quad(i\in D),\qquad
 u_i=(-b_{i,2},b_{i,1}),\qquad h_{ij}=u_i C_{ij} b_j .
\end{equation}
The active blocks $D$ are partitioned into rooted trees. Every tree, including an excluded one, is safe in the sense of \eqref{int:safe}, so $h_{ij}h_{ji}\ne0$ on each edge. The predicted row $a_B$ of a tree $B$ is defined by \eqref{int:tree} with root multiplier $1$. Root and parent choices will stay fixed until a merger.

For a row $z$ we test $zT_C(X)R$ on sets of one or two active blocks by setting all other variables to zero. A test for a specified column checks all coefficients with individual degrees at most $2$ in the expansion at zero. These suffice by the bordered determinant bound from Section~\ref{int:sec}. Indeed the denominator has constant term $1$, so vanishing in this box of degrees is equivalent to vanishing of the numerator. Each coefficient is a bounded-size polynomial in the indicated blocks of $C,z$ and the input column, by the expansion $X+XCX+XCXCX+\cdots$. In particular we can name a failure by a set of at most two blocks, a column and a monomial. We allow a specified linear combination of the actual columns in such a test.

Suppose all these tests pass for $z$ and every actual column. For the probe the linear and mixed quadratic coefficients give
\begin{equation}\label{fo:propagate}
 z_i=\alpha_i u_i,\qquad \alpha_i h_{ij}+\alpha_j h_{ji}=0 .
\end{equation}
Thus on each tree $z_B$ is either zero or a nonzero multiple of $a_B$. In the second case each actual column on $B$ has blocks $\mu_i b_i$ by the linear test, and the mixed test gives $\alpha_i h_{ij}(\mu_j-\mu_i)=0$ on each edge. The quadratic coefficient at $i$ for the probe gives $u_i C_{ii} b_i=0$. Hence necessary conditions in the second case are
\begin{equation}\label{fo:rankone}
 (\exists r_B)\ R_B=b_B r_B,\qquad C_{ii}b_i\in\Span(b_i)
 \quad(i\in B).
\end{equation}

Each tree has one of the following three records.
\begin{enumerate}
\item A \emph{candidate} satisfies \eqref{fo:rankone}.
\item An \emph{internally excluded tree} has one of the following witnesses. It may have a nonzero two-row, two-column minor of $R_B$, or a nonzero $\det[d_i,C_{ii}d_i]$ for one actual column $d$ and $i\in B$. The third possibility specifies a nonempty subset $A\subseteq B$, its own safe tree for an actual column $d$, and a failed local test within $A$ for that tree's predicted row with input $d_A$. This tree need not use the current root or parent map of $B$. All three witnesses force $z_B=0$. For the third, if $z_B\ne0$, then $z$ is nonzero on every block of $A$. Propagating \eqref{fo:propagate} on the recorded tree with $d$ in place of $b$ contradicts the failure.
\item An \emph{externally excluded tree} has $i\in B$, $j\in D\setminus B$, actual column indices $c,d$ and $\nu\in\{0,1\}$ with
\begin{equation}\label{fo:exterior}
 \det[R_i[:,c],C_{ij} C_{jj}^{\nu}R_j[:,d]]\ne0,\qquad h_{ij}h_{ji}=0 .
\end{equation}
This too forces $z_B=0$. Suppose $z_i\ne0$. If $z_j=0$, the coefficients of $x_i x_j$ and $x_i x_j^2$ give $z_i C_{ij}C_{jj}^{\nu}R_j[:,d]=0$ for both values of $\nu$, whereas $z_i R_i[:,c]=0$. If $z_j\ne0$, the single-block tests at both ends put the respective inputs on their probe lines and $C_{jj}$ preserves the line at $j$. The determinant gives $h_{ij}\ne0$ and \eqref{fo:propagate} gives $h_{ji}\ne0$. Both cases contradict \eqref{fo:exterior}.
\end{enumerate}

Internal witnesses use actual columns so that their nonvanishing can be protected independently of subsequent changes to the probe. The determinant in \eqref{fo:exterior} is protected in the same way. The zero condition there is retested after a shift. If both directions become nonzero, we can instead join the two trees by a safe edge.

\Needspace{5\baselineskip}
\subsection{Bounding the gap by unfinished tests}\label{fo:bound}

For a candidate $B$ take $\ell$ to be the first nonzero coordinate of $b$ in the root block and $j$ the other coordinate there. Thus $(a_B)_j\ne0$. Form the projections
\[
 A_B=\frac{e_j a_B}{(a_B)_j},\qquad
 U_B=\frac{b_B e_\ell\T}{(b_B)_\ell}.
\]
Let $Q$ be block diagonal on the forest, equal to $E_B-A_B$ on a candidate, $E_B$ on an excluded tree, and zero off $D$. The preceding argument gives $zQ=0$ whenever $z$ passes all local tests. Consider the three types of tables
\begin{equation}\label{fo:tables}
 LQ,\qquad E_{D^c} C Q,\qquad
 (E_B-U_B)C Q(I-E_B)\quad(B\in\mathcal C).
\end{equation}
Here $\mathcal C$ is the family of candidates. The last table tests the response from outside $B$ modulo its input line. The internal test of $B$ is the identity
\begin{equation}\label{fo:inner}
 a_B T_{C_{BB}}(X_B)b_B=0 .
\end{equation}

\begin{lemma}[A factorization]\label{fo:factor}
Suppose $LQ=0$. Let $J_1\subseteq D^c$ contain all inactive blocks having a nonzero row in the second table. Call any candidates certified to have zero third table and to satisfy \eqref{fo:inner} good, and put all other candidates, including unexamined ones, in $\mathcal B$. Then
\begin{equation}\label{fo:gap}
 \rk_{\K(x)} L T_C(X)R\ \le\ 2|J_1|+|\mathcal B|.
\end{equation}
\end{lemma}
\begin{proof}
Index the good trees and the single set $J_0=D^c\setminus J_1$ by $i$. Use $A_i=E_i$, $U_i=0$ for $J_0$. Put
\[
 A=\sum_i A_i,\qquad F=E_{J_1}+\sum_{B\in\mathcal B} A_B,\qquad
 C_*=\sum_i E_i C E_i,\qquad G=C-C_* .
\]
Then $A+F+Q=I$. For each $i$,
\[
 E_i R=U_i R,\qquad E_i GQ=U_i GQ .
\]
The first equality is \eqref{fo:rankone} or inactivity. For the second, $Q$ commutes with each $E_i$, and removing $E_i C E_i$ on these rows has the effect of masking the columns of $i$ in $CQ$. Now set
\[
 S=T_C(X),\qquad Z=T_{C_*}(X),\qquad W=T_{C_*+GA}(X).
\]
All are defined over the function field since the denominators have constant term $1$. The response $Z$ is block diagonal for these sets and their complement. By \eqref{fo:inner}, $A_i Z U_i=0$ for every $i$, so $AZR=AZGQ=0$. The resolvent identities
\[
 W=Z+WGAZ,\qquad S=W+WG(F+Q)S
\]
give first $AWR=AWGQ=0$ and then $ASR=AWGFSR$. Since $LQ=0$ this yields
\[
 \boxed{\,LSR=(L+LAWG)FSR\,}.
\]
Taking ranks proves the assertion. None of these symbolic products is formed by the algorithm.
\end{proof}

For the exact search $a=1$ with $L$ empty we will insist on $J_1=\mathcal B=\varnothing$ at termination. Then for \emph{every} left terminal $A'$,
\begin{equation}\label{fo:stationary}
 A'Q=0\quad\Longleftrightarrow\quad A'T_C(X)R=0 .
\end{equation}
The forward implication uses Lemma~\ref{fo:factor} with $A'$ as the left terminal. The reverse follows by restriction to the local tests. In this section all identities in indeterminates are identities of rational functions.

\Needspace{5\baselineskip}
\subsection{Finding a local failure}\label{fo:locate}

A nonzero entry in \eqref{fo:tables} is an entry of $zQ$ for a row $z$ of $L$, a row of $C$, or a row of the form
\begin{equation}\label{fo:outrow}
 z=\pi C(I-E_B),\qquad
 \supp\pi\subseteq B,\quad \pi b_B=0 .
\end{equation}
For the last type we use rows $\pi$ supported on at most two scalar coordinates, using $E_B Q=QE_B$. In an implementation some tests will use additional rows of the same type. The next lemma gives a stronger output than just a failure for $z$.

\begin{lemma}\label{fo:route}
Given a nonzero entry of $zQ$ with column in a tree $T$, one can find at most two active blocks, at least one in $T$, on which both $z$ and $zE_T$ fail a local test. The failing columns and coefficients can differ. After $O(M\log(2M))$ table accesses and operations of common preparation, this needs $O(\log^2(2M))$ accesses and operations per entry. A probe value or a scalar of the specified $z$ counts here as one access.
\end{lemma}
\begin{proof}
Compute all predicted rows by traversal, and store the $2^j$-th ancestors up to the height of each tree by repeated doubling. On an internally excluded tree prepare one failed test for the current predicted row on at most two blocks of the tree. For a recorded minor, scan the vertices and edges using its two columns. If they passed, the argument giving \eqref{fo:rankone} would make both columns proportional to the same $b_T$. For a diagonal witness use just that block and column. For a saved tree on $A$ use the saved column, scanning vertices and edges and then the saved failure. Success on the vertices and edges would identify the current row on $A$ with a nonzero multiple of that tree's prediction. Thus this last check must then fail. These scans have total length $O(M)$.

At query time compare $z$ with the prediction at the root. If they are not proportional, the linear test there fails for $b$. Otherwise fix the multiplier, possibly zero. Compare at the given entry's block and, for an internal exclusion, at the prepared test blocks, or for an external exclusion, at $i$ in \eqref{fo:exterior}. If all agree, a candidate would give zero in the specified entry since its normalizing coordinate is at the root. For an exclusion the multiplier must be nonzero. The prepared test applies in the internal case. In the external case use the two blocks $i,j$. The exclusion argument for \eqref{fo:exterior} only uses $b$ and the two recorded columns, and works for both choices of the value at $j$, namely $z_j$ and zero.

If there is a mismatch, bisect the path to the root, keeping an agreeing endpoint and a disagreeing endpoint. The precomputed jumps give any vertex at a specified distance upward in $O(\log(2M))$ operations. No monotonicity is needed. At adjacent endpoints the linear and mixed tests for $b$ cannot all hold by \eqref{fo:propagate}. Here both blocks are in $T$. In all cases a bounded list of local coefficients yields the desired failures.
\end{proof}

In the first table a local failure gives a regular rank gain supported on these blocks. For the second table, let $i$ be the inactive block whose row is used. Then $R'_i=C_{i,:}T_C(Z)R$ by \eqref{eq:shift}, so we obtain a regular shift activating $i$. In each case we may preserve a single nonzero scalar for the indicated column, possibly a probe, at the proposed point. A constant product grid of \emph{absolute} coordinate values suffices. Indeed translation does not change the degree bound, and we avoid zeros of the nonzero numerator times the determinant. The third table requires a different conversion.

\Needspace{5\baselineskip}
\subsection{Changes caused by one outside block}\label{fo:gate}

We first work with a safe tree $B$ for a single column $b$ and an outside block $j$ with $b_j\ne0$. Here we require neither \eqref{fo:rankone} nor any exclusion data. For each ordered pair $(r,s)$ in $B$ with $r=s$ or $rs$ a tree edge, inspect
\begin{equation}\label{fo:gate-test}
 u_r C_{rj}b_j,\qquad u_r C_{rj} C_{jj} b_j
\end{equation}
both now and after a symbolic shift on $s$, with all factors recomputed by \eqref{eq:shift}.

\begin{lemma}\label{fo:gate-lemma}
If all expressions inspected are identically zero, then
\begin{equation}\label{fo:colline}
 C_{B,j}b_j,\ C_{B,j}C_{jj}b_j\ \in\ \Span(b_B).
\end{equation}
Moreover, under any regular shift on $j$ alone there is a scalar $\lambda$ such that $b'_B=\lambda b_B$ and $h'_{rs}=\lambda^2 h_{rs}$ in both directions on all tree edges.
\end{lemma}
\begin{proof}
At the present center write $C_{rj}b_j=c_r b_r$ and $u_r C_{rj}=d_r u_j$. For a shift by $x$ on $s$ the first-order terms are
\[
 b'_r=b_r+x C_{rs}b_s+O(x^2),\qquad
 C'_{rj}=C_{rj}+x C_{rs} C_{sj}+O(x^2).
\]
These are power series at zero in arbitrary characteristic. In the first expression of \eqref{fo:gate-test} the variation of the first determinant column contributes $-c_r h_{rs}$, that of $C_{rj}$ contributes $c_s h_{rs}$, and that of $b_j$ contributes $d_r h_{js}$. Thus
\begin{equation}\label{fo:first}
 (c_s-c_r)h_{rs}+d_r h_{js}=0 .
\end{equation}
If $c_s\ne c_r$ on an edge, both $d_r h_{js}$ and $d_s h_{jr}$ are nonzero, contradicting $d_r h_{jr}=0$ from the pair $(r,r)$. Thus $c_r$ is constant. If $C_{jj}b_j$ is proportional to $b_j$, this already proves \eqref{fo:colline}. Otherwise $u_r C_{rj}$ vanishes on two independent inputs and hence is zero. Writing $C_{rj} C_{jj} b_j=c'_r b_r$, the analogous first-order equation for the second expression has no term from the variation of $C_{jj} b_j$, leaving $(c'_s-c'_r)h_{rs}=0$. This proves \eqref{fo:colline} also in this case.

For a regular shift on $j$ the response block $S_{jj}$ is a linear combination of $I_2,C_{jj}$, by the $2\times2$ inverse formula. Hence $b'_B=\lambda b_B$. The possible change in an edge determinant apart from the factor $\lambda^2$ comes from
\[
 u_r C_{rj} S_{jj} C_{js} b_s .
\]
If $u_r C_{rj}\ne0$, then $C_{jj}$ preserves $\Span(b_j)$ and $d_r\ne0$. Equation~\eqref{fo:first} gives $h_{js}=0$, so $C_{js}b_s$ and $S_{jj}C_{js}b_s$ lie on this line. Thus the displayed scalar is always zero.
\end{proof}

\begin{lemma}[Obtaining an outside witness]\label{fo:trigger}
Suppose $B$ is a candidate and a row \eqref{fo:outrow} fails a local test with column $Rw$ on one or two active blocks. There is a regular shift on at most two active blocks giving a nonzero determinant as in \eqref{fo:exterior}, without the condition on $h_{ij}h_{ji}$. The first possible shift block is one of the test blocks, the second is in $B$. Given access to entries of $Rv$ and $Rw$, before conversion to actual columns we can use $v$ or $w$ on each side and find the witness in $O(|B|)$ scalar accesses and operations.
\end{lemma}
\begin{proof}
Replace $b$ temporarily by $R(v+yw)$. Choose $y$ so this column is nonzero at the root and test blocks and the coefficient that failed on $Rw$ is nonzero on the replacement column. Each demand rules out at most one scalar, so five choices suffice. On $B$ the new column is a common nonzero multiple of the old one by \eqref{fo:rankone}. It still satisfies $\pi b_B=0$ and the tree is safe. The test cannot be supported entirely inside $B$.

First suppose all test blocks are outside $B$. Shift them symbolically one at a time. At each step apply Lemma~\ref{fo:gate-lemma} at the center just before the step, with $j$ the next block. Safety and nonzero input blocks persist symbolically by their constant terms. If the inspected expressions all vanished, $b_B$ would remain on its initial line through both steps. Since the shifts are outside $B$, their combined response $S$ would satisfy $zSb=\pi(b'_B-b_B)=0$, a contradiction.

It remains to consider a pair $s\in B$, $j\notin B$. Apply Lemma~\ref{fo:gate-lemma} for $j$ at \emph{two} centers, the current one and the one after a symbolic shift $x$ on $s$. At each center the hypothesis includes all its inspections after a \emph{further} shift on $t\in B$, at $r=t$ and at the neighbors $r$ of $t$ in the tree. The second application is over $\K(x)$, where safety and the nonzero inputs persist by specialization at $x=0$. If no failure occurs, \eqref{fo:colline} gives both $C_{B,j}b_j=c b_B$ and $C'_{B,j}b'_j\in\Span(b'_B)$. Now
\[
 C'_{B,j} b'_j-c b'_B=x C_{B,j} C_{js}b_s+O(x^2).
\]
The left side has zero constant term and is proportional to $b'_B$. Taking first-order coefficients of all its two-row minors with $b'_B$ puts $C_{B,j}C_{js}b_s$ on the initial line. Applying $\pi$ to these relations and \eqref{fo:colline} shows that $z_j$ annihilates $b_j,C_{jj}b_j,C_{js}b_s$. If $z_j=0$ the restricted row vanishes. Otherwise these three columns lie on the same line. Also $C_{sj}b_j$ lies on $\Span(b_s)$ and $C_{ss}$ preserves this line. The two-block matrix therefore preserves $\Span(b_s)\oplus\Span(b_j)$, as does $X$. The whole restricted response to the input is killed, contradicting the failing coefficient.

Consequently some expression in \eqref{fo:gate-test} is nonzero, possibly after shifting one test block and then one block of $B$. Compose the shifts. If the two coordinates coincide, a nonzero rational function of their sum still witnesses a nonzero one-coordinate expression. For each of $O(|B|)$ choices of a pair and a bounded number of other indices, enumeration on a constant product grid of absolute values finds any such witness. Indeed write $D=\det(I-CZ)$ on the at most two moved blocks. Each shifted entry has denominator $D$ and a bordered-determinant numerator of individual degree at most two by \eqref{eq:border}. Each summand in~\eqref{fo:gate-test} contains at most four such factors. Clearing by $D^4$ and multiplying by $D$ to ensure regularity gives individual degree at most ten. Thus eleven values per coordinate suffice. One can split a nonzero determinant for mixed columns into a nonzero term using $Rv$ or $Rw$ on each side by bilinearity. Only these two columns need be read, with all indices in the pair and the test blocks.
\end{proof}

\Needspace{5\baselineskip}
\subsection{Choosing the requests of a round}\label{fo:request}

Start a fresh search with a common probe nonzero on every active block, supplied by Lemma~\ref{lem:poly}. Take singleton trees, with a candidate where \eqref{fo:rankone} holds and an internal exclusion elsewhere. A round consists of collecting requests, moving to a common point for them, and either reporting a gain or updating the forest before repeating. An insufficient number of requests gives a stopping certificate before any move. Set $k=\lfloor8m/a\rfloor+1$. The following is the order of the tests. A saved failure from an earlier center can replace a new one if it is certified at the present center. Section~\ref{fo:archive} describes exactly what is saved.
\begin{enumerate}
\item If $LQ\ne0$, take the regular gain furnished by Lemma~\ref{fo:route} and finish.
\item For each inactive block get one activation request from the second table, or certify that its two rows vanish. For each candidate of size at most $k$ get an outside request from the third table by Lemma~\ref{fo:trigger}, or certify the table zero. An outside request means a nonzero determinant, with the zero condition in \eqref{fo:exterior} still to be tested. A saved failure may give a request directly.
\item In the intermediate ranges test \eqref{fo:inner} on all candidates of size at most $k$ without a request. For $a=1$ only do so if no request has yet been made, proceeding in nondecreasing order of size and stopping at the first failure. Use the decision algorithm of Theorem~\ref{thm:internal}. Each failure gives one internal request.
\end{enumerate}

Let $t$ count all requests. If $8t<a$, stop. Indeed, in this case no required scan was interrupted, and at most $a/8$ candidates are larger than $k$ by disjointness. Thus \eqref{fo:gap} gives $\Delta\le 2t+a/8<a$. This uses no prior estimate on $\Delta$. For $a=1$ it implies \eqref{fo:stationary}. Otherwise we process all requests simultaneously.

For an internal request on $B$, choose an actual column nonzero at the root. We keep one such column index for every active block. By \eqref{fo:rankone} the chosen column $d=R_{:,j}$ satisfies $d_B=\mu b_B$ with $\mu\ne0$. The safety determinants on the tree scale by $\mu^2$ in both directions, so the rooted multipliers do not change. The predicted row scales by $\mu$ and the scalar transfer by $\mu^2$. Apply the construction of Theorem~\ref{thm:internal} to this column on $B$. For its shift $Z_B$, extended by zero, block triangularity gives
\[
 \begin{aligned}
   \det(I-CZ)&=\det(I-C_{BB}Z_B),\\
   (C^Z)_{BB}&=(C_{BB})^{Z_B},\qquad
   (R^Z)_{B,j}=(I-C_{BB}Z_B)^{-1}d_B .
 \end{aligned}
\]
After merging we use the prediction recomputed for this column and its recorded tree. No proportionality to a later probe is required. The new safe tree, the specified actual column and the failed local coefficient for the recomputed prediction give an internal witness. If the construction only reports existence of the local failure, scanning all pairs in $O(|B|^2)$ finds one.

\paragraph{Nonzero conditions at the old center.}
We protect one nonzero component of $b_i$ and one of a designated actual column at each old active block, both directions on all old tree edges for $b$, and the nonzero parts of all exclusion records. We also protect the saved failures of Section~\ref{fo:archive}. For internal witnesses, use nonzero components and both edge directions for the recorded column and protect the failed coefficient. The latter uses at most two predicted blocks. Each multiplier is a product of signed ratios along a path from the recorded root. Clear the two denominators, protecting them separately. Since the failed coefficient is linear in the predicted row, the result is a sum of at most two products of bounded-size expressions along these paths. Only one such pair of paths is used per recorded tree. Thus all old conditions have total length $O(M)$. No zero equality needs protection.

\paragraph{Putting the requests at one point.}
Let $v_*$ be the sum of the sizes of the trees with internal requests. New requests have total support and condition length $O(t+v_*)$, with every moved block in $D$. The activation and outside proposals only use test blocks from $D$ and vertices of the candidate being processed. Internal proposals use their own trees. Use Lemma~\ref{lem:merge} first in a balanced tree for the new proposals and then once with the old center. At the first stage each subproblem can restrict to the union of its shift blocks and all blocks and input columns named by its conditions, including any specified probe treated as a column. Its two endpoint tables are obtained by shifting the common source on this restriction. At the second stage align only coordinates in the union of the supports. The center thus found is a regular proposal satisfying all old and new nonzero conditions. We always align with absolute grid values, including the coordinates of any internal proposal. One may include zero changes in the listed supports.

\Needspace{5\baselineskip}
\subsection{Localizing changes on remote trees}\label{fo:remote}

A trial supported on a few blocks can still change the projections of many disjoint candidates. We next ensure that the number requiring attention is controlled by actual progress, even if the trial does not raise rank. Throughout this procedure the probe combination $v$ is fixed.

Let $W\subseteq D$ be the current list of possible changes. For every old candidate $B$ disjoint from $W$ take the pairs consisting of a vertex and its parent, using the root itself as its parent. At two regular endpoints safe on these pairs, say that a pair agrees if its concatenated input columns differ by a common nonzero factor and, for an edge, the ratio $h_{ij}/h_{ji}$ is unchanged. This is an equivalence relation. It is checked by a bounded number of scalar equalities per pair. Agreement on all pairs of $B$ gives a common factor on $B$ because consecutive pairs overlap at a nonzero block. The prediction changes by that same factor. This comparison needs no assumption on the rank of the whole new $R_B$.

Start with an integer $s=s_0=C_0(t+v_*)$ for a sufficiently large absolute constant $C_0$, so $|W|\le s$. Compare the old and trial points. Count the disagreeing candidates disjoint from $W$. If there are fewer than $s$, accept the trial. Mark all the disagreeing candidates and all old candidates meeting $W$, at most $2s$ altogether. Otherwise select $s$ distinct disagreeing candidates and one disagreeing pair in each. We show how to add an outside request for every selected candidate, at a cost local to $W$ and the selected pairs.

\begin{lemma}[Simultaneous bisection]\label{fo:bisect}
For two such endpoints differing only on $W$, one can find a single regular point witnessing nonzero outside determinants for the selected candidates, using the fixed probe. Outside $W$ only vertices in the selected pairs need move. Given the corresponding restricted tables, the cost is $\Op(s^{9/4})$.
\end{lemma}
\begin{proof}
At a node write $x,y$ for the endpoints, $W'$ for the still differing list, and $\mathcal P$ for the assigned pairs. The pairs disagree, are safe at both ends, and all $b_j$ for $j\in W'$ are nonzero at both ends. These assertions hold initially by the conditions protected at the old point. We keep both endpoints equal outside $W'$. The result at a node will differ from $x$ only on $W'$ and the assigned vertices.

For $|W'|\ge2$, split $W'$ into nearly equal halves $W_0,W_1$. By Lemma~\ref{lem:merge} align $W_0$ at $x,y$ to get $u,y'$ respectively. Protect safety and the nonzero inputs at both new endpoints. On the $y$ side also protect, for every pair, one nonzero minor or cross-multiplied difference witnessing disagreement with the \emph{fixed} $x$. Assign the pair to $(x,u)$ if these disagree and to $(u,y')$ otherwise. The latter then disagree by transitivity. The child lists are $W_0,W_1$, respectively. Omit empty assignments. At a leaf $W'=\{j\}$, each pair itself is a safe tree of size one or two outside $j$. The contrapositive of Lemma~\ref{fo:gate-lemma} gives a nonzero expression \eqref{fo:gate-test} before or after moving one vertex of the pair starting from $x$. Here the hypothesis $b_j\ne0$ is exactly why we protected the inputs on $W'$. A constant grid gives a regular witness as before. The block $j$ is outside each corresponding old candidate.

At a leaf combine its witnesses by balanced merging, using only $j$ and the vertices named in each subproblem. On returning up the tree merge the child answers, using only the parent's list and assigned vertices. Indeed, the right child's base $u$ differs from $x$ only on $W_0$. Thus the two answers agree off this permitted union, even if the left child was omitted. If $r=|W'|+2|\mathcal P|$, the node needs just the restricted $C$ and $b$ on these $O(r)$ blocks at its base, together with the changed coordinates. All needed endpoint and child tables are formed by \eqref{eq:shift} within this restriction, in $\Op(r^{9/4})$ including merging. At leaves the balanced merges obey the same bound by summing sizes at each depth. The sum of $r$ over a depth is $O(s)$ since every pair goes to one child. The depth is $O(\log(2s))$. This proves the cost and the locality assertion.
\end{proof}

Merge this result with the current trial, protecting \emph{all} previous conditions at that trial. Enlarge $W$ by the assigned vertices and replace $s$ by $4s$. We still have $W\subseteq D$ and $|W|\le s$. Test again against the original center. There are $O(\log(2M))$ trials, since $s>m$ forces acceptance. If $v_{\rm req}$ counts distinct old candidates receiving at least one request, and $t_{\rm act}$ is the number of activation requests, the last scale satisfies
\begin{equation}\label{fo:scale}
 s=O(t_{\rm act}+v_{\rm req}+v_*)=O(M).
\end{equation}
Indeed the initial scale satisfies the bound, and after any retry there are at least $s/4$ distinct requested trees from the preceding comparison. Geometric summation bounds the total length of additional conditions by $O(s)$. We test the rank gain at the accepted point. Discarded proposals did not have to preserve rank.

\Needspace{5\baselineskip}
\subsection{Updating the forest and measuring progress}\label{fo:progress}

If there was no gain, use the shifted tables. All old active blocks remain active, and every activation request is realized. Find all newly active blocks and a nonzero actual column at each. Before changing $v$, convert any new outside determinant involving combinations to actual columns by two scans. Holding the second input fixed, some actual column on the first side must work by linearity. With that choice fixed scan the second side. A scan uses $O(1+p)$ operations given the two block rows, and those rows can be requested together for all determinants.

When some blocks become active choose a vector $w$ supported on columns detecting them, so one designated row at every such block is nonzero on $w$. Use the nonzero probe construction of Lemma~\ref{lem:poly}. Replace $v$ by $v+\lambda w$. For every old block protect a nonzero component for the old combination and for every new block use a component nonzero on $w$. Protect both $h$'s on old edges. The resulting polynomials in $\lambda$ have degrees at most two and are nonzero by their constant or linear terms. Avoid their roots together. Without new activations keep $v$. We give the cost of finding the detecting columns below.

Regard the old trees and the new singletons as children. For every nonzero outside determinant, old or new, inspect the two directions between its endpoints with the new probe. Whenever both directed $h$'s are nonzero, add that edge if it joins different components. This produces a forest of safe trees by taking a spanning forest of the resulting graph of children. Keep the old roots on unchanged trees. A tree inheriting an internal witness, including one just constructed, keeps such a witness and stays internally excluded. A surviving outside determinant pointing to a different tree has at least one vanishing $h$, so it can exclude its source tree. Remaining trees are checked for \eqref{fo:rankone}. If the rank condition fails, record a nonzero minor. If only the diagonal condition fails, any actual column nonzero at the offending block gives a witness. The others become candidates. It is also permissible to check \eqref{fo:rankone} on externally excluded trees and make a failure internal. We specify when to do this in Section~\ref{fo:right}.

A candidate receiving a request cannot survive as a candidate on its own. Nor can a previously excluded child become a candidate on its own. A surviving unmarked candidate which is the only child of its tree has the same $A_B,U_B$ as before. Indeed, the remote comparison used the old combination and proved proportionality of the shifted probe and the old probe on $B$, with fixed edge ratios. The shifted $R_B$ now has rank one, so reselecting the probe preserves proportionality and the ratios. In particular the first nonzero root coordinate stays the same.

The persistent combinatorial record $Y$ contains the active set, the rooted trees and their records, and a set of permanently marked vertices. This last set, distinct from the temporary marks of the remote comparison, gains all vertices of each internal request. It is contained in internally excluded trees thereafter. Let $d_0,t_0,c_0,f_0$ count active blocks, trees, candidates and permanently marked vertices. Let $\ell_i=\lfloor\log_2|B|\rfloor$ for $i\in B$ and $\ell_i=0$ off $D$. Define
\begin{equation}\label{fo:potential}
 \Phi(Y)=4(m-d_0)+2t_0+c_0+(m-f_0)
       +\sum_{i=1}^m\bigl(\lfloor\log_2 m\rfloor-\ell_i\bigr).
\end{equation}
The empty sum is zero for $m=0$. Since $c_0\le t_0\le d_0$,
\[
 0\le\Phi(Y)\le 5m+m\lfloor\log_2 \max(1,m)\rfloor .
\]

\begin{lemma}\label{fo:drop}
For a continuing round let $u$ count new active blocks, $p_0$ the number of edges added between children, $v_0$ the old candidates that do not survive as single-child candidates, and $h_*$ the blocks whose level $\ell_i$ increases. Then
\begin{equation}\label{fo:drop-eq}
 \delta=\Phi(Y)-\Phi(Y')\ \ge\ u+p_0+v_0+v_*+h_* .
\end{equation}
In particular $\delta\ge t\ge a/8$ and the final scale \eqref{fo:scale} is $O(\delta)$.
\end{lemma}
\begin{proof}
Every child contributes one unit. A surviving single-child candidate and every new singleton contribute one additional unit each. A parent with at least two children has enough units even if it is a candidate. A parent with only one child that is a candidate has the extra unit by the update rule. Thus
\[
 t'_0+c'_0+v_0\le t_0+c_0+2u,\qquad t'_0+p_0=t_0+u .
\]
Use $d'_0=d_0+u$, $f'_0=f_0+v_*$ and monotonicity of levels. Finally $u\ge t_{\rm act}$ and $v_0\ge v_{\rm req}$.
\end{proof}

\Needspace{5\baselineskip}
\subsection{Budgets for rectangular products}\label{fo:budgets}

It remains to implement a round without forming all three tables \eqref{fo:tables}. We give the numerical bounds first to make precise which operations can be repeated. Use the following parameters. In a row of the table, $\lceil M^\alpha\rceil\le a\le\lceil M^\gamma\rceil$.
\[
\begin{array}{c|cccc}
 &\alpha&\beta&\gamma&e\\ \hline
 1&0&1/2&0&5/2\\
 2&49/100&41/50&17/25&599/200\\
 3&17/25&91/100&18/25&599/200
\end{array}
\qquad
\begin{aligned}
 b_0&=\lceil M^\beta\rceil,\\
 d&=\lceil M^\gamma\rceil,\\
 \rho&=M^{e-1}/a .
\end{aligned}
\]
Here $b_0$ bounds the number of deferred updates up to constant factors and $d$ is the width used to divide products. We use $\lesssim$ for an inequality up to an absolute factor. By Lemma~\ref{lem:mm}, products with axes bounded by constant multiples of $(M,b_0,d)$ in any order cost $\Op(a\rho)$ and those of shape $(M,M,b_0)$ cost $\Op(b_0\rho)$. Indeed
\[
 U(1,\beta,\gamma)\le e-1,\qquad
 U(1,1,\beta)\le e-1-\gamma+\beta .
\]
The pairs of left sides, in the order of the table, are
\[
 \left(\frac{3}{2},2\right),\qquad
 \left(\frac{826898}{435625},\frac{2178}{1025}\right),\qquad
 \left(\frac{32638369}{16380000},\frac{19881}{9100}\right).
\]
In the last row the second upper bound is $437/200$. These calculations use the rectangular bound at the displayed fixed exponents only.

We will repeatedly use
\begin{equation}\label{fo:tariff}
\begin{gathered}
 a\le d\le b_0\le M,\qquad M^2\lesssim b_0\rho,\qquad M b_0\lesssim a\rho,\\
 M^{5/4}\lesssim\rho,\qquad
 (1+k)^{3/2}\lesssim\rho,\qquad b_0(1+k)\lesssim\rho .
\end{gathered}
\end{equation}
For the last line use $a(1+k)\le10M$, $5/4+\gamma\le e-1$, $3/2\le e-1$ and $1+\beta\le e-1$. In rows 2 and 3 we additionally have
\begin{equation}\label{fo:mid-tariff}
 M b_0(1+k)^{1/4}\lesssim a\rho,\qquad M(1+k)^{3/2}\lesssim a\rho .
\end{equation}
These follow from $1+\beta+(1-\alpha)/4\le e-1$ and $1+3(1-\alpha)/2\le e-1$. In row 1 we have $M b_0\lesssim\rho$.

For $j=O(M)$, a product with axes $(M,b_0,j)$ can be divided along $j$ into at most $1+\lfloor j/d\rfloor$ parts. Its cost is $\Op((a+j)\rho)$. A product with axes $(M,M,b_0+j)$ can be split at width $b_0$ for $\Op((b_0+j)\rho)$. Products and elimination with one long axis $O(M)$ and the other dimensions $O(1+j)$ take $\Op(M(1+j)^{5/4})=\Op((1+j)\rho)$ by square blocking and Lemma~\ref{lem:elim}. These bounds include arranging submatrices, summing partial products and writing outputs. They apply also to smaller rectangles. In the rest of the section a factor polylogarithmic in $2M$ in the number of calls of these routines is absorbed into $\Op$.

\Needspace{5\baselineskip}
\subsection{Deferred updates and normalized row bases}\label{fo:defer}

Divide the search into intervals, starting each with materialized tables $L^0,C^0,R^0$ and the current forest. Accumulate the drops \eqref{fo:drop-eq}. End the interval immediately after the first continuing round for which the accumulated drop reaches $b_0$, or at termination. During an interval keep the corrections as concatenated factors
\begin{equation}\label{fo:delay}
 L=L^0+P_L V_C,\qquad C=C^0+P_C V_C,\qquad R=R^0+P_C V_R .
\end{equation}
An accepted shift on $s$ listed blocks has scalar coordinates $I$ of cardinality at most $2s$. Write
\[
 T=Z_{II}(I_{|I|}-C_{II}Z_{II})^{-1},\quad
 A=L_{:,I},\quad E=C_{:,I},\quad U=C_{I,:},\quad V=R_{I,:}.
\]
By \eqref{eq:shift} the new factors appended on the left are $AT,ET$, and those on the right are $U,V$. The residual is $ATV$. If $P$ is a selected inverse of $V$, then
\[
 ATV\ne0\quad\Longleftrightarrow\quad (AT)(VP)\ne0
\]
by $VPV=V$. Thus only a table of width $O(s)$ is scanned for the gain test. Given the four strips $A,E,U,V$, forming the factors and doing the test cost $\Op((1+s)\rho)$. At round boundaries inside the interval the accumulated inner dimension in \eqref{fo:delay} is $O(b_0)$ by Lemma~\ref{fo:drop}. In particular we can do the following.
\begin{itemize}
\item Read any scalar in $O(b_0)$ operations by a dot product. Fetch $j$ full rows or columns at once for $\Op((a+j)\rho)$ using the first rectangular bound of Section~\ref{fo:budgets}. A subtable with both dimensions $O(q)$, $q\ge1$, costs $\Op((b_0+q)q^{5/4})$ by splitting the inner dimension into pieces of width $q$.
\item Maintain a set of $O(b_0)$ full columns through a shift by adding the new left factor times the restriction of the new right factor. Even if $j$ columns are newly needed, the cost is $\Op((a+s+j)\rho)$ when $s=O(b_0)$, by fetching the new ones separately. The probe for a fixed combination obeys $b'=b+ET b_I$ and takes $O(M(1+s))$. We maintain the current probe and also the probe for the combination at interval start.
\item Materialize everything after an additional shift of width $s$ in $\Op((b_0+s)\rho)$ by the second rectangular bound. If $s\ge b_0$ on a continuing round, this materialization and a full $O(M^2)$ scan can always be charged to $\Op(\delta\rho)$. We therefore also end an interval when $s\ge b_0$, since then $\delta$ is at least a constant times $b_0$.
\end{itemize}

\paragraph{Appending to a row space.}
We use two growing row spaces, of ambient dimension $O(M)$ and dimension $O(b_0)$ within an open interval. Represent such a space by a row basis $\Xi$ with $\Xi_{:,J}=I$ on an ordered list of pivot columns $J$. A row in the space is zero exactly when its entries on $J$ vanish. For $j$ new rows in a matrix $D_1$, reduce them to $D_1-(D_1)_{:,J}\Xi$. Eliminate these residuals by Lemma~\ref{lem:elim}, obtaining a normalized basis $Z_1$ with new pivots $J_1$ disjoint from $J$. Replace the old rows and append the new ones by
\begin{equation}\label{fo:insert}
 \Xi'=\begin{pmatrix}\Xi-\Xi_{:,J_1}Z_1\\ Z_1\end{pmatrix},\qquad J'=J\mathbin{\|}J_1.
\end{equation}
Since the residuals are zero on the old pivots, $\Xi'_{:,J'}=I$. The cost is $\Op((a+j)\rho)$ by the above products and elimination. At the same cost, given $j$ test rows $D_2$, we can decide membership row by row by comparing $D_2$ with $(D_2)_{:,J}\Xi$. In particular, all the membership queries of one stage will be processed together.

\Needspace{5\baselineskip}
\subsection{The right terminal}\label{fo:right}

The first space $W_R$ is the row space of $V_R$ in \eqref{fo:delay}. Write $J_R$ for its pivots. Keep the actual columns $R[:,J_R]$ available as above. Upon the shift we append $V$ to the space and refresh these columns. The increase in their number is at most $2s$. A row that was zero before the shift is now in $W_R$. Thus the newly active blocks and a detecting actual column for each can be found by scanning this panel. The probe construction of Section~\ref{fo:progress} uses only this panel for $w$ and costs $\Op(M b_0)$, including evaluation of $Rw$, forming all edge polynomials using $O(M)$ scalar accesses to $C$, and avoiding their roots. These steps cost $\Op((a+s)\rho)$ altogether when $s<b_0$. For $s\ge b_0$ use the full tables as just described.

For trees without an internal exclusion, store the input direction at the last time the rank-one condition of \eqref{fo:rankone} was checked in this interval. Perform this check even for externally excluded trees at interval start and when a merger creates a new tree. Any failure is recorded as internal. For an externally excluded tree remaining alone we can defer the next check until merger or restart. For a candidate remaining alone without a request we check at every step. A tree newly excluded by an outside request without a merger may keep its previous verified direction for this purpose. Every continuing rank-one test thus starts with a decomposition into old children $A$ with
\begin{equation}\label{fo:oldline}
 R_A^{\rm old}=f r,\qquad
 \row(R_A-R_A^{\rm old})\subseteq W_R ,
\end{equation}
and possibly new singletons, whose two rows can be fetched directly. In \eqref{fo:oldline} the row $r$ need not be stored. The second inclusion holds even across multiple shifts since $W_R$ contains every intervening right factor.

Here is the detailed test for an old child $A$. Let $g$ be a nonzero restriction of a current probe to $A$. On an unmerged candidate first use the \emph{old} combination at the new center, still nonzero at every block by protection. In a merger one can use the new probe. Test proportionality to $g$ of each column in $J_R$ on $A$. If this fails there are two scalar rows $i,j$ for which
\begin{equation}\label{fo:minor-fail}
 g_j R_{i,:}-g_i R_{j,:}\ne0 .
\end{equation}
If this passes and $f,g$ are proportional, all these differences belong to $W_R$ by \eqref{fo:oldline}, hence vanish. If it passes and $f,g$ are independent, choose indices with $g_j f_i-g_i f_j\ne0$. Modulo $W_R$, the difference in \eqref{fo:minor-fail} equals $(g_j f_i-g_i f_j)r$. Consequently all the required differences vanish if and only if $r\in W_R$. This is decided by membership of one current row with $f$-coordinate nonzero. A failed membership test gives \eqref{fo:minor-fail} for the two chosen indices. Since $g$ is a combination of the actual columns, such a pair of rows has rank two. From their full entries, select a nonzero column of the two-row matrix and then one independent of it by two scans.

For a merged tree whose children all pass, compare one representative row per child divided by the corresponding nonzero $g$-coordinate, using the common new probe. Equality of these rows is exactly the remaining rank-one condition. If two differ, they give \eqref{fo:minor-fail} across children. Finally inspect the diagonal condition at each required block. A successful check allows us to store the current probe direction for future use, since a rank-one input has just one nonzero column direction.

The pivot comparisons and the scans within $f,g$ cost $O(M b_0)$ in total. Full rows are required for at most $2p_0$ children in mergers, $u$ new vertices, and $O(s+v_0)$ other trees. Indeed the remote comparison makes $f,g$ proportional on an unmarked surviving candidate, using the fixed combination before reselection, and any failure costs us a candidate. We fetch the full rows in batches, one for representatives and membership and one for failed comparisons, with a bounded number of rows per affected child. Membership is batched as in \eqref{fo:insert}. Full row scans and comparisons then cost $O(M(1+p_0+u+s+v_0))$. Thus the entire right-terminal update costs $\Op(\delta\rho)$ by Lemma~\ref{fo:drop}, including the two-row scans for the $O(s)$ new outside determinants. The counts used in this bound need not be known to the algorithm before the scans.

\Needspace{5\baselineskip}
\subsection{Saving failures and detecting new ones}\label{fo:archive}

At interval start, check \eqref{fo:rankone} where required, making any failed check an internal exclusion. Use a superscript $0$ for the resulting data. Form $L^0 Q^0$ and $C^0 Q^0$ explicitly in $O(M^2)$ operations, since each column of $Q^0$ has at most two nonzero entries. If the first product is nonzero, finish by Lemma~\ref{fo:route}. For every inactive block failing the second table save a failed local coefficient by that lemma. Preserve its nonvanishing while the interval lasts, using the specified row of the current $C$ and the specified actual column or the fixed interval combination $v^0$ applied to the current $R$. As long as the block is still inactive, this gives an activation request.

For each initial tree $A$ that is not internally excluded, including externally excluded trees, form its projection $U_A^0$ onto the input line. This is possible by the rank-one check. Call another initial tree $T$ a partner if
\begin{equation}\label{fo:partner}
 (E_A-U_A^0)C^0 Q^0 E_T\ne0
\end{equation}
and save distinct partners up to a cap of $|A|$, saving them all if fewer. Scanning these tables takes $O(M^2)$ operations since the left factor uses at most two entries in each row. A bit array indexed by initial trees suffices to detect distinct partners, even if reset once per $A$. For a nonzero position in \eqref{fo:partner}, let $i$ be its row and $\ell$ the input pivot of $A$. Define, at any center in the interval,
\begin{equation}\label{fo:archive-row}
 f=Rv^0,\qquad \pi=f_\ell e_i\T-f_i e_\ell\T,\qquad
 z=\pi C(I-E_A).
\end{equation}
At the initial center the indicated entry of $zQ^0$ is nonzero. Apply Lemma~\ref{fo:route} and save the two failures for $z$ and $zE_T$ on the same set of at most two initial active blocks. Protect the two nonzero coefficients as functions of the current tables in \eqref{fo:archive-row}, keeping the sets $A,T$, the input column choices and monomials fixed. These are bounded-length conditions. In total there are $O(M)$ saved records. The common preparation of Lemma~\ref{fo:route} and all its calls fit in $\Op(M^2)$.

Let $B$ be a current candidate containing $A$ but not a saved partner $T$. The old tree $T$ is disjoint from $B$, since trees are only merged. By rank one, $f_B$ is proportional to $b_B$, so $\pi b_B=0$ follows directly from the two-coordinate formula. At least one test block lies in $T$. If any test block outside $T$ is now in $B$, use the failure of $zE_T$. Otherwise use that of $z$. In either case the chosen row on the test blocks is precisely the restriction of $\pi C(I-E_B)$. The input blocks used by the saved tests are still active. We can therefore apply Lemma~\ref{fo:trigger} to issue one outside request for $B$. This argument explains the need for both saved failures. The choice of at most one usable record for every $B$ takes a scan of the record lists with a table of current owners.

\paragraph{The second row space.}
Start a space $W_C$ at zero at interval start and append the following rows. We list the rows to make explicit which initial information has to be retrieved later.
\begin{enumerate}
\item Append the rows of $UQ^0$ from each accepted correction of \eqref{fo:delay}, and generators of the row space of each successive difference of projections. Indeed
\[
 Q=E_D-\sum_{B\in\mathcal C} A_B .
\]
Use two unit rows per newly active block, and the single nonzero row of each disappearing, appearing or changed rank-one term, using both old and new rows for a change. Only $O(\delta)$ such rows are needed per continuing round. Unmarked surviving candidates have the identical term, and new trees with at least two children number at most $p_0$.
\item For a newly active block append both corresponding rows of $C^0Q^0$.
\item For every initial $A$ reaching its cap of saved partners, append all its rows of $C^0Q^0$ when its vertices first rise above their initial level. The number of such rows in a round is at most $2h_*$. This early insertion ensures that we pay at the level increase, even if some partners are absorbed only later.
\item For an initial $A$ below its cap put $p_A=(C^0Q^0)_{\ell,:}/b^0_\ell$, using its initial pivot. Append this row at its first merger or at the first marked comparison of $A$ as a candidate, whichever is earlier. Here marked includes a tree meeting the support. The number per round is $O(p_0+s)$ since a merger involves at most $2p_0$ children in all. If $A$ is externally excluded throughout its unmerged life, only a merger could make this row necessary.
\end{enumerate}

The total number appended in a continuing round is $O(\delta)$, with $O(M)$ entries per row, each obtainable in constant time from the fetched factors and the initial data or the predicted rows. Thus in an open interval their cumulative number is $O(b_0)$, and the update by \eqref{fo:insert} costs $\Op(\delta\rho)$. If the interval ends on that round we simply discard the space.

\begin{lemma}\label{fo:detect}
Every row of the first table, and of the second table at an inactive block without a saved failure, belongs to $W_C$. For a current candidate $B$ without a usable saved outside failure, each row of its third table agrees outside $B$ with some row of $W_C$.
\end{lemma}
\begin{proof}
For $H=C,L$ the rows of
\[
 HQ-H^0 Q^0=(H-H^0)Q^0+H(Q-Q^0)
\]
belong to $W_C$ by the first group of additions. The first two assertions follow from the initial tests and monotonicity of activity. Consider the initial term $C^0Q^0$ on the rows in $B$. All those belonging to a newly active block have been added. Every initial tree $A\subseteq B$ was free of internal exclusions and all its saved partners lie in $B$. If the cap was reached, these partners are disjoint nonempty trees, so $|B|\ge2|A|$. The level has risen and all rows for $A$ have been added. Otherwise we saved every partner. Hence on columns outside $B$,
\[
 (C^0Q^0)_{A,:}= b_A^0 p_A .
\]
This uses \eqref{fo:partner} on other initial trees and $Q^0=0$ on initially inactive columns. If $p_A$ has not been added, then $B=A$ is an unmerged candidate whose input line is unchanged since interval start. Indeed an excluded tree cannot return alone and any change of direction of a surviving candidate would have caused a mark. In that case $E_B-U_B$ kills this initial term outright. All other terms, including mixtures of rows from different children, agree outside $B$ with rows in $W_C$. This proves the claim.
\end{proof}

\Needspace{5\baselineskip}
\subsection{Which columns must be read}\label{fo:pivots}

Write $\Xi,J$ for the normalized basis and pivot list of $W_C$ in this subsection. By Lemma~\ref{fo:detect}, reading the first two tables on $J$ suffices when saved failures are used first. For $H=L,C$, a column $(HQ)_{:,i}$ requires at most the raw column $H_{:,i}$ and, if $i$ lies in a candidate, the raw column at the candidate's output pivot $j$. Call $j$ its representative. Maintain these raw columns for $J$. New pivots need at most two columns each. On old pivots a missing representative can arise only from a new or changed candidate, at most one per such tree. Thus only $O(\delta)$ new columns are fetched on a continuing round within an interval. Keeping their values current costs $\Op(\delta\rho)$ by Section~\ref{fo:defer}, and scanning the projected panels costs $O(M b_0)$ per round.

In the third table for $B$ we only know agreement \emph{outside} $B$. Let $I_B$ be the row indices of $\Xi$ whose pivot lies in $B$ and put
\begin{equation}\label{fo:aux}
 t_B=|I_B|,\qquad M_B=\Xi_{I_B,:}(I-E_B),\qquad
 \sum_B t_B\le |J|=O(b_0).
\end{equation}
Here and below all scalar coordinates of a tree are included when testing membership in the tree. If the row to be tested vanishes at the pivots outside $B$, the agreeing row in $W_C$ uses only the basis rows in $I_B$ because $\Xi_{:,J}=I$. Hence it suffices to test, additionally, a maximal independent set of columns of $M_B$. We call these supplementary columns. The third table on each such column needs just the rows of $C$ in $B$, at that column and possibly its representative. Rows of $E_B-U_B$ have at most two nonzeros.

\paragraph{Intermediate ranges.}
Here we recompute the supplementary columns by elimination for each tested tree with $t_B>0$. Since $t_B\le2|B|\le2k$, the cost is
\[
 \Op\left(M\sum_{B:t_B>0} t_B^{5/4}\right)
 \ =\ \Op\bigl(M b_0(1+k)^{1/4}\bigr)=\Op(a\rho),
\]
where the sum is over the tested trees. For $q=|B|$, the raw subtable and the internal subtable $C_{BB}$ each have both dimensions $O(q)$, hence cost $\Op((b_0+q)q^{5/4})$ to extract. The same bound includes scanning them and running the $\Op(q^{9/4})$ internal decision. Summing using $\sum q\le m$ and \eqref{fo:mid-tariff} gives $\Op(a\rho)$. Untested large trees still participate in $Q$, the archive and the update of the global pivots.

\paragraph{Exact search.}
For $a=1$ the trees can be large and repeated elimination of $M_B$ can be too expensive. We give the update routine in detail.

\begin{lemma}\label{fo:frame}
For a $t$ by $n'$ matrix $M'$ with $1\le t\le n'$, a maximal independent set of columns can be maintained under a rank-one change in $O(t n')$ operations with $O(1)$ changes to selected column labels. A row can be appended for the same bounds with $t$ the new height. The empty matrix starts with an empty selection.
\end{lemma}
\begin{proof}
Adjoin the unit columns of height $t$. Keep a basis $D_1$ of $t$ columns containing as many original columns as possible, its inverse and $D_1^{-1}M'$. Distinguish original columns from adjoined ones by labels. If $M'$ becomes $M'+wv$, the selected basis at the same labels becomes $D_1+w v_J$, where $v_J$ is zero at adjoined positions. For $\alpha=1+v_J D_1^{-1}w\ne0$ its inverse is
\[
 D_1^{-1}- (D_1^{-1}w)(v_J D_1^{-1})/\alpha .
\]
For $\alpha=0$, the right and left kernels are spanned respectively by $D_1^{-1}w$ and $v_J D_1^{-1}$, as follows by multiplying out and noting the rank loss is at most one. A nonzero component of the right kernel must occur at an original column since $v_J D_1^{-1}w=-1$. Delete that column. The remaining columns are independent, and adjoining the unit column at any nonzero component of the left kernel restores invertibility. This is a total change $D_1+UV$ of width two. Its inverse is
\[
 D_1^{-1}-D_1^{-1}U(I+V D_1^{-1}U)^{-1}V D_1^{-1}.
\]
The middle inverse exists by the determinant identity for a rectangular product. Both formulas follow by direct multiplication. To update the stored product start from $D_1^{-1}M'+(D_1^{-1}w)v$ and apply the corresponding correction on the left. Each change uses $O(t n')$ operations.

If a row in the stored product at an adjoined position is nonzero, exchange the adjoined column for an original column with nonzero coefficient in that row. This is an invertible rank-one basis change. If no such row exists, all original columns are spanned by the selected original columns. At most two exchanges suffice, since the rank can increase by at most one and we removed at most one original column. To append a row, first extend with a zero row and its new unit column, then write the new entries by a rank-one change. All scans, label lookups and product updates are within the claimed cost.
\end{proof}

Use Lemma~\ref{fo:frame} on \eqref{fo:aux} for all trees, including excluded trees. At the start of an interval every $t_B$ is zero. Consider a continuing round inside the interval, writing $B$ for a new tree, possibly unchanged. If an old tree $A\subseteq B$ has more than $|B|/2$ vertices, inherit its auxiliary matrix and its selected columns. Otherwise start from the empty matrix and put $A=\varnothing$. Define $d_B=|B\setminus A|$. An old vertex in $B\setminus A$ belonged to a tree of size at most $|B|/2$ and so its level has increased. Hence
\begin{equation}\label{fo:donor}
 \sum_B d_B\le u+h_*\le\delta .
\end{equation}

Skip the update when the new $t_B$ is zero. Otherwise first zero the newly masked scalar columns on the inherited rows, at most $2d_B$ rank-one changes. Let $j$ be the number of added pivots in \eqref{fo:insert}, so $j=O(\delta)$. The change to the old basis rows in that formula is a sum of $j$ outer products, which we restrict to the inherited rows and mask on $B$. Apply them one by one. Append the other rows of the new $M_B$ in their final form. There are at most $2d_B+j$ such rows, because old pivots in $A$ were inherited. Rows may keep their own order with labels referencing the global pivots. Thus, with $t_B$ now denoting the final height, the total arithmetic cost is
\[
 O\left(M\sum_B t_B(1+j+d_B)\right)=O(M b_0(1+\delta)).
\]
Relative to the inherited set there are $O(j+d_B)$ new selected original column labels for $B$. This conclusion also holds when nothing is inherited.

We detail the cost of the corresponding accesses to $C$. Keep for each $B$ its scalar rows on its supplementary columns together with their necessary representatives. The total number of stored cells is at most $4\sum_B |B|t_B=O(M b_0)$. For the inherited rows, relative to the old column list at most $O(j+d_B+\delta)$ raw columns are missing. Indeed a new selected label requires at most two, and among retained labels a new representative is needed at most once per new or changed candidate in the entire forest, for this $B$. For the other $2d_B$ rows count all $O(t_B)$ columns. The number of missing cells is therefore
\[
 O\left(\sum_B \bigl(|B|(j+d_B+\delta)+d_B t_B\bigr)\right)=O(M\delta),
\]
by \eqref{fo:donor}. Read missing cells from \eqref{fo:delay} in $O(b_0)$ each. Update the retained ones by the new correction in $O(1+s)$ each. This costs $O(Mb_0(1+\delta))=\Op(\delta\rho)$ in the exact search.

For clarity, these bounds include locating the cells. Construct owner and size arrays by traversal. Group the $O(b_0)$ pivots by their owners. Only $O(b_0)$ trees with $t_B>0$ can require a scan through all $2m$ column numbers to prepare flags for the supplementary labels and representatives. Empty lists need no such flags. The union of the labels is read in sorted order by scanning the flags. Store their positions in the same arrays for lookups, and generate the cells using just these lists for the owned rows. Old and new lists and their owner arrays suffice to test whether a requested cell is already stored. The setup takes $O(M b_0)$ operations. The other forest operations use adjacency lists and traversals for components and roots, with a scan of the old and new owner arrays for majority children, levels and counts. Sorting by size, removing duplicates or preparing ancestor tables costs at most $\Op(M)$ on $O(M)$ labels by comparison sorting or doubling. In particular no step of a narrow update initializes an array of order $M^2$.

\Needspace{5\baselineskip}
\subsection{Cost of a round and completion at small gaps}\label{fo:sum}

We give the remaining costs, separating the final round since it need not decrease the potential.

\paragraph{Internal tests and construction.}
For the exact search, if at least one internal test is made and a failure found, let $q_*$ be the first failing size. Write $\mathcal I$ for the trees tested in this round, all of size at most $q_*$. The cost of extraction and decision, by Section~\ref{fo:defer} and Theorem~\ref{thm:internal}, is at most
\[
 \Op\left(\sum_{B\in\mathcal I} (b_0+|B|)|B|^{5/4}\right)
 \ =\ \Op\bigl(M(b_0+q_*)q_*^{1/4}\bigr)
 \ =\ \Op\bigl((1+v_*)\rho\bigr).
\]
Indeed here $v_*=q_*$, $M b_0\lesssim\rho$ and $M q_*^{1/4}\lesssim\rho$. If all candidates pass, the same estimate with maximum size $m$ before the last inequality gives $\Op(M^{9/4})$. If the internal tests were skipped there is no cost. In the intermediate ranges the cost was already included in $\Op(a\rho)$.

For either search and an internal request of size $q$ one can afford to reread all $O(q^2)$ scalars individually and run the construction of Theorem~\ref{thm:internal}. Since $q\le k$ the cost is
\[
 \Op(b_0 q^2+q^{5/2})=\Op(q\rho)
\]
by \eqref{fo:tariff}. The sum is $\Op(v_*\rho)$.

\paragraph{Proposals and retries.}
Locating local failures for all requests needs $\Op(M)$ accesses by Lemma~\ref{fo:route}. The constant grids for activations and all scans of Lemma~\ref{fo:trigger} also use $O(M)$ accesses, since each candidate is scanned for at most one request before the retries. The row in \eqref{fo:outrow} uses two scalar rows, so a needed entry of $z$ uses a bounded number of table entries. Every test column $Rw$ used in Lemma~\ref{fo:trigger} is an actual column, the current probe, or the probe for $v^0$. We maintain both probes through the shifts. In particular these local tests do not require separate dense products by a new vector $w$ for each tree. The old and new lists of nonzero conditions require $O(M)$ entries. These accesses cost $\Op(M b_0)$ using the deferred tables.

At scale $s$ take the possible shift blocks together with the blocks named by the new requests. This list has length $O(s)$ by the request and retry counts. Fetch the corresponding full rows and columns of $C$, rows of $R$ and columns of $L$ together. Their cost is $\Op((a+s)\rho)$. They suffice to form both endpoint strips for a merge. In fact at any proposed shift supported on that list, the needed strips on the list are updated by products with two axes $O(s)$ and the third $O(M)$. Any $O(M)$ specified additional entries of the trial tables, such as those on old edges, can then be formed separately in $O(M(1+s))$ using the same correction. This avoids materializing an entire trial table. The balanced merge of new proposals takes $\Op(s^{9/4})$ on their combined restricted data, using the sum of sizes at each depth. Merging with the old conditions uses $\Op(M(1+s)^{5/4})$ by Lemma~\ref{lem:merge}.

When a comparison fails on many remote trees, select their pairs from these entries first. Only then fetch a second group for their vertices, still $O(s)$ blocks. The bisection and the merge with the preceding proposal use just these groups and the specified entries. Lemma~\ref{fo:bisect} and the preceding strip calculations give $\Op((a+s)\rho)$ at this scale, including global rereads of the bounded-length conditions and all pair comparisons. There is no adaptive sequence of full row fetches inside the bisection. The total over retries satisfies the same bound with the last scale. This also covers the rank test for the accepted shift by \eqref{fo:delay}.

\paragraph{Summation.}
Starting an interval from materialized tables, including making or completing the active set, forming a safe probe, directly checking the required trees and preparing the records and panels, costs $\Op(M^2)\subseteq\Op(b_0\rho)$. For a fresh search choose the initial probe by Lemma~\ref{lem:poly} and start with singleton trees. Direct rank-one checks use a nonzero pivot entry and compare rows against the pivot row, costing $O(M^2)$ in all, and any failure gives a minor. The two auxiliary row spaces $W_R,W_C$ are initially zero. A continuing round costs $\Op(\delta\rho)$ by the preceding estimates and Lemma~\ref{fo:drop}, apart from $\Op(b_0\rho)$ for possible materialization and restart. Such a restart follows accumulated drop $\Omega(b_0)$ since the previous start, so all these costs sum to $\Op(\rho\sum\delta)$. The last round, if it reports a gain, uses $\Op(M^{9/4}+M\rho)$ since $s,v_*=O(M)$. If it stops for lack of requests, it uses $\Op(M^{9/4}+b_0\rho)$ including materialization of final tables. The latter bound requires no last drop. These estimates use a fixed number of layers of $\Op$ bounds and sums over logarithmic depths. The arbitrarily small exponent losses can therefore be budgeted in advance.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:forest}]
The initial numerical elimination and the formation of the three tables take $\Op(M^{9/4})$. As long as the search continues the integer potential strictly decreases. Its initial value is $O(M\log(2M))$. By the summation above and $M^{9/4}\lesssim M\rho$, a search with one fixed numerical rank costs $\Op(M\rho)=\Op(M^e/a)$. The successful exit is correct by Lemma~\ref{lem:shift}, the other by \eqref{fo:gap}. All retained changes use absolute grid values on their listed coordinates. The case of fixed zeros follows also from the fact that a block with zero input factor stays outside the active set.

Apply the upper intermediate range first, then the lower one. In a range start at $a=\lceil M^\gamma\rceil$ and successively halve, rounding up and stopping at $\lceil M^\alpha\rceil$ without crossing it. Whenever the incoming gap has a known bound $Ca$, at most $\lceil Ca\rceil$ searches at this threshold suffice to leave gap at most $a$. Indeed every call either increases rank or proves gap less than $a$. Recompute the numerical pivot at each call. After the first threshold the preceding bound is at most twice the next threshold, and no actual gap need be known. There are $O(\log(2M))$ thresholds, each costing $\Op(M^{599/200})$ in total. Finally at most $\lceil M^{49/100}\rceil$ exact searches suffice, costing $\Op(M^{5/2+49/100})=\Op(M^{299/100})$.
\end{proof}

\Needspace{5\baselineskip}
\subsection{Restarting at a stationary point}\label{fo:warm}

We now take the left terminal empty, and use $q$ for the capacity in blocks. Denote the original central table and right terminal by $B,D$ here, with $p\le4(1+q)$ columns in $D$. At a regular point $x$ write
\[
 B_x=B+B T_B(X)B,\qquad D_x=D+B T_B(X)D,\qquad
 X=\diag_{i\in[q]}(x_i I_2).
\]
A compatible starting state consists of $x$, probe coefficients $v$, and a record $Y$ as in Section~\ref{fo:progress} with the following relaxed requirements. Its recorded active set can be any subset of the nonzero block rows of $D_x$. The probe is nonzero there and all recorded trees are safe for $B_x,D_x v$. The nonzero parts of the internal and external records are valid on these data. External records point to other recorded active trees. Permanently marked vertices lie in internally excluded trees. No rank-one or diagonal checks are needed in advance. The empty record is compatible at zero with $v=0$.

\begin{theorem}[Stationary search with reusable state]\label{thm:warm}
Given any compatible state and a grid of $c(1+q)^2$ distinct elements of $\K$ for sufficiently large $c$, the following output can be obtained deterministically. It comprises a regular point $y$, updated coefficients $v'$ and record $Y'$, tables $B_y,D_y$, and matrices $Q,H$ of order $2q$. The state is compatible again. Each $y_i$ is either $x_i$ or a grid value. The recorded active set can only grow and at exit contains all nonzero block rows of $D_y$. With $Y_d=\diag_i(y_i I_2)$ and fresh indeterminates $Z$, the matrices satisfy
\begin{equation}\label{fo:warm-eq}
 \begin{aligned}
 A Q=0&\ \Longleftrightarrow\ A T_{B_y}(Z)D_y=0
 \quad(\forall A),\\
 H&=(I+T_B(Y_d)B)Q,\\
 a H=0&\ \Longleftrightarrow\ a T_B(Z)D=0 .
 \end{aligned}
\end{equation}
We also get equations $a_i=0$ or $a_i=\lambda_i a_{j(i)}$ on scalar coordinates, one per coordinate, with exactly the same solution space as $aH=0$. Here all displayed $\lambda_i$ are nonzero. With $m=q$ in \eqref{fo:potential}, the total work is
\begin{equation}\label{fo:warm-cost}
 \Op\left((1+q)^{9/4}+(1+q)^{3/2}(\Phi(Y)-\Phi(Y'))\right),
 \qquad \Phi(Y')\le\Phi(Y).
\end{equation}
Only $x,v$ and the combinatorial data of $Y$ are needed to reuse a state with given tables. Replacing originally unused slots while keeping old active rows of $D_x$ and the principal subtable of $B_x$ on the recorded active set unchanged preserves compatibility, provided the new center is regular and $v$ is retained.
\end{theorem}

\begin{proof}
Materialize the shifted tables at $x$ if necessary, by Lemmas~\ref{lem:mm} and~\ref{lem:elim} in $\Op((1+q)^{9/4})$. Complete the forest by the update of Section~\ref{fo:progress} at zero shift and with no new requests. Add all missing active blocks, reselect the probe if needed, merge using the outside records, and check \eqref{fo:rankone} directly. The counting proof of Lemma~\ref{fo:drop} still applies. In particular the potential cannot increase in this completion. It takes $\Op((1+q)^2)$ on full tables. Run the exact search. With no left terminal there is no exit by a rank gain. By composition of shifts the returned point is regular in the original coordinates and the two returned tables are $B_y,D_y$. The sum of the subsequent drops is at most $\Phi(Y)-\Phi(Y')$. The first interval opening, the final round and all intervening rounds therefore fit in \eqref{fo:warm-cost} by Section~\ref{fo:sum}, since $b_0\rho=O((1+q)^2)$ here. Forming the final $Q$ takes $O((1+q)^2)$, and \eqref{fo:stationary} proves the first equivalence.

By composition in Lemma~\ref{lem:shift},
\[
 a T_B(Y_d+Z)D
 =aT_B(Y_d)D+a(I+T_B(Y_d)B)T_{B_y}(Z)D_y .
\]
The variable term on the right vanishes if and only if $aH=0$. In this case the constant term also vanishes by the regular substitution $Z=-Y_d$. Conversely, identical vanishing on the left implies that the constant term and then the variable term vanish. This proves \eqref{fo:warm-eq} over any working field.

Take a selected inverse $P$ of $H$. The rows of $I-HP$ span the desired annihilator since $(I-HP)H=0$ and $a=a(I-HP)$ whenever $aH=0$. Find its zero columns and classify its nonzero columns by proportionality, normalizing each at its first nonzero entry and using Lemma~\ref{lem:poly} for equality of the normalized columns. For a zero column impose $a_i=0$. Otherwise choose a fixed representative $j(i)$ of the class and let $\lambda_i$ be the ratio of the column to its representative. These relations suffice by Lemma~\ref{lem:structure}. Indeed, in a basis formed by unit rows on the free coordinates and one row for each disjoint line, every nonzero column has exactly one nonzero entry. Its proportionality class specifies that independent row parameter. Passing to any spanning matrix preserves these classes and ratios, since the coefficient matrix from a basis to a spanning list has full column rank. This gives the indicated sparse equations. All operations after the search fit in $\Op((1+q)^{9/4})$, including $H$, the selected inverse and the classification of $O((1+q)^2)$ individual entries. Finally, compatibility uses only the data on the recorded active blocks, proving the reuse assertion.
\end{proof}

\paragraph{Rational heights in the two searches.}
The intermediate heights in Theorems~\ref{thm:forest} and~\ref{thm:warm} are polynomial in the dimensions and the input and grid heights. Here are the details that concern repetition. Suppose grid entries have height at most $h$. Each retained coordinate of a center is either its input value or a grid value. The probe coefficients change only when the number of active blocks increases, by adding a grid scalar times a vector with entries from the grid or zero. Thus along any chain of reusable states with no loss of active blocks, each coefficient height increases by at most $O(1+h)$ per increase and by $O(q(1+h))$ in total at capacity $q$. This follows from multiplying the two denominators and adding the cross products for each addition. If several descendants copy a state, the bound applies on each path separately. An initial probe on a fresh search can itself be chosen from the grid.

Each true table at one rank, including at the endpoints of the bisection, is obtained by a single regular shift from the original pivot. Similarly the tables for restarted restrictions have the one-shift formulas at the stated centers. Intermediate internal proposals are covered by Theorem~\ref{thm:internal}, and every merge uses absolute grid values on the coordinates being aligned. By the minor formulas for inverses and the arithmetic bounds of Section~\ref{sec:heights}, all these entries have polynomial height uniformly, independently of how many updates preceded them. Each appended factor in \eqref{fo:delay} is given directly by these true tables and a single shift. Predicted multipliers are products of $O(M)$ ratios of bounded-length expressions. The rows supplied to $W_R,W_C$ therefore have a common polynomial bound. Their normalized bases on fixed pivot lists are unique, equal to bases selected from the supplied rows and normalized by one square inverse. Thus repeated elimination in \eqref{fo:insert} has a uniform bound as well.

In updating \eqref{fo:aux}, partial changes of old rows consist of masks and partial sums of the outer products in \eqref{fo:insert}. Appended rows use the final basis directly. Even at intermediate steps, the inverse in Lemma~\ref{fo:frame} is the inverse of actual columns of such a matrix together with unit columns, and its stored product is the product of that inverse and the current matrix. Each elementary update has bounded arithmetic depth apart from sums over at most $O(M)$ entries. Its peak height is therefore polynomial in these uniform bounds. This controls heights of the actual operations, without iterating a polynomial estimate from the preceding round.

\Needspace{8\baselineskip}
\section{Sharing searches on small sets of variables}\label{sec:local}

\Needspace{5\baselineskip}
\subsection{Two ways to use a small search}

We first record a consequence of the exact forest search that will be used here and in Section~\ref{sec:batch}. It returns actual evaluations. The reusable search of Theorem~\ref{thm:warm} is faster for a different task, namely obtaining equations without evaluations.

\begin{lemma}[Reachable columns]\label{lem:reach}
Assume that $c(1+q)^2$ grid elements are available for a sufficiently large constant $c$. For $q$ blocks, one row $a$ and one column $b$, we can test $aT_C(X)b=0$ and in the negative case find a regular nonzero witness from the grid in $O((1+q)^3)$ operations. If $R$ has at most $4(1+q)$ columns, we can in $O((1+q)^6)$ operations construct a square $Y$ of order $2q$ such that, for every matrix $A$ with $2q$ columns,
\[
                        AY=0\quad\Longleftrightarrow\quad AT_C(X)R=0 .
\]
Each nonzero column of $Y$ comes with its expression $T_C(z)b$, with $z$ regular on the grid and $b$ an actual column of $R$.
\end{lemma}
\begin{proof}
Consider
\[
                   \begin{pmatrix}I-CX&b\\ aX&0\end{pmatrix}.
\]
Each variable occupies just two columns. Its rank at zero is $2q$ and can only increase by one. The determinant is $-\det(I-CX)aT_C(X)b$, so apply Theorem~\ref{thm:forest} with threshold one and slack $1/2$. If it becomes nonsingular, the leading block need not be nonsingular there. Merge this witness with zero by Lemma~\ref{lem:merge}, protecting the whole determinant on one side and the leading one on the other. The resulting point has the required two properties.

Start with $Y=0$ and take a selected inverse $P$ of the current $Y$. Test every row $a$ of $I-YP$ against every column $b$ of $R$. At the first failure insert the witnessed column in an unused position of $Y$ and restart. The span grows since $(I-YP)Y=0$. If there is no failure, $AY=0$ implies $A=A(I-YP)$ and hence the right side. The converse follows by evaluating at the chosen regular points. A full span also ends the search. There are at most $2q+1$ scans of $O((1+q)^2)$ pairs. Ordinary cubic arithmetic suffices for the remaining operations. Retained columns use only the initial tables and grid values, so the rational height estimate for one scan is independent of the earlier scans.
\end{proof}

\begin{theorem}[Local search]\label{thm:local}
Let $n,p\le4M$ and let $k\ge1$ be an integer with $k^7\le E M$ for a fixed constant $E$. Given the tables $L,C,R$ and $cM^2$ distinct grid elements for a sufficiently large fixed $c$, in
\begin{equation}\label{loc:bound}
                         \Op(M^2+Mk^9)
\end{equation}
operations a deterministic algorithm returns one of the two outputs below.
\begin{enumerate}
 \item a regular shift $x$, supported on at most $64k^4$ blocks and taking only zero or grid values, such that $LT_C(x)R\ne0$,
 \item a certificate by termination that $k^2\rk_{\K(X)}LT_C(X)R\le 100m$.
\end{enumerate}
The rank conclusion will in fact hold with $32m$. The grid may be translated separately in each coordinate. Intermediate heights over $\Q$ are polynomial in the sizes and the input and grid heights.
\end{theorem}

Put $K=k^2$. We perform $K$ passes with the \emph{same} $L,C,R$ unless a witness ends the computation. We store necessary equations for annihilation. When two explorations meet, or an exploration violates another component's equation, we request a new test on the union of a small set and one earlier test set. There are two separate issues. Few such requests must suffice to bound the rank, and a request extending an old set must cost less on average than solving the enlarged problem from scratch.

The two savings enter separately. In Section~\ref{loc:pass} we bound the total number of requests by $6m$, independent of $K$. A request can involve $O(k^4)$ blocks, so a new exact search each time would give a term $\Op(Mk^{10})$. Section~\ref{loc:cache} reduces the exponent of $k$ from ten to nine in this term by deciding when to keep a search state. This choice matters because $k$ will grow with $M$.

\Needspace{5\baselineskip}
\subsection{Stored equations and their origins}\label{loc:stored}

For $P\subseteq[m]$ let
\[
       \ann_P=\{a:a T_C(E_P X)R=0\}.
\]
Off $P$ the row is unrestricted. If $P\subseteq P'$ then $\ann_{P'}\subseteq\ann_P$ by specialization. Lemma~\ref{lem:twocol} allows the same two columns in place of $R$ throughout the tests on restrictions. We keep the original $R$ too. In particular, equations obtained with the two columns are valid for the full terminal and conversely.

A \emph{request} specifies an earlier answer as parent and at most $2K$ extra blocks. The initial answer is the empty set. The new answer is a fixed set $P$ containing both the parent's answered set and the extra blocks, with $|P|\le q=64k^4$. It supplies the equations defining $\ann_P$. We prove below that the freedom to include extra blocks permits this contract at the required cost. New requests in a pass can refer only to answers from strictly earlier passes.

Maintain the intersection $\mathcal H$ of all the $\ann_P$ obtained so far, initially the whole row space. Use indices $l,r$ for the $2m$ scalar coordinates. By Lemma~\ref{lem:structure} and the output format of Theorem~\ref{thm:warm}, every system can be written as
\begin{equation}\label{loc:eq}
                 v_l=0\qquad\text{or}\qquad v_l=\gamma v_r\quad(\gamma\ne0).
\end{equation}
In a two-coordinate equation use distinct indices that are not identically zero on the source space $\ann_P$. Indeed the ratio equations only connect nonzero columns of a spanning matrix. Keep an equation only when it decreases $\dim\mathcal H$, and store the equation itself with a pointer to its answer, called its \emph{origin}. Thus with $d=\dim\mathcal H$ there are precisely $2m-d$ stored equations. A row satisfies them all exactly when it belongs to $\mathcal H$.

Represent $\mathcal H$ by a root and a weight at every coordinate. A zero weight forces zero. Otherwise $v_l=w_l v_{\rho(l)}$, where each root $\rho(l)$ represents a free scalar and has weight one. To insert an equation substitute these expressions at its endpoints. A tautology costs constant time. A new equation kills one root or expresses it in terms of a distinct root, since at most two root variables occur. Scan and update all $2m$ entries in $O(M)$ time in this case. Equivalently, in a graph of nonzero ratios a connected component is forced to zero by a unary equation or an inconsistent cycle. Otherwise its ratios can be read on a spanning tree. The normalized weights are products of at most $2m$ original ratios or their inverses along simple paths. This also controls their height independently of the update sequence.

The unit settings of the roots give a basis. Group the roots by the block containing their index. For each resulting \emph{start} $j$, write $Q_j$ for its one or two basis rows and $B_j$ for the union of their block supports. Write $Z_0$ for the blocks on which every row of $\mathcal H$ is zero. The $B_j$ are disjoint. In fact, if two root rows touch different coordinates of the same block, its projection has dimension two in $\mathcal H$, hence in every $\ann_P$. Lemma~\ref{lem:structure} makes both coordinate rows of this block free in each space, so they are free in the intersection, and both coordinates are their own roots. Thus a two-row start is a free single block. Any nonzero basis row of a start touches every block of $B_j$.

Consider a stored ratio. On its origin, neither endpoint block is free since a coordinate unit row there would violate the ratio. The projection on that block is a line, and by the choice of~\eqref{loc:eq} the endpoint coordinate does not vanish on a nonzero vector of that line. It follows that every row of $\mathcal H$ nonzero on one endpoint block is nonzero on the other. Hence both endpoint blocks lie in the same $B_j$ or both are in $Z_0$. Call a stored equation \emph{live} if its block or blocks are outside $Z_0$. This includes a unary equation on a live block even when the coordinate itself is zero. Let $\mathcal E$ denote the live equations and $\mathcal E_j$ those belonging to $B_j$.

\Needspace{5\baselineskip}
\subsection{First arrival at a block}\label{loc:first}

The next argument is algebraic. It explains why a violation involving a large family of old restrictions can be charged to just one of them. Fix a restriction $P$ and abbreviate $V=\ann_P$. Use the square table $\widetilde C=E_P C$ and terminal $\widetilde R=E_P R$. This represents $V$ on all coordinates since $(I-X E_P C)^{-1}X E_P R=T_C(E_P X)R$. When a direction $Z$ is supported in $P$, $Z\widetilde C=ZC$.

For each block either both coordinate unit rows are in $V$, or it belongs to a set $G$ of blocks satisfying both conditions below.
\begin{enumerate}[nosep]
\item $V E_G\subseteq V$ and $\dim V E_G\le1$,
\item for every $a\in V$ and two independent displacements $X,Y$,
\begin{equation}\label{loc:two}
 a(I-X\widetilde C)^{-1}E_G(Y-X)
                  (I-\widetilde C Y)^{-1}\widetilde R=0 .
\end{equation}
\end{enumerate}
Indeed apply the proof of Lemma~\ref{lem:separation} with a basis of $V$ as left terminal. Its class identity $D_G(X)=0$ gives~\eqref{loc:two}. A generically zero left block can be taken as a singleton. A generically zero right block is free. Here we retain the \emph{whole generic class}, even where its line specializes to zero at some blocks.

\begin{lemma}[First coefficients]\label{loc:moments}
Let $a\in V$, let $Z$ be a numerical direction supported in $P$, and put $u_j=a(ZC)^j$, $j\ge0$. For the class $G$ above,
\begin{equation}\label{loc:moment}
                u_j E_G Z=0 \ \Longrightarrow\ u_{j+1} E_G\in V .
\end{equation}
The first nonzero $u_j E_G$, if there is one, belongs to $V$. If some nonzero $c\in V E_G$ has $cZ=0$, all $u_j E_G$ lie in $V$ and are multiples of $c$.
\end{lemma}
\begin{proof}
Set $X=\lambda Z$ in~\eqref{loc:two}. The left row before $E_G$ expands as $\sum_{j\ge0}\lambda^j u_j$. Writing $R_Y=(I-\widetilde C Y)^{-1}\widetilde R$, the coefficient of $\lambda^{j+1}$ gives
\[
             u_{j+1}E_G T_{\widetilde C}(Y)\widetilde R
                        = u_j E_G Z R_Y .
\]
This uses only formal series with unit denominator. It proves~\eqref{loc:moment}. At $j=0$ we already have $aE_G\in V$. This proves the first-arrival assertion, and in the last case induction applies since every projected row in $V$ is proportional to $c$.
\end{proof}

For a direction on at most $K$ blocks it suffices to compute $u_0,\ldots,u_{2K}$. Indeed the span of $u_1,\ldots,u_{2K}$ contains every positive power. It lies in the row space of $ZC$, of dimension at most $2K$, and the first equality of two successive spans makes the span invariant under right multiplication by $ZC$. If $Z$ is regular, $I-ZC$ maps this invariant space injectively to itself, hence onto. Therefore
\begin{equation}\label{loc:krylov}
             aT_C(Z)C\ \in\ \Span(u_1,\ldots,u_{2K}),
       \qquad (aT_C(Z)C)(I-ZC)=u_1 .
\end{equation}
For a block $h$ let $\nu_u(h)$ be the first index with $(u_j)_h\ne0$, or $\infty$ if there is none.

\Needspace{5\baselineskip}
\subsection{Collisions and crossings}\label{loc:collision}

An exploration from $B_i$ uses a set $S$ with
\[
                         B_i\subseteq S\subseteq B_i\cup Z_0.
\]
The following lemmas refer to the row space at the start of a pass. The origin of a stored equation $e$ is denoted by $P_e$. Every $\ann_P$ with $P\supseteq P_e$ satisfies $e$.

\begin{lemma}[Collision]\label{loc:meet}
Take distinct starts with sets $S,T$ as above, each of size at most $K$, and basis rows $a,b$ of the respective starts. Let $Z,W$ be regular directions supported on $S,T$. Suppose $aT_C(Z)C$ and $bT_C(W)C$ both have nonzero block $i_0\in Z_0$. There is a stored equation $e$ such that any answer containing $P_e\cup S\cup T$ loses at least one of $a,b$. Given the directions and $i_0$, one can find such an $e$ in $\Op(M+K^4)$ time.
\end{lemma}
\begin{proof}
Let $u_j=a(ZC)^j$ and $v_j=b(WC)^j$. Minimize $\nu_u(h)+\nu_v(h)$ on
\[
            \{i_0\}\ \cup\ \{h:Z_h\ne0,\ a_h=0\}.
\]
All these blocks are in $Z_0$ since $a$ touches its whole start. There is a finite minimum by~\eqref{loc:krylov}. Write $p,t$ for the two orders at a minimizer. Both are positive. Define a single row on \emph{all} blocks by
\begin{equation}\label{loc:lead}
 z_h=\begin{cases}
             (u_p)_h,&(\nu_u(h),\nu_v(h))=(p,t),\\
             0,&\text{otherwise}.
            \end{cases}
\end{equation}
This row is nonzero at a zero block of $\mathcal H$ and so violates a stored equation.

We show that \emph{any} violated equation will do. Fix a stored equation $e$ and suppose $a,b$ both survive on $P\supseteq P_e\cup S\cup T$. Use the classes for $V=\ann_P$. For a block $h$ with orders $(p,t)$ in a nonfree class $G$, let $l\le p$ and $j\le t$ be the first indices with nonzero projection onto $G$. By Lemma~\ref{loc:moments},
\[
                    c=u_l E_G,\qquad c'=v_j E_G
\]
are nonzero proportional rows in $V$. If $l=p$, then $c_h\ne0$, hence $c'_h\ne0$ and $j=t$. The converse is identical. Suppose instead that $l<p$ and $j<t$. Then $c_h=c'_h=0$. If $cZ=0$, the last assertion of the lemma forces $(u_p)_h=0$, impossible. Thus $c$ is nonzero on some block $g$ of the support of $Z$. Moreover $aE_G=0$. Otherwise this row is nonzero in $V E_G$, vanishes at $h$ since $p>0$, and annihilates $W$ since $a$ is zero on the other start and on $Z_0$. Applying the last assertion to the $v$ sequence would give $(v_t)_h=0$. Consequently $a_g=0$ and $g$ was among the minimization candidates. Both $c,c'$ touch $g$, giving sum of orders at most $l+j<p+t$, a contradiction.

At a coordinate of $e$ with nonzero value in $z$ the block cannot be free in $V$, since its unit row would violate $e$. For its class $G$ we have just proved that $u_p E_G$ and $v_t E_G$ are the first nonzero projected rows and are proportional. Apply $e$ to $u_p E_G$. A unary equation is impossible. For a ratio the other coordinate belongs to the same class and is also nonzero in $u_p E_G$ and $v_t E_G$. Both first orders at its block are therefore $(p,t)$. Thus $z$ obeys this ratio too. Reversing a nonzero ratio allows either endpoint to be the starting coordinate. This proves the claim.

For the cost, compute the powers on the support of each direction by iterative row multiplication, and any one extra block by a dot product at each power. Only coordinates on the support can feed the next multiplication. Even recomputing in $O(K^3)$ time per block costs $O(K^4)$ for the minimization. We cannot afford this at all $m$ blocks just to find a violated equation.

Instead start at a coordinate of the minimizing block with nonzero $z$ value. In the graph of stored ratios use a spanning tree from this coordinate and propagate predicted values along its edges. Scan the unary equations and all edges. Some equation in this component must fail on the predictions, since otherwise these values extended by zero give a row in $\mathcal H$ nonzero at a forced zero. If the failing equation fails on $z$, return it. Otherwise some endpoint differs from its prediction. Along the tree path there is agreement at the start and disagreement at the end. Bisect, evaluating~\eqref{loc:lead} only at the midpoint and retaining a subpath with this property. The last edge violates its equation. Adjacency lists and a queue take $O(M)$ operations to build and scan, and the bisection takes $O(\log(2M))$ further block evaluations. This proves the bound.
\end{proof}

\begin{lemma}[Crossing]\label{loc:cross}
Let $a$ be a basis row of a start with set $S$, and let $Z$ be regular on $S$. Suppose $aT_C(Z)C$ violates a live equation $e$ in another component. For $P\supseteq P_e\cup S$ it is impossible that $a\in\ann_P$ and that, at each endpoint block of $e$, some row of $\ann_P$ is nonzero there and zero throughout $S$.
\end{lemma}
\begin{proof}
Assume these conditions. No endpoint block can be free in $\ann_P$. For its class $G$ the specified row projected onto $G$ is nonzero and annihilates $Z$. Thus $a(ZC)^j E_G\in\ann_P$ for every $j$ by Lemma~\ref{loc:moments}. If one endpoint value of $a(ZC)^j$ is nonzero, apply $e$ to this projection. It forces the other endpoint to lie in the same class and have the prescribed ratio, or prohibits the nonzero value in the unary case. Thus every $a(ZC)^j$ satisfies $e$. By~\eqref{loc:krylov} so does $aT_C(Z)C$, a contradiction. Here one may take $K=|S|$ in the span argument.
\end{proof}

\Needspace{5\baselineskip}
\subsection{A pass and the rank bound}\label{loc:pass}

Write $T_S(X)=T_C(E_S X)$, extended by zero. Throughout one pass keep the basis and the stored equations fixed. Start with no retained sets, an empty queue of requests and an empty set $\mathcal F$ of equations temporarily retired from crossing tests. Each start $j$ is processed once as follows.

\begin{enumerate}
\item \emph{Grow.} Set $S=B_j$. While $|S|<K$, look for $h\in Z_0\setminus S$ with
\begin{equation}\label{loc:grow}
                        Q_j T_S(X) C E_h\ne0 .
\end{equation}
If there is none, stop growing. Otherwise record the old set, a witnessing basis row and a scalar column of $C E_h$ for which the rational expression is nonzero. Adjoin $h$.
\item \emph{Test for collision.} If $S$ meets a retained set, take a block $h$ of intersection. It belongs to $Z_0$, and both sets have a record of adding $h$. For the two recorded sets reconstruct regular witnessing directions by Lemma~\ref{lem:reach}. Take the equation $e$ supplied by Lemma~\ref{loc:meet} and request the union of these two recorded sets with parent $P_e$. Remove both starts from this pass, releasing the previously retained set. Continue with the next start.
\item \emph{Test a short set.} If $|S|<K$, first check $Q_j T_S(X)R=0$. A failure requests $S$ from the empty parent. If it passes, for $e\in\mathcal E\setminus(\mathcal F\cup\mathcal E_j)$ with equation column $z_e$ (so that $v z_e=0$ expresses $e$), check
\begin{equation}\label{loc:crosscheck}
                         Q_j T_S(X)C z_e=0 .
\end{equation}
At a failure request $S$ with parent $P_e$ and add just $e$ to $\mathcal F$. In either type of failure remove the current start from this pass and proceed to the next one. A nonzero expression in~\eqref{loc:crosscheck} admits a regular witnessing direction by Lemma~\ref{lem:reach}.
\item \emph{Retain.} In all remaining cases keep $S_j=S$, including an initially large $B_j$. Record the owner of each of its blocks.
\end{enumerate}

The retained sets are disjoint. Any intersection in step two concerns two sets of size at most $K$, since a larger initial set has no zero blocks. A failed terminal test loses a basis row on any answering superset by monotonicity. A crossing retires one equation for just this pass, so the crossing equations are distinct. Process the queued requests only after all starts have been considered. Intersect $\mathcal H$ with their answers and check the new equations against all rows of $L$. An equation failure on a row of $L$ provides a nonzero transfer on its origin, which we use to return a numerical gain as detailed below. Otherwise continue, for $K$ passes in all.

\begin{lemma}\label{loc:account}
The total number of requests in all passes is at most $6m$. Upon completion of $K$ passes without a gain,
\[
                             K\rk LT_C(X)R\le32m .
\]
\end{lemma}

\begin{proof}
Use primes for the state after a pass, $\delta=d-d'$ for the dimension lost, and $r$ for the number of requests in this pass. Exactly $\delta$ new equations are stored. Every one of the old basis rows no longer in $\mathcal H'$ violates some new equation. Since each scalar coordinate involves at most one old root, at most $2\delta$ starts lose any basis row. No zero block can become live, so $|\mathcal E'\setminus\mathcal E|\le\delta$.

Collisions and failed terminal tests always lose a basis row. For a crossing from $j$ suppose all its old basis rows survive. If the targeted equation remains live, take a row of $\mathcal H'$ nonzero on an endpoint block. Subtract its part on $B_j$, a combination of the surviving rows $Q_j$. The difference is zero on $S_j$ (use the attempted $S$ for a removed start), because all other blocks there belong to $Z_0$. It is still nonzero at the chosen block and, for a ratio, at the other endpoint block as well. This contradicts Lemma~\ref{loc:cross} on the answering set. Thus a crossing either loses a row of its start or makes its equation cease to be live. Distinct requests use disjoint starts and distinct crossing equations. Consequently
\begin{equation}\label{loc:budget}
 r\le2\delta+|\mathcal E\setminus\mathcal E'|,\qquad
 \Phi=3d+|\mathcal E|,\qquad
 r+\Phi'\le\Phi\le6m ,
\end{equation}
using $d+|\mathcal E|\le2m$. Summation proves the request bound. Also $\sum|\mathcal E\setminus\mathcal E'|\le2m$ since a stored equation never revives.

For the rank assertion consider the state \emph{before} processing the requests of this pass. Let $Z_*$ have all stored equation columns, even those on zero blocks. Make $Z$ by zeroing the $\mathcal F$ columns. Then $LZ=0$ by the earlier checks, and
\[
                   \rk Z\ \ge\ \rk Z_*-|\mathcal F|=2m-d-|\mathcal F| .
\]
For a retained short start $j$ put $P_j=E_{S_j}$ and $M_j=C P_j$. Since the rows $Q_j$ are supported in $S_j$,
\[
                   Q_j T_{M_j}(X)=Q_j T_{S_j}(X).
\]
The latter transfer factor kills $R$ by the terminal test. Moreover
\[
                  Q_j T_{M_j}(X)(C-M_j) Z=0 .
\]
Indeed, before multiplication by $Z$, the rows are zero on $S_j$ by $C-M_j=C(I-P_j)$, and zero on $Z_0\setminus S_j$ by the stopping condition of growth. This settles all nonlive equations and the start's own equations. Every other live equation passed~\eqref{loc:crosscheck} or has been zeroed in $Z$.

Stack all these $Q_j$ as $Q$ and stack
\[
          \widehat Q_j=Q_j-Q_j T_{M_j}(X)(C-M_j)=Q_j(I-XM_j)^{-1}(I-XC)
\]
as $\widehat Q$. For $Y=T_C(X)R$ we have $Y=T_{M_j}(X)(R+(C-M_j)Y)$, by the equation $Y=X(R+CY)$. Hence $\widehat QY=\widehat QZ=0$, and $\rk\widehat Q\ge\rk Q$ by specialization to zero. On $\ker\widehat Q$ the kernel of $L$ contains $\im Z$. Thus
\begin{align*}
 \rk(LY)&\le 2m-\rk\widehat Q-\rk Z\\
        &\le d-\rk Q+|\mathcal F|
          \le 2\lfloor m/K\rfloor+4r+|\mathcal F|
          \le 2\lfloor m/K\rfloor+5r .
\end{align*}
The penultimate inequality omits at most $\lfloor m/K\rfloor$ disjoint long starts and at most $2r$ removed starts, each contributing at most two rows. The matrix $LY$ is the same in all passes. Summing gives $K\rk(LY)\le 2m+5(6m)$.
\end{proof}

\Needspace{5\baselineskip}
\subsection{Reusing an earlier answer}\label{loc:cache}

We implement the request contract without foreknowledge of the order of parents. No enumeration over candidate enlarged sets is involved.

\begin{lemma}\label{loc:history}
From the empty answer, a sequence of $h$ requests of depth at most $K$ can be answered in
\[
                              \Op(h k^9+k^{10})
\]
operations, including the sparse equations on each returned set. Here the depth of a new answer is its parent's depth plus one.
\end{lemma}
\begin{proof}
Use the common two-column terminal from Lemma~\ref{lem:twocol}. Its construction is charged once outside this lemma. Store a set $A$ in $q=64k^4$ slots, a slot being empty or containing a distinct block. Let $J$ insert the occupied pairs of scalar coordinates into their actual positions and send the empty pairs to zero. In the slots use $J\T CJ,J\T R$, where $R$ now denotes the two columns. The identities
\[
 T_C(JXJ\T)=J T_{J\T CJ}(X)J\T,\qquad
       \det(I-CJXJ\T)=\det(I-J\T CJ X)
\]
follow by multiplication or block elimination. They prove the restriction claim, since the empty slots impose no equations. In the sparse output delete the tautologies on unused slots. A nontrivial ratio with a used endpoint cannot involve a free unused coordinate.

We may copy the state of Theorem~\ref{thm:warm} and fill empty slots, giving newly inserted coordinates value zero. Indeed, previously empty slots were disconnected and inactive, and their center values could be reset to zero. In~\eqref{eq:shift} only the old occupied slots can now contribute to the correction. Thus the old regularity, the shifted terminal on the old slots and the shifted central table between them are unchanged. The old probe is still valid. Call the theorem on the enlarged set. Denote its potential~\eqref{fo:potential} by $\pi$, and the drop on this call by $\delta$. Set
\[
 H=q(5+\lfloor\log_2 q\rfloor),\quad
 \lambda=8(5+\lfloor\log_2 q\rfloor),\quad
 \tau=4k^3\lambda,\quad u=2\tau .
\]
Then $0\le\pi\le H=ku$. The call costs $\Op(q^{9/4}+q^{3/2}\delta)$, including the computed equations. Testing the amount of the drop is cheap. Count flags, tree sizes and the levels of their members by scans of lists or masks. The reusable state, tables and slot copies take $O(q^2)$ entries. Even searching the slot list for each added block and any duplicate takes $O(q^2)$ operations.

\paragraph{Which states to save.}
Keep records at levels $\ell\ge0$ with a use count $v$ capped at $k$. A saved record has $v=k$ and owns a slot set $A$ and a compatible state. An unsaved record points to a saved record one level lower and carries an extra list $U$ of at most $2k^3$ blocks. For a saved record let it point to itself and set $U=\varnothing$. In both cases $A$ refers to the current contents of the saved record pointed to. Initially there is only a saved level-zero record with empty slots, zero center and empty forest.

An answer at depth $\ell k+j$ points to a record of level $\ell$ and stores $j$ and a list $V$ with
\begin{equation}\label{loc:record}
 0\le j<k,\qquad j\le v,\qquad |V|\le 2k^2 j,\qquad
               P_{\rm old}\subseteq A\cup U\cup V.
\end{equation}
The actual answered set $P_{\rm old}$ is fixed once returned. For the empty answer use $j=0$, $V=\varnothing$.

For a request with this answer as parent and extra set $S$, form $W=V\cup S$, so $|W|\le2k^3$. Extend a copy of the saved state on $A$ to
\[
                              P=A\cup U\cup W
\]
and answer on $P$. Increment the parent record's count, capped at $k$.
\begin{enumerate}
\item If the count first reaches $k$, save the new state as this record's own state, with set $P$. Keep the formerly referenced record unchanged.
\item Otherwise, if $\delta\ge\tau$, overwrite the referenced saved state by this state on $P$.
\item Otherwise discard the new state after reading its answer.
\end{enumerate}
The accessible $A\cup U$ of every record can only grow, so~\eqref{loc:record} still holds for all earlier answers. If $j+1<k$, attach the new answer to the same record, with $j+1,W$. If $j+1=k$, the parent record is saved by now since $j\le v$ before the call. Create a fresh unsaved record one level higher pointing to it, with $U=W$ and count zero. Attach the new answer with $j=0$, $V=\varnothing$. Both cases preserve~\eqref{loc:record} at the new depth, including when no new state was saved.

\paragraph{Capacity and cost.}
Maintain for every saved record of level $\ell$
\begin{equation}\label{loc:room}
                       \lambda |A|+\pi\le H+\ell\tau .
\end{equation}
Initially this holds. Saving for the first time increases the level relative to the referenced state by one and adds at most $4k^3$ blocks. Overwriting at the same level is paid for by a drop of at least $\tau$. These facts prove the invariant whenever the call fits. Before making a call the referenced level is at most $k+1$, so by the \emph{old} invariant
\[
                 \lambda|P|\le H+(k+2)\tau\le \lambda q
\]
since $12k^4+8k^3\le64k^4$. Thus space for the slots is assured without circular reasoning.

Let $\Psi$ sum the potential $\pi$ on saved records and $vu$ on unsaved ones. For each call
\[
                       \delta+\Psi'\le\Psi+\tau+u .
\]
In the first case the old credit $(k-1)u$ plus $u$ covers the new potential plus the drop, since the latter sum is the referenced potential, at most $H=ku$. In the second case the referenced potential pays the drop. In the last case $\delta<\tau$. In both of these cases the count increases the sum by at most $u$. New unsaved records have zero credit. Consequently $\sum\delta\le H+h(\tau+u)$. Summing the actual costs gives
\[
 \Op\bigl(h q^{9/4}+q^{3/2}(H+h(\tau+u))\bigr)
                              =\Op(h k^9+k^{10}).
\]
The equations need only be translated through the slot lists. Static copies of answered sets cost $O(q)$ per call. Along each chain of states the rational height control in Theorem~\ref{thm:warm} applies, since no active block is lost upon filling slots.
\end{proof}

\Needspace{5\baselineskip}
\subsection{Finding a failed test without a full scan}\label{loc:compare}

It remains to explain how to carry out~\eqref{loc:grow} and~\eqref{loc:crosscheck}. Checking a whole row of length $2m$ at every growth would be too expensive. We use two arrays of $O(M)$ columns. The first contains the coordinate unit columns at zero blocks, with other positions set to zero. The second has fixed positions for the stored equations, using $z_e$ exactly when $e\in\mathcal E\setminus\mathcal F$, and zero elsewhere. Positions for as yet unstored equations are zero. Each column $z$ in either array uses at most two scalar coordinates.

\begin{lemma}[Testing an interval]\label{loc:comparelemma}
Here and in the following query bounds the size parameter for slack is $M$. An array of the above kind can be prepared in $\Op(M^2)$ operations and one column changed in $\Op(M)$. Given a row $w$ supported on at most two scalar coordinates, one can locate a position with $w C z\ne0$ outside a list of $f$ forbidden positions, or certify that none exists, in $\Op(1+f)$ operations.
\end{lemma}
\begin{proof}
Build a binary interval tree on the columns. At each node store, for every scalar row of the product of $C$ with the array, its first nonzero entry on this interval and a label for the subrow normalized by that entry. Use a zero flag and a distinguished label for the zero subrow. At a leaf each entry needs a bounded number of operations. For an internal node the child labels, the zero flags, and, if both children are nonzero, the ratio of the second child's first entry to the first child's, determine the new normalized class exactly. The parent's first entry is the first available one. Classify the ratios by Lemma~\ref{lem:poly} and the resulting bounded tuples of integer labels by sorting. A node costs $\Op(M)$, and a change uses only its ancestor path.

To test a combination of two subrows, discard zero coefficients and flagged rows. Zero surviving terms give a zero combination, one a nonzero combination. For two surviving terms, vanishing is equivalent to equal labels and vanishing of the weighted sum of the first nonzero entries. These tests cost a constant number of operations. Sort the forbidden positions and split their complement into disjoint node intervals. There are $O((1+f)\log(2M))$ such intervals, by taking maximal subtrees in each gap. On the first failing interval descend to a leaf, testing its children in order. This proves the query bound.
\end{proof}

For a short set $S$, compute the column space of solutions $b$ of
\[
                (Q_j)_{:,S}\,T_{C_{SS}}(X_S)b=0
\]
in equation form. Indeed, transpose the transfer, using $T_C(X)\T=T_{C\T}(X)$, and start Theorem~\ref{thm:warm} with empty state on $|S|$ blocks. By~\eqref{fo:potential} and~\eqref{fo:warm-cost} this costs $\Op((1+|S|)^{5/2})$. Its $O(|S|)$ equations are rows $w$ of support at most two. Use the list of blocks of $S$ to translate each endpoint to its original scalar index in constant time. Zero extension outside $S$ is implicit. Keep only the indices and coefficients of the nonzero entries of $w$, and supply forbidden positions as a list to Lemma~\ref{loc:comparelemma}. A short test thus needs no fresh array of length $2m$. Thus for any column $z$,
\[
            Q_j T_S(X)C z=0\quad\Longleftrightarrow\quad
            w C z=0\ \text{for all these } w .
\]
This is precisely the query in Lemma~\ref{loc:comparelemma}. For growth exclude the coordinates of $S$, and for a crossing exclude $\mathcal E_j$. The terminal test uses the same rows against the two compressed columns directly. A failed growth test supplies one scalar column. If necessary find which row of $Q_j$ fails, and a regular direction, by at most two calls to the scalar part of Lemma~\ref{lem:reach}. One may defer the numerical reconstruction until a collision. The same procedure works for a crossing.

\Needspace{5\baselineskip}
\subsection{Total work and recovery of a gain}\label{loc:total}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
The case $m=0$ is immediate. We make the two-column compression once, using $\Op(M^2)$ operations. Since $k^7\le EM$, all local capacities are $O_E(M)$ and their quadratic grid requirements fit the given grid. A pass uses $O(M)$ setup operations. Scan the root arrays to form the $B_j$ by lists with headers and next pointers, and group live equations by the start of their left block. Initialize an owner array on blocks and an empty request list. When an exploration stops, scan its set for a previous owner. If two starts are removed, scan the earlier set to clear its ownership. Each added block can store a pointer to the prefix of the growth list just before it was added. The basis rows on such a prefix are read from the roots and weights on its listed coordinates. Collect requests by appending lists and origin pointers. Even using $O(M+K)$ operations per removal for set operations suffices.

A growth or short-set test, including reading $C_{SS}$, constructing the sparse rows, handling up to $2K$ exclusions and any scalar witness, costs $\Op(K^3)$. For crossing with more exclusions the bound $\Op((1+|\mathcal E_j|)K^3)$ suffices. Their multiplicities sum to $O(M)$ per pass. The total number of growth iterations is $O(MK)$. Indeed the sets still held at the end of each pass have total size at most $m$. A removed start has grown to at most $K$ blocks and there are at most two removed starts per request. The last failed tests and initial scans contribute $O(M)$ per pass. Use Lemma~\ref{loc:account} for the total request count. Hence all of this work is $\Op(MK^4)$. Finding the violated equation at each collision adds $\Op(M+K^4)$ per request.

The two comparison trees need only $O(M)$ column changes \emph{over all passes}. Each block becomes a zero block at most once, each stored equation is inserted once and ceases to be live at most once, and a temporary retirement and restoration are charged to a crossing. Identify the changed positions by comparing old and new masks with a scan per pass. Thus the comparison structures cost $\Op(M^2)$ in addition to their queries. The incidence graph for Lemma~\ref{loc:meet} may even be rebuilt per collision.

Every request has at most $2K$ additional blocks and depth at most the pass number. By Lemma~\ref{loc:history} all answers together cost $\Op(M k^9+k^{10})$. Inserting the equations costs $O(q)$ per answer plus $O(M)$ per genuine dimension drop. Check each newly stored equation on the rows of $L$ in $O(M)$ time, with at most $2m$ such equations ever. Complete the queued insertions for the pass before exiting on a violation. The old equations retain their original endpoints and origin. A detected violation by $a$ implies $aT_C(E_P X)R\ne0$ on its origin $P$. By Lemma~\ref{lem:twocol} this holds for the compressed terminal. Try its two columns in Lemma~\ref{lem:reach} and extend the successful shift by zero. The original residual is nonzero as well, and regularity holds by the restriction formula. This final computation costs $O((1+q)^3)$ only once. To impose prescribed translates of the grid, use Lemma~\ref{lem:merge} on this support with the two scalar witness determinants, taking the specified list at each leaf. This costs $\Op((1+q)^{9/4})$ and changes no coordinate off the support.

Collecting the bounds and using $K=k^2$, $q=64k^4$ gives
\[
                 \Op(M^2+Mk^8+Mk^9+k^{10}+k^{12})
                        =\Op(M^2+Mk^9),
\]
since $k^7\le E M$. Without an early exit, Lemma~\ref{loc:account} gives the asserted upper bound. All tests and all counts above concern this same deterministic run.

For rational heights, the equations supplied by any answer are intrinsic ratios or forced zeros for the given restriction, computed by Theorem~\ref{thm:warm}. Observations on continued states satisfy the height bound proved there. Normalized root values, propagated predictions and first coefficients require only products along paths of length $O(M)$ or a fixed-matrix power of degree $O(K)$. The comparison labels use ratios of actual entries. The additional probes and scalar searches take data of these bounded heights. Section~\ref{sec:heights} makes the resulting polynomial bound explicit in terms of the types of arithmetic used.
\end{proof}

\Needspace{8\baselineskip}
\section{Reducing a large rank gap in batches}\label{sec:batch}

At a gap of order $M$ we cannot afford even a quadratic calculation
for each unit of rank gained. We shall instead pay for a batch of
increases. The difficulty is that the left columns of many blocks
can lie in a low-dimensional space. We measure this congestion by asking
how many columns can be packed into a prescribed number of independent
sets. A batch can make progress by increasing such a packing, even
when it leaves the numerical rank unchanged.

Throughout this section $s$ denotes the current numerical rank.
We reserve $r$ for an integer scale. With a fixed integer $Q_0\ge 2000$, put
\begin{equation}\label{ba:scale}
 r=Q_0+\lceil M^{1/3200}\rceil,\qquad q=r^8,\qquad
 b=r^{2432}=q^{304},\qquad g=r^{3184}=q^{398}.
\end{equation}
Thus $M\le r^{3200}=q^{400}$ and $r\le(Q_0+2)M^{1/3200}$.
The scale can be found by binary search using fixed integer powers.
The parameter $b$ is the desired gain within a batch, and $g$ is
the scale of the gap at which we stop.

\begin{theorem}\label{thm:batch}
Consider a compressed pencil with at most $4M$ rows and $4M$
columns and variable coefficients of rank at most two. Fix any subset of the blocks on which shifts are
permitted and take any starting point. Over the working field with
a grid of $c_{\rm grid} M^2$ distinct elements, for a sufficiently
large constant $c_{\rm grid}$, there is a deterministic procedure returning a point
with rank at least the starting rank and gap at most $534g$ for
this restriction. It uses $\Op(M^{599/200})$ operations. Each
coordinate is unchanged or takes a grid value. Over $\Q$ the
intermediate heights are polynomial in the dimensions and the
heights of the inputs, starting point and grid.
\end{theorem}

\paragraph{Where the saving comes from.}
A round makes at most two trials, each with one column specified per block used in that trial. The first looks for a rank gain. The second looks for a change making more columns independent after projection. In Section~\ref{ba:round} we use both outcomes to bound the number of rounds by $O(r^{816})$. We can therefore afford $\Op(r^{8768})$ per round, since $(816+8768)/3200=2.995$.

Inside a trial the problem is different. We may need many small moves to construct one large gain. Sections~\ref{ba:trace} and~\ref{ba:ledger} show why equations learned before a move still help to bound the gap after it. Sections~\ref{ba:panel} and~\ref{ba:cost} show how to keep these equations and use them without repeatedly scanning the whole matrix.

In this section,
$X(z)=\bigoplus_i z_i I_2$ and $T_C(X)=X(I-CX)^{-1}$.
We write $\langle D\rangle$ for the two coordinates of each block
in a set $D$. For a coordinate set $H$, use $L_H=L_{:,H}$,
$C_H=C_{:,H}$ and $R_H=R_{H,:}$. In a subscript designating a
block set, both coordinates of each block are understood. All
choices with several valid answers can be made in index order.

\Needspace{5\baselineskip}
\subsection{The trial with designated columns}\label{ba:contract}

A coloring of a matrix is a collection of disjoint sets of column
indices, one per color, with the columns of each set independent.
Empty sets are allowed. Independence is tested separately within
each color. Uncolored indices need not be independent.

\begin{lemma}\label{ba:trial}
Let $D$ be a set of at most $m$ blocks, with data $L^0,C^0,R^0$
on these blocks. Each terminal has outer dimension at most $4M$.
One column of $L^0$ is designated at each block. A coloring with
$1\le a\le 3r^{16}$ colors is given in which every designated
index belongs to exactly one color. For
\[
 \Phi(z)=L^0T_{C^0}(X(z))R^0
\]
one can obtain either a regular $z$ with $\rk\Phi(z)\ge b$, or
the bound $\rk_{\K(z)}\Phi(z)\le 254g$, in $\Op(r^{8768})$
operations. Regularity means $\det(I-C^0X(z))\ne0$.
In the former case every $z_i$ is zero or a grid value.
\end{lemma}

We prove Lemma~\ref{ba:trial} starting in
Section~\ref{ba:windows}. The advantage of a coloring is that a
linear map can send all the designated columns of one color to
arbitrary prescribed columns. We use this freedom to separate
blocks into small groups. A shift on well-separated blocks can
have little direct effect on the rank, yet change the dependences
among the remaining columns of the left terminal. This leads to
two kinds of trials in each round.

\Needspace{5\baselineskip}
\subsection{An additive approximation to a coloring}\label{ba:colour}

For a matrix with column set $E$, let $\rho(B)$ be the column rank
on $B\subseteq E$ and let $r_j$ be the maximum number of columns
covered by a $j$-coloring. For every $B$,
\begin{equation}\label{ba:weak}
 r_j\le f_j(B),\qquad f_j(B)=|E\setminus B|+j\rho(B),
\end{equation}
since each color contains at most $\rho(B)$ indices of $B$.

\begin{lemma}\label{ba:paint}
For at most $2q^{400}$ columns of length at most $8q^{400}$ and
$0\le j\le4q^2$, one can find a $j$-coloring of size $n_j$ and
a set $J_j\subseteq E$ satisfying
\begin{equation}\label{ba:near}
 n_j\le r_j\le f_j(J_j)\le n_j+\eta_0,\qquad \eta_0=2q^{288},
\end{equation}
in $\Op(q^{1093})$ operations.
\end{lemma}

\begin{proof}
For $j=0$ take $J_0=E$. Otherwise maintain a basis for each color,
initially the coordinate unit vectors. Its slots contain either
colored columns or the remaining unit vectors, called dummies.
Stack the matrices giving the coordinates of all input columns in
these bases into $D$. Thus $D_{sx}$ is the coefficient in slot $s$
of the expansion of column $x$ in that slot's basis.

Give each input column a nonnegative integer label $\ell(x)$, initially
zero, and give the dummies a common label $d_0$, initially one.
At the start of each phase fix the price $p(s)$ of a slot to be its
occupant's label. Between successive searches we maintain
\begin{equation}\label{ba:price}
 \ell(x)=0\quad
\text{for uncolored }x,\qquad
 D_{sx}\ne0\ \Longrightarrow\ p(s)\le\ell(x)+1.
\end{equation}
The inequalities hold initially. Prices are fixed within a phase
even if the occupants change.

\paragraph{One phase.}
Perform depth-first searches from uncolored columns. From $x$
use a slot $s$ with $D_{sx}\ne0$ and $p(s)=\ell(x)+1$.
The occupant must be a dummy, which ends a successful path, or a
column $y$ with $\ell(y)=p(s)$ that has not been marked dead.
Continue the search from $y$. Mark a column dead for this phase
when no continuation is left. Labels increase strictly along a
path. On success exchange along the path from its start, entering
each incoming column into the chosen slot and displacing that
slot's occupant. At each pivot the incoming column is uncolored,
either a root or the occupant just displaced. As the final occupant
is a dummy, the number colored increases by one.

Here is the pivot calculation. When $x$ enters slot $s$, in that
color alone, the change is
\[
 D_{uy}\ \longleftarrow\
 D_{uy}+\frac{\mathbf 1_{u=s}-D_{ux}}{D_{sx}}D_{sy}.
\]
Indeed, the new coefficient of $x$ in the expansion of $y$
is $D_{sy}/D_{sx}$, and subtracting that multiple of $x$ gives
the other coefficients. Every change satisfies
$p(u)\le p(s)\le\ell(y)+1$, by
\eqref{ba:price}. Consequently all pivots later on the path are
unchanged, and the price inequalities persist. A used slot now has
an occupant with label $p(s)-1$ and cannot be used again in this phase.

Dead columns remain dead. Indeed, suppose that the exchange could
create a move from a dead $y$ to a slot $u$ of price $\ell(y)+1$.
The displayed formula forces $p(s)=p(u)$ and $D_{sy}\ne0$ before
the exchange. But $s$ was usable, contradicting the mark on $y$.
No change of occupant makes a previously unusable slot usable.

When all uncolored columns are dead, add one to $d_0$ and to the
labels of the columns that are not dead. Clear the marks.
For a formerly dead $x$, a nonzero coefficient in a slot of price
$\ell(x)+1$ had to be in a used slot or one with a dead occupant.
Its price therefore does not increase. All other prices increase by
at most one. This proves \eqref{ba:price} for the next phase.

\paragraph{The certificate.}
After $T$ phases reset the prices to the labels of the current
occupants. We have $d_0=T+1$. Put $U_i=\{x:\ell(x)\le i\}$.
For $0\le i<T$, each basis spans $U_i$ using only its occupants
in $U_{i+1}$, by \eqref{ba:price}. Dummies have higher label.
Let $n(T)$ denote the current number colored. The occupants in
$U_{i+1}$ have distinct indices across the $j$ bases. Every index
outside $U_{i+1}$ is colored, since uncolored indices have label
zero. Consequently
\[
 j\rho(U_i)\le n(T)-|E\setminus U_{i+1}|,\qquad
 f_j(U_i)\le n(T)+|U_{i+1}\setminus U_i|.
\]
The $T$ differences are disjoint. Choose $i$ minimizing their sizes
by counting labels. By \eqref{ba:weak},
$r_j-n(T)\le |E|/T$. At $T=q^{56}+q^{112}$ take $n_j=n(T)$
and $J_j=U_i$, proving \eqref{ba:near}. At $T=q^{56}$ the same
bound allows at most $2q^{344}$ further augmentations.
Each successful path has length $d_0$, since the prices along it
increase in unit steps from one to the dummy price.
There are at most $|E|$ successes in the first part, so the total
number of pivots is at most
\[
 2q^{400}(1+q^{56})+2q^{344}(1+q^{56}+q^{112})
 \le 10q^{456}.
\]

\paragraph{Cost.}
Both dimensions of $D$ are bounded by $N_0=q^{403}$.
Keep an explicit matrix and fewer than $q^{172}$ pending outer
products, appending one per pivot. One entry costs $O(q^{172})$
to read and a pivot row and column cost $O(N_0 q^{172})$.
In a phase each search call ends in a new dead mark or belongs
to a successful path. A successful-path column subsequently occupies
a used slot. A call keeps its place in the slot list while a child
is active and resumes at the next slot on failure. Thus $O(|E|)$
scans of the slot list suffice per phase. Scanning also pays for
the occupant, label and mark arrays and for the pivot factors. The
phase cost is $O(N_0^2q^{172})=O(q^{978})$.

Every $q^{172}$ pivots add the pending corrections to the explicit
matrix in a single rectangular product and empty the buffer.
Since $172<403/2$, Lemma~\ref{lem:mm} gives $\Op(q^{806})$
per product. The $\Op(q^{284})$ products and $O(q^{112})$ phases
fit the asserted bound. The final labels and coloring are read
directly from arrays.
\end{proof}

\Needspace{5\baselineskip}
\subsection{Combining nearby colorings}\label{ba:combine}

Start a round at the current point $t$ by taking a maximum numerical
pivot. Form $L,C,R$ as in Lemma~\ref{lem:shift}, restricting all
block indices to the allowed blocks. Let $E$ consist of both
coordinates of these blocks. We use the ranks and colorings of
$L$ with column set $E$. Compute the packings and cuts of
Lemma~\ref{ba:paint} for $0\le j<J$, where
\[
 J=3q^2+2,\qquad \eta=2\eta_0=4q^{288}.
\]

We need two sets $A\subseteq B$ such that $B$ has low rank, few
indices lie between $A$ and $B$, and the part outside $B$ can
almost all be colored even after taking the quotient by $B$.
For $0\le i<q^2$ consider
\[
 c=q^2+2i,\qquad B=J_c,\qquad U=J_{c+2},\qquad A=B\cap U.
\]
Submodularity of column rank, which follows from the dimension
formula for a sum of subspaces, gives
\begin{equation}\label{ba:submod}
 2\bigl(\rho(B\cup U)-\rho(B)\bigr)
 \le f_c(B)+f_{c+2}(U)-f_c(B\cup U)-f_{c+2}(A)
 \le 2\eta_0.
\end{equation}
The last inequality uses \eqref{ba:weak} and \eqref{ba:near}.
Since $f_c(B)-f_c(B\cup U)\le\eta_0$, we have
$|U\setminus B|\le(c+1)\eta_0$. The sum of $|B|-|U|$ over
the indices $i$ telescopes and is at most $|E|$. Hence by scanning
the sizes we can choose $i$ with
\begin{equation}\label{ba:thin}
 |B\setminus A|\le 2g+(3q^2+1)\eta_0,\qquad
 \rho(B)\le 2g+\eta_0.
\end{equation}
The rank bound holds for every $i$ since $c\rho(B)\le |E|+\eta_0$
and $c\ge q^2$. Fix the chosen $i$ and set $k=c+1$.

For a quotient by a set of columns, project along their span
onto a coordinate complement, using Lemma~\ref{lem:elim}.
Use the following three collections.
\begin{enumerate}
\item Restrict the $(k+1)$-coloring to $A$, obtaining $H_1,\ldots,H_{k+1}$.
Rearranging \eqref{ba:submod} and using $k+1=c+2$ gives
$f_{k+1}(A)-f_{k+1}(U)\le f_c(B)-f_c(B\cup U)\le\eta_0$.
Thus
\[
 f_{k+1}(A)\le f_{k+1}(U)+\eta_0\le n_{k+1}+2\eta_0 .
\]
Since at most $|E\setminus A|$ members of the coloring are outside
$A$, the sum of $\rho(A)-|H_i|$ over all $i$ is at most $2\eta_0$.
\item In $B\setminus A$ apply Lemma~\ref{ba:paint} with $k$ colors
in the quotient by $A$, obtaining $T_1,\ldots,T_k$. They cover
at least the quotient optimum minus $\eta_0$.
\item In $E\setminus B$ apply Lemma~\ref{ba:paint} with $k-1$
colors in the quotient by $B$, obtaining $D_2,\ldots,D_k$.
At most $\eta$ columns remain uncolored. In fact the original
$c$-coloring has $n_c$ members. Project each color to the
quotient by $B$ and keep an independent subset of full projected
rank. At least $n_c-c\rho(B)\ge |E\setminus B|-\eta_0$ remain
and all of these are outside $B$. Recoloring loses at most
another $\eta_0$.
\end{enumerate}

Make $k$ arrangements, omitting one of $H_2,\ldots,H_{k+1}$
in each. Assign $H_1$ to color one and the remaining $k-1$
sets, in order, to the other colors. Add $T_i$ to each color
$i$ and $D_i$ to each color $i\ge 2$. Each color is independent
by the successive quotient tests. The first color is always
\[
 F=H_1\cup T_1,\qquad
 |F|\le\rho(B),\qquad
 \rho(A\cup F)-\rho(F)\le \rho(A)-|H_1|\le 2\eta .
\]

Every arrangement has at least $r_k-4\eta$ members. To verify
this, any $k$-coloring has at most $|E\setminus B|$ members
outside $B$. Inside $B$ each color has size at most $\rho(A)$
plus the rank of its part in $B\setminus A$ in the quotient by $A$.
The sum of those projected ranks is at most the quotient optimum,
since one may select independent subfamilies separately.
The three losses above sum to at most $2\eta_0+\eta_0+\eta$,
which suffices. If $U_i$ is the set of unused indices of $A$ in
arrangement $i$, then
\begin{equation}\label{ba:spare}
 \bigcup_{i=1}^k U_i=A\setminus H_1 .
\end{equation}
Indeed, $H_1$ is always used, and each other $H_i$ is omitted once.

Let $D$ be the set of blocks having at least one coordinate in
$\bigcup_{i=2}^k D_i$. Designate one such coordinate per block
and keep its color. They are independent in each color even
modulo $B$. We have
\begin{equation}\label{ba:miss}
 \bigl|(E\setminus\langle D\rangle)\setminus A\bigr|
 \le |B\setminus A|+\eta .
\end{equation}

\Needspace{5\baselineskip}
\subsection{Two trials and the progress measure}\label{ba:round}

Allow shifts $Z=X(z)$ supported on $D$, using zero outside $D$.
Take a left inverse $E_F$ of $L_F$ and put
\[
 \Pi=I-L_FE_F,\qquad
 \bar C=C-C_FE_FL,\qquad
 \bar R=C_A-C_FE_F L_A .
\]
Run Lemma~\ref{ba:trial} first on $\Phi_1$, and if it gives an
upper bound, on $\Phi_2$, where
\begin{equation}\label{ba:two}
 \Phi_1(z)=LT_C(Z)R,\qquad
 \Phi_2(z)=(\Pi L)T_{\bar C}(Z)\bar R .
\end{equation}
Only the rows and columns of the internal matrices indexed by
$\langle D\rangle$ enter the trials. The designated columns in
each color stay independent under $\Pi$, since $F\subseteq B$.
The number of colors is $c\le 3r^{16}$.

We record exactly what the second trial measures. With $T=T_C(Z)$
let $L^z=L+LTC$ be the moved left terminal before any further
elimination, and put $P_z=L^z_F$. By interchanging the factors
inside a determinant of the form $\det(I+UV)$,
\begin{equation}\label{ba:det}
 \det(E_F P_z)=\det(I+E_F LTC_F)
             =\frac{\det(I-\bar C Z)}{\det(I-CZ)}.
\end{equation}
When both determinants on the right are nonzero let
$H=(E_F P_z)^{-1}$ and $\Pi_z=I-P_zHE_F$.
Then
\begin{equation}\label{ba:motion}
 \Pi_z L^z_A=\Pi L_A+\Phi_2(z).
\end{equation}
Indeed the inverse update for $I-\bar C Z=I-CZ+C_FE_FLZ$
gives $T_{\bar C}(Z)=T-TC_F HE_F LT$ and hence
$T_{\bar C}(Z)C_F=TC_F H$. Also $\Pi_z=\Pi-\Pi LTC_F H E_F$,
by $I-H=E_F LTC_F H$. Substitution gives \eqref{ba:motion}.

\paragraph{Two upper bounds.}
First give the variables on $D$ independent indeterminate shifts.
They are regular for both transfers since the denominators have
constant term one. By Lemma~\ref{lem:shift} the gain on $D$ is
$\rk\Phi_1$. By \eqref{ba:motion} and $\ker\Pi_z=\im P_z$,
\[
 \rk L^z_A\le |F|+\rk \Pi L_A+\rk\Phi_2
             \le |F|+2\eta+254g .
\]
After the additional pivots on $\Phi_1$ the left terminal is a
projection of $L^z$. Thus, by the shift formula again, the gain
from the remaining variables is at most
$\rk L^z_{E\setminus\langle D\rangle}$. Since the two sets of
shifts together range over all allowed variables, \eqref{ba:thin}
and \eqref{ba:miss} yield
\begin{equation}\label{ba:stop}
 \begin{aligned}
 \Delta
  &\le 254g+|F|+2\eta+254g+|B\setminus A|+\eta\\
  &\le 512g+16q^{288}+6q^{290}\le 534g .
 \end{aligned}
\end{equation}
Return the current point.

\paragraph{Preserving the colorings on a successful move.}
Suppose a trial succeeds at $z^0$. We select the \emph{new
values} $y_i$ on $D$ from the grid, so that the shifts are
$z_i=y_i-t_i$ on $D$ and zero elsewhere. The following determinant
conditions are imposed simultaneously.
\begin{enumerate}
\item At $y=t$ protect $\det(I-CZ)$. For every color $H'$ of every
original approximate coloring and every arrangement take a left
inverse $E_{H'}$ of $L_{H'}$ and protect
\[
 \det\bigl(I-(C-C_{H'}E_{H'}L)Z\bigr) .
\]
All these determinants are one there. Formula \eqref{ba:det}
with $H'$ in place of $F$ guarantees that $L^z_{H'}$ stays
independent.
\item Use the data $L^0,C^0,R^0$ of the successful trial.
At $y=t+z^0$ on $D$, select row and column sets $I_1,I_2$ of
a nonsingular minor of order $b$ of the transfer. This takes
two eliminations, first to find $b$ independent columns and
then to find $b$ independent rows on them. With $Z_D$ the
restriction to $D$, protect
\begin{equation}\label{ba:border}
 \det(I-C^0Z_D),\qquad
 \det\begin{pmatrix}
 I-C^0Z_D&R^0_{:,I_2}\\
 -L^0_{I_1,:} Z_D&0
 \end{pmatrix}.
\end{equation}
The second determinant is the first times the selected minor,
by block elimination.
\end{enumerate}

The original colorings use $\sum_{j=0}^{J-1}j$ colors in all,
and the arrangements use another $k^2$. This gives at most
$3+2J^2$ determinants. In the second trial we may use the original
$E_F$ wherever $H'=F$. Since even the successful minor has order
$b\le 2|D|$, every determinant has order $O(M)$. Each variable
occurs in at most two columns of each matrix, even after translation.
The sum of the degrees is $O(J^2 M)=O(M^2)$ by \eqref{ba:scale}.
Lemma~\ref{lem:merge} therefore applies. The chosen point keeps
the old pivot nonsingular and the successful transfer of rank
at least $b$. In particular, when the second trial succeeds,
\eqref{ba:motion} applies at the chosen shift.

\paragraph{Progress.}
Write $r_j^\star$ for the packing numbers of $L^z$, before
additional elimination. We have $r_j^\star\ge r_j-\eta$ for
$0\le j<J$ by the protected approximate colorings. For the first
trial, success gives an actual rank gain
$s'=\rk\Phi_1(z)\ge b$. In the second case,
\[
 \sum_{i=1}^{k}\rk \Pi_z L^z_{U_i}
 \ \ge\ \rk\Pi_z L^z_A
 \ \ge\ \rk\Phi_2(z)-\rk\Pi L_A\ \ge\ b-2\eta .
\]
The first inequality follows from \eqref{ba:spare} and
$\Pi_z L^z_F=0$. In arrangement $i$ we can add
$\rk\Pi_z L^z_{U_i}$ unused columns to its first color $F$.
Indeed, independence of their projections gives independence
together with $F$. The arrangements can be enlarged separately,
so
\[
 k r_k^\star\ge k(r_k-4\eta)+b-2\eta,\qquad
 r_k^\star\ge r_k+b/J-6\eta .
\]

In both cases let $s'=\rk\Phi_1(z)$ and take the additional
pivots of order $s'$. They project the left terminal by a map
of nullity $s'$, by Lemma~\ref{lem:shift}. A color can lose at
most $s'$ columns when choosing an independent projected subset.
The next round therefore has
\[
 s_{\rm new}=s+s',\qquad r'_j\ge r_j^\star-js' .
\]
This holds even if a different maximum pivot is selected anew.
The column ranks of the resulting left terminal are the ranks
of the original factor columns modulo the image of the evaluated
pencil, independently of the pivot.

Define
\begin{equation}\label{ba:potential}
 \Psi=2J\left[
    \left(1+\sum_{j=0}^{J-1}j\right)s+\sum_{j=0}^{J-1}r_j
       \right] .
\end{equation}
In the first case $s'\ge b$ and in the second $s'\ge0$
with the gain in the $k$-color packing estimated above. Hence
\[
 \Psi'-\Psi
 \ge 2J\left(s'+\sum_{j=0}^{J-1}(r_j^\star-r_j)\right)
 \ge 2b-2J(J+6)\eta\ge b .
\]
Indeed $J\le4q^2$ and $\eta=4q^{288}$ imply
$2J(J+6)\eta\le320q^{292}\le b$. The algorithm need never
compute the exact $r_j$ or the potential. Since $s\le4M$ and $r_j\le2m$,
$0\le\Psi\le4MJ^3+8MJ\le2304r^{3248}$. Including the final stopping round,
at most $2305r^{816}$ rounds suffice.

\paragraph{Round cost.}
There are $O(q^2)$ calls of Lemma~\ref{ba:paint}, of total
cost $\Op(q^{1095})$. Use indicator arrays to form intersections,
quotients' index lists and all the color sets, scanning at most
$O(J^2)$ times over $O(M)$ positions. Left inverses, quotient maps,
pivoting, forming determinant data and the merge together cost
$\Op(J^2 M^{9/4})$, by Lemmas~\ref{lem:mm}, \ref{lem:elim}
and \ref{lem:merge}. Counting the two trials, the cost per round
is $\Op(r^{8768})$. Thus the total cost is
\[
 \Op(r^{816+8768})=\Op(r^{9584})=\Op(M^{599/200}),
 \qquad g=O(M^{199/200}).
\]
It remains to prove the trial bound and to check heights.

\Needspace{5\baselineskip}
\subsection{A trial with a small moving support}\label{ba:windows}

We now prove Lemma~\ref{ba:trial}. The procedure has a current
point $x$ and uses local tests to find a further increase of
$\rk\Phi(x)$. An increase changes the internal matrix. Repeating
all work on the new matrix would cost too much. We shall retain
row spaces from the successful tests at earlier points, and
bound the effect of \emph{all} changes by a common space of
small dimension. The following integer parameters separate the
dimensions of the tests.
\begin{center}
\begin{tabular}{ll}
\toprule
Number of layers in the tests & $d=r^{16}$\\
Rows in a chunk of $L^0$, number of chunks
  & $u=r^{2880},\quad c_0=r^{321}$\\
Blocks in a panel, number of panels
  & $h=r^{2461},\quad e=r^{739}$\\
Bound on the number of coordinates moved
  & $w=2bda\le6r^{2464}$\\
Dimension bound for small square products
  & $H=r^{2478}$\\
\bottomrule
\end{tabular}
\end{center}
Chunk and panel sizes are upper bounds. Empty parts can be
omitted, since $uc_0\ge4M$ and $he\ge m$.

\paragraph{Quotients.}
Start with $x=0$ and $W=\varnothing$, where $W$ contains both
coordinates of each block already used for a move, including
blocks on which a chosen shift happens to be zero. Each move
will use at most $da$ fresh blocks, and there will be at most
$b$ moves. Thus $|W|\le w$. An epoch $\tau$ will refer to one
run of the tests with fixed point and current row chunk.

For any column space $\mathcal B$ with basis matrix $B$,
choose a set $J_0$ of coordinates whose restriction $E_{J_0}$
is an isomorphism on $\mathcal B$. The quotient projection is
\begin{equation}\label{ba:projection}
 P=I-B(E_{J_0} B)^{-1}E_{J_0} .
\end{equation}
It is uniquely specified by $v-Pv\in\mathcal B$ and
$(Pv)_{J_0}=0$. To insert a vector $v$ into $\mathcal B$,
put $y=Pv$. If $y=0$ do nothing. Otherwise choose $i$ with
$y_i\ne0$, append $i$ to $J_0$ and set
\begin{equation}\label{ba:projupdate}
 P\ \longleftarrow\ P-yP_{i,:}/y_i .
\end{equation}
The new map satisfies the two required properties, since $y$
belongs to the enlarged space and vanishes on the old pivots.

Take such projections $M_\tau,N_\tau$ modulo $\im L^0_W$
and $\im (R^0_W)\T$, respectively. Denote their growing pivot
sets by $Y,Z_R$. Put $S=T_{C^0}(X(x))$. Its support lies
in $W\times W$, so the columns and transposed rows of
$F_x=\Phi(x)$ lie in the respective spaces. Consequently
\[
 \rk F_x=\rk (F_x)_{Y,Z_R},\qquad
 (F_x)_{Y,Z_R}=L^0_{Y,W} S_{W,W} R^0_{W,Z_R}.
\]
We use a selected inverse $Q_x$ from the small matrix, extending
it by zeros outside $Z_R\times Y$. In particular $F_xQ_x F_x=F_x$.

\paragraph{The residual measured in the quotients.}
Use the matrices
\begin{equation}\label{ba:state}
 \begin{aligned}
 C^{[x]}&=C^0+C^0SC^0,&
 L^{[x]}&=L^0+L^0SC^0,&
 R^{[x]}&=R^0+C^0SR^0,\\
 C^\tau&=C^{[x]}-R^{[x]} Q_x L^{[x]},&
 L^\tau&=M_\tau L^0,& R^\tau&=R^0N_\tau\T .
 \end{aligned}
\end{equation}
For a fresh shift $Z=X(z)$ at which both $I-C^{[x]}Z$
and $I-C^\tau Z$ are nonsingular, $x+z$ is regular and
\begin{equation}\label{ba:gain}
 \begin{aligned}
 \rk\Phi(x+z)-\rk F_x&=\rk B_\tau(Z),\\
 B_\tau(Z)&=(I-F_x Q_x)L^{[x]} T_{C^\tau}(Z)
                        R^{[x]}(I-Q_x F_x).
 \end{aligned}
\end{equation}
Indeed, by the shift identity in Lemma~\ref{lem:shift},
$\Phi(x+z)=F_x+L^{[x]}T_{C^{[x]}}(Z)R^{[x]}$ and
$I-C^0(X(x)+Z)=(I-C^0X(x))(I-C^{[x]}Z)$. In the matrix
\[
 \begin{pmatrix}
 I-C^{[x]}Z&R^{[x]}\\ -L^{[x]}Z&F_x
 \end{pmatrix}
\]
eliminate the top left part to get $\Phi(x+z)$. Alternatively,
eliminate the pivot of $F_x$ first. The four blocks become
$I-C^\tau Z$, $R^{[x]}(I-Q_x F_x)$,
$-(I-F_xQ_x)L^{[x]}Z$ and zero, with zero rows and columns
at eliminated indices understood. Eliminating the new top left
block gives \eqref{ba:gain}.

Since $M_\tau$ kills the columns of $L^0_W$ and $N_\tau$
the transposed rows of $R^0_W$, we have
\begin{equation}\label{ba:measured}
 M_\tau B_\tau(Z)N_\tau\T=L^\tau T_{C^\tau}(Z)R^\tau .
\end{equation}
These projections lose at most $2w$ in rank. We need two further
facts about changes over time. First, $\im R^\tau$ can only
shrink, since $\im N_\tau\T=(\ker N_\tau)^\perp$. Here and below
orthogonal complements use the coordinate bilinear pairing.
Second, for all $\sigma\le\tau$,
\begin{equation}\label{ba:common}
 \row(C^\tau-C^\sigma)\subseteq\row J_*,
 \qquad J_*=\begin{pmatrix} C^0_{W,:}\\ L^0_{Y,:}\end{pmatrix},
 \qquad \rk J_*\le2w ,
\end{equation}
using the sets $W,Y$ in epoch $\tau$. In fact each correction
to $C^0$ in \eqref{ba:state}, including every earlier correction,
is a left multiple of this single $J_*$. We shall use $C^\tau$
through its restricted submatrices and its action on sparse
columns.

\Needspace{5\baselineskip}
\subsection{Keeping the groups small}\label{ba:keys}

If $D$ is empty or either outer dimension is zero we can return
the upper bound immediately. Otherwise inject the blocks into
\[
 [r^{2560}]\times [r^{320}]\times [r^{320}],
 \qquad i\longmapsto (\alpha_i,\beta_i,\gamma_i) ,
\]
for example in lexicographic order. Use two keys
\[
 \kappa_0(i)=(\alpha_i,\beta_i),\qquad
 \kappa_1(i)=(\alpha_i,\gamma_i)
\]
with values in $[u]$. Each key value is shared by at most
$r^{320}$ blocks, and the two together identify the block.

For each color $\lambda$ and $\nu=0,1$, construct a linear map
sending the designated column of each block $i$ of that color
to the coordinate vector $e_{\kappa_\nu(i)}$. Take a left inverse
on those columns and multiply it on the left by the prescribed
unit columns. Apply this fixed map to $L^0$ to form a table.
In each of the $2a$ tables separately, project modulo the span
of the table's columns in $W$ as in \eqref{ba:projection}. Stack
these projected tables vertically.

Initially every block forms a singleton group. At each epoch
discard an entire old group if some block $i$ in it has
$\kappa_\nu(i)$ in the pivot set of a table for key $\nu$.
A discarded group keeps its members and is never used for a
future move. In the two tables for its own color the designated
column of any surviving block is still the original pair of unit
vectors, since their pivot coordinates vanish. In particular all
blocks in $W$ have been discarded, as their table columns vanish.

Group surviving blocks by proportionality of their designated
columns in the stack. Two distinct blocks of the same color
cannot be proportional, so every group has at most $a$ blocks.
Every subsequent quotient map factors through the previous one,
by inclusion of their kernels. Thus old proportions persist
among survivors and groups only merge. The total number $d_*$
of discarded blocks satisfies
\begin{equation}\label{ba:discard}
 d_*\le 2a\cdot w r^{320}\cdot a\le108r^{2816}.
\end{equation}
Indeed each of the $2a$ tables has at most $w$ pivot coordinates
over the whole trial, each affecting at most $r^{320}$ blocks,
and each affected block can cause the loss of at most one
group of size at most $a$.

Split the rows of $L^0$ consecutively into chunks of at most $u$
rows. Take the current chunk and project modulo the span of its
own columns in $W$. Append it below the stack to obtain the
matrix $\widehat L$. This extra chunk is used only for measurement.
The groups are always determined by the $2a$ projected key tables.
Each component of $\widehat L$ is of the form $D_0 L^0$
with $D_0 L^0_W=0$. Thus $D_0=D_0 M_\tau$ by
\eqref{ba:projection} and $\widehat L$ is a left multiple of
$L^\tau$.
Every surviving block has a nonzero designated column, and
the designated columns of any two blocks in different surviving
groups are independent. We can thus apply the group separation
and passage between groups of Lemma~\ref{lem:structure} to
$\widehat L$ on any union of surviving groups.

\Needspace{5\baselineskip}
\subsection{Retained row spaces and a search through the layers}\label{ba:trace}

For each layer $j=1,\ldots,d$ maintain a row space $V_j$,
initially zero, on the $2|D|$ coordinates. Let $V_0$ always
be the whole row space. Each $V_j$ grows with time, is a direct
sum over the current groups, and satisfies
\begin{equation}\label{ba:nest}
 V_j\subseteq V_{j-1},\qquad
 \im Z_{j-1}\subseteq \im Z_j,\qquad
 \im Z_j=V_j^\perp .
\end{equation}
By the direct sum, we may take each column of $Z_j$ supported
on just one group. In particular $Z_0=0$. For fixed $j$ the
space $\im Z_j$ shrinks as rows are inserted into $V_j$.

\paragraph{One test.}
At each epoch start at layer one, proceeding to the next layer
only if all groups have passed. For a surviving group $G$ write
$\bar G=D\setminus G$ and set
\begin{equation}\label{ba:test}
 \begin{aligned}
 A_{G,j}&=\left[\, R^\tau_G,\quad
       C^\tau_{G,\bar G}(Z_{j-1})_{\bar G,:}\,\right],\\
 T_G(\xi)&=T_{C^\tau_{G,G}}(X(\xi)),\\
 \mathcal A_{G,j}&=\{v:v T_G(\xi) A_{G,j}=0
\ \text{identically in }\xi\}.
 \end{aligned}
\end{equation}
Here $v$ ranges over constant rows of length $2|G|$. For the
coordinate restriction $\operatorname{pr}_{\bar G}$ we have
\[
 \im A_{G,j}=\im R^\tau_G+
       C^\tau_{G,\bar G}\operatorname{pr}_{\bar G}(V_{j-1}^{\perp}).
\]
Thus $\mathcal A_{G,j}$ is independent of the choice of generators
in $Z_{j-1}$. During the scan of layer $j$ only $V_j$ receives
new rows. The space in this display stays fixed even when we
repeat a test or use different generators in different panels.
The test passes if the rows of $\widehat L_G$ belong to
$\mathcal A_{G,j}$. On a pass insert \emph{all} of
$\mathcal A_{G,j}$, extended by zeros off $G$, into $V_j$.
For a discarded group insert all its coordinate rows and
count it as passed. For the test on a surviving group take a
basis of actual columns of $A_{G,j}$, keeping their origins.
Lemma~\ref{lem:reach} yields a matrix $Y_G$ with at most $2|G|$
columns such that $\mathcal A_{G,j}=\{v:vY_G=0\}$. Each nonzero
column is a value $T_G(\xi)b_0$ with a regular point $\xi$
and a selected input column $b_0$. Thus the test and the choice
of a row of $\widehat L_G$ on failure use $\widehat L_G Y_G$.

The direct sums are preserved by group mergers and insertions.
For the nesting in \eqref{ba:nest}, at layer one the inclusion
is automatic. At $j>1$ layer $j-1$ has passed in the current
epoch. Its input space on $G$ is contained in the present one
because $\im Z_{j-2}\subseteq\im Z_{j-1}$. Its annihilating
rows, already in $V_{j-1}$, contain $\mathcal A_{G,j}$. For a
discarded group its coordinate rows have already been inserted
at layer $j-1$. This proves the inclusion after each insertion.
In particular even the work in an unfinished layer is retained.

\paragraph{Tracing a failure.}
If the test fails, choose a row $v$ of $\widehat L_G$ and an
input column on which $vT_G(\xi)$ is nonzero at a regular point.
If this is a column of $R^\tau_G$, stop the trace. Otherwise,
since the columns of $Z_{j-1}$ have single-group support,
there is a different surviving group $G'$ and a column $z_{G'}$
supported there with
\begin{equation}\label{ba:step}
 v'=vT_G(\xi) C^\tau_{G,G'},\qquad v'z_{G'}\ne0.
\end{equation}
Indeed $j>1$ and discarded groups have full row space at the
previous layer. If $v'$ belonged to $\mathcal A_{G',j-1}$, its
extension by zeros would be in $V_{j-1}$ and would annihilate
the selected column of $Z_{j-1}$, contradicting \eqref{ba:step}.
Recreate the preceding test on $G'$ with $v'$ as the row to
test. The spaces used as its inputs have not changed since
that layer passed. Continuing this way reaches $R^\tau$ after
visiting at most $d$ groups, possibly with repetitions.

\paragraph{From the trace to an increase.}
Let $U$ be the union of the visited groups. We claim
\begin{equation}\label{ba:visited}
 \widehat L_U T_{C^\tau_{U,U}}(X_U) R^\tau_U\ne0
\quad\text{as a rational matrix}.
\end{equation}
Suppose instead that it vanishes. Let $\mathcal N$ consist of
all constant columns $f$ for which
$\widehat L_U T_{C^\tau_{U,U}}(X_U) f=0$. It contains every
column of $R^\tau_U$. For a group $G$ let $\iota_G$ insert
a column in $G$ with zeros elsewhere on $U$. By
Lemma~\ref{lem:structure}, for $f\in\mathcal N$ we have
\[
 \iota_{G'} f_{G'}\in\mathcal N,\qquad
 \iota_G C^\tau_{G,G'}T_{G'}(\zeta) f_{G'}\in\mathcal N
 \quad(G'\ne G)
\]
for all regular $\zeta$. The second inclusion follows by moving
only the group $G'$ in the first column and using the lemma
for passage from $G'$ to $G$.

The first row $v$ in the trace has
$vT_G(\xi)f_G=0$ for every $f\in\mathcal N$ and every regular
$\xi$, by setting all variables off $G$ to zero. Substituting
the second column above gives $v'T_{G'}(\zeta)f_{G'}=0$
for the next row \eqref{ba:step}. The property propagates to the
last row, contradicting its nonzero test on a column of $R^\tau$.
This proves \eqref{ba:visited} without requiring the individual
witness points along the trace to be compatible.

Choose a basis from the columns of $R^\tau_U$. Equation
\eqref{ba:visited} remains true on these at most $2|U|$ columns,
since every omitted column is their constant linear combination.
Since $|U|\le da$, use Lemma~\ref{lem:reach} on $U$ with this
basis and multiply the returned columns by $\widehat L_U$. A
nonzero entry gives a regular point and the original right column
witnessing it. Merge the denominator and the bordered
determinant for this entry, as in \eqref{ba:border}, at that
point with the determinant of $I-C^{[x]}_{U,U}X_U$ at zero.
By Lemma~\ref{lem:merge} this gives a grid shift $z$ on $U$,
zero outside, preserving all three conditions.
Since $\widehat L$ factors through $L^\tau$, equations
\eqref{ba:measured} and \eqref{ba:gain} show that $x+z$ is
regular and $\rk\Phi(x+z)\ge\rk\Phi(x)+1$.

\paragraph{Order of the tests.}
After an increase replace $x$ by $x+z$ and add $\langle U\rangle$
to $W$. These are fresh coordinates, so all entries of $x$ are
zero or grid values. Restart at layer one with the same row
chunk, updating the quotients and groups. If all layers pass,
go to the next chunk without changing $x$. Keep all $V_j$
in either case. Stop on completing $b$ increases, which gives
the required witness, or on passing the last chunk. There are
at most $b+c_0$ epochs in total.

\Needspace{5\baselineskip}
\subsection{A rank bound from tests performed at different points}\label{ba:ledger}

Suppose the last chunk passes. Use $L_*,C_*,R_*$ for the
final $L^\tau,C^\tau,R^\tau$ and use $V_j,Z_j$ without epoch
indices for their final values. Let $X$ have independent
indeterminates on the final surviving blocks and zero elsewhere.
Work over their rational function field and put
\[
 Y_*=T_{C_*}(X)R_*,\qquad \delta=\rk(L_*Y_*).
\]
When a row chunk passed, its projected rows were inserted
in every layer. In fact their restrictions to each group passed
the test, and the spaces on discarded groups were full. The
projected rows thus still belong to every $V_j$. Undoing the
projection \emph{used at that time} costs at most $w$ in rank
for the chunk, since $I-P$ in \eqref{ba:projection} has rank
at most $w$. Stacking the original chunks and multiplying by
the final $M_\tau$ gives
\begin{equation}\label{ba:chunk}
 \rk (L_*Z_j)\le c_0 w\qquad (0\le j\le d).
\end{equation}

Fix $1\le j\le d$ and put $Z=Z_{j-1}$. Collect, for the
argument only, the rows inserted into $V_j$, writing them as
matrices $Q_i$ by group and time of insertion. Their vertical
stack has rank $\dim V_j$. Let $C_i$ be the then current
internal matrix $C^\tau$ and let $D_i$ agree with $C_i$ inside
that group and be zero elsewhere. We have
\begin{equation}\label{ba:historical}
 Q_iZ=0,\qquad Q_i T_{D_i}(X)R_*=0,\qquad
 Q_i T_{D_i}(X)(C_i-D_i)Z=0.
\end{equation}
The first follows from $V_j\subseteq V_{j-1}$. For the others, both $\im R_*$
and $\im Z$ are contained in their counterparts at insertion.
The test \eqref{ba:test} annihilates these two inputs after
restriction to the old group, with $C_i-D_i$ supplying exactly
the columns from outside. Only this restriction matters because
$Q_i T_{D_i}(X)$ is supported on the old group.
Specializing any of its variables to zero is legitimate since the
denominator has constant term one. Rows inserted for discarded
groups have $Q_i T_{D_i}(X)=0$.

Stack the matrices
\[
 B_i=Q_i(I-XD_i)^{-1}(I-XC_*)
\]
vertically into $B$. Evaluation at zero gives the stack of
$Q_i$, so $\rk B\ge\dim V_j$. Moreover, $BY_*=0$ by
$(I-XC_*)Y_*=XR_*$ and \eqref{ba:historical}. Writing
$C_*-C_i=P_iJ_*$ by \eqref{ba:common}, we obtain
\[
 B_i Z
 =Q_i Z-Q_i T_{D_i}(X)(C_*-D_i)Z
 =-Q_i T_{D_i}(X)P_i J_* Z .
\]
The right factor $J_*Z$ is common to every insertion, so
$\rk(BZ)\le 2w$ independently of the number of earlier epochs.

Apply $B$ and $L_*$ separately to $\mathcal S=\im Y_*+\im Z$.
Since $BY_*=0$, and since $\mathcal S\cap\ker L_*$ contains
$\im Z\cap\ker L_*$, we have
\[
 \delta+\rk Z-\rk (L_* Z)\le\dim\mathcal S
 \le 2|D|-\rk B+\rk(BZ).
\]
Using \eqref{ba:chunk} and $\rk Z=2|D|-\dim V_{j-1}$ yields
\[
 \delta\le \dim V_{j-1}-\dim V_j+2w+c_0w .
\]
Sum over all $d$ layers and divide by $d$ to obtain
$\delta\le 2m/d+2w+c_0w$.

Take these indeterminate shifts from the final point $x$.
They are regular in \eqref{ba:gain} because the relevant
determinants have constant term one. Equations \eqref{ba:gain}
and \eqref{ba:measured} show that restoring the two projections
and the selected pivot costs at most $2w+\rk F_x\le3w$ in rank.
Finally assign independent shifts to the discarded blocks as well.
The increase in rank is at most $2d_*$, by the identity
\[
 T_{C^0}(X_1)-T_{C^0}(X_2)
  =(I-X_1 C^0)^{-1}(X_1-X_2)(I-C^0 X_2)^{-1} .
\]
Here $X_1,X_2$ include the final point and differ only on the
discarded blocks. Translation of the independent variables
does not change the generic rank. With \eqref{ba:discard} this gives
\begin{equation}\label{ba:trialstop}
 \rk_{\K(z)}\Phi(z)\le 2m/d+5w+c_0w+2d_*
 \le (2+30+6+216)r^{3184}=254g .
\end{equation}
This proves the alternatives in Lemma~\ref{ba:trial}.

\Needspace{5\baselineskip}
\subsection{Restricting each layer to a small number of columns}\label{ba:panel}

We next bound the cost of implementing the trial. In
\eqref{ba:test} the second input can have $2|D|$ columns.
Reading them all separately for every group in every epoch is
too expensive. We next construct shared sets of column indices
that preserve the exact input spaces and also preserve the
origin of each column needed for tracing.

Partition the blocks once into at most $e$ panels of at most
$h$ blocks. In a panel, visit its blocks and test their current
groups, allowing repeated tests. Let $B$ denote the coordinates
of all groups meeting the panel. Include the discarded groups.
Then $B$ grows with time and $|B|\le 2ha$. The following
computations are shared by all groups visited within the panel
in one layer.

\paragraph{Input columns from the previous layer.}
Put $V=V_{j-1}$, and maintain a pivot set $J'$ for the row space
\begin{equation}\label{ba:prime}
 V'=V+\row
 \begin{pmatrix}
 C^0_{B\cup W,:}\\ L^0_{Y,:}\\ I_{B,:}
 \end{pmatrix}.
\end{equation}
Here the last array consists of coordinate rows. Restriction
to $J'$ is injective on $V$. Choose $J\subseteq J'$ giving an
isomorphism on $V$, doing this one group at a time by the
direct sum. Specifically, on each group take a row basis of $V$
restricted to that group, choose independent columns on $J'$
of full row rank, and take the union of their indices.
Use \eqref{ba:projection} with kernel $V\T$ and pivot set $J$,
writing $P$ for this projection. It is block diagonal over the
groups. We may take $Z_{j-1}=P\T$ since its image is $V^\perp$.
The chosen representative of this image may vary between panels.

For a group $G$ visited here, form $A$ from $C^\tau_{G,:}$
by zeroing the columns in $G$. By \eqref{ba:state} and the
presence of $I_{B,:}$, $\row A\subseteq V'$. Each row of
$AP\T$ differs from the corresponding row of $A$ by an element
of $V$ and vanishes on $J$. Therefore restriction to
$J'\setminus J$ is injective on $\row(AP\T)$. It follows that
the columns of $AP\T$ indexed by $J'\setminus J$ span its entire
column space. Furthermore
\begin{equation}\label{ba:width}
 |J'\setminus J|\le 2|B|+|W|+|Y|\le H .
\end{equation}
Thus we compute $C^\tau_{B,:}(P\T)_{:,J'\setminus J}$ once.
For the rows in $G$, zero the columns indexed in $G$ and keep
all others. This gives the required columns of $AP\T$ since a
column of $P\T$ is supported on the group of its index.
This group is also the origin used in \eqref{ba:step}.
At $j=1$, $V$ is full and no such columns are needed.

\paragraph{Input columns from the right terminal.}
For each panel also maintain a pivot set $J_R$ for
$\row R^0_{B\cup W,:}$. The rows of $R^\tau_B$ belong to this
space. Hence $R^\tau_{B,J_R}$ has the same rank as $R^\tau_B$
and its columns span $\im R^\tau_B$. With $Q_R$ a selected inverse of $R^0_{W,Z_R}$,
\begin{equation}\label{ba:right}
 R^\tau_{B,J_R}
 =R^0_{B,J_R}-R^0_{B,Z_R} Q_R R^0_{W,J_R}.
\end{equation}
Indeed, before restriction, the right side subtracts a linear
combination of rows of $R^0_W$ so as to vanish on $Z_R$.
This characterizes multiplication by $N_\tau\T$.
Here $|J_R|\le |B|+|W|\le H$.

\paragraph{Computing the needed parts of the internal matrix.}
For the two computations of $C^\tau_{B,B}$ and
$C^\tau_{B,:}(P\T)_{:,J'\setminus J}$, let $K$ be respectively
the inclusion of the coordinates $B$ or the indicated columns of
$P\T$. Put $S_W=S_{W,W}$ and $Q=(Q_x)_{Z_R,Y}$.
Expanding \eqref{ba:state} gives
\begin{equation}\label{ba:small}
 \begin{aligned}
 C^\tau_{B,:} K
  ={}& C^0_{B,:}K+C^0_{B,W}S_W(C^0_{W,:}K)\\
    &-(R^0_{B,Z_R}+C^0_{B,W}S_W R^0_{W,Z_R})
       Q (L^0_{Y,:}K+L^0_{Y,W}S_W(C^0_{W,:}K)).
 \end{aligned}
\end{equation}
Compute the three products with $K$ first. Its columns have
at most $2a$ entries to read, so these products cost $O(H^2a)$.
All other matrices in the formula, in \eqref{ba:right}, and in
the computations of $S_W$ and $Q$ have both dimensions at most
$H$. A constant number of products and eliminations suffices.
Taking other small row and column sets in this formula also
allows us to read $C^\tau_{G,G'}$ in \eqref{ba:step}, even
when the two groups meet different panels.

\Needspace{5\baselineskip}
\subsection{Table maintenance and the cost of a trial}\label{ba:cost}

\paragraph{The two terminal quotients.}
The full projections $M_\tau,N_\tau$ need not be updated as
dense square matrices. For each keep the basis columns, pivot
rows and inverse in \eqref{ba:projection}. Test a new column
by a matrix-vector product. If independent, the new pivot
submatrix is the previous one bordered by one row and one
column. Its inverse follows by eliminating the old part and
inverting the scalar $y_i$ in \eqref{ba:projupdate}.
This costs $O(Mw+w^2)$ per insertion and
$O(Mw^2+w^3)=O(r^{8128})$ over the trial.

Constructing the $2a$ fixed maps and tables of
Section~\ref{ba:keys} costs $\Op(a r^{7200})$ by
Lemmas~\ref{lem:mm} and \ref{lem:elim}, since the dimensions
are $O(r^{3200})$. When a chunk changes, its quotient table
can be built from scratch with the same square bound
$\Op(r^{7200})$ per chunk. For each added coordinate of $W$
update every current projected table of at most $u$ rows by
\eqref{ba:projupdate}, using the residual column already in
the table and the pivot row of the table. The cost is
\[
 O\bigl((2a+1)uMw\bigr)=O(r^{8560})
\]
over all such additions.

\paragraph{Finding the groups.}
Prepare a directory indexed by the two keys, initialized with
empty entries, in $O(u^2+m)$ operations. Store each block at
its unique address. At each epoch mark the pivot coordinates
in each table and scan the old groups for discards.
For a surviving designated column and a proposed color, find
the first nonzero entry in each of the two tables for that color.
If either is absent there is no proportional surviving column
of that color. Otherwise, any such column must have these
two keys, so the directory gives at most one candidate.
Check its color and survival, then compare for proportionality
entry by entry in the $2a$ key tables, using one nonzero entry
to fix the ratio. This finds all group members in
\[
 O(mua^2+ua)=O(r^{6112})
\]
per epoch, including the cost of writing group lists and
removing duplicates by scanning the lists of length at most $a$.

\paragraph{Projections shared by a panel.}
Within each $V_j$ store a basis of inserted rows in each group,
keeping only independent additions, as checked by elimination
on that group. Upon merging groups simply concatenate their
bases with the appropriate zero extensions, at a cost of at
most $O(dM(1+a)^2)$ per epoch over all groups and layers.
For \eqref{ba:prime} maintain, for every panel and layer, the
projection with kernel $(V')\T$ applied to the fixed array
\[
 \big[\, (C^0)\T,\ (L^0)\T,\ I\,\big].
\]
When $B,W,Y$ grow, the new rows of \eqref{ba:prime}, transposed,
are columns of this array. Whenever a row increases $V_{j-1}$,
send it once to every panel for layer $j$. Merging groups makes
no such addition. At layer one $Z_0=0$, so the table for $V'$
can be omitted. A transmitted row is supported on at most $2a$
coordinates, so its projected
transpose is a linear combination of at most $2a$ projected
unit columns. Only independent additions to $V$ need be sent
because all panels already contain the preceding space.
Test the received residual and use \eqref{ba:projupdate} when
nonzero, recording the pivot. For the right side maintain the
projection modulo the transposed rows of $R^0_{B\cup W,:}$
on the array $(R^0)\T$ the same way, recording $J_R$.
For the final witness of each epoch also keep one shared table
$N_\tau(R^0)\T$. Its incoming vectors are the transposes of the
rows of $R^0$ as their indices enter $W$. Start with $(R^0)\T$,
and use exactly the order and pivots of the updates to $N_\tau$.
There are at most $2m$ such vectors over the whole trial.

For a fixed table, the total number of incoming vectors over
all epochs is $O(M)$. Indeed $B,W,Y$ grow monotonically, so
each relevant index is added at most once per list, and
$\dim V$ increases by at most $2m$ in total.
The updates can therefore be batched. Bound both dimensions
and the number of vectors by $O(r^{3201})$. Store an explicit
table and fewer than $r^{1592}$ pending outer products from
\eqref{ba:projupdate}. Each entry read uses $O(r^{1592})$
operations. For an incoming vector read at most $2a$ columns,
form and scan the residual, and if necessary read a pivot row
and append two factors. The total for these accesses per table
is bounded by
\[
 O\bigl(r^{3201}r^{3201+16+1592}\bigr)=O(r^{8010}).
\]
When the buffer fills, add its corrections to the table by
one product. Lemma~\ref{lem:mm} applies with
$1592<3201/2$, giving even $\Op(r^{6402})$ per product.
Allow $\Op(r^{6404})$ including explicit writes, initialization
and resetting the count. There are $O(r^{1609})$ products
per table. Over the $O(ed)$ tables, the resulting cost is
\begin{equation}\label{ba:maint}
 \Op\bigl(r^{739+16}(r^{8010}+r^{1609+6404})\bigr)
  =\Op(r^{8768}) .
\end{equation}

To determine which indices to add, mark the fixed panel
members, $W$ and $Y$ in indicator arrays. Visit the group of
each panel member to mark $B$, and scan the arrays to compare
with the previous sets. This requires $O(M+ha)$ operations per
panel per epoch even with repeated visits. It is included in the
following bound for the tests. Only the pivot lists of the
shared projections are needed at readout.

\paragraph{One panel at one layer.}
Form the indicator array of $J'$ once. Choosing $J$ and
computing the projection $P$ group by group costs at most
$O(M(1+a)^3)$ by ordinary elimination, with each block of
$P$ stored separately. This also pays for listing the at most
$H$ sparse columns and forming the index arrays for the panel.
Equations \eqref{ba:right} and \eqref{ba:small} cost
$\Op(H^{9/4}+H^2 a)$.

After restriction to the two panel lists, one group has at
most $2a$ input rows and $2H$ input columns.
Compress to actual independent columns in $O(Ha^2)$ by ordinary
elimination. Apply Lemma~\ref{lem:reach} in $\Op((1+a)^6)$,
multiply by the at most $(2a+1)u$ measurement rows, and scan
the result in $O((2a+1)u a^2)$ operations. The local elimination
for an annihilator basis and for its independent additions to
$V_j$ costs $O((1+a)^3)$. Identifying the positions of group
coordinates in $B$ and retrieving the appropriate rows also
fits these bounds, even by scanning $B$ per group coordinate.
Altogether this is $\Op(r^{2930})$ per group visit. There are
at most $h$ visits in the panel. Consequently the total is
\begin{equation}\label{ba:panelcost}
 \Op\bigl(M(1+a)^3+H^{9/4}+H^2a+h r^{2930}\bigr)
 \ \le\ \Op(r^{5578}),
\end{equation}
since $2478\cdot 9/4=5575.5$ and $2461+2930=5391$.

\paragraph{Tracing, moving and summation.}
Recreate at most one panel per layer during a trace.
For \eqref{ba:visited} read all of $R^\tau_U$ by extracting
the corresponding columns of $N_\tau(R^0)\T$. Including the
pending corrections, this costs
$O(M(1+|U|)r^{1592})=O(r^{4824})$.
Compress these right columns in $O(M(1+|U|)^2)$, read
$C^\tau_{U,U}$ and $C^{[x]}_{U,U}$ by \eqref{ba:small},
and run the local test and merge on at most $da\le3r^{32}$
blocks. This last witness calculation costs $\Op(r^{5578})$,
including multiplication by the measurement rows. The earlier
group tests request columns of $R^\tau$ only at the indices of
the corresponding $J_R$.

Combining the panel visits, the search for proportional columns,
the trace and move, and the scans of the sets, we spend
\[
 \Op(ed r^{5578}+r^{6112}+r^{5578})=\Op(r^{6333})
\]
per epoch, in addition to the aggregate updates already charged.
Multiplying by $b+c_0=O(r^{2432})$ gives $\Op(r^{8765})$.
The updates \eqref{ba:maint} dominate, giving $\Op(r^{8768})$
for the trial. This finishes the proof of Lemma~\ref{ba:trial}.

\Needspace{5\baselineskip}
\subsection{Rational heights in the repeated computations}\label{ba:height}

We finish Theorem~\ref{thm:batch} by checking that its loops
preserve polynomial bit length. The general estimates for the
primitives are detailed in Section~\ref{sec:heights}. Here call
a rational entry short if both reduced numerator and denominator
have length bounded by a fixed polynomial in the dimensions
times one plus the maximum input, starting-point and grid
height. A polynomial-size matrix of short entries has short
minors, by clearing denominators and bounding the sum over
permutations. Thus a bounded number of successive inversions,
eliminations and products preserves shortness. A loop needs a
bound uniform over all its iterations.

At the start of each round the point consists of original or
grid coordinates, since we merge in the variables $y_i$.
The pivot matrices and $L,C,R$ are defined directly by the
input and that point. During coloring each slot basis consists
only of given columns and unit vectors. The coordinates after
each exchange, including an intermediate pivot on a path, are
therefore short by the minor bound. The two quotient colorings
require only one preliminary projection each. All trial data
and all the determinant conditions for the final merge of the
round have short entries by the same argument.

Within a trial $x$ consists of zeros and grid values on the
successively chosen disjoint sets. Formula \eqref{ba:state}
expresses each current matrix using only this point, selected
indices and the fixed trial data. The projections of the two
terminals and the measurement tables use
\eqref{ba:projection} with basis columns chosen from the fixed
unprojected tables. Thus these matrices are uniformly short.

The subtle case is insertion into $V_j$. The input to the
test may depend on earlier spaces. When a surviving group passes,
each block of $\widehat L_G$ is nonzero. By the short generators in
Lemma~\ref{lem:structure}, $\mathcal A_{G,j}$ is spanned by
coordinate rows and restrictions of rows of $\widehat L_G$
to subsets of blocks. Only those that are annihilating rows
are used in this assertion. All are uniformly short,
independently of $A_{G,j}$. There is no need to enumerate
the subsets. Compute a basis of $\{v:vY_G=0\}$ by selecting
free coordinates and giving them the successive unit values.
This normalized basis is unique for those coordinates. It is
therefore the same basis one would obtain by taking independent
short generators of that space and normalizing their matrix on
those coordinates. In particular the actual new rows are short
with a bound independent of earlier insertions. For a discarded
group we insert unit rows.

Keep an independent subset of these actual new rows, without
replacing old rows by combinations after each insertion.
Every projection for $V_j$ and $V'$ now has a direct minor
description from short data by \eqref{ba:projection}. So do
the inputs to the next local test, by \eqref{ba:right} and
\eqref{ba:small}. This bounds the intermediate calculations
of that test, while the previous paragraph bounds what it
passes on. In both kinds of delayed updates, for coloring and
for shared tables, a bounded number of matrix operations on
the true current entries and short inserted columns gives the
pending factors. Reading a partly accumulated sum involves only
polynomially many such products. Clearing their denominators
together proves the same bound during reads and full updates.

Finally, each row in a trace is an initial measurement row
times at most $d$ successive short matrix factors of the form
in \eqref{ba:step}, since the regular points used by
Lemma~\ref{lem:reach} are on the grid. Use one common
denominator per factor. At each multiplication the denominator
lengths add, and the maximum numerator length increases by at
most the corresponding factor length plus the logarithm of
the inner dimension and a constant. The total remains polynomial.
All indexing and loop counts above are polynomial in the
dimensions. This proves the height assertion and completes
Theorem~\ref{thm:batch}.

\Needspace{8\baselineskip}
\section{From the three searches to the main theorem}\label{sec:assembly}

All stages will be started and stopped using information returned by the algorithms. The unknown difference $\Delta=r_*-\rk A(t)$ will be used only to bound their running times. In particular, a search that reports a small gap does not need to know the value of the gap.

\Needspace{5\baselineskip}
\subsection{Inexpensive pivot changes}

First apply Lemma~\ref{lem:compress}. We work on the resulting pencil with at most $4M$ rows and columns, with any disallowed coefficients set to zero. This costs $\Op(N^{9/4})$ once. For any given center the cost of forming the three tables in~\eqref{eq:lcr} from scratch, including evaluating the matrix and finding a pivot, is $\Op(M^{9/4})$. We can pay this when changing types of search. During the local stage we need a cheaper update. To evaluate the pencil, scale the two columns of $U$ for each coordinate and multiply the resulting matrix by $V$ in one product. Reading the factors and adding the constant matrix take $O(N^2)$ operations before compression and $O(M^2)$ afterwards.

\begin{lemma}\label{as:change}
Suppose $4M\le s^2$, and the combined number of scalar coordinates of the changed blocks is at most $s$. Given the current tables and a regular displacement, we can update the point, the numerical rank and the tables for a new full pivot in $\Op(s^4)$ operations.
\end{lemma}
\begin{proof}
Use $W$ for these coordinates, $X$ for the displacement and $T$ for $T_C(X)$. Only $T_{W,W}$ is needed, obtained by inversion on $W$. The residual in Lemma~\ref{lem:shift} is
\[
                  F=L_{:,W} T_{W,W} R_{W,:}.
\]
Find a row basis indexed by $Y$ of $L_{:,W}$ and a column basis indexed by $Z$ of $R_{W,:}$. Restriction to $Y$ is injective on the column space of $L_{:,W}$ and hence of $F$, and the dual assertion holds for $Z$. Therefore $\rk F_{Y,Z}=\rk F$. Choose a full pivot of this small matrix and extend its selected inverse by zero to get the $D$ of~\eqref{eq:repivot}. Its row and column supports have size at most $s$. The rank increases by the computed rank of $F_{Y,Z}$.

Elimination with shorter side at most $s$ and longer side at most $s^2$ takes at most $\Op(s^{2+5/4})$ operations by Lemma~\ref{lem:elim}. If the longer side is to be given priority, one can also scan it in batches of $s$, reselecting a basis among the previous basis and the next batch, at cost $\Op(s^{1+9/4})$. This uses lists of the original indices. All products in forming $F$ and in~\eqref{eq:shift} and~\eqref{eq:repivot} can be made with outside dimensions at most $s^2$ and inner dimension at most $s$, by restricting to the indicated supports. Their cost is $\Op(s^4)$ by Lemma~\ref{lem:mm}. Scanning the input displacement, adding it and writing the tables fit this bound. The full selected inverse of the large matrix need never be written.
\end{proof}

\Needspace{5\baselineskip}
\subsection{The schedule}

Take the grid of Lemma~\ref{lem:grid} with $c M^2$ elements, with $c$ large enough for all the searches. Choose $c$ after fixing the desired exponent slack and the capacity constants. Subcalls use prefixes of one list, translated when necessary. In the simulation all calls share the current modulus $g$. Restoring a saved search state, for example after a failed deletion, restores its entries but never an older modulus. Read them modulo the current divisor. One surviving field component therefore validates the entire execution, and the overhead is charged once on the total number of working-field operations and accesses.

Start at zero. By Theorem~\ref{thm:batch} and~\eqref{ba:scale}, at cost $\Op(M^{599/200})$ we reach a point with
\[
                \Delta\le534(Q_0+\lceil M^{1/3200}\rceil)^{3184}
                              =O(M^{199/200}).
\]
The same fixed $Q_0\ge2000$ can be used for the following finer choice of scales. Put
\[
             v=Q_0+2\lceil M^{1/400}\rceil,\qquad
             k=v^i,\qquad s=v^j .
\]
For each row of the table below repeat Theorem~\ref{thm:local} until it returns the bound on the gap. On a successful move use Lemma~\ref{as:change}. The entering and leaving bounds on $\Delta$ are $O(v^a)$ and $O(v^{a'})$, respectively. The exponent $\ell$ bounds the cost of one call including its update, before slack.

\begin{center}
\begin{tabular}{@{}crrrrrr@{}}
\toprule
Stage & $i$ & $j$ & $a$ & $a'$ & $\ell=\max\{800,400+9i,4j\}$ & $a+\ell$\\
\midrule
1&44&200&398&312&800&1198\\
2&53&213&312&294&877&1189\\
3&56&225&294&288&904&1198\\
\bottomrule
\end{tabular}
\end{center}

Indeed $4M\le v^{400}$, $v\le(Q_0+4)M^{1/400}$ and $7i\le400$. Thus $k^7\le EM$ for a fixed $E$. The at most $128k^4$ changed scalar coordinates fit in $s$ since $4i+1\le j$, and $4M\le s^2$. These facts and~\eqref{loc:bound} give $\ell$. Each successful move increases the rank by at least one, so a stage makes $O(v^a)$ calls including its last. Since $a'+2i=400$, the last call ensures
\[
                     \Delta\le 100m/k^2\le 100v^{a'} .
\]
This proves the induction through the three rows. Their total cost, including initialization, is
\[
                  \Op(v^{1198})=\Op(M^{599/200}).
\]
In the last row we even have $\Delta\le100m/v^{112}\le100M^{18/25}$. The last assertion of Theorem~\ref{thm:forest} now gives a point of maximum rank at the same cost. Prescribed zeros can be respected at every stage by disregarding proposed changes to the zeroed coefficients. At the end evaluate the original matrix and find a full pivot by Lemma~\ref{lem:elim}, at cost $\Op(N^{9/4})$. The offset in~\eqref{eq:compression} is the same at all points. Over any field extension a minor is a nonzero polynomial exactly when it was one before extension. Thus the rank just obtained is $r_*$, with the stated restriction if one was imposed.

\Needspace{5\baselineskip}
\subsection{Prescribing the alphabet}\label{sec:rounding}

\begin{lemma}[Successive choices]\label{lem:round}
Let $B$ be a nonsingular matrix of order at most $d$. There are at most $d$ decisions in a fixed order. At decision $i$ try a bounded number of replacements
\[
                  B\longleftarrow B+L_i D R_i.
\]
The outside factors are fixed throughout and have inner width at most a constant. The small matrices $D$ are given, or cost a bounded number of operations to form from the input and the choices so far, without accessing the evolving large matrix. If some choice always preserves nonsingularity, one can make all the choices in $\Op(d^{9/4})$ operations for $d\ge1$.
\end{lemma}
\begin{proof}
Form the table $H_{ij}=R_i B^{-1}L_j$. A choice works exactly when $\det(I+D H_{ii})\ne0$. For an interval split into $P$ followed by $Q$, process $P$ on its own subtable. If $D_P$ is the block diagonal of its choices, the entrance table for $Q$ is
\[
          H_{QQ}-H_{QP}(I+D_PH_{PP})^{-1}D_P H_{PQ}.
\]
The determinant ratio of the final and initial matrices for $P$ is nonzero, so the inverse exists. This follows by eliminating either diagonal block of the usual bordered matrix for a low-rank update. At size $b$ the work in addition to the two recursive calls is $\Op(b^{9/4})$ by Lemmas~\ref{lem:mm} and~\ref{lem:elim}. Balanced bisection gives the bound including the initial inversion. The tables are restrictions of the formula for the original $B$ with the chosen updates, so the height bound of Section~\ref{sec:heights} applies when these data have polynomial height.
\end{proof}

Start with the nonzero minor at the point retained by the rank algorithm. With all but one variable fixed, its determinant has degree at most two. Indeed in the column expansion, any three columns taken from a single coefficient matrix are dependent. One of any three prescribed distinct scalars therefore works. Lemma~\ref{lem:round} with the original factors restricted to the minor gives all the assignments within $\Op(N^{9/4})$. Here $D=(\xi-x_i)I_2$ for a trial value $\xi$. The list can vary with the coordinate. The final determinant, evaluated in the ground field when the lists lie there, witnesses the same rank there by injectivity of scalar extension. Without a supplied third scalar we can use $0,1,-1$ except in characteristic two. In that characteristic use $0,1,\theta$ with $\theta^2+\theta+1=0$. Use a grid of at least three elements and retain the first tower generator of Lemma~\ref{lem:grid}, expressed in the final power basis, for $\theta$. In the last quotient algebra the determinant of the chosen minor is a unit. If $\theta$ reduces to a constant, we have an explicit root in $\F$. Otherwise $1,\theta$ are linearly independent and the quadratic algebra $\F[t]/(t^2+t+1)$ embeds into the quotient. An element of a finite-dimensional subalgebra that maps to a unit is itself a unit, since multiplication by it is injective, hence surjective. Thus the output labels work at either root even if the quadratic splits over $\F$. An extension of degree at most two suffices to interpret the answer. In the nonconstant case output the labels $0,1,\theta$ and the quadratic polynomial, without factoring it over $\F$.

\begin{remark}[Applying the field simulation to the earlier algorithm]\label{rem:oldgrid}
For the first row of Table~\ref{tab:comparison}, form all coefficient matrices from the factors in $O(N^3)$ operations. Apply Lemma~\ref{lem:grid} with $B=32(m+2)^3$ to the grid version of \cite[Theorem~1]{matoya-two}. Its $O(N^{14})$ operations include all zero tests and individual array accesses. The simulation adds $\Op(B)$ preparation and polylogarithmic overhead per operation. The earlier algorithm returns a minor and a point on the working grid at which it is nonzero. Apply the preceding alphabet procedure to that minor, retaining the current modulus and spending only $\Op(N^{9/4})$ more. This gives a point in an extension of degree at most two in total time $\Op(N^{14})$, independently of the faster rank search.
\end{remark}

\Needspace{5\baselineskip}
\subsection{Lexicographic recovery and a coefficient}\label{sec:recovery}

We now work with the compressed pencil again. Keep a set of allowed indices $S$ and a working point of rank $r_*$ on the original scale, zero off $S$. Initially $S=[m]$ and use the point before alphabet reduction. Visit the indices in order. To attempt deletion of $i$, set just $x_i$ to zero and exclude $i$. The new numerical rank, still measured with the same offset, satisfies
\[
              r_*-2\le \rk A(x_{\rm new})
                   \le \rho(S\setminus\{i\})\le r_*,
\]
by the rank bound on the single removed summand. Use Theorem~\ref{thm:forest} with threshold one on the restricted compressed instance. Each call gives a strict gain or certifies maximality. Call only while the numerical rank is below $r_*$, and stop on a certificate. At most two calls are needed. After one gain the deficit is at most one, so a further call settles the question. If it is reached, commit the deletion and the new point. Otherwise restore $i$ and the previous point. A copy of the point or mask costs $O(M)$, and even rebuilding the restricted compressed pencil at each deletion costs only $O(M^2)$ per attempt.

The invariant $\rho(S)=r_*$ is preserved. At the first place a competing support with the same prefix tries to choose zero where we chose one, it is a subset of the attempted set at that step. Its rank is too small by monotonicity. Thus the final $\mathbf1_S$ is lexicographically least. In particular, every $i\in S$ is essential in $S$. The total extra time is $\Op(M^{7/2})$. One last evaluation in the original dimensions gives row and column sets $I,J$ for a nonsingular minor. Use the alphabet procedure on the allowed coordinates only, leaving zero elsewhere. Every allowed coordinate must be nonzero at the resulting point, for otherwise a proper subset would work. Indeed any prescribed pair of distinct nonzero values suffices on $S$. With all other coordinates fixed at a current witness, the univariate determinant is nonzero, has degree at most two and vanishes at zero by essentiality. It cannot vanish at both proposed values. This again permits Lemma~\ref{lem:round}.

Fix the increasing orders on $I,J$. Put
\[
             F(X)=\det A(X)_{I,J},\qquad F_S(X)=F(X_S,0_{\bar S}).
\]
Every nonzero term of $F_S$ has support exactly $S$, since setting any one further coordinate to zero kills the polynomial. To distinguish occurrences of degree one from those of degree two, use fresh variables $Y$, put $D(Y)=\diag_i(Y_i I_2)$, and zero the block columns of $U$ outside $S$ to form $U_S$. Apply the procedure just proved for supports to the new pencil
\begin{equation}\label{as:reflect}
     B(Y)=\begin{pmatrix}
             D(Y)&-V_{:,J}\\
             (U_S)_{I,:}&(A_0)_{I,J}
           \end{pmatrix}.
\end{equation}
It has order $2m+r_*$ and rank-two variable coefficients. Eliminating $D(Y)$ in the fraction field gives
\[
          G(Y)=\det B(Y)=\Bigl(\prod_i Y_i^2\Bigr)
                                F_S(Y_1^{-1},\ldots,Y_m^{-1}) .
\]
Distinct exponents $d$ in $F_S$ go to distinct nonnegative exponents $\mathbf2-d$ with the same coefficients. In particular $G\ne0$ and its support procedure preserves full rank. Let $T$ be the returned set. All terms remaining in $G_T$ have support $T$ by the same minimality argument. For every such term its antecedent must have
\[
 d_i=\begin{cases}
     0 & i\notin S,\\
     1 & i\in S\cap T,\\
     2 & i\in S\setminus T .
 \end{cases}
\]
There is therefore just one term left. Its coefficient in the original $F$ is
\[
                   [X^d]F=G_T(\mathbf1)\ne0 ,
\]
obtainable by one numerical determinant over $\F$. The minus sign in~\eqref{as:reflect} fixes the sign of this identity. The second support computation has size parameter $O(N)$ and the same number $m$ of variables. There is no recursive call to coefficient recovery. The order-zero determinant is one, so the convention works also when $r_*=0$.

\begin{example}\label{ex:reflect}
Over $\Q$ take $A(X)=\diag(X_1,X_2,1-3X_1+2X_2)$. Both variables are essential for rank three. Setting both to one gives rank only two, whereas $(1,2)$ gives rank three. The first deletion pass therefore yields $S=\{1,2\}$ but does not tell us which of three terms to use. The reflection gives
\[
         G(Y)=Y_1Y_2-3Y_2+2Y_1 .
\]
We can now set $Y_1$ to zero and must keep $Y_2$. Thus $T=\{2\}$, the original exponents are $(2,1)$ and evaluating $G(0,1)$ returns the coefficient $-3$ of $X_1^2 X_2$.
\end{example}

\Needspace{5\baselineskip}
\subsection{Intermediate bit lengths over the rationals}\label{sec:heights}

We give the common arithmetic details used in the height arguments of the preceding sections. Write a rational $x$ in lowest terms with positive denominator and set
\[
 h(x)=\left\lceil\log_2\bigl(2+\max(|\operatorname{num}x|,
                                      \operatorname{den}x)\bigr)\right\rceil .
\]
With maximum input height $H$, the bounds below are polynomial in $N$ and $H+1$ for fixed slack. For $\Q$ no algebraic extension is used. An entry of a prescribed alphabet counts as input. If either matrix dimension is zero, return rank zero, the empty support and the empty minor immediately, writing zero for a support witness and any allowed letter for each coordinate of an alphabet witness. For positive dimensions, the explicit input size dominates each dimension and the number of variables. This addresses also a dimension encoded in binary next to a zero dimension.

\paragraph{Common denominators.}
For $l$ numbers of height at most $B$, take their product denominator in the analysis. It and the new numerators have length $O(lB+1)$. Evaluating a polynomial of degree at most $d$ and integer coefficient norm (sum of absolute values) at most $2^c$ gives length $O(d(lB+1)+c+1)$, by clearing the $d$-th power of that denominator. A quotient of two such values obeys the same bound when defined. In particular minors of order $t$ use $d=t$, $c\le t\log_2(2t)$. Inverses and elimination residuals are ratios of minors. For a product of polynomially many matrices of polynomial size and height, take one common denominator per factor. At each multiplication add the lengths for the two factors and the logarithm of the inner dimension with constant overhead. All partial products, including the partial sums of their dot products, have polynomial height. A repeated factor is counted as many times as it occurs.

\paragraph{The insides of fast operations.}
Each of the finitely many formulas used over $\Q$ in Lemma~\ref{lem:mm} has fixed rational coefficients. On the descent, take a common denominator for each input matrix and multiply it by a fixed integer per level to cover the linear combinations. Numerator magnitudes grow by at most a fixed factor per level. The two sides multiply only at the leaves. The ascent is again linear, with the same length estimate. There are logarithmically many levels. In recursive elimination each matrix passed down is a submatrix of a Schur complement in the original array. Indeed eliminating a first and then a second pivot is elimination of their union, by the triangular factorization in Lemma~\ref{lem:elim}. Its entries and the inverse of the selected submatrix at any node consequently have a direct bound by the preceding paragraph. A node assembles its answer by a bounded number of products and additions. This avoids multiplying a height bound by a new polynomial at every level.

For polynomial multiplication in Lemma~\ref{lem:poly} take the fixed small interpolation nodes $0,\ldots,2k-2$ over $\Q$. Both descent and ascent are linear off the leaf multiplications, as before. A product-tree value is the product of the original leaves below it. The logarithm of the number of terms at any coefficient is bounded by the sum of the logarithms of the numbers of available terms in the factors. At precision $b$ the truncated reciprocal of $g=g_0+Th$ with $g_0\ne0$ is
\[
             g_0^{-1}\sum_{i=0}^{b-1}(-Th/g_0)^i\bmod T^b .
\]
This bounds every completed precision directly, and doubling uses a bounded number of products. In a remainder tree the remainder at each node is that of the \emph{original} dividend by the monic polynomial of the node. Reversal and the reciprocal formula apply to those two polynomials. Root classification and sorting add only labels and copies. The same reasoning applies when polynomials describe bounded changes and when a coefficient in a fixed number of indeterminates of bounded degree is being tested.

\paragraph{Repeated searches.}
A polynomial number of repetitions of arbitrary polynomial-height maps would not by itself suffice. We detail what passes from one repetition to the next.
\begin{enumerate}
\item For choices over $\Q$ use a grid of small consecutive integers. A successful test contributes the grid element at the selected position. Large test values are never used as replacements for it. At every level of a merge the retained coordinates are old coordinates or grid elements. For the inner problem in Theorem~\ref{thm:internal}, the normalized parameters are used to test conditions on actual displacements. On returning through changes of coordinates, merge again to put the witness on the parent grid. Restrictions use original submatrices. The expressions specific to the inner problem and to the forest, including products along trees and the updated bases and probes, were bounded in the proofs of Theorems~\ref{thm:internal}, \ref{thm:forest} and~\ref{thm:warm}.
\item During a local call the different requests all refer to the same tables, including when they reuse a state under a restriction. Equations, paths, and auxiliary powers have the bounds in Section~\ref{loc:total}. In the batch search, the potential source of repeated dependence on earlier subspaces is addressed in Section~\ref{ba:height} by choosing new generators from current measurements. All these arguments involve only a fixed number of nested uses of the primitive height estimates or products and sums of polynomial length.
\item Across moves in the outer schedule the stored point stays small. We can change to an absolute grid value by translating a list, or add a small grid displacement. Even a sum of polynomially many such integers has logarithmic length. At any time the three true tables are exactly those given by the compressed input and one selected inverse at this point. This follows from Lemma~\ref{lem:shift}, including the case of extended pivots. The tables thus have a common polynomial height bound irrespective of the number of moves. In partial updates one sums polynomially many outer products of factors given by such tables and individual displacements. This costs additive length after clearing the denominators.
\item Deletions keep only the current allowed indices and a grid point, or restore these data. The choices from a prescribed alphabet in Section~\ref{sec:rounding} use one inverse at the current assignment to describe every table. The new problem~\eqref{as:reflect} copies only the input and the selected indices, with zeros, signs and units. Thus neither recovery procedure iterates a bound on a previously computed inverse.
\end{enumerate}
For each arithmetic step even the unreduced products of numerators and denominators need only a constant times the sum of the two input lengths, plus a constant. Reduce each result before reuse. This proves the stated bit-length bound for the operations actually counted.

\Needspace{5\baselineskip}
\subsection{Completion of the proof and a width refinement}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The schedule, alphabet selection and recovery above give the required outputs. For dense input, factor a nonzero coefficient $B$ by finding $B_{ij}\ne0$, subtracting $B_{:,j} B_{i,:}/B_{ij}$ and repeating on the remainder. Elimination on this pivot reduces rank by one, hence at most two subtractions suffice. Fill unused factors by zero. Scanning, updating and copying cost $O((1+m)np+N)$ in total, since $n+p\le2np$ for positive dimensions. This adds only boundedly many layers to the height bound.

The grid and simulation in Lemma~\ref{lem:grid} add $\Op(M^2)$ preparation and at most polylogarithmic overhead per operation. All fixed exponents used in the schedule are rational. For a given $\varepsilon$ start with small enough slacks in the finitely many bounds above. In a cost involving $N$ and $M$ one may always absorb $N^\eta$ into the separately stated losses, by splitting at $N^{9/4}=M^\beta$ for the relevant $\beta$. In the second region $N\le M^{4\beta/9}$. These observations give~\eqref{eq:rankcost} and~\eqref{eq:maskcost}. No branching depends on a supplied certificate of the symbolic rank.
\end{proof}

\begin{corollary}[Many variables]\label{as:resize}
Put $D=1+n+p$, $t=\min(m,np)$ and $R=1+t$. In both bounds of Theorem~\ref{thm:main} one can replace $M$ by $R$ while keeping $N$ unchanged. More precisely, on factored inputs all the stated outputs are available in
\begin{equation}\label{eq:manyvar}
 O_\varepsilon\bigl(D^{9/4+\varepsilon}+M R^{\gamma(M,R)+\varepsilon}
                         +R^{\beta+\varepsilon}\bigr)
\end{equation}
operations, with $\gamma$ from~\eqref{eq:widthpower}, $\beta=599/200$ for part~(i) and $\beta=7/2$ for part~(ii). Thus once $m\ge np$ the bound is linear in $m$ at fixed dimensions. For dense input add the same scan term as before.
\end{corollary}
\begin{proof}
The cases $np=0$ and $m\le np$ follow from the empty matrix convention and Theorem~\ref{thm:main}, respectively, since $(D+m)^{9/4+\varepsilon}=O_\varepsilon(D^{9/4+\varepsilon}+M^{9/4+\varepsilon})$. Assume $1\le t=np<m$. Flatten each coefficient matrix to a column of length $t$ at cost $O(t)$ from its factors. Select a basis by scanning indices from last to first, keeping a column if independent of those already chosen. Apply Lemma~\ref{lem:wide} with $T=R,H=M$, padding by trailing zeros as necessary. The cost including data movement is $O_\varepsilon(M R^{\gamma(M,R)+\varepsilon})$. Keep the original factors of the retained columns in increasing index order. Each original coefficient is a linear combination of retained ones whose indices are at least its own.

Whenever one coefficient list spans a second, the symbolic rank for the second is at most that for the first, with the same constant. Substitution by the corresponding linear forms produces the second pencil, and a zero minor stays zero. Thus the retained pencil has the same rank. Its size parameter is at most $D+t$, so Theorem~\ref{thm:main} on this pencil costs $O_\varepsilon(D^{9/4+\varepsilon}+R^{\beta+\varepsilon})$.

For part~(ii), take its lexicographically least support and extend by zeros. If a smaller support worked on the original input, its first deviation would omit a retained index $i$ that was required. The earlier choices agree. All coefficients after $i$ lie in the span of the retained ones after $i$. Even allowing every such retained index would therefore have sufficed at that deletion, a contradiction. Extend the corresponding assignment and exponent vector by zeros. The minor indices and the coefficient of the chosen term are unchanged by this restriction.

For part~(i) we can also set the other coordinates to zero, except when a prescribed alphabet omits zero. In that case fix the discarded coordinates at an allowed value and add their contributions to $A_0$ \emph{before} running the rank procedure. This takes $O(mt)$ operations. The addition is a linear combination of the retained coefficients. It translates the retained variables by constants and hence preserves the symbolic rank. The algorithm does not need to compute the translating constants. A point from the prescribed alphabet on this new pencil extends by the fixed values, with its minor unchanged. All the new sums have polynomial bit length for rational data. Finally $\gamma(M,R)\le5/4$ gives $M R^{\gamma(M,R)+\varepsilon}\le N^{9/4+\varepsilon}$, proving also the first assertion.
\end{proof}

\paragraph{Two useful forms of the bound.}
For a fixed exponent on $R$ put $\sigma_\beta=(\beta+1-\sqrt{\beta(\beta-2)})/2$. Then
\[
             M R^{\gamma(M,R)}\le M R^{\sigma_\beta}+R^\beta .
\]
Indeed for $R>1$ put $a=\log_R M$ and $c=\beta-\sigma_\beta$. We have $c>1$ and $1+1/(4c)=\sigma_\beta$. For $1\le a\le c$, monotonicity gives $a+1+1/(4a)\le\beta$, and for $a\ge c$ we have $\gamma(M,R)\le\sigma_\beta$. The case $R=1$ is immediate. One can thus use $1.135$ in place of $\gamma$ for part~(i), and $1.105$ for part~(ii).

When the dimensions differ, set $H=1+\max(n,p)$ and $T=1+\min(\max(n,p),\min(n,p)+2t)$. One can replace $D^{9/4+\varepsilon}$ in~\eqref{eq:manyvar} by $H T^{\gamma(H,T)+\varepsilon}$. For example, if $p>n+2t$, stack the retained $V_i$ below $A_0$ after the variable reduction and keep a column basis by Lemma~\ref{lem:wide}. Every other column of the pencil is a fixed combination of the retained ones at every point, including after any variable deletions. Thus all ranks are preserved and a minor uses original indices. Transpose for $n>p+2t$. The remaining dimensions are $O(T)$ and $T^{9/4}\le H T^{\gamma(H,T)}$ by the same monotonicity. The dense scan term still uses the original dimensions.

\Needspace{5\baselineskip}
\subsection{Cost for a small initial gap or a small support}\label{sec:outsize}

There is an alternative to testing single deletions. In an interval of the variable order we can charge the work to the number of indices that will survive in that interval. The key is to enter the interval at a point which is already optimal with \emph{all} its variables turned off. We can use this same point to start both halves.

\begin{corollary}\label{as:outsize}
Use $D,M,R$ as in Corollary~\ref{as:resize}. Let $d=r_*-\rk A_0$ and $s=|S|$, where $S$ is the lexicographically least support in Theorem~\ref{thm:main}(ii). Put
\[
                 F_\varepsilon=D^{9/4+\varepsilon}
                    +M R^{\gamma(M,R)+\varepsilon}.
\]
For every fixed $\varepsilon>0$ the respective costs of all outputs of parts~(i) and~(ii) on factored inputs can be bounded by
\begin{equation}\label{eq:outcost}
 \begin{aligned}
 &O_\varepsilon\bigl(F_\varepsilon+R^{5/2+\varepsilon}
                                 \min\{1+d,R^{99/200}\}\bigr),\\
 &O_\varepsilon\bigl(F_\varepsilon+(1+s)R^{5/2+\varepsilon}\bigr).
 \end{aligned}
\end{equation}
Neither $d$ nor $s$ has to be supplied. In particular, for $s=O(R^{99/200})$ the second bound fits the worst-case value bound in~\eqref{eq:manyvar}.
\end{corollary}
\begin{proof}
Begin with the variable reduction of Corollary~\ref{as:resize}, retaining at most $R-1$ indices in their original order. At this step leave $A_0$ unchanged, even for an alphabet omitting zero. Compress the dimensions once by Lemma~\ref{lem:compress}. Subsequent restrictions simply zero the corresponding coefficient factors in this fixed compressed pencil. The fixed offset cancels in all rank differences. The cost so far is $O_\varepsilon(F_\varepsilon+R^{9/4+\varepsilon})$. Empty dimensions and zero variables need only scans and numerical elimination. Below, the local parameter in $\Op$ is $R$, and $\rho$ denotes rank on the original scale with discarded variables set to zero. By the proof of Corollary~\ref{as:resize}, $S$ uses only retained indices.

\paragraph{The value.}
Start at zero and seek successive gains by Theorem~\ref{thm:forest} with threshold one. Stop at a certificate, or after $\lceil R^{99/200}\rceil$ calls switch to the full schedule on the reduced instance. Without the cutoff at most $d+1$ calls would suffice, including the certificate. Each costs $\Op(R^{5/2})$ and the full schedule costs $\Op(R^{599/200})$. Since $5/2+99/200=599/200$, this proves the search bound.

Find a witnessing minor on the original rows and columns. If a prescribed alphabet omits zero and variables were discarded, fix the discarded variables at allowed values. Write their total contribution as a linear combination of the retained coefficients. This time compute the scalars of the combination, by one more elimination of order $O(R)$ on the flattened basis columns, since in this case $np=R-1$. Forming the right side costs $O(mnp)$, covered by $F_\varepsilon$. Subtract those scalars from the retained point. With the discarded variables at their fixed values this gives the very same numerical matrix as before. Apply Lemma~\ref{lem:round} just on the retained coordinates. This postponement of the translation preserves the initial gap $d$ in the search bound.

\paragraph{The support.}
We already have $d\le2s$ by the rank bound on the summands indexed by $S$. Also $s\le r_*$ by the total degree of a maximum minor with a term of support $S$. Finding the target $r_*$ therefore fits the second bound as well. Bisect the retained list recursively. At an interval $I$ let $P$ be the indices kept before $I$ and $J$ all indices after $I$. Supply at entry a point of rank $\rho(P\cup J)$ using only $P\cup J$. At the root this point is zero. Allowed coordinates can be zero at any intermediate point. Inductively, the earlier decisions agree with $S$. In particular
\begin{equation}\label{eq:interval}
             0\le r_*-\rho(P\cup J)\le 2|S\cap I|
\end{equation}
because adding $S\cap I$ permits all of $S$. Equality on the left is equivalent to $S\cap I=\varnothing$. Indeed, a rank-preserving mask with the same earlier bits and zeros throughout $I$ prevents the lexicographic minimum from using any index of $I$.

If the supplied rank is $r_*$, discard $I$. Each corresponding single deletion would have succeeded by monotonicity. Otherwise a singleton must be kept. In the remaining case write $I=I_1\sqcup I_2$ in order.
\begin{enumerate}[nosep]
 \item Starting at the entry point of $I$, allow the additional variables in $I_2$ at initial value zero. Find a maximizing point on $P\cup I_2\cup J$ by threshold-one searches until reaching $r_*$ or certifying optimality. This is the required entry for $I_1$. Process $I_1$ and denote its retained set by $P_1$.
 \item Return to the saved entry point of $I$. This time allow the additional variables in $P_1$ at zero. Maximize on $P\cup P_1\cup J$ in the same way. This gives the entry for $I_2$. Process $I_2$.
\end{enumerate}
These are precisely the allowed indices outside the respective children after the preceding decisions. Induction proves the entry invariant and gives exactly the same support as the sequential scan.

Each of the two searches starts at rank $\rho(P\cup J)$ and uses at most $r_*-\rho(P\cup J)$ calls. A final call without a gain is made only strictly below the target, so it fits this count. Thus~\eqref{eq:interval} charges at most $4|S\cap I|$ calls to the split. Every split meets $S$. Intervals at one depth are disjoint, so there are at most $s$ splits and at most $4s$ calls at that depth. Over $O(\log(2R))$ depths the total cost fits $\Op((1+s)R^{5/2})$, including $O(R^2)$ per visit for copying masks, points and restricted input data. Original indices are restored only at the end.

\paragraph{The other outputs.}
From zero on $S$, at most $d\le2s$ gains suffice for a point of rank $r_*$. Apply the recovery argument of Section~\ref{sec:recovery} with just these $s$ variables in the reciprocal border~\eqref{as:reflect}, extending exponents by zero elsewhere. Before rounding, each coordinate $x_i$ on $S$ is nonzero by essentiality. Thus $y_i=x_i^{-1}$ gives a full-rank initial point for this border. The target is known, so at most $2s$ more exact calls are needed. The sequential support procedure on this border costs $O_\varepsilon(D^{9/4+\varepsilon}+(1+s)^{7/2+\varepsilon})$, within the claimed bound since $1+s\le R$. All interval searches use one grid and the same compressed data with masks. Restore saved points with the current modulus, which is never rolled back. All earlier rank tests remain valid on each surviving field component. As in Section~\ref{sec:heights}, grid values and the initial reciprocals have bounded height, and the single extra elimination for the alphabet uses original columns and a sum of input contributions. The rational height bound follows.
\end{proof}

\Needspace{5\baselineskip}
\subsection{When the rank gain nearly exhausts the coefficient ranks}\label{sec:complement}

The opposite extreme from a small support can be easy as well. If each variable contributes almost its full rank, there are few directions left over when we eliminate the coefficient factors. Taking reciprocals puts the remaining problem on just these directions. Deletions in the original variable order will become additions of constant rows and columns.

For example, let $m\ge3$ and take
\[
   A(X)=\bigl(\diag(X_1,\ldots,X_{m-1})+X_m\mathbf1\mathbf1\T\bigr)\otimes I_2 .
\]
Here $\mathbf1$ has length $m-1$. Every coefficient has rank two, and they are linearly independent. Omitting any one variable and setting the others to one gives full rank $2m-2$. Indeed the corresponding $m-1$ columns among the coordinate vectors and $\mathbf1$ form a basis. Omitting two variables loses rank by subadditivity. Thus the answer uses $m-1$ variables, but the difference between the sum of the coefficient ranks and the rank gain is just two.

\begin{proposition}\label{as:complement}
Put $c_i=\rk(U_iV_i)$, $w=\sum_i c_i$, $d=r_*-\rk A_0$ and
\[
              \delta=w-d,\qquad T=1+\min(m,\delta^2).
\]
On factored inputs the following alternative bounds hold, with local size parameter $N$ in $\Op$.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Output & Operations\\
\midrule
All of Theorem~\ref{thm:main}(i) & $\Op(N^{9/4}+T^{599/200})$\\
One term of a maximum minor, including its coefficient & $\Op(N^{9/4}+(1+\delta)T^{5/2})$\\
All of Theorem~\ref{thm:main}(ii) & $\Op(N^{9/4}+MT^{5/2})$\\
\bottomrule
\end{tabular}
\end{center}
The second line imposes no order on the support. No advance estimate of $\delta$ is required. In particular, if $\delta=O(M^{399/1000})$, even the last line fits the worst-case value bound~\eqref{eq:rankcost}.
\end{proposition}

\begin{proof}
First give each factorization inner dimension $c_i$. Choose a basis of the columns of $U_i$, express the columns in it and apply the resulting coordinate matrix to $V_i$. Choose a row basis of this product and absorb its coordinate matrix on the left. The first basis has independent columns, so the row rank in the second step is exactly $c_i$. These steps take $O(n+p+1)$ operations per variable. A zero coefficient gives an empty block. Delete it whenever testing supports.

\paragraph{One small pencil for all tests.}
As in Lemma~\ref{lem:compress}, reduce $A_0$ to an identity of order $r_0=\rk A_0$ and zeros. Use $U_+,U_-,V_+,V_-$ for the transformed factors on the pivot and off it, and put
\[
             K=V_+U_+,\qquad u=\rk U_-,\qquad v=\rk V_-,
             \qquad Y=\diag_i(Y_i I_{c_i}).
\]
Let the rows of $L$ be a basis of the left kernel of $V_-$ and the columns of $H$ a basis of the kernel of $U_-$. Put $a=w-v$, $b=w-u$. The common $a$ by $b$ pencil is $C(Y)=L(K+Y)H$. For deleted indices $D\subseteq[m]$ put $w_D=\sum_{i\in D}c_i$ and let $E_D$ consist of the corresponding $w_D$ columns of the identity of order $w$. We claim
\begin{equation}\label{eq:dualborder}
 \begin{aligned}
 C_D(Y)&=\begin{pmatrix} C(Y)&LE_D\\E_D\T H&0 \end{pmatrix},\\
 \rho([m]\setminus D)&=r_0-w-w_D+u+v+\rk C_D(Y).
 \end{aligned}
\end{equation}
In particular $\delta=a+b-\rk C(Y)$, so
$\max(a,b)\le\delta\le a+b$.

To see the claim, compute the rank of
\[
             \begin{pmatrix}
              0&U_-&0\\-V_-&K+Y&E_D\\0&E_D\T&0
             \end{pmatrix}
\]
in two orders. Elimination of $U_-$ and $-V_-$ contributes $u+v$ and leaves $C_D(Y)$. Indeed, use constant basis changes reducing the two strips to identity and zeros, with $L,H$ on the respective unpivoted sides. Drop any all-zero rows and columns.

Alternatively pivot first on $E_D$ and its transpose. This contributes $2w_D$ and erases the deleted coordinates of the middle block, leaving the other entries unchanged. Write $S=[m]\setminus D$, $w_S=w-w_D$ and use $S$ also for its scalar positions. The remaining matrix is what one obtains by eliminating the pivot of order $r_0$ in
\begin{equation}\label{eq:dualoriginal}
               \begin{pmatrix}
                   A_0&U_{:,S}\\ -V_{S,:}&Y_{S,S}
               \end{pmatrix}
\end{equation}
with the original factors, after the same changes of bases. Eliminating $Y_{S,S}$ instead gives rank $w_S+\rho(S)$ by the invertible substitution $X_i=Y_i^{-1}$ on $S$. Equating ranks proves~\eqref{eq:dualborder}. The same proof applies to numerical points whenever $Y_i\ne0$ for $i\in S$, with no restriction on $Y_i$ for $i\in D$.

If $ab<m$ keep a column basis of the flattened coefficients of $C$ as in Corollary~\ref{as:resize}. Otherwise keep all of them. There are at most $T-1$ retained variables. This selection preserves the symbolic ranks of \emph{every} $C_D$ because only constant borders were added. It is used only in these rank tests. Decisions on $D$ still use the full original list of indices. Compute the rank of $C$ and a maximizing point on the retained variables by Theorem~\ref{thm:main}(i), before alphabet restriction. This gives $r_*$ and $\delta$.

In the example above we can take $L=H\T=[-\mathbf1\T,1]\otimes I_2$. We get $C(Y)=(\sum_iY_i)I_2$. One auxiliary variable suffices for all the tests, even though every original variable must be considered for deletion.

\paragraph{Deletions.}
Starting with $D=\varnothing$, keep a maximizing point of $C_D$ whenever the associated original rank is $r_*$. Try to delete $i$ by adjoining $c_i$ rows and $c_i$ columns to $C_D$. The rank cannot decrease at the saved point. By~\eqref{eq:dualborder} and monotonicity, the symbolic rank can increase by at most $c_i$, and deletion is possible exactly at equality.
Hence at most $c_i$ threshold-one calls suffice, ending at the target or at a certificate below it. Commit the deletion and new point only at equality. Processing indices in order gives precisely the lexicographic answer by Section~\ref{sec:recovery}.

For the value alone, omit the deletion loop. In either case extend the auxiliary point by zeros on discarded auxiliary variables. Protect a maximum minor of $C_D$ and use Lemma~\ref{lem:round} to give $Y_i$ one of three distinct nonzero working grid values for every $i\in S=[m]\setminus D$. This includes the variables just filled in with zero if their indices belong to $S$. Set $X_i=Y_i^{-1}$ on $S$ and $X_i=0$ on $D$. The numerical form of~\eqref{eq:dualborder} proves maximality. Choose a minor on the original indices. The alphabet step of Theorem~\ref{thm:main} can now be used on this minor, changing only coordinates in $S$ if we ran the deletion loop.

\paragraph{A term on the original indices.}
Use the point before this last alphabet step. Write $F_S$ for the chosen minor polynomial with the variables of $D$ set to zero. For the second line of the proposition take $D=\varnothing$. For the third line take the result of the deletion loop. Apply the construction again with just $S$ on this square minor, using the same block widths $c_i$ even if restriction lowers a coefficient rank. Write $r'_0$ for its constant rank. Now both off-pivot strips have rank $r_*-r'_0$. Otherwise the columns or rows of the pencil would lie in a proper constant subspace. The resulting residual pencil $C_F$ is square of order
\[
                  \delta_F=w_S-r_*+r'_0\le\delta .
\]
The eliminations give, for some constant $\lambda\ne0$,
\begin{equation}\label{eq:dualsign}
      \det C_F(Y)=\lambda\Bigl(\prod_{i\in S}Y_i^{c_i}\Bigr)
                                  F_S((Y_i^{-1})_{i\in S}).
\end{equation}
Indeed the determinant of~\eqref{eq:dualoriginal} on the minor equals the right side without $\lambda$, by elimination of $Y_{S,S}$. The other elimination uses only constant pivots. To see their signs as well, use the strip notation for the minor, write $Z=K+Y$ and extend $L,H$ to invertible matrices by adding rows $L'$ and columns $H'$. After removing the constant pivot of order $r'_0$, put the rows and columns in the order giving
\[
             \begin{pmatrix}
               -L' V_- & L' Z H & L' Z H'\\
                   0  & C_F   & L Z H'\\
                   0  & 0     & U_- H'
             \end{pmatrix}.
\]
The outer diagonal blocks are nonsingular by the choices of bases. Compute $\lambda$ in the base field by multiplying the determinants of the row and column basis changes, including permutation signs, and dividing by the determinants of the constant pivots. They have bounded total order $O(N)$.

Apply the recovery procedure of Corollary~\ref{as:outsize} to $C_F$. The returned term has exponents $e_i\le c_i$ and coefficient $z$. The corresponding term of the original minor has exponents $c_i-e_i$ on $S$, zero elsewhere, and coefficient $z/\lambda$. When $S$ is minimal it uses every index of $S$. For $\delta_F=0$ use the empty determinant.

\paragraph{Cost.}
The initial reductions, kernel bases, coefficient selection, final lift and numerical work on the original minor cost $\Op(N^{9/4})$. The first symbolic search costs $\Op(T^{599/200})$, since $a,b\le\delta\le2m$ are $O(T)$. At an accepted state $w_D\le\delta$ because $d\le w-w_D$. A trial increases $w_D$ by at most two. Thus each trial costs $\Op(T^{5/2})$ including rebuilding the borders from the fixed arrays, with zero blocks added to the capacity if needed. Keep the list of deleted positive-width blocks so that a trial need not scan $m$ positions. Only the final lift needs all surviving coordinates, at most $m$ choices on a matrix of order $O(N)$ after restricting to the protected minor. The final pencil $C_F$ has at most $m$ variables and order at most $\delta$, so its reduced variable count is at most $T-1$. A term of its determinant uses at most $\delta_F$ variables. Its recovery costs $\Op(N^{9/4}+(1+\delta)T^{5/2})$ by~\eqref{eq:outcost}. This includes the first search bound since $\sqrt T\le1+\delta$. For the stated special case use $1+5(399/1000)=599/200$.

The simulation and the height bounds apply as before. In particular borders use the original kernel bases, saved points are read with the current modulus, and reciprocation uses only nonzero grid values. Constant basis changes and their determinants are computed at bounded nesting depth.
\end{proof}

\Needspace{8\baselineskip}
\section{Assignments and combinatorial witnesses}\label{sec:applications}

The distinction between finding an evaluation and identifying the variables of a term has an algorithmic consequence. In general we have used several rank searches to get a support. When the relevant polynomial is multiaffine, a single evaluation can suffice even for the term. We give precise versions, including the cost of updating the matrix as decisions accumulate.

\Needspace{5\baselineskip}
\subsection{The two-occurrence representation}\label{sec:representation}

There is a size-preserving interpretation of the occurrence restriction in the introduction. Put $h=2m$, concatenate the $U_i$ horizontally and the $V_i$ vertically, and write $D(X)=\diag_i(X_i I_2)$. Over every specialization,
\begin{equation}\label{eq:readtwo}
  \rk\begin{pmatrix} I_h&0&V\\D(X)&I_h&0\\0&U&A_0\end{pmatrix}
                  =2h+\rk A(X).
\end{equation}
Eliminate the first two block rows. Every variable occurs in only two entries, with coefficient one. Conversely, for a symbol occurring at most twice, the two elementary outer products at those positions give its factors. Thus the symbolic rank problems with an arbitrary constant part are equivalent up to a linear increase in total dimension. In the reverse direction one pass over the array and initialization of the factors cost $O(N^2)$. This also proves the three-value assertion for read-twice matrices.

\begin{remark}[Affine coefficients of rank one]\label{rem:rankone}
With one column in each $U_i$ and one row in $V_i$ use $h=m$ in~\eqref{eq:readtwo}, with $D(X)=\diag_i(X_i)$. Each variable now changes just one column of the bordered matrix, different for different variables. Give that column two alternatives by setting the variable to zero or one. A fixed column has one alternative. Intersect the linear matroid of these columns with the partition matroid allowing at most one alternative at each position. The latter is represented by a coordinate vector per position, repeated for its alternatives. A common independent set extends to a choice of columns by filling the remaining positions arbitrarily. Conversely any such choice contains a common independent set of size equal to its rank. The largest Boolean rank equals the symbolic rank, since a nonzero multiaffine minor cannot vanish on the Boolean cube, by successively testing its variables. Subtracting $2m$ therefore gives the desired rank. There are $O(N)$ columns and rows in both representations. Removing dependent rows by Lemma~\ref{lem:elim} and applying \cite[Theorem~1.1]{hamada} gives $\Op(N^{5/2})$ including an assignment.
\end{remark}

\Needspace{5\baselineskip}
\subsection{Choosing a term by homogenization}\label{sec:pfaffian}

For an alternating matrix $B$ (skew-symmetric with zero diagonal, also in characteristic two), every row basis $I$ gives a nonsingular principal submatrix $B[I]$. Indeed $I$ indexes a column basis as well, and restriction to the basis rows does not change the right kernel. We use the Pfaffian of an even alternating matrix, normalized by the upper entry in order two and by $1$ in order zero. Its signed perfect-matching expansion and $\det B=\Pf(B)^2$ hold in every characteristic. For example the latter is an integer polynomial identity, proved in characteristic zero by the alternating normal form and the transformation law for the top exterior power. Odd alternating matrices are singular by the same normal form.

\begin{corollary}[Alternating completion]\label{cor:alt}
If $A_0$ and all $U_i V_i$ are alternating, the value bound of Theorem~\ref{thm:main} suffices for a maximizing Boolean assignment and a nonsingular principal minor of maximum order. Within the same bound one can also select the index set and coefficient of a nonzero term of the Pfaffian of such a minor.
\end{corollary}
\begin{proof}
Take a row basis at the point $z$ of maximum rank. Write $B(X)$ for the corresponding principal submatrix, with factors restricted accordingly. Since the individual determinant degrees are at most two, $f(X)=\Pf(B(X))$ has individual degrees at most one. This proves the Boolean assertion by Lemma~\ref{lem:round}, using only the determinant to test nonvanishing.

For the term assertion use a separate run from the same $z$. Put $S=\diag_i(s_iI_2)$ and $T=\diag_i(t_iI_2)$. With $B_0=B(0)$, consider
\begin{equation}\label{eq:projective}
 \det\begin{pmatrix}B_0&UT\\-V&S\end{pmatrix}
     =\left(\Bigl(\prod_i s_i\Bigr) f(t_1/s_1,\ldots,t_m/s_m)\right)^2 .
\end{equation}
Elimination over the fraction field proves the polynomial identity, including the cases $s_i=0$. The expression being squared is homogeneous linear in each pair. Start at $(s_i,t_i)=(1,z_i)$ and successively choose $(1,0)$ or $(0,1)$. At least one choice keeps the expression nonzero. Only two columns change, by a linear combination of four fixed columns, so Lemma~\ref{lem:round} applies. The final unsquared expression is exactly the coefficient on the set of indices chosen as $(0,1)$. The two output procedures need not select the same set.
\paragraph{Recovering the scalar coefficient.}
The determinant test only gives its square. To recover the sign as well, write the restricted coefficient at index $i$ as $W_i J W_i\T$ with $J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$. This costs linear time per index. If $U_i$ has rank below two, its alternating product with $V_i$ is zero. Otherwise obtain a left inverse $L$ supported on two independent rows. Since $U_iL$ acts as the identity on the columns of both $U_iV_i$ and its transpose,
\[
      U_iV_i=U_i H U_i\T,\qquad H=L(U_iV_i)L\T.
\]
The alternating matrix $H$ is $H_{12}J$, so scale the first column of $U_i$ by $H_{12}$ to obtain $W_i$.

Let $\mathcal P$ be the returned set and $W_{\mathcal P}$ the corresponding column pairs in increasing order. Then
\[
   \left[\prod_{i\in\mathcal P}X_i\right] f
    =(-1)^{|\mathcal P|}\Pf
        \begin{pmatrix}B_0&W_{\mathcal P}\\-W_{\mathcal P}\T&0\end{pmatrix}.
\]
Indeed, set all other variables to zero and temporarily replace the lower zero by $\diag_{i\in\mathcal P}(-X_i^{-1}J)$. Eliminate it by a triangular congruence of determinant one. The Pfaffian becomes $f$ times $\prod_{i\in\mathcal P}(-X_i^{-1})$. Taking the constant Laurent coefficient proves the claim. We used $\Pf(D B D\T)=\det(D)\Pf(B)$, again an integer polynomial identity from the top exterior power.

To compute the right side for a nonsingular alternating matrix of order $2h>0$, find a principal pivot of maximum order $r$ within the first $h$ indices by Lemma~\ref{lem:elim}. Eliminate it. The $k=h-r$ remaining leading indices have zero principal block by maximality. Their cross block has full row rank, so choose $k$ columns giving a nonsingular square $D$. In the next pivot $\left(\begin{smallmatrix}0&D\\-D\T&E\end{smallmatrix}\right)$ every perfect matching must use the cross block. Its Pfaffian is $(-1)^{k(k-1)/2}\det D$ by moving each matched partner to the corresponding leading index. Eliminate this pivot too. The final Schur complement has order $r$. Multiply the pivot and residual Pfaffians with the permutation signs, recursing only on the first pivot and the final Schur complement. Both have order at most $h$, and the empty Pfaffian is one. The nonrecursive cost is $\Op((2h)^{9/4})$, which therefore suffices in total. Schur complements are ratios of minors of the original data, and the matching expansion bounds the heights of all returned Pfaffians as in Section~\ref{sec:heights}.

\end{proof}

\paragraph{Dependence on the number of pairs.}
The bound~\eqref{eq:manyvar} with $\beta=599/200$ also applies to Corollary~\ref{cor:alt}. Perform the basis selection first and use zero for each discarded variable. A term of the retained Pfaffian has the same coefficient in the original Pfaffian. For comparison with Pak's $O(mn^3)$ arithmetic operations and comparisons over $\Q$ \cite[Theorem~1.1]{pak}, let $m=\Theta(n^\alpha)$ with fixed $\alpha\ge0$. Our bound has exponent in $n$, up to arbitrarily small slack,
\begin{equation}\label{eq:density}
 \begin{cases}
  \max(9/4,\,599\alpha/200) & 0\le\alpha\le2,\\
  \max(\alpha+2+1/\alpha,\,599/100) & \alpha\ge2 .
 \end{cases}
\end{equation}
Indeed $R=1+\min(m,n^2)$ in~\eqref{eq:manyvar}. For $\alpha\ge2$ we have $\log_R M=\alpha/2+O(1/\log n)$, so the preprocessing exponent is $u(\alpha)=\alpha+2+1/\alpha$. The bound~\eqref{eq:density} is strictly below $3+\alpha$ for $\alpha<200/133$ or $\alpha>299/100$.

For a stronger comparison, consider the Boolean assignment. We can use the parity search of Geelen, Iwata and Murota \cite{gim} on a reduction of Soma \cite{soma}, choosing the initial feasible set and controlling pivot sizes as in Remark~\ref{rem:altcompare}. With coefficient reduction for $m>n^2$, the exponent obtained by this combination is
\begin{equation}\label{eq:oldratio}
 \begin{cases}
  \max(9/4,\,13\alpha/4) & 0\le\alpha\le1,\\
  2+\alpha+\alpha^2/4 & 1\le\alpha\le2,\\
  \max(5,\,u(\alpha)) & \alpha\ge2 .
 \end{cases}
\end{equation}
Comparing~\eqref{eq:density} and~\eqref{eq:oldratio} shows a strict improvement precisely for
\[
        \frac{9}{13}<\alpha<\frac{399-\sqrt{79201}}{100}
                                \simeq1.17573 .
\]
The upper endpoint is the smaller root of $\alpha^2-7.98\alpha+8=0$. Both estimates apply over any field. Figure~\ref{fig:density} also includes Pak's stated rational bound. The gain over it for $\alpha>299/100$ is explained by preprocessing. In fact, running Pak after the same coefficient reduction costs $O_\varepsilon(M R^{\gamma(M,R)+\varepsilon}+n^5)$ for $m>n^2$, since at most $n^2$ pairs remain and the assignment extends by zeros. All these comparisons concern arbitrary input pairs. For mixed alternating matrices with a separate variable on each of $\Theta(n^2)$ edges, Soma's $O(n^4)$ bound \cite[Theorem~4.3]{soma} has a smaller exponent than both formulas at $\alpha=2$.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=3.1cm,y=1.03cm,font=\sfont\small,
 line cap=round,line join=round,
 rnew/.style={Sea,line width=1.6pt},
 rbase/.style={draw=brown!72!black,line width=1.1pt,dash pattern=on 4pt off 3.2pt},
 rpak/.style={Slate,line width=1pt,dash pattern=on 0pt off 2.3pt}]
\fill[Soft] (0.69230769,2) rectangle (1.175732777,7);
\foreach \y in {2,3,4,5,6,7} {
  \draw[Slate!21,line width=.35pt] (0,\y)--(4,\y);
  \node[anchor=east,Ink] at (-.035,\y) {$\y$};
}
\foreach \x in {0,1,2,3,4} {
  \draw[Slate!21,line width=.35pt] (\x,2)--(\x,7);
  \node[anchor=north,Ink] at (\x,1.97) {$\x$};
}
\draw[Slate] (0,7)--(0,2)--(4,2);
\node[rotate=90,Ink] at (-.36,4.5) {Exponent in $n$};
\node[Ink] at (4.16,2) {$\alpha$};
\draw[rpak] (0,3)--(4,7);
\draw[rnew] (0,2.25)--(.751252087,2.25)--(2,5.99)--(3.72127489,5.99)
    plot[domain=3.72127489:4,samples=21] (\x,{\x+2+1/\x});
\draw[rbase] (0,2.25)--(.69230769,2.25)--(1,3.25)
    plot[domain=1:2,samples=33] (\x,{2+\x+\x*\x/4})--(2.61803399,5)
    plot[domain=2.61803399:4,samples=41] (\x,{\x+2+1/\x});
\begin{scope}[shift={(1.875,-3.27)}]
\filldraw[fill=white,draw=Slate!24,rounded corners=2pt] (.07,5.51) rectangle (2.045,6.87);
\draw[rnew] (.16,6.60)--(.43,6.60);
\draw[rbase] (.16,6.19)--(.43,6.19);
\draw[rpak] (.16,5.78)--(.43,5.78);
\node[Ink,anchor=west,font=\sfont\footnotesize] at (.47,6.60) {Our bound};
\node[Ink,anchor=west,font=\sfont\footnotesize] at (.47,6.19) {Parity search with compression};
\node[Ink,anchor=west,font=\sfont\footnotesize] at (.47,5.78) {Pak as stated};
\end{scope}
\end{tikzpicture}
\caption{Exponents for Boolean alternating completion over $\Q$ with $m=\Theta(n^\alpha)$. The shaded interval marks the strict gain of~\eqref{eq:density} over~\eqref{eq:oldratio}. Curves show upper bounds, omitting arbitrarily small slack.}\label{fig:density}
\end{figure}

\paragraph{Linear matroid parity.}
For column pairs $(u_i,v_i)$ put $A(X)=\sum_i X_i(u_iv_i\T-v_iu_i\T)$. On any $2k$ rows $I$ the principal Pfaffian is
\begin{equation}\label{eq:parity}
     \sum_{|P|=k}\det [\,u_i,v_i\,]_{I,\,i\in P}\prod_{i\in P} X_i,
\end{equation}
with the pairs in increasing order. Over characteristic zero expand the $k$th exterior power of $\sum X_i u_i\wedge v_i$ and cancel $k!$. The identity has integer coefficients and hence holds over every field. Thus the rank is twice the largest number of pairs independent together. The second output of Corollary~\ref{cor:alt} gives these pairs, and setting just their variables to one attains the rank by homogeneity. The pairs of coordinate vectors at the ends of edges give ordinary graph matching \cite{tutte,lov80}.

If the alternating constant has rank at most two, multiplying it by one fresh variable preserves the symbolic rank. Divide by that variable and rescale all the others. Splitting a general constant into several independent variables can change the answer. For instance, write $u\wedge v=uv\T-vu\T$ and in order six consider
\[
 s\,e_1\wedge e_2+t\,e_3\wedge e_4
  +X_1 e_5\wedge(e_1+e_3)+X_2 e_6\wedge(e_2-e_4).
\]
In the expansion above only two terms survive, using one or the other of the first two pairs. The Pfaffian is $(s-t)X_1X_2$. Fixing $s=t=1$ gives rank four from the constant matrix and rules out rank six in every characteristic. Treating $s,t$ as independent gives rank six.

\paragraph{Linear matroid intersection.}
For $A(X)=\sum X_i u_iv_i\T$, the order-$k$ minor on $I,J$ is
\[
  \sum_{|P|=k}\det [u_i]_{I,\,i\in P}\det [v_i]_{J,\,i\in P}
                  \prod_{i\in P}X_i
\]
by Cauchy--Binet. The rank is the largest common independent size. The same two choices recover the set using one column per index in the border of~\eqref{eq:projective}, with no square and with the determinant in place of the Pfaffian. Both reductions explain inclusion in the problem class. Faster specialized bounds are discussed in Section~\ref{sec:literature}.

\Needspace{5\baselineskip}
\subsection{Matching in a matrix with blocks of order two}\label{sec:blocks}

Consider the homogeneous matrix with blocks $X_{\alpha\beta}C_{\alpha\beta}$,
where $1\le\alpha\le\mu$, $1\le\beta\le\nu$ and each $C_{\alpha\beta}$ is
of order two and the symbols are all distinct. The nonzero blocks form a bipartite graph with edge set $E$.
Put $s=1+|E|$ and $d=\mu+\nu+s$. Write $A_I$ for the symbolic matrix
retaining only the blocks in $I\subseteq E$. A matching in the sense of
Hirai and Iwamasa \cite[Eq.~(2.1)]{hi} is a set $I$ for which deleting
any one edge lowers $\rk A_I$.

\begin{corollary}\label{cor:blocks}
In $\Op(d^{9/4}+s^{599/200})$ operations one can find a matching $I$
with $\rk A_I=r_*$ and with rank $r_*$ also at the Boolean assignment $\mathbf1_I$. Within the same bound one can find a minor of order $r_*$ and a term of its determinant with support $I$, including its exponents and coefficient.
\end{corollary}
\begin{proof}
A scan of the blocks and initialization of the factors take $O(d^2)$
operations. Take the point and minor returned by Theorem~\ref{thm:main}(i).
We first make the assignment Boolean and reduce the degrees of the block
graph while keeping this minor nonsingular. The capacity of each vertex
is its number of rows or columns in the minor.

Process the row vertices in turn. At one such vertex let $h$ be its
capacity. For $h=0$ discard the incident variables. Otherwise, if $B$
is the current minor matrix, write its $h$ rows at this vertex as
$\sum_i z_i R_i$, summing over the incident edges with current values $z_i$.
Let $L$ consist of the corresponding columns of the identity, and put
$T_i=R_i B^{-1}L$. Then $\sum_i z_i T_i=I_h$. Replacing these values by
$y_i$ gives determinant ratio $\det(\sum_i y_i T_i)$, by multiplying the
new matrix on the right by $B^{-1}$. This nonzero homogeneous form of
degree $h\le2$ is nonzero on some indicator of at most $h$ edges.
Indeed, singletons test all pure powers and, if $h=2$ and these vanish,
pairs test all mixed coefficients. Set just the chosen variables to one
and the others in the group to zero. Now repeat on the transpose, allowing
only the edges retained in the first pass. The final graph has degrees at
most the corresponding capacities.

Here is the cost of a pass. In the table of Lemma~\ref{lem:round}, use
$L_i=L$, $R_i$ as above and update $(y_i-z_i)I_h$ at each edge.
Keep each group together. Its diagonal subtable supplies all $T_i$,
so a group of $a$ edges takes $O(a^2)$ trials of constant size.
We transfer only after the entire group update. Its nonsingularity suffices for
the transfer formula in that lemma. To split a list of groups, process
the groups preceding the median edge's group, that group alone, and the
following groups, in order, transferring the table after each part as needed.
Both recursive lists have at most half as many edges. At a node of $b$
edges the transfers cost $\Op(b^{9/4})$, giving $\Op(d^{9/4})$ in all
including the initial table. All choices have the same height control
as in Lemma~\ref{lem:round}.

Each nontrivial component is a path or a cycle. In the selected minor each
component contributes a square nonsingular submatrix, since different
components use disjoint rows and columns. For a component with $k$ edges
its order is at least $k$, by summing capacities on one side. Hence the
component's Boolean rank is at least $k$. On every subgraph the Boolean
rank is at most the symbolic rank, and neither total rank can exceed $r_*$. From this point we preserve the ranks of the full component matrices.
The selected minor itself may change.

On a path of at least two edges, whenever an end block has rank two,
delete the next edge. The end block becomes isolated. This preserves both
ranks by elimination using the invertible end block, since its end vertex
has no other edge. The remaining path loses two edges and two units of
rank. Repeat at either end. Isolated edges are indispensable. A remaining
path of $k\ge2$ edges has rank-one end blocks. Any path of $\ell$ edges
with at least one rank-one end has rank at most $\ell$. For even $\ell$
use the smaller side, and for odd $\ell$ the two rows or columns at that
end contribute at most one. Deleting any edge of the remaining path
therefore leaves rank at most $k-1$, since each nonempty piece retains
one old end.

A cycle of $k$ edges has rank $k$. If every block in one of its two
alternating edge classes is invertible, keep just that class. Otherwise
deleting any edge leaves a path of odd length. Its square block matrix is
block triangular in path order, with the opposite edge class on the
diagonal. That class contains a singular block. Thus every retained edge
is indispensable. The graph operations take $O(d^2)$ time even by
repeated scans.

One can also report a nonzero determinant term with this support.
The component ranks just proved give
\[
   r_*=|I|+\#\{\text{isolated invertible edges of }I\}.
\]
Select a fresh nonsingular minor of order $r_*$ at $\mathbf1_I$ by
Lemma~\ref{lem:elim}. After setting the other variables to zero,
every surviving monomial contains each $X_i$ for $i\in I$ because
deletion lowers rank. An isolated invertible block must contribute
both rows and columns, hence exponent two. Homogeneity and the
displayed equality force exponent one on all other edges.
Thus the Boolean determinant is the coefficient of that single
monomial, unchanged in the original minor.
\end{proof}

On an edge list the bound sharpens to $\Op(s^{599/200})$. Sort and
reindex only the incident vertices in $O(s\log(2s))$ index operations.
Each side then has at most $|E|$ vertices, and the factors can be
initialized in $O(s^2)$ time. More precisely, if the nonempty connected
components of the original graph have $s_j$ edges, the bound is
$\Op(s+\sum_j s_j^{599/200})$. Find the components by adjacency
lists, scanning every incidence once, and run the construction
separately. The ranks add and deletions act within one component.
For a full block array add $O((1+\mu)(1+\nu))$ for scanning it. Multiply the component coefficients, correcting for the two permutation signs when the rows and columns are restored to their given order. Counting the cycles of both permutations after sorting takes linear time. The empty graph has rank zero and the empty term has coefficient one.

\Needspace{5\baselineskip}
\subsection{Strong witnesses for linear delta-matroids}\label{sec:delta}

The constant part in Corollary~\ref{cor:alt} allows a further application. We give the reduction in detail because maximizing rank on a specified set of \emph{rows} makes it possible to keep both projection witnesses. We use the matrix presentation of \cite{gim,kw}. On a common public set $E$, side $j=1,2$ has private indices $P_j$, an alternating matrix $A_j$ on $E\sqcup P_j$ over the common field, and a twist $T_j\subseteq E$. A set $F_j\subseteq E$ is feasible if
\begin{equation}\label{eq:dm}
       \det A_j[(F_j\sh T_j)\sqcup Z_j]\ne0
                        \quad\text{for some } Z_j\subseteq P_j .
\end{equation}
Here $\sh$ denotes symmetric difference. Private twists can be absorbed into $Z_j$ and undone on output. Put $d=1+|E|+|P_1|+|P_2|$.

\begin{theorem}\label{thm:dm}
In $\Op(d^{9/4}+(1+|E|)^{599/200})$ deterministic operations one can find feasible $F_1,F_2$, with both $Z_j$, minimizing or maximizing $|F_1\sh F_2|$. In the same bound one can find a disjoint feasible pair maximizing $|F_1\cup F_2|$ or report that no disjoint pair exists. Consequently the bound includes common feasibility, partition, and for one presentation and a partition of $E$ into pairs, finding a feasible set that meets as few pairs as possible in just one element.
\end{theorem}

\begin{proof}
Take the direct sum, using separate copies of $E$. For each twisted public index add a leaf joined to that index by a constant alternating edge of upper entry one. Designate the leaf as the visible copy, and the old index as mandatory. An untwisted public index is its own visible copy. Let $D_0$ be the set of mandatory indices. In a nonsingular constant principal submatrix containing $D_0$, a present leaf forces its old index as partner. Deleting all such paired indices in the Pfaffian leaves exactly the submatrices in~\eqref{eq:dm}, with $F_j$ given by the present visible copies on side $j$. This equivalence works in both directions.

We use two observations for an alternating matrix $B(X)$ obtained by adding independent variable edges, one indeterminate per edge.
\begin{enumerate}
\item For a set $D$ of required rows, over the function field,
\begin{equation}\label{eq:row}
  \rk B(X)[D,{:}]=
  \max\{\,|D\cap I|:\det B(X)[I]\ne0\,\}.
\end{equation}
Independence gives the upper bound on the right. Extend a row basis of the restriction to a full row basis to obtain equality. Algorithmically find a maximizing point for the rectangular matrix by Theorem~\ref{thm:main}, then take such an extension at this point, processing $D$ first. Full symbolic rank of the unrestricted matrix need not be attained.
\item For a nonsingular principal minor so found, use the second construction of Corollary~\ref{cor:alt} at the known point, with this particular minor. A nonzero Pfaffian coefficient specifies disjoint variable edges whose endpoints lie in the minor. Removing their endpoints leaves a nonsingular \emph{constant} principal submatrix. In the perfect-matching expansion the specified edges are forced and the remaining coefficient is, up to sign, precisely the Pfaffian on the remaining vertices. This also proves the converse.
\end{enumerate}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
 x=9.7mm,y=9mm, every node/.style={font=\small},
 vis/.style={circle,minimum size=7mm,inner sep=0pt,draw=Ink,line width=.65pt,fill=Soft},
 aux/.style={vis,fill=white}, paneltitle/.style={font=\sfont\small\bfseries,text=Ink},
 var/.style={draw=Sea,line width=1pt,dash pattern=on 3.3pt off 1.6pt},
 con/.style={draw=Ink,line width=.9pt}]
\foreach \x in {2.35,5.55,9.73}
   \draw[Slate!30] (\x,-.62)--(\x,1.35);
\node[paneltitle] at (.65,1) {(a) Twist};
\node[aux] (a1) at (-.1,0) {$u_j$};
\node[vis] (a2) at (1.4,0) {$v_j$};
\draw[con] (a1)--(a2);
\node[paneltitle] at (3.95,1) {(b) Distance};
\node[vis] (b1) at (3.2,0) {$v_1$};
\node[vis] (b2) at (4.7,0) {$v_2$};
\draw[var] (b1)--(b2);
\node[paneltitle] at (7.64,1) {(c) Disjoint union};
\node[vis] (c1) at (6.34,0) {$v_1$};
\node[aux] (c0) at (7.64,0) {$c_e$};
\node[vis] (c2) at (8.94,0) {$v_2$};
\draw[var] (c1)--(c0) (c0)--(c2);
\node[paneltitle] at (12.21,1) {(d) Negative weight};
\node[aux] (dx) at (10.41,0) {$p_e$};
\node[vis] (d1) at (11.61,0) {$v_1$};
\node[aux] (d0) at (12.81,0) {$c_e$};
\node[vis] (d2) at (14.01,0) {$v_2$};
\draw[var] (dx)--(d1) (d1)--(d0) (d0)--(d2);
\end{tikzpicture}
\caption{Added edges at one public element $e$. For a twist, the old index $u_j$ and the visible copy $v_j$ on side $j$ are joined by a constant edge. The dashed edges in the other panels carry distinct variables. In (d), including the optional $p_e$ forces the center $c_e$ to use $v_2$, leaving neither visible copy after deletion of the selected variable edges.}\label{fig:gadgets}
\end{figure}

\paragraph{Distance.}
Join the two visible copies of each $e$ by a variable edge as in Figure~\ref{fig:gadgets}(b) and let $D$ consist of $D_0$ and all visible copies. Then
\begin{equation}\label{eq:closest}
  |D|-\rk B(X)[D,{:}]
       =\min_{F_1,F_2\ \mathrm{feasible}} |F_1\sh F_2|.
\end{equation}
Given a feasible pair, represent it by constant submatrices as above. For each $e\notin F_1\cup F_2$, add both visible copies and use the variable edge. This misses just one required index per disagreement and gives a nonzero coefficient.

Conversely take an optimizing $I$ from~\eqref{eq:row} and remove the selected variable edges with their endpoints. The remaining constant principal submatrix splits by sides. In it delete all present leaves together with their forced partners. On side $j$ let $W_j$ be the old public indices left, and $Z_j$ the private indices left. Return $F_j=W_j\sh T_j$, feasible by construction. For any $e$ for which all its required indices were present in $I$, there is agreement. If its variable edge was used, both decoded bits are zero. Otherwise both visible copies are present in the constant principal submatrix just before removing the leaves, so both decoded bits are one. This argument allows a mandatory index to be missing from $I$. Each disagreement charges a distinct missing index, which proves~\eqref{eq:closest} and optimality of the returned sets. Replacing $T_2$ by $E\setminus T_2$ and complementing the second output gives maximum symmetric difference. Distance zero detects intersection, and maximum difference $|E|$ detects a partition.

\begin{example}
The qualification about missing indices matters even for $E=\{a\}$. Take two zero matrices of order one and twist only the first. The only feasible pair is $\{a\},\varnothing$. The two visible copies alone form an optimal principal submatrix, using their variable edge. Deleting this edge and its endpoints leaves both old index sets empty. Undoing the first twist recovers the unique answer.
\end{example}

\paragraph{Disjoint covering.}
Instead add a new mandatory vertex $c_e$ for each $e$, with two distinct variable edges from it to the two visible copies. Write $D'_0$ for all mandatory vertices including these centers, and $D'=D'_0\cup\{\text{visible copies}\}$. First test whether the $D'_0$ rows are independent. If they are, maximize the number of $D'$ rows in a nonsingular principal submatrix containing $D'_0$. This maximum is $\rk B(X)[D',{:}]$. To realize both requirements, obtain a witnessing minor at a point for each of the two row sets and preserve both by Lemma~\ref{lem:merge}. Process the rows in the order $D'_0$, $D'\setminus D'_0$, then the rest. These searches can use one common working field and a grid of $O(d^2)$ elements.

In any such minor a selected term must pair each $c_e$ to exactly one visible copy. The remainder decodes to disjoint sets. Conversely every disjoint pair yields such a minor by adjoining the centers and one unused visible copy per element. The number of included $D'$ indices is $|D'_0|+|E|+|F_1\cup F_2|$. Thus the independence test is exact and the row priority gives optimality.

\begin{example}
Maximizing just one of the two ranks can lose the other condition. Take $E=\{a,b\}$ with no private indices. Let the first matrix be zero, twisted at $a$, and the second be a nonsingular alternating block with no twist. The unique disjoint pair is $\{a\},\varnothing$. If only the edge from $c_b$ to the first copy of $b$ is set to one and all other variables to zero, there are three disjoint nonzero edges. Thus the rank is six, maximum in order seven, yet the $c_a$ row is zero. Maximizing the rank on $D'$ alone would allow this point.
\end{example}

\paragraph{Broken pairs and cost.}
As second family take all unions of the prescribed pairs, represented by a direct sum of nonsingular alternating blocks of order two. The nearest such union to $F_1$ differs by one element per pair met exactly once. This proves the parity assertion. All constructions use $O(d)$ rows and columns and $O(1+|E|)$ variables in factor form. Only a constant number of value calls are needed. The additional eliminations, merge and term selections cost $\Op(d^{9/4})$. The output consists of index sets, so works over the original field. All auxiliary coefficients are from the input or $0,\pm1$, and Section~\ref{sec:heights} and Lemma~\ref{lem:round} give the rational height bound.
\end{proof}

The parity objective here counts broken pairs. Even when its optimum is zero, maximizing the number or weight of pairs in a feasible union asks a further question.

\begin{remark}[Comparison for alternating completion]\label{rem:altcompare}
For the input pairs of Section~\ref{sec:literature}, Soma's reduction \cite[\S\S4--5]{soma} and the parity algorithm of Geelen, Iwata and Murota \cite{gim} give a Boolean assignment in $\Op((1+n+m)^{13/4})$ operations using fast multiplication as in~\cite{kw}. To obtain~\eqref{eq:oldratio} we choose a starting set and bound the orders of later pivots. Put $U=[u_1,v_1,\ldots,u_m,v_m]$ and $D=\diag_i\bigl(\begin{smallmatrix}0&X_i\\-X_i&0\end{smallmatrix}\bigr)$. The alternating matrix
\[
 \begin{pmatrix}A_0&U&0\\-U\T&0&I\\0&-I&D\end{pmatrix}
\]
has rank $4m+\rk(A_0+UDU\T)$ at every point, by elimination of the last two block rows. Call the two auxiliary index sets $T,L$ in that order. Put $r_0=\rk A_0$ and $d=r_*-r_0$.

Eliminate a nonsingular principal pivot of $A_0$ of order $r_0$. The remaining original indices now have a zero block among themselves and couple only to $T$. Keep a row basis of this cross block among them, deleting the others with their columns. The deleted rows are fixed linear combinations of retained ones and the columns obey the same relations by alternation. This costs $\Op((1+n+m)^{9/4})$. The reduced order is $4m+w$ with $w\le\min(n-r_0,2m)$ and the symbolic rank is $4m+d$. Write $Q$ for the new constant part. On $T\cup L$ it has the nonsingular form
\[
               \begin{pmatrix}Q'&I\\-I&0\end{pmatrix},
                           \qquad \rk Q'\le r_0 ,
\]
since the correction to the zero block on $T$ factors through the pivot.

In the linear delta-matroid of $Q$ pair the endpoints of each variable edge of $L$. Pair every other vertex with a fresh dummy always present by twisting an isolated zero. For a feasible set with nondummy part $F$, let $\widehat F$ be $F$ enlarged by the endpoints of all variable edges disjoint from $F$. The number of broken pairs equals $4m+w-|\widehat F|$. By the matching expansion of principal Pfaffians, the maximum enlarged size equals symbolic rank. Indeed the edges in a nonzero term leave a nonsingular constant principal submatrix. Conversely each enlargement gives a nonzero coefficient since every variable edge has its own label.

Start at $F_0=T\cup L$ with all dummies present. The initial number of broken pairs is $w$, and the optimum is $w-d$. From any feasible set one search of \cite[\S5]{gim} lowers this number by two or certifies optimality. There are $d/2$ augmentations and at most one final search. Given a fundamental matrix, a search costs $O(M^2)$ by \cite[\S5.2]{gim}.

At most $w$ vertices of $T$ are ever absent, since each is paired with a dummy. In the Pfaffian of $Q[F]$ each present vertex of $L$ forces its partner in $T$. Deleting all such pairs leaves a nonsingular matrix. Its remaining rows from $T$ have rank at most $w+r_0$, since they meet at most $w$ original columns and a submatrix of $Q'$. Thus at most $2w+r_0$ vertices of $L$ are absent. Consequently
\[
                     |F\sh F_0|\le4w+r_0\le4n .
\]
Compute the fundamental matrix at $F_0$ once. By the principal pivot identity \cite[Theorem~2.1]{gim} its principal submatrix on $F\sh F_0$ is nonsingular, and pivoting there gives a fundamental matrix at $F$. The dummies stay fixed. Each recomputation uses an inverse of order $O(\min(n,m))$, a bounded number of products with axes at most $O(m),O(m),O(\min(n,m))$ up to permutation, and $O(M^2)$ other operations. The transform and height argument in Proposition~\ref{prop:priority} below applies to these searches as well.

For optimal $F$, the indicated term of the Pfaffian on $\widehat F$ gives a Boolean assignment by one application of Lemma~\ref{lem:round}. In~\eqref{eq:projective} for this submatrix start at $(0,1)$ on the term and $(1,0)$ elsewhere. The determinant is its coefficient squared. For each pair choose $(1,0)$ or $(1,1)$ while preserving nonvanishing, possible by linearity before squaring. Thus the assignment maximizes rank on the input pairs. This conversion costs $\Op(M^{9/4})$.

For $m\le n$, square pivots and $d\le2m$ give $\Op((1+n)^{9/4}+M^{13/4})$ in total. For $1\le\alpha\le2$ and $m=\Theta(n^\alpha)$ each recomputation and search has exponent at most
\[
           U(\alpha,\alpha,1)=2\alpha+(2-\alpha)^2/4 .
\]
There are $O(n)$ searches. The preparation and Boolean conversion are covered by the resulting exponent $2+\alpha+\alpha^2/4$. For $\alpha\ge2$ first apply the coefficient reduction of Corollary~\ref{as:resize}. The remaining at most $n^2$ pairs cost $\Op((1+n)^5)$ by the same argument, padding by zero pairs if needed. This proves~\eqref{eq:oldratio}.
\end{remark}

\paragraph{Arbitrary diagonals in characteristic two.}
The same result holds under the convention allowing symmetric presentations with an arbitrary diagonal in characteristic two. The connection with projection is known \cite{gim,kw}. Here is a conversion over the original field that needs no extraction of square roots. For $A=(a_{ij})$ put $u_i=a_{ii}$, add one private index $\star$, and form the alternating matrix
\[
 H=\begin{pmatrix} (a_{ij}^2+u_i u_j)_{ij}&u\\u\T&0\end{pmatrix}.
\]
For a set $S$ of old indices, put $S'=S$ if $|S|$ is even and $S'=S\cup\{\star\}$ otherwise. Then $\Pf H[S']=\det A[S]$. Indeed the contributions of a permutation and its inverse cancel in the determinant unless the permutation is an involution. Writing $V(J)$ for the matched vertices, we obtain a sum over partial matchings $J$ of $S$, with summand
\[
   \prod_{ij\in J} a_{ij}^2 \prod_{i\in S\setminus V(J)}u_i .
\]
In the Pfaffian expansion, specify the edges on which the $a_{ij}^2$ term is chosen. The other vertices, possibly including $\star$, can be paired arbitrarily and give precisely the remaining diagonal factors. The number of such pairings is odd, by successively pairing the first remaining vertex, including one pairing for the empty set. This proves the identity. The other lift of $S$ has odd order and is singular. Forming $H$ takes $O(d^2)$ operations, and discarding the extra private index restores the original witnesses.

\Needspace{5\baselineskip}
\subsection{All prefixes of a row order in an alternating pencil}\label{sec:rowgreedy}

With many distinct rewards, maximizing rank on one row set at a time could require a linear number of searches. A point maximizing the full rank need not suffice. For instance,
\[
       \begin{pmatrix}0&X&0\\-X&0&1\\0&-1&0\end{pmatrix}
\]
has rank two even at zero, where the first row disappears. We will use a forest at a maximizing point to represent the ranks of \emph{all} row sets by lists of constant vectors. Each list can then be passed to just one of two smaller problems.

\begin{proposition}[Row priorities]\label{prop:rowgreedy}
Let $B(X)=B_0+G X V$ be alternating of order $n$, where $B_0$ is alternating,
$V=U\T$, $G=U J$ and
$J=\diag_i\bigl(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\bigr)$.
Here $U$ has $2m$ columns and $X=\diag_i(X_i I_2)$. Put $b=1+n+m$, $M=1+m$.
For any ordering of the rows we can deterministically find their greedy basis over $\F(X)$ in $\Op(b^{9/4}+M^{599/200})$ operations. Within this bound we can also find a Boolean assignment attaining all prefix ranks simultaneously, and the index set and coefficient of a nonzero term of the principal Pfaffian on that basis.
\end{proposition}
\begin{proof}
Use a common working grid of $O(b^2)$ elements and a common current modulus as in Lemma~\ref{lem:grid}. By Theorem~\ref{thm:main}(i) take a point of maximum rank $r$, before alphabet restriction. On the original alternating pencil select a row basis there and its nonsingular principal pivot. Let $B$ denote the current numerical matrix, $P$ its zero-extended principal pivot inverse, and $K$ the $h=n-r$ columns of $I-PB$ outside the pivot. These form a basis of the kernel with the identity on the outside positions. Take
\[
          R=VK,\qquad C=-VPG,\qquad L=K\T G=R\T J.
\]
These are the data of~\eqref{eq:lcr} with the zero rows and columns at pivot positions omitted from the terminals, since $B\T=-B$ and $P\T=-P$. Thus $L T_C(X)R=0$, with $X$ now denoting displacements. At a regular displacement $Z$, the normalized kernel basis becomes
\begin{equation}\label{eq:prker}
          K(Z)=K-PG T_C(Z)R .
\end{equation}
Indeed multiplication by $B+G Z V$ gives $(I-BP)G T_C(Z)R=0$, and the outside rows do not change.

\paragraph{The forest at maximum rank.}
If $m=0$, numerical elimination and Corollary~\ref{cor:alt} suffice. Otherwise, select actual columns $\widehat R=R[:,J_0]$ forming a basis, so $R=\widehat R H$ with $H[:,J_0]=I$. This takes $\Op(b^{9/4})$. The reduced terminal has at most $2m$ columns. Apply Theorem~\ref{thm:warm} to $(C,\widehat R)$ from the empty state with $q=m$. This costs $\Op(M^{5/2})$ since the initial potential is $O(M\log(2M))$.

Move to its regular output point, keep the pivot positions and recompute the full data. They agree with the updated tables by~\eqref{eq:shift} and $VK(Z)=R+C T_C(Z)R$. In particular, the full and reduced terminals retain both relations above, since they are multiplied on the left by the same matrix. They have the same column space on every restriction to block rows. Extend the probe coefficients by zeros outside $J_0$. In what follows $R$ denotes the full updated terminal, and $L=R\T J$ still satisfies $L T_C(X)R=0$. Thus $L$ annihilates the transfer with the reduced terminal too.

Retain the final forest in the proof of Theorem~\ref{thm:warm}. At threshold one a stop requires zero requests and all trees are small enough to be tested. Thus the second and third types of tables in~\eqref{fo:tables} vanish and every candidate passes~\eqref{fo:inner}. By~\eqref{fo:stationary}, $LQ=0$. Every active block has nonzero $L_i=R_i\T J_i$, while $Q$ is the identity on excluded trees. Thus all trees are candidates.

Write the trees as $B_1,\ldots,B_c$. On tree $j$ denote its probe and predicted row by $b_j,a_j$, with zero extension when convenient. Let $H_j=\ker a_j$ within its own coordinates. This is the image of the corresponding diagonal block of $Q$. Put
\[
       D=[\,b_1\ \cdots\ b_c\,],\qquad
       C_0=\sum_j E_{B_j} C E_{B_j}.
\]
We have $R=D R_0$ by~\eqref{fo:rankone}. Moreover there is a constant matrix $F$ such that
\begin{equation}\label{eq:prcross}
          (C-C_0)w=D Fw\qquad (w\in\bigoplus_j H_j).
\end{equation}
Indeed the inactive rows vanish on this space by the second table. The third table puts the output on $B_j$ in the line of $b_j$ after masking the input on $B_j$. Thus row $j$ of $F$ can be the row of $C-C_0$ at any nonzero coordinate of $b_j$, divided by that coordinate. The same row selection gives $R_0$ from $R$.

Set $W=T_{C_0}(X)D$. Its $j$th column $w_j$ uses only the variables of $B_j$, has zero constant term and lies in $H_j$ by~\eqref{fo:inner}. Its power series coefficients span $H_j$. Indeed the linear coefficients give the probe vectors on individual blocks. Modulo their span, the mixed quadratic coefficient on each tree edge has nonzero entries at both ends by safety and zero elsewhere. These $|B_j|-1$ vectors are independent by deleting leaves. This gives $2|B_j|-1=\dim H_j$ independent coefficients.

\paragraph{One column per tree.}
By~\eqref{eq:prcross},
\[
        T_C(X)R=W(I-FW)^{-1}R_0 .
\]
In fact the right side solves $Y=T_{C_0}(X)(R+(C-C_0)Y)$, which is equivalent to $(I-XC)Y=XR$. All inverses exist at zero. Consider the $(c+n)$ by $(c+h)$ matrix
\[
         M(X)=
          \begin{pmatrix}
             I_c-FW & R_0\\
             PGW & K
          \end{pmatrix}.
\]
For $S\subseteq [n]$ append the unit columns $e_{c+v}$ for $v\in S$, obtaining $M_S(X)$. Then
\[
       \rk M_S(X)=c+\rk[\,K(X)\ \ (e_v)_{v\in S}\,]
                   =c+h+\rk B(X)[S,{:}].
\]
The first equality eliminates the upper left block and uses~\eqref{eq:prker}. The second takes the quotient by the kernel of the shifted pencil and uses alternation to pass from columns to rows. Translation of the variables and field extension both preserve every symbolic row rank.

Quotient the constant ambient space by the last $h$ columns of $M(X)$, which are independent because of $K$. Write $z_v$ for the image of $e_{c+v}$ and $\mathcal U_j$ for the list of images of $e_j$ and
\[
        \begin{pmatrix}-F\\ PG\end{pmatrix}u
             \qquad (u\text{ in a basis of }H_j),
\]
with zero extension. In the quotient replace tree column $j$ by a generic linear combination of $\mathcal U_j$, using independent variables at all list positions. This preserves the rank for every choice of appended columns. Indeed the coefficients of the power series for column $j$ span exactly the span of $\mathcal U_j$. A minor is multilinear in the tree columns it uses. As these have disjoint variables, the coefficient for a product of one monomial per such column is the minor evaluated on the corresponding coefficient vectors. Hence the minor is identically zero precisely when it vanishes on every choice from the lists. This argument uses the series only in the proof.

\paragraph{A minimum formula and its minimizer.}
For a set $A$ of row indices and a set $T$ of trees put
\[
       Z_A=\Span\{z_v:v\in A\}, \qquad
       U_T=\Span\bigcup_{j\in T} \mathcal U_j .
\]
The row rank on $A$ is
\begin{equation}\label{eq:prmin}
       f(A)=\min_{T\subseteq[c]}\{\dim(Z_A+U_T)-|T|\}.
\end{equation}
This is the rank version of Rado's independent representative theorem \cite{rado} in a quotient. We give a constructive proof. Project the lists modulo $Z_A$. Use Theorem~\ref{thm:main}(i) on the generic columns in this quotient. Each variable occurs in one column, so for a list vector $u$ in position class $j$ its coefficient is given by the factors $u e_j\T$. Let $P'$ index a column basis at the maximizing point. The rank before projection, including the appended $z_v$ for $v\in A$, is $\dim Z_A+|P'|$. Subtracting $c$ gives the desired row rank by the two preceding rank equalities. Each expression in~\eqref{eq:prmin} bounds this rank above, by allowing one further dimension for every tree outside $T$.

Start a search from all tree indices outside $P'$. At each reached list, first check whether any projected vector lies outside the selected column span. If none does, follow the nonzero coordinates of the vectors in the selected basis. An outside vector cannot occur. Otherwise take a shortest path $j_0,\ldots,j_t$ from a starting index to such a list. Replace the basis columns at $j_1,\ldots,j_t$ by the vectors witnessing the consecutive steps. Their coordinates on these positions are triangular with nonzero diagonal, since a later nonzero would shorten the path. Now append the outside vector from $j_t$. The new choices use distinct lists, and they contradict maximality. Thus for the reached set $T$ the projected lists span exactly the basis positions in $P'\cap T$. Inclusion in one direction follows by closure, and in the other because each such basis column is a linear combination of its own list. Since $T$ contains all indices outside $P'$, this gives equality in~\eqref{eq:prmin}.

\paragraph{All prefixes at once.}
Bisect the ordered row indices into an initial half $A$ and the rest. Find a minimizer $T$ for $A$. For the first half keep its $z_v$ and the lists in $T$. For the second half keep its $z_v$ and the remaining lists, projecting all of them modulo $Z_A+U_T$. Indeed $g(S,J)=\dim(Z_S+U_J)-|J|$ is submodular on the disjoint union of row and tree indices, by the dimension formula. For $S\subseteq A$ and any minimizer $J$ for $S$,
\[
   g(S,J\cap T)+g(A,J\cup T)\le g(S,J)+g(A,T).
\]
Equality follows from minimality, so $J\cap T$ remains optimal for $S$. Dually, for $S\supseteq A$ one can take an optimum containing $T$. Thus the two new minimum formulas give $f(S)$ for $S\subseteq A$ and $f(A\cup S)-f(A)$ for $S$ in the second half, respectively. Both functions are zero on the empty set. Recurse down to single rows and retain just those with increment one. This gives the required greedy basis.

\paragraph{Cost and heights.}
The lists have total length at most $2m$ and are formed in $\Op(b^{9/4})$ operations by matrix multiplication. For a node of size $s$, counting rows and list positions, work in the span of its vectors. The ambient dimension is at most $s$. Extend the selected columns in the projection to a basis, form all coordinates by one product with its inverse, and scan the resulting arrays. Together with projection and compression of both child spans this takes $\Op(s^{9/4})$ by Lemmas~\ref{lem:mm} and~\ref{lem:elim}. For total list length $\ell$ there is one variable per list position. Thus by Theorem~\ref{thm:main}(i) the rank call takes $\Op(s^{9/4}+(1+\ell)^{599/200})$, using a prefix of the common grid and the current modulus, before alphabet restriction. Empty sets of trees or zero-dimensional spaces need only numerical rank computations and scans. No list is duplicated, so at each level the sum of $s$ is $O(b)$ and the sum of $\ell$ is at most $2m$. There are $O(\log(2b))$ levels, giving the asserted total.

Over $\Q$ the initial lists and vectors have polynomial height by Theorem~\ref{thm:warm} and Section~\ref{sec:heights}. At each node use a basis selected from the surviving images. All coordinates are those of original vectors modulo the span of a subset of the original vectors. Lifting the basis and adjoining a basis of the contracted span gives a single system in the original data, so its minors bound the coordinate heights. Numerical representatives computed in recursive rank calls are discarded after finding the minimizing index set.

Finally run Corollary~\ref{cor:alt} on the principal submatrix of the \emph{original} pencil on the greedy basis. It is nonsingular over the function field, so this returns the required term indices and coefficient within the same bound. Its Boolean assignment also attains every symbolic prefix rank simultaneously, since the basis remains independent there.
\end{proof}

For many variables we may first use the coefficient basis of Corollary~\ref{as:resize}. This preserves the symbolic ranks of every row subset by the same substitutions of linear forms. Both the Boolean assignment and the chosen term extend by zeros. Thus~\eqref{eq:manyvar} with $\beta=599/200$ applies as well, splitting the slack as in Section~\ref{sec:assembly}.

\Needspace{5\baselineskip}
\subsection{Signed weights and private indices}\label{sec:weighted}

\paragraph{Reducing the private sets.}
Put $e_0=1+|E|$. In Theorem~\ref{thm:dm} one may replace $d^{9/4}$ by $d e_0^{\gamma(d,e_0)}$ under individual array access, with $\gamma$ as in~\eqref{eq:widthpower} and slack on $e_0$ alone. We will use this refinement for the signed objectives as well.
For a presentation $A$ on $E\sqcup P$ keep a spanning set $P'$ of columns of
$A[E,P]$, taking a basis if necessary, so $|P'|\le |E|$. For each $S\subseteq E$,
\[
   \exists Z\subseteq P\ \det A[S\sqcup Z]\ne0
   \quad\Longleftrightarrow\quad
   \rk A[S,S\sqcup P]=|S|.
\]
In one direction restrict the independent rows.
In the other extend $S$ to a row basis of $A[S\sqcup P]$ and take
its principal minor. Replacing $P$ by $P'$ preserves the rank condition
since the column relations restrict to $S$. Thus we may use the actual
principal submatrix on $E\sqcup P'$. Every recovered private set is
already a witness on the original indices, before undoing private twists.
This reasoning applies also to symmetric matrices, so it precedes
the diagonal conversion in characteristic two. Lemma~\ref{lem:wide} with $T=e_0,H=d$ finds the basis in $O_\varepsilon(d e_0^{\gamma(d,e_0)+\varepsilon})$ time, keeping all private indices
if $|P|\le |E|$. Apart from the cross block only the retained square
of order $O(e_0)$ is needed. Take $P^\prime=\varnothing$ if $E=\varnothing$. Undoing private twists takes $O(d)$ operations. If a sequential scan of every input entry is required, add $O(d^2)$.

\begin{corollary}[Weighted symmetric differences and disjoint covering]\label{cor:dmweights}
With signed weights from an ordered field, one can minimize or maximize the weight of $F_1\sh F_2$, maximize the weight of $F_1\cup F_2$ subject to disjointness, or minimize the sum of penalties on broken pairs for a partition into pairs. The algorithms return the feasible sets and their private witnesses, or report infeasibility, in $O_\varepsilon(d e_0^{\gamma(d,e_0)+\varepsilon}+e_0^{599/200+\varepsilon})$ deterministic operations, with no restriction on the number of distinct weights.
\end{corollary}
\begin{proof}
We first show how to impose priorities on $O(e_0)$ designated rows $D$ of any of the alternating pencils $B(X)$ used here. Give some of those indices mandatory status, and assign nonnegative rewards to the others. To maximize reward in a nonsingular principal submatrix containing the mandatory indices, take a row basis of $C=B(X)[D,{:}]$ over $\F(X)$ with mandatory rows first, followed by decreasing reward. A dependence among the mandatory rows certifies infeasibility. Otherwise the greedy basis saturates the rank of every prefix. Let $w_1\ge\cdots\ge w_t\ge0$ be the rewards on the optional designated rows, and set $w_{t+1}=0$. If $p_i$ rows are chosen among the first $i$ of these, the total reward is $\sum_{i=1}^t(w_i-w_{i+1})p_i$. The greedy basis maximizes all $p_i$ simultaneously, hence also the total reward. Extending this basis to a row basis of $B$ gives a nonsingular principal submatrix. Conversely the designated rows of any nonsingular principal submatrix are independent and can be extended to a basis of $C$ without decreasing reward.

Apply the private-index reduction before constructing the pencils. In each resulting pencil order the rows as above, placing all undesignated rows last. Apply Proposition~\ref{prop:rowgreedy}. Each variable edge on $u,v$ has the required form with column pair $(e_u,e_v)$ in the orientation of the edge. The mandatory rows are independent precisely when the greedy basis contains them all. In this case the principal minor and its term give the data required by the decoding argument of Theorem~\ref{thm:dm}. Ties can be resolved by index.

For nonnegative discrepancy costs $w_e$, give every required index for $e$ in~\eqref{eq:closest} reward $w_e$, with no mandatory constraint. The missing reward bounds the discrepancy cost from above, by the injection in that proof. Conversely any feasible pair gives a minor missing exactly its discrepancy cost. A negative cost is handled by toggling $e$ in the second twist, using $|w_e|$ and adding the constant $w_e$ to the objective. Undo the toggle on output. Negating the costs gives maximization. For a pair of penalty $w$, assign both endpoints cost $|w|$ and use the family of unions of pairs as in Theorem~\ref{thm:dm}. For $w<0$ twist this family at one endpoint of the pair. Its closest pattern now costs $|w|$ for an unbroken pair and zero for a broken one, giving the requested penalty after adding $w$. In particular, for a negative penalty and broken-pair indicator $x$,
the distance contribution is $|w|(1-x)$, and
$w+|w|(1-x)=wx$. These nearest patterns may be chosen separately
in each pair.

For disjoint covering retain all mandatory indices in the center construction. When $w_e\ge0$, give each visible copy reward $w_e$. When $w_e<0$, make both visible copies mandatory and add an optional vertex $p_e$ of reward $-w_e$ joined only to the first copy by a fresh variable edge, as in Figure~\ref{fig:gadgets}(d). In a nonzero term the center uses one visible copy. For negative weight, if the optional vertex occurs it uses the first copy and forces the center to the second, leaving neither for the decoded sets. If it is absent, exactly one copy remains. Conversely both choices are possible for the corresponding disjoint pairs, using the optional vertex exactly when neither set contains $e$. The reward in either sign case is $|w_e|+w_e\mathbf1_{e\in F_1\cup F_2}$.

After reducing the private sets there are $O(e_0)$ rows, columns and variables. Adding the preprocessing cost $O_\varepsilon(d e_0^{\gamma(d,e_0)+\varepsilon})$ to Proposition~\ref{prop:rowgreedy} gives the stated bound. Sorting takes $O(e_0\log(2e_0))$ comparisons and elementary operations by mergesort. Weights enter only sign tests, comparisons, negations and sums, preserving polynomial bit lengths for rational data.
\end{proof}

\begin{remark}[Comparison for signed objectives]\label{rem:dmcompare}
The general deterministic weighted intersection algorithm
\cite[Theorem~1.1]{matoya} gives an $O(d^5)$ bound for the objectives
of Corollary~\ref{cor:dmweights} by a linear increase in dimension.
On one side take the direct sum of the inputs on separate copies and
a free bit $c$ per element, realized by projecting away the partner
of a nonsingular alternating pair. On the other side put an alternating
triple on the two bits $a,b$ and $c$, with all upper entries one.
Its feasible triples have even parity, so $c$ is the discrepancy bit.
Setting instead the $ab$ entry to zero, with its opposite entry also
zero, forbids $(1,1,0)$ and makes $c$ the union bit of a disjoint pair.
For broken pairs start with one input, take $a,b$ to be the two bits
of each prescribed pair and use one free bit $c$ per pair. In all cases
weight only the $c$ bits, negating the weights for minimization.
\end{remark}

\Needspace{5\baselineskip}
\subsection{A comparison using ordinary parity search}\label{sec:priority}
The next bound is a separate consequence of the row formulation and the unweighted algorithm of Geelen, Iwata and Murota. It uses the special form of the variable edges in the reductions above. We include it to make the comparison in Table~\ref{tab:comparison} precise.

\begin{proposition}[One parity search per priority decision]\label{prop:priority}
For the signed objectives of Corollary~\ref{cor:dmweights} one also has the
deterministic bound $O_\varepsilon(d e_0^{\gamma(d,e_0)+\varepsilon}+e_0^{13/4+\varepsilon})$.
\end{proposition}
\begin{proof}
Use the private-index reduction above. We implement the greedy row
decisions of that corollary by the augmenting search of Geelen, Iwata
and Murota \cite[\S5]{gim}. Write $B(X)$ on $V$ as the constant
alternating matrix $Q$ plus independent variable edges. Pad with one
isolated zero index if necessary to make $|V|$ even. For $S\subseteq V$
the rows of $S$ are independent over $\F(X)$ precisely when some
nonsingular principal submatrix contains $S$, by~\eqref{eq:row}.

Form a constant alternating matrix from $Q$ by adjoining, for each
variable edge $uv$, two new leaves attached to $u$ and $v$ respectively
with upper entries one. Pair these two leaves with each other in the
parity problem. Pair each original $v$ with a new dummy $w_v$.
On the dummy set $W$ take a separate alternating block with upper entries
one between $w_u,w_v$ for distinct $u,v\notin S$, zero elsewhere.
Twist the entire set $W$. The feasible dummy subsets are exactly
$W\setminus T$ for even subsets $T$ of the dummies outside $S$.
Indeed every even principal Pfaffian of the all-ones strict upper
triangle is one, by expansion in its first row.

A feasible set with no broken pair exists precisely when the rows of
$S$ are independent. To see this, let $I$ be its original vertices.
They include $S$, and each selected pair of leaves forces the two
corresponding endpoints in $I$. These endpoints are all distinct.
Deleting the leaves and their forced partners leaves a nonsingular
constant principal submatrix. Thus the selected variable edges give
a nonzero coefficient of $\Pf B(X)[I]$. Conversely, take a nonzero
coefficient on any such $I\supseteq S$, add the leaf pairs for its
edges and select the dummies indexed by $I$. This works because both
$|I|$ and $|V|$ are even.

Start with $S=\varnothing$ and the empty feasible set. Indeed all dummies may be absent at this stage. Maintain a
feasible set with no broken pair. Try adjoining a row $v$ to $S$.
If $w_v$ is present, the witness already works. Otherwise the even
set of absent dummies contains $w_v$ and another dummy. Add these two
dummies alone. For the enlarged $S$ this gives a feasible set with
exactly two broken pairs. From any feasible set the search
of \cite[\S5, Lemmas~5.1--5.2 and \S5.1]{gim} either certifies optimality
or reduces the number of broken pairs by two. Thus a single search
decides the insertion and returns a new witness on success. On failure
restore the previous state, reporting infeasibility if the row was
mandatory. At the end, $I$ contains every row of the greedy basis. It cannot contain an additional designated row, since that row was rejected as dependent. Thus $I$ and the chosen leaf pairs already specify the
principal submatrix and term needed for decoding.

The augmented order $b$ is $O(e_0)$. Per trial, recompute the
fundamental matrix by principal pivoting on the untwisted feasible
subset using one inverse and a constant number of products
\cite[\S2.1]{gim}. This costs $\Op(b^{9/4})$ by
Lemmas~\ref{lem:mm} and~\ref{lem:elim}. A single search costs $O(b^2)$
by \cite[\S5.2]{gim}. There are $O(e_0)$ trials. Resolve ties by index order. Only the new feasible set is carried to the next trial, so pivot calculations never build on a chain of old pivots.

Over $\Q$ the fresh pivot entries have polynomial height by minors.
Within a search, write $A$ for the initial fundamental matrix.
Each new transform column has the form
$A^\times_{zp} A^\times_q-A^\times_{zq} A^\times_p$ in the current
extended matrix $A^\times$, where $p,q$ are original indices and
$z$ denotes an earlier index \cite[\S5]{gim}.
On the original rows its entries are homogeneous polynomials in $A$
of degree at most one more than that of the column indexed by $z$,
with coefficient absolute sum at most doubled. There are $O(e_0)$
transforms. Between two transforms the same formula uses products of
two entries involving original indices. Clearing a common denominator
in $A$ therefore gives polynomial bit lengths throughout.
\end{proof}

\Needspace{8\baselineskip}
\section{Scope of the results and companion formalization}\label{sec:verification}

\paragraph{Which cost is paid for recovery?}
In a completely general pencil the row and column sets of a maximizing minor and a maximizing point are already available at the value bound. For the lexicographically least support, sequential deletion needs at most two exact forest calls per variable. The interval method of Corollary~\ref{as:outsize} needs only $O(1+|S|\log(2M))$ calls after the value search. In particular the worst-case value bound suffices for full recovery when $|S|=O(M^{99/200})$, or, by Proposition~\ref{as:complement}, when the sum of the coefficient ranks exceeds the rank gain by only $O(M^{399/1000})$. For an alternating pencil, selecting a Pfaffian term takes just one series of low-rank decisions. The two tasks differ even if both outputs are interpreted as subsets of $[m]$. An open algorithmic question suggested by the proof is whether one can match the value bound for the lexicographic support of an arbitrary rank-two pencil. Another issue is the large size of the fixed constants in the subcubic bound. The exponents describe asymptotic operation counts and offer no estimate of a practical crossover size.

\paragraph{Relation to Lean.}
The main Lean~4 theorem is
\href{https://github.com/tomabou/math/blob/a9c74f3ff31b340994f0bbb70b8bc4939671ff82/rank2-edmonds/Rank2/Compiled.lean\#L24}{\texttt{Rank2.compiled}} in \texttt{Rank2/Compiled.lean}. Its two output modes correspond to the rank and to the rank together with the lexicographically least support in Theorem~\ref{thm:main}. For every positive slack it fixes a precision and a finite list of natural numbers before the mode, dimensions, field and input are chosen. The same procedure works for all those inputs. For the rank and mask outputs it includes the first assertion of
Corollary~\ref{as:resize}. With $R=1+\min(m,np)$ and $\beta$ equal
to $599/200$ or $7/2$ according to the mode, the charge in
\href{https://github.com/tomabou/math/blob/a9c74f3ff31b340994f0bbb70b8bc4939671ff82/rank2-edmonds/Rank2/Resize/Fast.lean}{\texttt{Resize.fastTime}}
is proportional to
\[
   N^{9/4+\varepsilon}+M R^{5/4+\varepsilon}+R^{\beta+\varepsilon}.
\]
Since $R\le M\le N$, the middle term is at most the first.
For dense inputs the formal statement allows an additional
$800(m+1)np+400N$ operations. The sharper width bound~\eqref{eq:manyvar}, the dependence on the output size in~\eqref{eq:outcost} and the complementary bounds of Proposition~\ref{as:complement} are proved here. The specialization \texttt{Rank2.compiled\_strict} gives exponents $2.996$ and $3.501$ in $N$ on factored inputs.

The contract \texttt{UniformResult.Statement} refers to a single execution with fields for the answer, work and peak height. The work field is an upper charge in the unit-cost model. Changing the height monitor leaves the answer and work unchanged. The rational bounds use \texttt{Complete.Binary}. The support contract \texttt{Pencil.Solution} includes the \emph{existence} of a corresponding term and realizing points. The compiled theorem returns no array of exponents, numerical point or minor indices. Separate theorems for programs indexed by the input dimensions give three-value assignments and minors (\href{https://github.com/tomabou/math/blob/a9c74f3ff31b340994f0bbb70b8bc4939671ff82/rank2-edmonds/Rank2/Forest/GridCanonical.lean}{\texttt{Rank2.Triple.automatic}}) and, with inclusion-minimal support, the exponents and signed coefficient of a nonzero term (\href{https://github.com/tomabou/math/blob/a9c74f3ff31b340994f0bbb70b8bc4939671ff82/rank2-edmonds/Rank2/Forest/GridComplete.lean}{\texttt{Rank2.Triple.complete}}). The witness algorithms of Sections~\ref{sec:rounding} and~\ref{sec:recovery} and the applications of Section~\ref{sec:applications} have their own mathematical proofs here. The compiled theorem makes no claim about the delta-matroid algorithms.

The two developments share the search strategy. Some implementations differ. For example, the formalization uses an integral matrix multiplication library \cite{oai-lean} and a fixed $481$-sample argument in the inner search. The paper uses Lemma~\ref{lem:mm} and the specialization proof of Lemma~\ref{int:sample}. No step of the mathematical proof requires running a proof assistant or accepting a statement from the companion files.

\paragraph{Materials and contact.}
The \href{https://github.com/tomabou/math/tree/a9c74f3ff31b340994f0bbb70b8bc4939671ff82/rank2-edmonds}{\texttt{rank2-edmonds} directory of \texttt{tomabou/math}}
pins Lean~4.34.1 and the dependency revisions.
From that directory, run \texttt{bash verify.sh} to check file digests,
obtain the mathlib cache, build the library, run the audits and examples,
and replay the kernel in a fresh environment. For a shorter check of the
main theorem after obtaining the cache, run \texttt{lake build Rank2.Compiled}.
The \href{https://github.com/tomabou/math/blob/a9c74f3ff31b340994f0bbb70b8bc4939671ff82/rank2-edmonds/VERIFY.md}{verification guide}
lists the individual commands and the results of the original checks.
The author can be reached through the repository account \href{https://github.com/tomabou}{\texttt{tomabou}}.

\paragraph{Methodology.}
OpenAI Codex (Astra 6.3), including parallel agents, was used in the development of the algorithms and proofs from the research materials, the Lean formalization, the preparation and translation of the English and Japanese manuscripts, literature searches and verification of references. Separate passes checked the mathematical arguments against the descriptions of the algorithms and the formal statements. Small finite-field examples were enumerated by scripts to test, among other things, the variable reduction and interval decisions in Corollaries~\ref{as:resize} and~\ref{as:outsize}, the bordered tests and coefficient signs in Proposition~\ref{as:complement}, the decoding of private indices in Section~\ref{sec:delta} and the simultaneous row conditions in Section~\ref{sec:rowgreedy}. These computations are supplementary checks. The bounds and correctness arguments are independent of the experiments.
In this revision OpenAI Codex helped compare input formats and output
guarantees, relate the bounds to the Lean declarations and update the
verification instructions.

\FloatBarrier
\begingroup
\renewcommand{\baselinestretch}{1.032}\small
\phantomsection
\endgroup
\end{document}